\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem}
\usepackage{xcolor,tikz}
\usepackage[margin=2.6cm]{geometry}
\usepackage[colorlinks,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{calculation}[theorem]{Finite calculation}
\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb{E}}
\renewcommand{\Pr}{\mathbb{P}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Var}{\mathcal{V}}
\newcommand{\Dt}[1][t]{D_{#1}}
\newcommand{\Def}[1][t]{\Delta_{#1}}
\newcommand{\kap}[1][t]{\kappa_{#1}}
\newcommand{\aval}{0.198256}
\newcommand{\qval}{\tfrac{50109}{62500}}
\newcommand{\qzero}{q_0}
\newcommand{\qzeroval}{\tfrac{80177}{100000}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\unl}[2][\sigma]{[\![#2]\!]_{#1}}
\newcommand{\cnn}[1]{F(#1)}
\newcommand{\para}[1]{\paragraph{#1}}

\newcommand{\archivedoi}{}
\newcommand{\archiveref}{\ifx\archivedoi\empty\TODO{Zenodo DOI of the certificate archive: set \texttt{\protect\textbackslash archivedoi} in \texttt{main.tex}}\else\href{https://doi.org/\archivedoi}{doi:\nolinkurl{\archivedoi}}\fi}

\allowdisplaybreaks[1]

\renewcommand{\archivedoi}{10.5281/zenodo.25877489}

\title{Bipartite distance and multipartite stability\\ in clique-free graphs}
\author{%
J\'ozsef Balogh\thanks{Department of Mathematics, UIUC, Urbana, IL, USA. E-mail: \texttt{jobal@illinois.edu}. Partially supported by NSF grants RTG DMS-1937241, FRG DMS-2152488, and DMS-2554179, UIUC  Campus Research Board Award RB26026, the  Simons Collaboration grant [SFI-MPS-TSM-00013107, JB].}
\and 
Ignacy Buczek\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'ow, Poland. E-mail: \texttt{ignacy.buczek@doctoral.uj.edu.pl}. Work of this author was supported by the National Science Centre grant 2021/42/E/ST1/00193.}
\and 
Ce Chen\thanks{Centro de Modelamiento Matemático (CMM), Universidad de Chile, Santiago, Chile. E-mail: \texttt{ce.chen@cmm.uchile.cl}.}
\and 
Andrzej Grzesik\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'ow, Poland. E-mail: \texttt{andrzej.grzesik@uj.edu.pl}. Work of this author was supported by the National Science Centre grant 2021/42/E/ST1/00193.}
\and 
Piotr Kuc\thanks{Faculty of Mathematics and Computer Science, Jagiellonian University, {\L}ojasiewicza 6, 30-348 Krak\'ow, Poland. E-mail: \texttt{piotr.kuc@student.uj.edu.pl}. Work of this author was supported by the National Science Centre grant 2021/42/E/ST1/00193.}
\and 
Bernard Lidick\'{y}\thanks{Department of Mathematics, Iowa State University, Ames, IA. E-mail: {\tt lidicky@iastate.edu}. Research of this author is supported in part by NSF FRG DMS-2152490 and DMS-2554129, the Simons Foundation TSM-00013439 and Scott Hanna Professorship.}
\and 
Jan Volec\thanks{Department of Theoretical Computer Science, Faculty of Information Technology, Czech Technical University in Prague, Th\'akurova 9, Prague, 160 00, Czech Republic. E-mail: {\tt jan@ucw.cz}.
Research of this author was supported by the grant
23-06815M of the Grant Agency of the Czech Republic.}
}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
The bipartite distance $D_2(G)$ of a graph $G$ is the least number of edges whose deletion makes $G$ bipartite. Sudakov proved that $D_2(G)\le n^2/9$ for every $K_4$-free graph $G$ on $n$ vertices, and asked whether for every $t\ge3$ every $K_{t+1}$-free graph on $n$ vertices satisfies $D_2(G)\le\kappa_tn^2$, where $\kappa_tn^2$ is the bipartite distance of the balanced complete $t$-partite graph when $t$ divides $n$. We show that this holds for every $t\ne4$, with equality only for the balanced complete $t$-partite graph, and that it fails for $t=4$: there are $K_5$-free graphs with $D_2(G)=\frac{17}{135}n^2>\frac18n^2$, while $D_2(G)<0.126792\,n^2$ for every $K_5$-free graph with $n\ge1$. For most $t$ the proof goes through the $t$-partite version of the problem. We show that every graph of clique number at most $t$ can be made $t$-partite by deleting at most $\frac45$ of its (real) deficit from the Tur\'an density if $t\le34$, which is best possible and proves a conjecture of Hu, Lidick\'y, Martins, Norin and Volec for these $t$, and at most $0.80175$ times this deficit for every $t$. A random grouping of the parts converts such a saving into a good bipartition. Several steps are computer-assisted. The finite calculations are checked in exact rational arithmetic, and Lean verifies the upper bounds for $K_7$-, $K_9$- and $K_{11}$-free graphs, the equality cases for $K_7$ and $K_9$, the sharp $t$-partite bound for $t\le34$, and the $t$-partite bound for all $t$.
\end{abstract}

\part{Overview}
\section{Introduction}\label{sec:intro}

\subsection{Making a graph bipartite}
How many edges must be deleted from a graph $G$ to make it bipartite? Writing $\Dt[2](G)$ for this number, the \emph{bipartite distance} of $G$, we have $\Dt[2](G)=e(G)-\operatorname{MaxCut}(G)$, and a random bipartition shows that $\Dt[2](G)\le\frac12e(G)$ for every graph. The coefficient $\frac12$ cannot be improved even for $H$-free graphs, for any fixed graph $H$ that contains a cycle~\cite{Erdos67a}, and much work concerns the surplus $\operatorname{MaxCut}(G)-\frac12e(G)$ of $H$-free graphs with a given number of edges. For example, Alon~\cite{Alon96} proved that the smallest surplus of a triangle-free graph with $m$ edges is of order $m^{4/5}$, and Alon, Krivelevich and Sudakov~\cite{AKS05} obtained the same order when $H$ is a fixed forest with at least one edge joined to a new vertex.

For dense graphs it is natural to measure $\Dt[2](G)$ against $n^2$. Erd\H{o}s asked how much the trivial bound can be improved when $G$ has no small cliques. He conjectured~\cite{Erdos71,Erdos76} that every triangle-free graph on $n$ vertices can be made bipartite by deleting at most $n^2/25$ edges, which would be sharp when $5\mid n$, as the balanced blow-up of the five-cycle shows. This conjecture is still open. Erd\H{o}s, Faudree, Pach and Spencer~\cite{EFPS88} proved that $\Dt[2](G)\le(1/18-\varepsilon+o(1))n^2$ for some $\varepsilon>0$ and that the conjecture holds for graphs with at least $n^2/5$ edges. In this range Erd\H{o}s, Gy\H{o}ri and Simonovits~\cite{EGS92} proved more: some blow-up of the five-cycle on $n$ vertices has at least as many edges as $G$ and at least as large a bipartite distance. Balogh, Clemen and Lidick\'y~\cite{BCL21} used flag algebras to prove the best known general bound $\Dt[2](G)\le 2n^2/47$, together with the conjectured bound for large graphs with $e(G)\le0.2486\binom n2$ or $e(G)\ge0.3197\binom n2$.

For $K_4$-free graphs, Erd\H{o}s conjectured that $\Dt[2](G)\le(1/9+o(1))n^2$; see~\cite{EFPS88}. Sudakov~\cite{Sudakov07} proved the exact bound $\Dt[2](G)\le n^2/9$ and showed that equality holds only for the complete tripartite graph with three equal parts. Balogh, Clemen and Lidick\'y~\cite{BCL24} studied bipartitions into two halves of equal size; they proved that a triangle-free graph on $n$ vertices, $n$ even and large, has such a bipartition with at most $n^2/16$ edges inside the halves, which is sharp, and conjectured that $n^2/9$ suffices for $K_4$-free graphs. Balogh, Buczek, Grzesik and Kuc~\cite{BBGK26} recently proved this conjecture, which strengthens Sudakov's theorem. For even $n$ it also shows that one of the two halves spans at most $n^2/18$ edges. This is the sparse half bound for $K_4$-free graphs, conjectured by Chung and Graham~\cite{CG90} and proved for all $n$ by Reiher~\cite{Reiher23}; the analogous conjecture of Erd\H{o}s~\cite[Problem~25]{Erdos76}, that every triangle-free graph has a half spanning at most $n^2/50$ edges, is open.

Sudakov~\cite{Sudakov07} asked whether his theorem extends to all larger cliques. To state the question, let
\begin{equation}\label{eq:intro:kappa}
\kap=\begin{cases}\dfrac{(t-1)^2}{4t^2}&t\text{ odd},\\[2ex]\dfrac{t-2}{4t}&t\text{ even}.\end{cases}
\end{equation}
If $t$ divides $n$, the balanced complete $t$-partite graph $T_t(n)$ has $\Dt[2](T_t(n))=\kap n^2$: some optimal bipartition keeps every part on one side, and it is best to split the $t$ parts as evenly as possible (Lemma~\ref{lem:part:turan}).

\begin{conjecture}[Sudakov~\cite{Sudakov07}; see also~\cite{HLMNV21}]\label{conj:intro:sudakov}
Let $t\ge3$. Every $K_{t+1}$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le\kap n^2$.
\end{conjecture}

The case $t=3$ is Sudakov's theorem. Hu, Lidick\'y, Martins, Norin and Volec~\cite[Theorem~5]{HLMNV21} announced the case $t=5$, including the characterization of equality, in an extended abstract with a sketch of the method; Theorem~\ref{thm:intro:A} below includes a complete proof of this case. Note that the conjecture concerns the real quadratic bound; it does not determine the largest value of $\Dt[2](G)$ when $t\nmid n$, which may be smaller.

\subsection{Main results}
We determine for which $t\ge3$ Conjecture~\ref{conj:intro:sudakov} holds: it holds for every $t\ne4$, and it fails for $t=4$.

\begin{mainthm}\label{thm:intro:A}
Let $t\ge3$ and $t\ne4$. Every $K_{t+1}$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le\kap n^2$. The bound is attained by $T_t(n)$ whenever $t\mid n$, and equality holds only if $t\mid n$ and $G=T_t(n)$.
\end{mainthm}

\begin{mainthm}\label{thm:intro:B}
For every $k\ge1$ there is a $K_5$-free graph on $n=45k$ vertices with
\[
\Dt[2](G)=\frac{17}{135}n^2=\Bigl(\frac18+\frac1{1080}\Bigr)n^2 .
\]
On the other hand, every $K_5$-free graph $G$ on $n\ge1$ vertices satisfies
\[
\Dt[2](G)<\frac{15849}{125000}\,n^2=0.126792\,n^2 ,
\]
and the supremum of $\Dt[2](G)/n^2$ over these graphs is smaller than $0.126792$.
\end{mainthm}

The construction (Section~\ref{sec:k5c}) is a blow-up of a fifteen-vertex graph, and its analysis is elementary. The upper bound (Theorem~\ref{thm:k5:upper} in Section~\ref{sec:k5u}) is proved by a flag algebra calculation on nine sampled vertices, which needs neither extremal weightings nor bounds for graphs of smaller clique number; its finite part is checked by computer in exact arithmetic but is not formally verified. Section~\ref{sec:k5d} gives the weaker bound $\Dt[2](G)\le\frac{17431}{130000}\,n^2<0.13409\,n^2$ for $K_5$-free graphs $G$ on $n\ge1$ vertices (Corollary~\ref{cor:k5d:fallback}); it follows from an affine density bound and a random cut, both of which are formally verified for natural-number masses. The two constants of Theorem~\ref{thm:intro:B} differ by $\frac{2923}{3375000}<0.00087$. We do not know the supremum of $\Dt[2](G)/n^2$ over $K_5$-free graphs.

Our proof of Theorem~\ref{thm:intro:A} for most $t$ goes through a second problem: how many edges must be deleted to make a $K_{t+1}$-free graph $t$-partite? Let $\Dt(G)$ be this number and
\[
\Def(G)=\frac{t-1}{2t}n^2-e(G)
\]
the (real) deficit of $G$ from the Tur\'an number. Tur\'an's theorem says that $\Def(G)\ge0$ if $\omega(G)\le t$, and F\"uredi~\cite{Furedi15} proved, by analysing a greedy partition built from vertices of maximum degree, that
\[
\Dt(G)\le e(T_t(n))-e(G)\le\Def(G),
\]
where $T_t(n)$ is the Tur\'an graph. A randomized version of this partition gives the weaker bound $\Dt(G)\le\Def(G)$ for weighted graphs as well (Corollary~\ref{cor:prelim:furedi}). Hu, Lidick\'y, Martins, Norin and Volec~\cite{HLMNV21} conjectured that $\Dt(G)\le\frac45\Def(G)$ for every $t\ge2$. They announced this bound for $t=2,3,4$ and, for each $t\ge5$, a bound $\Dt(G)\le(1-\varepsilon_t)\Def(G)$ with some $\varepsilon_t>0$ that tends to zero as $t$ grows. The constant $\frac45$ would be best possible for every $t\ge2$, as their family of examples shows. Its simplest member is the following: join a five-cycle with mass two at each vertex to a clique of order $t-2$ with mass five at each vertex. The resulting weighted graph has clique number $t$, total mass $5t$ and $2e=40+100(t-2)+25(t-2)(t-3)$, and
\begin{equation}\label{eq:intro:pentagon}
\Def=\frac{t-1}{2t}(5t)^2-e=5,\qquad \Dt=4 ;
\end{equation}
blowing it up gives graphs with $\Dt=\frac45\Def$ (Proposition~\ref{prop:sharp:pentagon}). We prove the conjecture of Hu et al.\ for $t\le34$, and a uniform saving for all $t$.

\begin{mainthm}\label{thm:intro:C}
Let $t\ge1$, and let $G$ be a graph with $\omega(G)\le t$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $t\le34$, then $\Dt(G)\le\frac45\,\Def(G)$.
\item $\Dt(G)\le\qval\,\Def(G)=(1-\aval)\,\Def(G)$.
\end{enumerate}
For each $2\le t\le34$, the coefficient in~(a) is best possible, and for every $t\ge2$ there are graphs with $\Def(G)>0$ and $\Dt(G)=\frac45\Def(G)$.
\end{mainthm}

Part~(a) is sharp by~\eqref{eq:intro:pentagon}, and it contains a complete proof of the cases $t=2,3,4$ announced by Hu et al.~\cite{HLMNV21}. Part~(b) is weaker than~(a) for $t\le34$, since $\frac45<\qval$; it is needed for $t\ge35$, and the computer-assisted proofs of Parts~IV and~V use it in a form with a slightly weaker, formally verified coefficient.

\subsection{From \texorpdfstring{$t$}{t} parts to two}
The connection between the two problems is a simple averaging argument (Lemma~\ref{lem:part:group}). Group the classes of an optimal $t$-partition at random into two sides, splitting one class at random if $t$ is odd. If $\Dt(G)\le(1-a)\Def(G)$, the expected number of monochromatic edges is at most $\kap n^2$, and hence some bipartition has at most $\kap n^2$ monochromatic edges, as soon as $a\ge2/t$ for even $t$, or $a\ge1/t$ for odd $t$ (Corollary~\ref{cor:part:threshold}). The saving $\frac15$ of Theorem~\ref{thm:intro:C}(a) meets or exceeds the threshold for odd $5\le t\le33$ and even $10\le t\le34$, and the saving $\aval>\frac16$ of part~(b) exceeds it for all odd $t\ge7$ and all even $t\ge12$. Together they settle Conjecture~\ref{conj:intro:sudakov} for $t=5$, $t=7$, $t=9$ and all $t\ge10$, that is, for $K_6$, $K_8$, $K_{10}$ and all cliques from $K_{11}$ on. If the saving exceeds the threshold, the conversion also characterizes equality. At $t=5$, where the saving equals the threshold, the strict form of the random grouping still does so (Lemma~\ref{lem:asm:five}); at $t=10$ it does not, and the equality case for $K_{11}$ needs a separate argument. By~\eqref{eq:intro:pentagon} no saving exceeds $\frac15$, while at $t=3,4,6,8$ the required saving is larger than $\frac15$. So the cases $t=6$ and $t=8$ need separate arguments, besides Sudakov's case $t=3$, and rank $4$ is a genuine exception: the graph of Theorem~\ref{thm:intro:B} has $\Dt[4]=\frac{32}{59}\Def[4]$, just above the threshold $\frac12$ (Remark~\ref{rem:k5c:four}).

\subsection{Related work}\label{sec:intro:related}
\para{Other forbidden graphs.} Sudakov~\cite[Corollary~1.2]{Sudakov07} deduced from his theorem that $\Dt[2](G)\le(1/9+o(1))n^2$ for every $H$-free graph $G$ on $n$ vertices, where $H$ is any fixed graph with $\chi(H)=4$. The same argument extends Theorem~\ref{thm:intro:A}: if $\chi(H)=t+1$ with $t\ge3$ and $t\ne4$, then every $H$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le(\kap+o(1))n^2$. Indeed, by the removal lemma~\cite[Lemma~3]{Furedi15}, one can delete $o(n^2)$ edges of $G$ so that the remaining graph contains no homomorphic image of $H$; in particular it is $K_{t+1}$-free, since a proper $(t+1)$-colouring of $H$ maps $H$ into $K_{t+1}$, and Theorem~\ref{thm:intro:A} applies to it. In the same way the upper bound of Theorem~\ref{thm:intro:B} gives $\Dt[2](G)\le(0.126792+o(1))n^2$ when $\chi(H)=5$. The first bound is asymptotically sharp, since $T_t(n)$ is $H$-free, but neither bound says anything about equality.

\para{Graphs close to the Tur\'an density.} The stability theorem of Erd\H{o}s and Simonovits~\cite{Erdos67b,Simonovits68} states that if $H$ is a fixed graph with $\chi(H)=t+1$, then every $H$-free graph $G$ on $n$ vertices with $e(G)\ge e(T_t(n))-o(n^2)$ can be turned into $T_t(n)$ by adding and deleting $o(n^2)$ edges. F\"uredi's inequality is an explicit form of this for forbidden cliques: it bounds the number of deletions needed to make $G$ $t$-partite, for every deficit and every $n$, and F\"uredi~\cite{Furedi15} used it to give a short proof of the stability theorem. For $K_{t+1}$-free graphs with few missing edges much more is known. Roberts and Scott~\cite{RS18} proved, more generally for forbidden graphs with a critical edge, that $e(G)\ge e(T_t(n))-f$ with $f=o(n^2)$ implies $\Dt(G)=O(f^{3/2}/n)$, and this order is sharp for $H=K_{t+1}$. For $K_{t+1}$-free graphs and $f=\alpha n^2$, Balogh, Clemen, Lavrov, Lidick\'y and Pfender~\cite{BCLLP21} determined the asymptotically sharp constant: $\Dt(G)\le\bigl(\frac{2t}{3\sqrt3}+o(1)\bigr)\alpha^{3/2}n^2$ as $\alpha\to0$, with an explicit error term for $0\le\alpha\le10^{-7}t^{-12}$ and $n\ge3t^2$. Kor\'andi, Roberts and Scott~\cite{KRS21} showed that there is $\delta_t>0$ such that, among the $K_{t+1}$-free graphs on $n$ vertices with at least a given number $m\ge e(T_t(n))-\delta_tn^2$ of edges, the largest value of $\Dt$ is attained by a blow-up of the join of a five-cycle and a clique of order $t-2$ with suitable part sizes. These results concern deficits that are very small compared with $n^2$. Our proofs need, instead, a saving that holds throughout an explicit range of deficits up to $n^2/(25t^2)$, also for weighted graphs, and we prove an elementary bound of this kind in Section~\ref{sec:dense} (see Remark~\ref{rem:dense:literature}).

\para{Ramsey--Tur\'an variants.} Balogh, Chen and Lidick\'y~\cite{BCC26} studied the bipartite distance of $K_{t+1}$-free graphs with independence number $o(n)$. They proved that such graphs can be made bipartite by deleting $(1/18+o(1))n^2$ edges for $t=4$, $(1/12+o(1))n^2$ for $t=5$ and $(1/9+o(1))n^2$ for $t=6$, and that these constants are best possible. Under this additional assumption the answer for $K_5$-free graphs is therefore far below $\frac18n^2$; the blow-ups in Theorem~\ref{thm:intro:B} have independent sets of linear size.

\para{Flag algebras and cuts.} Our computer-assisted proofs use flag algebras~\cite{Razborov07} to compare the expected cost of bipartitions, or $t$-partitions, defined by the neighborhoods of a few randomly chosen vertices. This builds on the local cuts of Hu, Lidick\'y, Martins, Norin and Volec~\cite{HLMNV21} and of Balogh, Clemen and Lidick\'y~\cite{BCL21}; Balogh, Buczek, Grzesik and Kuc~\cite{BBGK26} adapted the method to partitions with prescribed part sizes.

\subsection{Overview}\label{sec:intro:overview}
Section~\ref{sec:roadmap} gives an outline of the paper: its parts, the dependencies between the sections, and the common pattern of the computer-assisted proofs.

Several of the proofs are computer-assisted: they reduce the problem to finitely many inequalities on graphs with a bounded number of vertices, which are certified by rational flag algebra certificates~\cite{Razborov07} and checked in exact arithmetic. The bounds of Theorem~\ref{thm:intro:A} for $t=6,8,10$, with the equality cases for $t=6,8$, together with the finite calculations of their formal proofs, Theorem~\ref{thm:intro:C}(a), and Theorem~\ref{thm:intro:C}(b) with the weaker coefficient $\frac{80177}{100000}$ in place of $\qval$, are also formalized in the proof assistant Lean. For $t=6$ and $t=10$ the formal proofs evaluate the certificates described in this paper; for $t=8$ the formal proof evaluates a related but different finite calculation built from the same data. Weighted statements are formalized for natural-number masses, and their versions for real masses follow by a short approximation argument (Corollary~\ref{cor:prelim:transfer}). Lean also verifies the lower bound of Theorem~\ref{thm:intro:B}, for the graphs of Theorem~\ref{thm:k5:construction} on $45k$ vertices, $k\ge1$. Not formalized are the characterization of equality for $t=10$, the conversion lemma (and hence the cases of Theorem~\ref{thm:intro:A} that rest on it, among them $t=5$), the upper bound of Theorem~\ref{thm:intro:B}, whose finite calculation is checked by an exact program, and the coefficient $\qval$. Section~\ref{sec:verification} gives the details.

\subsection*{Use of AI}
The proofs in this paper were obtained with the AI models GPT-6.3-astra (OpenAI) and Claude Fable~5.2 (Anthropic). The writing of the paper and the verification of its proofs and computations also used GPT-6.3-astra and Claude Opus~5.5 (Anthropic). The certificates for the upper bound of Theorem~\ref{thm:intro:B} and for Theorem~\ref{thm:intro:C}(a) were also obtained with GPT-6.3-astra. Independently of these models, every computational step is checked by exact programs, and the parts listed in Section~\ref{sec:verification} are formally verified in Lean.
\section{Outline of the paper}\label{sec:roadmap}

The paper is long, mostly because several cases need their own computer-assisted argument. Each part can be read on its own, and the computer-assisted sections are built from the same few steps. This section lists the parts and sections, gives the dependencies between them, and describes the common pattern.

\subsection{Parts and sections}
\begin{description}[leftmargin=1.2em,style=nextline]
\item[Part~I: Overview.] Section~\ref{sec:intro} states the problem and the three main theorems; this section is the map.

\item[Part~II: Tools.] Five short sections used throughout.
\begin{itemize}[leftmargin=*]
\item Section~\ref{sec:prelim}: weighted graphs, the Tur\'an deficit $\Def$, twins, and the random greedy partition, which already gives F\"uredi's bound $\Dt\le\Def$.
\item Section~\ref{sec:partition}: the \emph{conversion lemma}. A $t$-partition with saving $a$, that is, with $\Dt\le(1-a)\Def$, is grouped at random into two sides; if $a$ reaches an explicit threshold $h_t$ (Table~\ref{tab:part:thresholds}), this gives $\Dt[2]\le\kap n^2$. This is the bridge from Theorem~\ref{thm:intro:C} to Theorem~\ref{thm:intro:A}; it is also used in the dense range and for $K_{11}$.
\item Section~\ref{sec:dense}: an elementary proof that $\Dt\le\frac9{16}\Def$ when $\Def$ is small. It is used in the proof of Theorem~\ref{thm:intro:C}, and together with the conversion lemma it settles the range near the Tur\'an density in the proofs for $K_7$ and $K_9$.
\item Section~\ref{sec:ext}: extremal weightings. If vertex masses maximize $f+\alpha p$, the density of the bipartite distance plus a multiple $\alpha>-\frac12$ of the edge density, then every vertex of positive mass has large degree; and if the maximum is at least a target value $b$, a part of the graph that is cut on its own may be charged only $b$ (Corollary~\ref{cor:flags:cut}(ii)).
\item Section~\ref{sec:flags}: flags on vertices sampled with replacement, cut charges, and how a finite certificate proves an inequality for all graphs.
\end{itemize}

\item[Part~III: Savings in the $t$-partite problem.] Section~\ref{sec:sharp} states Theorem~\ref{thm:intro:C}(a), the sharp saving $\Dt\le\frac45\Def$ for $t\le34$, and shows that $\frac45$ is best possible at each rank $2\le t\le34$. Section~\ref{sec:uniform} proves both parts of Theorem~\ref{thm:intro:C} by one argument, which uses only Part~II; the uniform saving $\Dt\le\qval\,\Def$ of part~(b) holds at every rank. Through the conversion lemma, part~(b) gives Theorem~\ref{thm:intro:A} for all odd $t\ge7$ and all even $t\ge12$, and part~(a) adds the rank $t=5$, where the saving $\frac15$ equals the threshold, with its equality case; at rank $t=10$ it gives a second proof of the bound.

\item[Part~IV: The exceptional clique $K_5$.] Section~\ref{sec:k5c} constructs the $45$-vertex graph behind the lower bound of Theorem~\ref{thm:intro:B}, with a short hand proof. Section~\ref{sec:k5d} proves density-dependent upper bounds for $K_5$-free graphs; they are inputs for $K_7$ and $K_9$, and together with a random cut they also give a weaker upper bound for $K_5$-free graphs whose inputs are formally verified for natural-number masses. Section~\ref{sec:k5u} proves the upper bound of Theorem~\ref{thm:intro:B} by a single computer-assisted calculation on nine sampled vertices; it uses only Sections~\ref{sec:prelim}, \ref{sec:ext} (for notation) and~\ref{sec:flags}.

\item[Part~V: The cliques $K_7$, $K_9$ and $K_{11}$.] Sections~\ref{sec:k7}, \ref{sec:k9} and~\ref{sec:k11} prove Theorem~\ref{thm:intro:A} at the ranks $t=6,8,10$, including the equality cases. At the ranks $6$ and $8$ the conversion lemma would need a saving larger than $\frac15$, which does not exist. At rank $10$ the bound also follows from Theorem~\ref{thm:intro:C}(a), but the conversion does not characterize equality there; Section~\ref{sec:k11} proves the bound and the equality case; of the two parts of Theorem~\ref{thm:intro:C} it uses only part~(b), in the form~\eqref{eq:flags:q0}.

\item[Part~VI: Conclusion.] Section~\ref{sec:part:assembly} assembles the proof of Theorem~\ref{thm:intro:A}; it includes the equality case at rank five (Lemma~\ref{lem:asm:five}). Section~\ref{sec:verification} lists every computation and what is formally verified. Section~\ref{sec:open} collects open problems.

\item[Appendices.] Appendix~\ref{app:encoding} fixes the encoding of graphs and flags used by the seven-position certificate files. Appendix~\ref{app:furedi} completes the proof of Theorem~\ref{thm:intro:C}(b): it proves the independent set lemma and specifies its certificate. Appendices~\ref{app:cert:k7}--\ref{app:cert:k11} describe the data formats of the certificates and how they are checked, and justify the reductions from the finite checks to the stated inequalities. Appendix~\ref{app:lean} describes the Lean formalization.
\end{description}

\subsection{Dependencies}
Figure~\ref{fig:roadmap:deps} shows which results each part uses. Both parts of Theorem~\ref{thm:intro:C} are proved in Part~III from Part~II alone, by one argument; neither part is used in the proof of the other. Parts~IV and~V use only part~(b), with the slightly weaker coefficient $\qzero=\qzeroval$, and only as a black box; part~(a) is used only in Section~\ref{sec:part:assembly}. Within Part~V, the cases $K_7$ and $K_9$ are inputs for $K_{11}$, and $K_7$ is an input for $K_9$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  box/.style={draw,rounded corners=2pt,align=center,font=\small,inner sep=3pt,minimum height=7mm},
  main/.style={box,fill=blue!8},
  arr/.style={-latex,thin}]
\node[box] (pre) at (0,0) {\S\ref{sec:prelim} weighted graphs,\\ greedy partition};
\node[box] (par) at (-5.2,-1.5) {\S\ref{sec:partition} conversion\\ lemma};
\node[box] (den) at (-1.9,-1.5) {Lemma~\ref{lem:dense:main}\\ dense saving};
\node[box] (ext) at (1.4,-1.5) {\S\ref{sec:ext} extremal\\ weightings};
\node[box] (fla) at (4.8,-1.5) {\S\ref{sec:flags} flags,\\ cut charges};
\node[box] (dcb) at (-5.2,-3.1) {Cor.~\ref{cor:dense:density}\\ dense range};
\node[main] (C) at (-1.9,-3.1) {Thm~\ref{thm:intro:C}(b)\\ \S\ref{sec:uniform}};
\node[main] (Ca) at (4.8,-3.1) {Thm~\ref{thm:intro:C}(a)\\ \S\S\ref{sec:sharp}, \ref{sec:uniform}};
\node[box] (k5d) at (1.4,-4.4) {\S\ref{sec:k5d} $K_5$ density\\ bounds};
\node[box] (k7) at (-3.6,-5.8) {\S\ref{sec:k7} $K_7$};
\node[box] (k9) at (0.6,-5.8) {\S\ref{sec:k9} $K_9$};
\node[box] (k5u) at (4.8,-5.8) {\S\ref{sec:k5u} $K_5$ upper\\ bound};
\node[box] (k5c) at (2.9,-7.3) {\S\ref{sec:k5c} $K_5$\\ construction};
\node[box] (k11) at (-2.6,-7.3) {\S\ref{sec:k11} $K_{11}$};
\node[main] (A) at (0.2,-8.7) {Thm~\ref{thm:intro:A}\\ \S\ref{sec:part:assembly}};
\node[main] (B) at (4.8,-8.7) {Thm~\ref{thm:intro:B}};
\draw[arr] (pre)--(par); \draw[arr] (pre)--(den); \draw[arr] (pre)--(ext); \draw[arr] (pre)--(fla);
\draw[arr] (par)--(dcb); \draw[arr] (den)--(dcb); \draw[arr] (den)--(C);
\draw[arr] (C)--(k5d); \draw[arr] (ext)--(k5d); \draw[arr] (fla)--(k5d);
\draw[arr] (den)--(Ca);
\draw[arr] (dcb)--(k7); \draw[arr] (dcb)--(k9);
\draw[arr] (C)--(k7); \draw[arr] (k5d)--(k7); \draw[arr] (k5d)--(k9); \draw[arr] (k7)--(k9);
\draw[arr] (C)--(k11); \draw[arr] (k7)--(k11); \draw[arr] (k9)--(k11);
\draw[arr] (par.west) -- ++(-0.45,0) |- (k11.west);
\draw[arr] (par.west) -- ++(-0.45,0) |- (A.west);
\draw[arr] (C)--(A); \draw[arr] (Ca)--(A); \draw[arr] (k7)--(A); \draw[arr] (k9)--(A); \draw[arr] (k11)--(A);
\draw[arr] (k5c)--(B); \draw[arr] (k5u)--(B);
\draw[arr] (fla.east) -- ++(0.45,0) |- (k5u.east);
\end{tikzpicture}
\caption{Dependencies between the main parts. Shaded boxes are the main theorems. Sections~\ref{sec:prelim} and~\ref{sec:ext} are used in more places than drawn; only the main arrows are drawn.}\label{fig:roadmap:deps}
\end{figure}

\subsection{The common pattern of the computer-assisted proofs}
Sections~\ref{sec:k5d}--\ref{sec:k11} are built from the following four steps, and each begins with an outline in these terms. Not every section uses every step; the table after the list says which ones it uses.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{Reduction to an extremal weighting.} A counterexample can be taken to be a weighted graph whose masses maximize the functional of the inequality, such as the density of the bipartite distance (Section~\ref{sec:ext}). This gives a lower bound on every degree, and it allows a part of the graph that is cut on its own to be charged only the target value, the excess being recovered from the cost of the whole coloring.
\item \emph{The dense range.} If the edge density is close to the Tur\'an density, Lemma~\ref{lem:dense:main}, combined with the conversion lemma, settles the case directly (Corollary~\ref{cor:dense:density}).
\item \emph{Cut charges.} A random cut, built from a few sampled vertices (the roots) and the rule of Section~\ref{sec:flags}, has expected cost at least the bipartite distance. This turns the problem into a linear inequality among densities of small graphs.
\item \emph{A finite certificate.} The inequality is proved for all graphs at once by a flag algebra certificate on six to nine sampled vertices~\cite{Razborov07}. The certificate is a finite set of rational numbers, and checking it is a finite computation in exact arithmetic, described in the appendices (for Section~\ref{sec:k5u}, in the certificate archive).
\end{enumerate}
\begin{center}\small\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllll@{}}\toprule
section & (1) extremal weighting & (2) dense range & (3) cut charges & (4) certificates\\\midrule
\S\ref{sec:k5d}, affine bound & for $f+0.085\,p$ & -- & yes & $4$ on $7$ positions\\
\S\ref{sec:k5d}, quadratic bound & -- & -- & yes & $3$ on $7$ positions\\
\S\ref{sec:k5u}, $K_5$ upper bound & -- & -- & yes, localized & $6$ on $9$ positions\\
\S\ref{sec:k7}, $K_7$ & for $f$ & $p\ge\frac{187}{225}$ & yes, and joint cuts & $15$ on $7$ positions\\
\S\ref{sec:k9}, $K_9$ & for $f$ & $p\ge0.87375$ & yes & $3$ on $7$ positions\\
\S\ref{sec:k11}, $K_{11}$ & for $f$ & -- & yes & $2$ on $\le6$ positions\\\bottomrule
\end{tabular}
\end{center}
For $K_9$ the degree bound of step~(1) gives $p\ge\frac34$, so the certificates need to cover only $\frac34\le p\le0.874$. For $K_{11}$ the certificates do not finish the proof. They show that the random greedy partition produces, with positive probability, a clique of ten pivots whose associated independent sets are large in total, and an exchange argument then selects two independent sets from which the final cut is built. For the $K_5$ upper bound the window $p\ge\frac12$ comes from a random cut, and six certificates cover $\frac12\le p\le\frac34$ in seven windows. The bounds for $K_7$-, $K_9$- and $K_{11}$-free graphs, and the density bounds of Section~\ref{sec:k5d}, are also proved in Lean, where weighted statements are formalized for natural-number masses; the versions for real masses follow by Corollary~\ref{cor:prelim:transfer}. The formal proofs of the $K_5$ density bounds and of the bounds for $K_7$ and $K_{11}$ evaluate the certificates described in this paper, whereas the formal proof for $K_9$ evaluates a related but different finite calculation built from the same data (Section~\ref{sec:verification} and Appendix~\ref{app:cert:k9}). The lower bound of Theorem~\ref{thm:intro:B} (Theorem~\ref{thm:k5:construction}) is also verified in Lean; the upper bound of Section~\ref{sec:k5u} is not formally verified.

\subsection{Reading guide}
For Sudakov's conjecture for $K_6$, $K_8$, $K_{10}$ and all $K_{t+1}$ with $t\ge10$, it suffices to read Section~\ref{sec:partition}, the statement of Theorem~\ref{thm:intro:C} and Section~\ref{sec:part:assembly}; the equality case for $K_{11}$ is in Section~\ref{sec:k11}. For the counterexample at rank four, read Section~\ref{sec:k5c}; it is self-contained. For the upper bound at rank four, Section~\ref{sec:k5u} needs only Section~\ref{sec:flags} with the definitions it uses, the random-cut inequality~\eqref{eq:prelim:half} and the theorem of Motzkin and Straus (Lemma~\ref{lem:prelim:ms}). Each of Sections~\ref{sec:k7}--\ref{sec:k11} can be read after Part~II, taking the results it cites from other sections as given. Section~\ref{sec:uniform} is the longest and most technical; it depends only on Part~II and its own appendix, and Section~\ref{sec:sharp} builds on it.

\part{Tools}
\section{Weighted graphs and the Tur\'an deficit}\label{sec:prelim}

This section fixes the basic notation: weighted graphs, the quantities $\Dt$ and $\Def$, and twins, which allow us to pass between graphs and weighted graphs. It then introduces the random greedy partition, which proves F\"uredi's bound $\Dt\le\Def$ in one line (Corollary~\ref{cor:prelim:furedi}) and is the starting point of Sections~\ref{sec:k11} and~\ref{sec:uniform}.

\subsection{Weighted graphs}
All graphs are finite and simple. It is convenient to allow vertex weights, which we call masses.

\begin{definition}\label{def:prelim:weighted}
A \emph{weighted graph} is a graph $G$ together with masses $\mu_v\ge0$, $v\in V(G)$. The mass of a set $B\subseteq V(G)$ is $\abs B=\sum_{v\in B}\mu_v$, an edge $uv$ has weight $\mu_u\mu_v$, and $e(B)$ is the total weight of the edges with both ends in $B$. We write $e(G)=e(V(G))$. For an integer $t\ge1$, a \emph{$t$-coloring} is a map $c\colon V(G)\to\{1,\dots,t\}$, and
\[
\Dt(G)=\min_{c}\ \sum_{uv\in E(G),\ c(u)=c(v)}\mu_u\mu_v
\]
is the least weight of monochromatic edges over all $t$-colorings. The clique number $\omega(G)$ always refers to the subgraph induced by the vertices of positive mass. Finally,
\[
\Def(G)=\frac{t-1}{2t}\abs{V(G)}^2-e(G)
\]
is the (real, unrounded) \emph{Tur\'an deficit} of rank $t$.
\end{definition}

With all masses equal to $1$ these are the usual quantities: $\abs{V(G)}=n$, $e(G)$ is the number of edges, $\Dt(G)$ is the least number of edges whose deletion leaves a $t$-partite graph, and $\Dt[2](G)=e(G)-\operatorname{MaxCut}(G)$ is the \emph{bipartite distance} of $G$. A uniformly random $2$-coloring shows
\begin{equation}\label{eq:prelim:half}
\Dt[2](G)\le\tfrac12e(G).
\end{equation}

Two distinct vertices $u,v$ are \emph{twins} if they are nonadjacent and have the same neighborhood.

\begin{lemma}[Twins]\label{lem:prelim:twins}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Let $u,v$ be twins in a weighted graph $G$, and let $G'$ be obtained by merging them into one vertex with the same neighborhood and mass $\mu_u+\mu_v$. Then $\abs{V(G')}=\abs{V(G)}$, $e(G')=e(G)$, $\omega(G')=\omega(G)$ and $\Dt(G')=\Dt(G)$ for every $t\ge1$. Moreover $G$ has an optimal $t$-coloring in which $u$ and $v$ have the same color.
\item Let $G$ be a graph and $m_v\ge0$ integers, $v\in V(G)$. Let $G[m]$ be obtained by replacing every vertex $v$ by an independent set of $m_v$ copies of $v$, two copies being adjacent if and only if the original vertices are. Then $\omega(G[m])$, $\Dt(G[m])$, $e(G[m])$ and $\abs{V(G[m])}$ equal the corresponding quantities of $G$ with masses $\mu_v=m_v$; in particular $\omega(G[m])\le\omega(G)$, with equality if all $m_v\ge1$. Moreover, $G[m]$ has an optimal $t$-coloring that is constant on every set of copies.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $N$ be the common neighborhood of $u$ and $v$; it contains neither of them. Fix a $t$-coloring of $G$ and let $w(i)$ be the mass of the vertices of $N$ of color $i$. The monochromatic edges at $u$ or $v$ have weight $\mu_uw(c(u))+\mu_vw(c(v))$, and the other monochromatic edges do not depend on $c(u)$ and $c(v)$. Recoloring $u$ and $v$ by a color minimizing $w$ does not increase the cost. Colorings of $G'$ correspond to the colorings of $G$ with $c(u)=c(v)$, with the same cost, so $\Dt(G')=\Dt(G)$. The equalities for $\abs V$ and $e$ are clear. A clique contains at most one of $u$ and $v$, and the merged vertex has positive mass if and only if one of $u,v$ has, so $\omega(G')=\omega(G)$.

(b) Give every vertex of $G[m]$ mass $1$ and merge the copies of each $v$ one pair at a time using (a); a vertex with $m_v=0$ contributes nothing to any of the four quantities, and neither does a vertex of mass zero in $G$. The last assertion follows from the last assertion of (a), applied at each merge.
\end{proof}

Conversely, by part~(a), splitting a vertex into twins of arbitrary nonnegative masses with the same total changes none of these quantities.

\begin{corollary}[Transfer to weighted graphs]\label{cor:prelim:transfer}
Let $s,t\ge1$ be integers and let $S\subseteq\mathbb{R}^3$ be a closed set with $\lambda S\subseteq S$ for every $\lambda>0$. If
\[
P(G)=\bigl(\abs{V(G)}^2,\ e(G),\ \Dt(G)\bigr)\in S
\]
for every graph $G$ with $\omega(G)\le s$, then $P(G)\in S$ for every weighted graph $G$ with $\omega(G)\le s$. This applies to every inequality $\Phi(P(G))\le0$ in which $\Phi$ is continuous and positively homogeneous of some degree, for instance $\gamma\,\Dt(G)\le\alpha\abs{V(G)}^2+\beta\,e(G)$ with real $\alpha,\beta,\gamma$.
\end{corollary}

\begin{proof}
Let $G$ be a weighted graph with masses $\mu$ and $\omega(G)\le s$. If all masses vanish, then $P(G)=0$, which lies in $S$ because $S$ is closed and contains $\lambda P(K_1)$ for every $\lambda>0$. Otherwise, for $k\ge1$ put $m^{(k)}_v=\lceil k\mu_v\rceil$, so that $m^{(k)}_v\ge1$ exactly when $\mu_v>0$, and let $G_k$ be $G$ with the masses $m^{(k)}_v/k$. By Lemma~\ref{lem:prelim:twins}(b), the clique number of the blow-up $G[m^{(k)}]$ equals that of $G$ with masses $m^{(k)}_v$, which is $\omega(G)\le s$, as the vertices of positive mass are the same; and $P(G[m^{(k)}])$ equals $P$ of $G$ with masses $m^{(k)}_v$, which is $k^2P(G_k)$, as multiplying all masses by $k$ multiplies $P$ by $k^2$. By hypothesis $P(G[m^{(k)}])\in S$, and hence $P(G_k)=k^{-2}P(G[m^{(k)}])\in S$. As $k\to\infty$ we have $m^{(k)}_v/k\to\mu_v$ for every $v$, since $0\le m^{(k)}_v/k-\mu_v<1/k$. The quantities $\abs V^2$, $e$ and $\Dt$ (a minimum of finitely many polynomials) are continuous in the masses, so $P(G_k)\to P(G)$, and $P(G)\in S$ because $S$ is closed.
\end{proof}

Corollary~\ref{cor:prelim:transfer} transfers only such closed, scale-invariant conditions. It does not transfer strict inequalities, characterizations of the cases of equality, or statements involving divisibility; wherever we state such properties, they are proved directly for the graphs in question. In the other direction, every statement about weighted graphs applies to ordinary graphs with unit masses.

\subsection{The random greedy partition}
For vertices $u,v$ we write $u\sim v$ if $u=v$ or $uv\notin E(G)$; this relation is reflexive and symmetric. The \emph{closed non-neighborhood} of $v$ is $\cnn{v}=\{u\in V(G):u\sim v\}$; it contains $v$.

\begin{definition}\label{def:prelim:greedy}
Let $G$ be a weighted graph whose masses are all positive. Put $B_1=V(G)$. While $B_j\ne\emptyset$, choose the \emph{pivot} $u_j\in B_j$ at random, using fresh randomness, so that conditionally on $u_1,\dots,u_{j-1}$ each $u\in B_j$ is chosen with probability $\mu_u/\abs{B_j}$, and put
\[
V_j=B_j\cap\cnn{u_j},\qquad B_{j+1}=B_j\setminus V_j .
\]
\end{definition}

The set $B_{j+1}$ consists of the neighbors of $u_j$ in $B_j$. So every pivot is adjacent to all later pivots, the pivots form a clique, and if $\omega(G)\le t$ there are at most $t$ classes $V_j$. Every vertex lies in exactly one class. The following identity is the basic tool for computing expectations over the process. The conditioning is on the pivots chosen so far, which determine $B_j$.

\begin{lemma}[Pivot identity]\label{lem:prelim:pivot}
Let $j\ge1$, and let $g\colon V(G)\to\mathbb R$ be a function that may depend on $u_1,\dots,u_{j-1}$. Then
\[
\E\bigl[\abs{V_j}\,g(u_j)\bigm| u_1,\dots,u_{j-1}\bigr]=\E\Bigl[\sum_{v\in V_j}\mu_v\,g(v)\Bigm| u_1,\dots,u_{j-1}\Bigr],
\]
where both sides are zero if $B_j=\emptyset$. In particular, for a fixed function $g$, summing over $j$ gives $\E\sum_j\abs{V_j}\,g(u_j)=\sum_{v\in V(G)}\mu_v\,g(v)$.
\end{lemma}

\begin{proof}
If $B_j\ne\emptyset$, both sides equal $\abs{B_j}^{-1}\sum\mu_u\mu_v\,g(u)$ over the ordered pairs $u,v\in B_j$ with $u\sim v$: on the left $u=u_j$, on the right $u\in V_j$ and $v=u_j$, and $\sim$ is symmetric. The last statement follows because the classes $V_j$ partition $V(G)$.
\end{proof}

The expected cost of the greedy partition is computed from an identity that holds for every partition. Let $V_1,\dots,V_t$ be a partition of $V(G)$ into $t$ classes, empty classes allowed, and write $x_j=\abs{V_j}$,
\[
s=\sum_{j=1}^te(V_j),\qquad \Var=\sum_{j=1}^t\Bigl(x_j-\frac{\abs{V(G)}}{t}\Bigr)^2 ,
\]
and let $M$ be the total weight $\sum\mu_u\mu_v$ of the \emph{missing cross pairs}, that is, of the unordered pairs $\{u,v\}$ of nonadjacent vertices in different classes. The pairs of vertices in different classes have total weight $\sum_{i<j}x_ix_j$, and those among them that are edges have weight $\sum_{i<j}x_ix_j-M$; hence $e(G)=\sum_{i<j}x_ix_j-M+s$. Since $\sum_jx_j=\abs{V(G)}$, we have $\sum_{i<j}x_ix_j=\frac12\bigl(\abs{V(G)}^2-\sum_jx_j^2\bigr)=\frac{t-1}{2t}\abs{V(G)}^2-\frac12\Var$, and therefore
\begin{equation}\label{eq:prelim:count}
\Def(G)+s=M+\tfrac12\Var .
\end{equation}

For the random greedy partition we first set the vertices of mass zero aside, since Definition~\ref{def:prelim:greedy} requires positive masses, and run the process on the vertices of positive mass. If $\omega(G)\le t$ it produces at most $t$ classes, and we add empty classes so that there are exactly $t$; if no vertex has positive mass, all $t$ classes are empty. Finally we add the vertices of mass zero to $V_1$. They carry no weight, so they change none of $\abs{V(G)}$, $e(G)$, $\Def(G)$ and the values of $s$, $\Var$ and $M$. We write $s_0$ for the value of $s$ of this partition; the quantities $\Var$ and $M$ refer to this partition as well.

\begin{lemma}[Symmetry identity]\label{lem:prelim:symmetry}
If $\omega(G)\le t$, then the random greedy partition satisfies $\E M=2\E s_0$, and consequently
\[
\E\,s_0=\Def(G)-\tfrac12\E\,\Var .
\]
\end{lemma}

\begin{proof}
For $j\ge1$ let $M_j$ be the weight of the missing pairs between $V_j$ and $B_{j+1}$ (zero if $B_j=\emptyset$). If $\{u,v\}$ is a missing cross pair with $u\in V_j$, $v\in V_k$ and $j<k$, then $v\in B_k\subseteq B_{j+1}$, so the pair is counted in $M_j$ and in no other $M_i$. Hence $M=\sum_jM_j$.

Apply Lemma~\ref{lem:prelim:pivot} with $g(v)=\abs{B_j\cap\cnn{v}}$, which depends only on $B_j$, that is, on $u_1,\dots,u_{j-1}$. Since $g(u_j)=\abs{V_j}=x_j$, the left side is the conditional expectation of $x_j^2$. For $v\in V_j$ the set $B_j\cap\cnn{v}$ is the disjoint union of $V_j\cap\cnn{v}$ and $B_{j+1}\cap\cnn{v}$. Summing $\mu_v\abs{V_j\cap\cnn{v}}$ over $v\in V_j$ gives the weight of the ordered pairs $(v,w)$ in $V_j$ with $v\sim w$, that is, $x_j^2-2e(V_j)$; summing $\mu_v\abs{B_{j+1}\cap\cnn{v}}$ over $v\in V_j$ gives $M_j$, because $v\notin B_{j+1}$. So the right side is the conditional expectation of $x_j^2-2e(V_j)+M_j$, and the lemma shows that $M_j$ and $2e(V_j)$ have the same conditional expectation given $u_1,\dots,u_{j-1}$. Taking expectations and summing over $j$ gives $\E M=2\E s_0$. Finally, taking expectations in~\eqref{eq:prelim:count} gives $\Def(G)+\E s_0=2\E s_0+\frac12\E\Var$.
\end{proof}

Since $\Dt(G)\le s_0$ for every outcome, the lemma has the following consequence, a weighted form of a theorem of F\"uredi~\cite{Furedi15} with the real deficit.

\begin{corollary}\label{cor:prelim:furedi}
If $\omega(G)\le t$, then $\Dt(G)\le\Def(G)-\frac12\E\Var\le\Def(G)$.
\end{corollary}

As $\Dt(G)\ge0$, this contains the weighted form of Tur\'an's theorem, which we state with its case of equality.

\begin{lemma}[Motzkin and Straus~\cite{MS65}]\label{lem:prelim:ms}
If $\omega(G)\le t$, then $\Def(G)\ge0$, with equality if and only if the vertices of positive mass induce a complete $t$-partite graph whose $t$ parts all have mass $\abs{V(G)}/t$. In particular, a graph $G$ on $n$ vertices with $\omega(G)\le t$ has $e(G)\le\frac{t-1}{2t}n^2$, with equality if and only if $t\mid n$ and $G=T_t(n)$.
\end{lemma}

\begin{proof}
By Corollary~\ref{cor:prelim:furedi}, $0\le\Dt(G)\le\Def(G)$. Deleting the vertices of mass zero changes neither $\Def(G)$ nor the assertion, so let all masses be positive. (If no vertex remains, then $\Def(G)=0$, and the empty graph is complete $t$-partite with $t$ empty parts of mass $0=\abs{V(G)}/t$, so the assertion holds.) Suppose that $\Def(G)=0$, and take a partition into $t$ classes with $s=\Dt(G)=0$. By~\eqref{eq:prelim:count}, $M+\frac12\Var=0$, so $M=0$ and $\Var=0$. As all masses are positive, $s=0$ means that the classes are independent, $M=0$ means that any two vertices in different classes are adjacent, and $\Var=0$ means that all $t$ classes have mass $\abs{V(G)}/t$. Conversely, for a graph of this form the partition into its parts has $s=M=\Var=0$, so $\Def(G)=0$ by~\eqref{eq:prelim:count}. With unit masses the parts have $n/t$ vertices, that is, $t\mid n$ and $G=T_t(n)$.
\end{proof}
\section{From \texorpdfstring{$t$}{t}-partitions to bipartitions}\label{sec:partition}

The main argument in this section is due to Sergey Norin, which he discovered during his collaboration with the last two authors on the results of~\cite{HLMNV21}.
It shows how a good partition into $t$ classes gives a good bipartition: group the classes at random into two sides (Lemma~\ref{lem:part:group}). As a consequence, a saving $\Dt\le(1-a)\Def$ in the $t$-partite problem implies Sudakov's bound $\Dt[2]\le\kap n^2$ as soon as $a$ reaches an explicit threshold (Corollary~\ref{cor:part:threshold} and Table~\ref{tab:part:thresholds}). This reduces the bipartite problem for $K_{t+1}$-free graphs, for most $t$, to the $t$-partite problem. The section ends with the value of $\Dt[2]$ for the Tur\'an graph (Lemma~\ref{lem:part:turan}).

\begin{lemma}\label{lem:part:group}
Let $G$ be a weighted graph and let $V_1,\dots,V_t$ be a partition of $V(G)$, with empty classes allowed, whose classes contain edges of total weight $s$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $t=2r$ is even, then $\displaystyle \Dt[2](G)\le\frac{r-1}{2r-1}\,e(G)+\frac{r}{2r-1}\,s$.
\item If $t$ is odd, then $\displaystyle \Dt[2](G)\le\frac{t-1}{2t}\,e(G)+\frac12\,s$, and the inequality is strict if $s>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $k=\lfloor t/2\rfloor$, and color a uniformly random set of $k$ classes red and the other $t-k$ classes blue. Every edge inside a class is monochromatic. If $t\ge2$, two distinct classes receive the same color with probability
\[
\rho_t=1-\frac{k(t-k)}{\binom t2}=\begin{cases}\dfrac{r-1}{2r-1}&t=2r,\\[1.5ex]\dfrac{t-1}{2t}&t\text{ odd},\end{cases}
\]
as $r^2/\binom{2r}2=\frac r{2r-1}$ and $\frac{t-1}2\cdot\frac{t+1}2/\binom t2=\frac{t+1}{2t}$. For $t=1$ there are no two distinct classes, and we put $\rho_1=0=\frac{t-1}{2t}$. Hence the expected weight of the monochromatic edges is $s+\rho_t(e(G)-s)$, which proves~(a).

(b) Let $t$ be odd, so that there are $k+1$ blue classes. Choose one of them uniformly at random, say $V_i$, and recolor its vertices by independent fair coins. Each class is chosen with probability $\frac{k+1}t\cdot\frac1{k+1}=\frac1t$, and given that $V_i$ is chosen, the other $t-1$ classes are split into $k$ red and $k$ blue ones uniformly at random, so each of them is red with probability $\frac12$. Hence an edge between $V_i$ and another class is monochromatic with probability $\frac12$ both before and after the recoloring, and the recoloring does not change the expected weight of the monochromatic edges between classes, which remains $\rho_t(e(G)-s)$ (for $t=1$ there are no such edges). Inside $V_i$ it replaces the weight $e(V_i)$ by its expectation $\frac12e(V_i)$ under fair coins, so the expected weight of the monochromatic edges inside classes becomes $s-\frac1t\sum_i\frac12e(V_i)=\bigl(1-\frac1{2t}\bigr)s$. In total the expected weight of the monochromatic edges is
\[
\frac{t-1}{2t}(e(G)-s)+\Bigl(1-\frac1{2t}\Bigr)s=\frac{t-1}{2t}e(G)+\frac12s.
\]
If $s>0$, some class $V_i$ has $e(V_i)>0$. The colorings of $V_i$ by fair coins have average cost $\frac12e(V_i)$, and the constant coloring costs $e(V_i)>\frac12e(V_i)$, so some coloring of $V_i$ has cost $c_i<\frac12e(V_i)$. Fix such a coloring, and modify the random coloring above as follows: whenever $V_i$ is the chosen class, color $V_i$ by this fixed coloring instead of by fair coins, independently of the split of the other classes. Conditionally on choosing $V_i$, each other class is still red or blue with probability $\frac12$, independently of the coloring of $V_i$, so every edge between $V_i$ and another class is still monochromatic with probability $\frac12$; the edges inside the other classes are not affected. So the only change in the expected weight of the monochromatic edges is inside $V_i$ on the event that $V_i$ is chosen, which has probability $\frac1t$, and the expectation decreases by $\frac1t\bigl(\frac12e(V_i)-c_i\bigr)>0$. This includes the case $t=1$. Hence some coloring costs less than $\frac{t-1}{2t}e(G)+\frac12s$, and the inequality is strict.
\end{proof}

Recall the constant $\kap$ from~\eqref{eq:intro:kappa}. Applying Lemma~\ref{lem:part:group} to an optimal partition and writing $e(G)=\frac{t-1}{2t}\abs{V(G)}^2-\Def(G)$ gives the following, for both parities at once.

\begin{corollary}\label{cor:part:threshold}
Let $t\ge2$, and put $b_t=\lfloor t/2\rfloor/(t-1)$, and $h_t=2/t$ for even $t$ and $h_t=1/t$ for odd $t$. Let $0\le a\le1$, and let $G$ be a weighted graph with $\omega(G)\le t$ and $\Dt(G)\le(1-a)\Def(G)$. Then
\[
\Dt[2](G)\le\kap\abs{V(G)}^2-b_t(a-h_t)\Def(G).
\]
In particular, by Lemma~\ref{lem:prelim:ms}, $\Dt[2](G)\le\kap\abs{V(G)}^2$ whenever $a\ge h_t$, and if $a>h_t$, equality forces $\Def(G)=0$.
\end{corollary}

\begin{proof}
Let $s=\Dt(G)$ be the internal weight of an optimal partition into $t$ classes. In both parts of Lemma~\ref{lem:part:group} the bound reads $\Dt[2](G)\le b_t\bigl((1-h_t)e(G)+s\bigr)$: for $t=2r$ we have $b_t=\frac r{2r-1}$ and $b_t(1-h_t)=\frac{r-1}{2r-1}$, and for odd $t$ we have $b_t=\frac12$ and $b_t(1-h_t)=\frac{t-1}{2t}$. Substituting $s\le(1-a)\Def(G)$ and $e(G)=\frac{t-1}{2t}\abs{V(G)}^2-\Def(G)$ gives
\[
\Dt[2](G)\le b_t(1-h_t)\frac{t-1}{2t}\abs{V(G)}^2-b_t\bigl((1-h_t)-(1-a)\bigr)\Def(G),
\]
and $(1-h_t)-(1-a)=a-h_t$. Finally $b_t(1-h_t)\frac{t-1}{2t}$ equals $\frac{r-1}{2r-1}\cdot\frac{2r-1}{4r}=\frac{t-2}{4t}$ for $t=2r$ and $\bigl(\frac{t-1}{2t}\bigr)^2$ for odd $t$, that is, $\kap$ by~\eqref{eq:intro:kappa}.
\end{proof}

Thus a saving of a fixed proportion of the deficit in the $t$-partite problem settles Conjecture~\ref{conj:intro:sudakov} for $K_{t+1}$-free graphs once the proportion reaches the threshold $h_t$ in Table~\ref{tab:part:thresholds}.

\begin{table}[ht]\centering\small
\caption{The saving $a$ in $\Dt\le(1-a)\Def$ that suffices, by Corollary~\ref{cor:part:threshold}, for the bound $\Dt[2]\le\kap n^2$ for $K_{t+1}$-free graphs. For $t\ge12$ the threshold is at most $\frac16$.}\label{tab:part:thresholds}
\begin{tabular}{@{}l*{10}{c}@{}}\toprule
forbidden clique & $K_4$ & $K_5$ & $K_6$ & $K_7$ & $K_8$ & $K_9$ & $K_{10}$ & $K_{11}$ & $K_{12}$ & $K_{13}$\\
rank $t$ & 3 & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12\\\midrule
saving needed & $\tfrac13$ & $\tfrac12$ & $\tfrac15$ & $\tfrac13$ & $\tfrac17$ & $\tfrac14$ & $\tfrac19$ & $\tfrac15$ & $\tfrac1{11}$ & $\tfrac16$\\\bottomrule
\end{tabular}
\end{table}

The proof of Theorem~\ref{thm:intro:A}, which combines this corollary with the results of the later sections, is given in Section~\ref{sec:part:assembly}. It uses the following computation, which shows that the bound of Conjecture~\ref{conj:intro:sudakov} is attained. Recall that $T_t(n)$ is the balanced complete $t$-partite graph on $n$ vertices.

\begin{lemma}\label{lem:part:turan}
Let $t\ge2$ and $t\mid n$. Then $\Dt[2](T_t(n))=\kap n^2$.
\end{lemma}

\begin{proof}
The $t$ parts of $T_t(n)$ consist of pairwise twins, so by Lemma~\ref{lem:prelim:twins}(a) some optimal $2$-coloring of $T_t(n)$ is constant on every part. If $k$ parts are red and $t-k$ blue, the monochromatic edges number $\bigl(\binom k2+\binom{t-k}2\bigr)n^2/t^2$, which is smallest for $k=\lfloor t/2\rfloor$. This gives $\Dt[2](T_t(n))=\frac{t-2}{4t}n^2$ for even $t$ and $\frac{(t-1)^2}{4t^2}n^2$ for odd $t$, that is, $\kap n^2$ by~\eqref{eq:intro:kappa}.
\end{proof}
\section{Graphs close to the Tur\'an density}\label{sec:dense}

Close to the Tur\'an density the $t$-partite problem has an elementary solution with a saving much larger than $\frac15$ (Lemma~\ref{lem:dense:main}). Combined with the conversion lemma, it settles Sudakov's bound for graphs whose edge density is close to the Tur\'an density (Corollary~\ref{cor:dense:density}). This is step~(2) of the common pattern in Section~\ref{sec:roadmap}: the proofs for $K_7$ and $K_9$ need to treat only edge densities below an explicit threshold. The proof of Theorem~\ref{thm:intro:C} uses Lemma~\ref{lem:dense:main} directly. The case $K_6$ of Theorem~\ref{thm:intro:A} uses this lemma through Theorem~\ref{thm:intro:C}(a). The density bounds for $K_5$ in Section~\ref{sec:k5d} use it through Theorem~\ref{thm:intro:C}(b), and the proof for $K_{11}$ through Theorem~\ref{thm:intro:C}(b) and the cases $K_7$ and $K_9$. The nine-position upper bound of Theorem~\ref{thm:intro:B} does not use it.

\begin{lemma}\label{lem:dense:main}
Let $t\ge2$ and let $G$ be a weighted graph with $\omega(G)\le t$. If $\Def(G)\le\abs{V(G)}^2/(25t^2)$, then
\[
\Dt(G)\le\tfrac9{16}\,\Def(G),
\]
with strict inequality unless $\Def(G)=0$.
\end{lemma}

\begin{proof}
\emph{Plan.} We fix an optimal partition and suppose that $\Dt(G)\ge\frac9{16}\Def(G)>0$. Using that $G$ is $K_{t+1}$-free, we bound the internal degrees (Step~1), and after a normalization we bound the smallest class from below (Step~2). We then show that the ends of every internal edge have many non-neighbors in other classes (Step~3), and count the missing cross pairs with weights given by suitably scaled internal degrees (Step~4). The resulting inequality contradicts the lower bound of Step~2 (Step~5). The letters introduced in this proof are local to it.

If $\Def(G)=0$, then $\Dt(G)=0$ by Corollary~\ref{cor:prelim:furedi}, and there is nothing to prove. Vertices of mass zero affect neither side nor the hypothesis, so we delete them. Fix a partition $V_1,\dots,V_t$ of $V(G)$ (empty classes allowed) with internal weight $s=\Dt(G)$, and write $d=\Def(G)$, $\ell=\abs{V(G)}/t$, $x_i=\abs{V_i}$, $L=\min_ix_i$ and
\[
\nu=\tfrac12\sum_{i=1}^t(x_i-\ell)^2 .
\]
Let $M$ be the total weight of the missing cross pairs, the unordered pairs of nonadjacent vertices in different classes, and $M_{jk}$ the weight of those between $V_j$ and $V_k$. By~\eqref{eq:prelim:count} and Corollary~\ref{cor:prelim:furedi},
\begin{equation}\label{eq:dense:count}
M+\nu=d+s,\qquad s\le d .
\end{equation}
Suppose, for a contradiction, that $d>0$ and $s\ge\frac9{16}d$; in particular $s>0$. For a vertex $x\in V_i$ let $u_x$ be the mass of its neighbors in $V_i$ and $a_x$ the mass of its non-neighbors outside $V_i$, so that $\sum_x\mu_xu_x=2s$. Let $\deg_j(x)$ be the mass of the neighbors of $x$ in $V_j$.

\emph{Step 1: $u_x^2\le M$ for every $x$, and $M>0$.} Moving $x$ from $V_i$ to $V_j$ changes the internal weight by $\mu_x(\deg_j(x)-u_x)\ge0$, so $\deg_j(x)\ge u_x$ for all $j\ne i$. Suppose $u_x>0$, and choose one neighbor of $x$ in every class $V_1,\dots,V_t$ (including $V_i$) independently, with probabilities proportional to mass. The expected number of nonadjacent pairs among the chosen vertices is at most $\sum_{j<k}M_{jk}/(\deg_j(x)\deg_k(x))\le M/u_x^2$. If this were less than $1$, some choice would give $t$ pairwise adjacent neighbors of $x$, a copy of $K_{t+1}$. Hence $u_x^2\le M$. As $s>0$, some $u_x$ is positive, and so $M>0$.

\emph{Normalization.} The quantities $d$, $s$, $M$, $\nu$, $\ell^2$, $L^2$, $u_x^2$ and $a_x^2$ are homogeneous of degree two in the masses, and the hypothesis $d\le\abs{V(G)}^2/(25t^2)=\ell^2/25$ is invariant under scaling. Multiplying all masses by $M^{-1/2}$, we may therefore assume that $M=1$. Then $u_x\le1$ for every $x$ by Step~1.

\emph{Step 2: $L^2\ge23(1-z)$, where $z=\min\{s,\frac{25}{46}\}$ satisfies $\frac9{25}\le z\le\frac{25}{46}$.} Since $(x_i-\ell)^2\le2\nu$ for every $i$, we have $\ell\le L+\sqrt{2\nu}$, and for every $k>0$ the Cauchy--Schwarz inequality gives
\[
\ell^2\le\bigl(L+\sqrt{2\nu}\bigr)^2\le(k+2)\Bigl(\frac{L^2}k+\nu\Bigr).
\]
By~\eqref{eq:dense:count} and $d\le\ell^2/25$, taking $k=\frac{21}2$ and $k=23$ respectively,
\[
1=M=d+s-\nu\le2d-\nu\le\tfrac2{25}\ell^2-\nu\le\tfrac2{21}L^2,\qquad
1-s=d-\nu\le\tfrac1{25}\ell^2-\nu\le\tfrac1{23}L^2 .
\]
So $L^2\ge\frac{21}2$ and $L^2\ge23(1-s)$. If $s\le\frac{25}{46}$ then $z=s$, and otherwise $23(1-z)=\frac{21}2$; in both cases $L^2\ge23(1-z)$. Finally $1=M\le d+s\le\frac{16}9s+s=\frac{25}9s$ by~\eqref{eq:dense:count} and our assumption, so $s\ge\frac9{25}$ and $\frac9{25}\le z\le\frac{25}{46}$. In particular $L>0$, so every class is nonempty.

\emph{Step 3: for every edge $xy$ inside a class, $a_x+a_y\ge L-1/L$.} Let $x,y\in V_i$, and choose one vertex $w_j$ in every class $V_j$, $j\ne i$, independently, with probabilities proportional to mass. The $t+1$ vertices $x$, $y$ and $w_j$ ($j\ne i$) do not form a clique, so the expected number of nonadjacent pairs among them is at least $1$. The vertex $w_j$ is a non-neighbor of $x$ with probability equal to the mass of the non-neighbors of $x$ in $V_j$ divided by $x_j\ge L$; summing over $j$, the expected number of non-neighbors of $x$ among the $w_j$ is at most $a_x/L$, and likewise for $y$. A pair $w_j,w_k$ is nonadjacent with probability $M_{jk}/(x_jx_k)\le M_{jk}/L^2$, and these probabilities sum to at most $M/L^2=1/L^2$ (for $t=2$ there are no such pairs). As $x$ and $y$ are adjacent, $1\le(a_x+a_y)/L+1/L^2$, that is, $a_x+a_y\ge L-1/L$.

\emph{Step 4: $z(L-1/L)\le1+2z^2$.} Put $v_x=(z/s)u_x$. Since $z\le s$, Step~1 gives $0\le v_x\le u_x\le1$, and $\sum_x\mu_xv_x=(z/s)\cdot2s=2z$. Multiply the inequality of Step~3 by $(z/s)\mu_x\mu_y$ and sum over the edges $xy$ inside classes, whose total weight is $s$. Every vertex $x$ lies in internal edges of total weight $\mu_xu_x$, so
\[
z\Bigl(L-\frac1L\Bigr)\le\frac zs\sum_{xy}\mu_x\mu_y(a_x+a_y)=\frac zs\sum_x\mu_xu_xa_x=\sum_x\mu_xv_xa_x=\sum_{\{x,y\}}\mu_x\mu_y(v_x+v_y),
\]
where the last sum runs over the missing cross pairs, as $a_x$ is the mass of the vertices $y$ that form a missing cross pair with $x$. Now $(1-v_x)(1-v_y)\ge0$ gives $v_x+v_y\le1+v_xv_y$. The missing cross pairs have total weight $M=1$, and the sum of $\mu_xv_x\mu_yv_y$ over them is at most the sum over all unordered pairs of distinct vertices, which is at most $\frac12\bigl(\sum_x\mu_xv_x\bigr)^2=2z^2$. Hence $z(L-1/L)\le1+2z^2$.

\emph{Step 5: the contradiction.} The function $\psi(w)=\sqrt w-1/\sqrt w$ is increasing on $(0,\infty)$, and $L-1/L=\psi(L^2)$. By Steps~2 and~4, dividing by $z>0$,
\[
\Phi(z):=\psi\bigl(23(1-z)\bigr)-\frac1z-2z\le\psi(L^2)-\frac1z-2z\le0 .
\]
On the other hand, $\Phi$ is concave on $[\frac9{25},\frac{25}{46}]$: the function $\sqrt{23(1-z)}$ is concave, $-1/\sqrt{23(1-z)}$ is concave because $w\mapsto w^{-1/2}$ is convex, $-1/z$ is concave for $z>0$, and $-2z$ is linear. So it suffices to show $\Phi>0$ at both endpoints. At $z=\frac9{25}$ we have $23(1-z)=\frac{368}{25}$, $\psi(\frac{368}{25})=\frac{343}{20\sqrt{23}}$ and $\frac1z+2z=\frac{787}{225}$; at $z=\frac{25}{46}$ we have $23(1-z)=\frac{21}2$, $\psi(\frac{21}2)=\frac{19}{\sqrt{42}}$ and $\frac1z+2z=\frac{1683}{575}$. All these numbers are positive, so we may square them, and
\[
\frac{117649}{9200}>\Bigl(\frac{787}{225}\Bigr)^2\qquad\text{and}\qquad
\frac{361}{42}>\Bigl(\frac{1683}{575}\Bigr)^2
\]
are both true. Hence $\Phi>0$ on $[\frac9{25},\frac{25}{46}]$, a contradiction, and so $s<\frac9{16}d$.
\end{proof}

For a weighted graph $G$ of total mass $m>0$ write $p(G)=2e(G)/m^2$ and $f(G)=2\Dt[2](G)/m^2$, the ordered densities of edges and of the bipartite distance (they reappear in~\eqref{eq:ext:densities}). In this notation the lemma gives the following bound, which is used in Sections~\ref{sec:k7} and~\ref{sec:k9}.

\begin{corollary}\label{cor:dense:density}\label{cor:dense:sudakov}
Let $t\ge3$ and $t\ne4$, and put $c_t=b_t\bigl(\frac7{16}-h_t\bigr)$ with $b_t,h_t$ as in Corollary~\ref{cor:part:threshold}, that is, $c_t=\frac{7t/32-1}{t-1}$ for even $t$ and $c_t=\frac12\bigl(\frac7{16}-\frac1t\bigr)$ for odd $t$; then $c_t>0$. Let $G$ be a weighted graph of positive mass with $\omega(G)\le t$ and $p(G)\ge\frac{t-1}t-\frac2{25t^2}$. Then
\[
f(G)\le2\kap-c_t\Bigl(\frac{t-1}t-p(G)\Bigr)\le2\kap .
\]
If, moreover, $G$ is a $K_{t+1}$-free graph on $n\ge1$ vertices with unit masses and $\Dt[2](G)=\kap n^2$, then $t\mid n$ and $G=T_t(n)$.
\end{corollary}

\begin{proof}
For even $t\ge6$ we have $\frac{7t}{32}\ge\frac{42}{32}>1$, and for odd $t\ge3$ we have $\frac7{16}>\frac13\ge\frac1t$, so $c_t>0$. Both sides of the inequality are invariant under scaling the masses, so let $m=1$. Then $\Def(G)=\frac12\bigl(\frac{t-1}t-p(G)\bigr)\le\frac1{25t^2}$, and Lemma~\ref{lem:dense:main} gives $\Dt(G)\le\frac9{16}\Def(G)$. Corollary~\ref{cor:part:threshold} with $a=\frac7{16}$ gives $\Dt[2](G)\le\kap-c_t\Def(G)$; multiply by $2$. The last inequality holds because $p(G)\le\frac{t-1}t$ by Lemma~\ref{lem:prelim:ms}. For the last assertion, $\Dt[2](G)=\kap n^2$ means $f(G)=2\kap$, so the inequality gives $c_t\bigl(\frac{t-1}t-p(G)\bigr)\le0$, that is, $\Def(G)\le0$, as $c_t>0$. Hence $\Def(G)=0$ by Lemma~\ref{lem:prelim:ms}, and the same lemma gives $t\mid n$ and $G=T_t(n)$.
\end{proof}

For example, $c_6=\frac1{16}$ and $c_8=\frac3{28}$. For $t=6$ and $t=8$ the hypothesis says that $p(G)$ is at least $\frac{187}{225}=0.8311\ldots$ and $0.87375$, respectively; for a graph on $n$ vertices with unit masses it says that $e(G)\ge\frac{t-1}{2t}n^2-\frac{n^2}{25t^2}$.

\begin{remark}\label{rem:dense:literature}
For $K_{t+1}$-free graphs $G$ on $n$ vertices with $e(G)\ge e(T_t(n))-\alpha n^2$, Balogh, Clemen, Lavrov, Lidick\'y and Pfender~\cite{BCLLP21} proved the asymptotically sharp bound $\Dt(G)\le\bigl(\frac{2t}{3\sqrt3}+30t^3\alpha^{1/6}\bigr)\alpha^{3/2}n^2$ for $n\ge3t^2$ and $0\le\alpha\le10^{-7}t^{-12}$, and Kor\'andi, Roberts and Scott~\cite{KRS21} determined the extremal graphs exactly when $\alpha$ is below an unspecified constant $\delta_t>0$. These results are much stronger than Lemma~\ref{lem:dense:main} within their ranges, but the ranges are far smaller than the one needed in Sections~\ref{sec:k7} and~\ref{sec:k9}: for $t=6$, for example, the lemma applies whenever $\Def[6](G)\le n^2/900$, whereas the explicit range above requires $\alpha\le10^{-7}\cdot6^{-12}<5\cdot10^{-17}$. Lemma~\ref{lem:dense:main} gives instead a linear bound throughout the explicit range $\Def(G)\le\abs{V(G)}^2/(25t^2)$, for weighted graphs as well, with an elementary proof.
\end{remark}
\section{Extremal weightings}\label{sec:ext}

To prove an inequality between the densities of edges and of the bipartite distance, it suffices to consider counterexamples whose masses are optimal for the underlying graph (Lemma~\ref{lem:ext:reduction}). Such \emph{extremal weightings} have two properties that the computer-assisted proofs of Parts~IV and~V use as hypotheses: every reweighting of the graph, in particular every restriction to a part of it, satisfies the inequality with the extremal value (Lemma~\ref{lem:ext:residual}), and every vertex has large degree (Lemma~\ref{lem:ext:degree}). For Sudakov's bound, Lemma~\ref{lem:ext:equality} reduces both the bound and its equality case to extremal weightings. This is step~(1) of the common pattern in Section~\ref{sec:roadmap}.

In this section, and wherever the densities below are used, we measure edges and cuts by \emph{ordered} pairs; the edge weight $e(\cdot)$ still counts every edge once. Let $G$ be a weighted graph of total mass $m=\abs{V(G)}>0$. For a $2$-coloring $c$ of $V(G)$ let
\[
\operatorname{cost}_G(c)=\sum_{\substack{(u,v):\ uv\in E(G)\\ c(u)=c(v)}}\mu_u\mu_v ,
\]
the sum running over ordered pairs, so that $\operatorname{cost}_G(c)$ is twice the weight of the monochromatic edges. For $U\subseteq V(G)$ let $G[U]$ be the induced weighted subgraph and $E(U)=2e(U)$ its ordered edge weight. Put
\begin{equation}\label{eq:ext:densities}
p(G)=\frac{2e(G)}{m^2},\qquad f(G)=\frac{2\Dt[2](G)}{m^2}=\min_c\frac{\operatorname{cost}_G(c)}{m^2},\qquad d_G(v)=\frac1m\sum_{u\in N(v)}\mu_u .
\end{equation}
These quantities do not change when all masses are multiplied by the same positive number. By~\eqref{eq:prelim:half}, $0\le f(G)\le p(G)/2$, and by Lemma~\ref{lem:prelim:ms}, $p(G)\le 1-1/t$ if $\omega(G)\le t$. In this notation the bound of Conjecture~\ref{conj:intro:sudakov} reads $f(G)\le2\kap$.

A \emph{weighting} of a graph $G$ is a vector $\mu\in[0,\infty)^{V(G)}$ that is not identically zero, and $G_\mu$ denotes $G$ with the masses $\mu$. Since the clique number of a weighted graph refers to the vertices of positive mass, $\omega(G_\mu)\le\omega(G)$.

Let $G$ be a graph with at least one vertex and let $\alpha$ be a real number. On the simplex $S_G=\{\mu\ge0:\sum_v\mu_v=1\}$, which is then nonempty, the map $\mu\mapsto 2e(G_\mu)$ is a quadratic form, and $\mu\mapsto 2\Dt[2](G_\mu)$ is the minimum of the finitely many quadratic forms $\operatorname{cost}_{G_\mu}(c)$. Hence $\mu\mapsto f(G_\mu)+\alpha p(G_\mu)$ is continuous on the compact set $S_G$ and attains its maximum. We call a maximizing $\mu$ an \emph{extremal weighting} of $G$ for the functional $f+\alpha p$. By scale invariance it also maximizes $f+\alpha p$ over all weightings of $G$.

\begin{lemma}[Reduction to an extremal weighting]\label{lem:ext:reduction}
Let $t\ge1$ and $\alpha$ be real, and let $J$ be a weighted graph of positive mass with $\omega(J)\le t$. Then there is a weighted graph $G$ of total mass $1$, all of whose masses are positive, such that $\omega(G)\le t$, the masses of $G$ form an extremal weighting of its underlying graph for $f+\alpha p$, and the maximum $\beta$ satisfies $\beta\ge f(J)+\alpha p(J)$. Moreover $\beta$ is the maximum of $f+\alpha p$ over all weightings of the graph obtained from $J$ by deleting its vertices of mass zero.
\end{lemma}

\begin{proof}
Delete the vertices of mass zero from $J$ and let $G_0$ be the remaining underlying graph; then $\omega(G_0)\le t$, and hence $\omega((G_0)_\mu)\le t$ for \emph{every} weighting $\mu$ of $G_0$. (Without the deletion, a maximizer could put positive mass on vertices that formed a forbidden clique of mass zero.) Let $\mu$ be an extremal weighting of $G_0$ for $f+\alpha p$, with maximum $\beta$. The normalized masses of $J$ are one of the weightings, so $\beta\ge f(J)+\alpha p(J)$. Let $G$ be the subgraph of $G_0$ induced by the support of $\mu$, with the masses $\mu$. Every weighting of the underlying graph of $G$ extends by zeros to a weighting of $G_0$ with the same values of $f$ and $p$, so $\mu$ is also an extremal weighting of the underlying graph of $G$, with the same maximum $\beta$.
\end{proof}

\begin{lemma}[Reweightings and residual parts]\label{lem:ext:residual}
Let $G$ be a graph, $\alpha$ a real number, and $\mu\in S_G$ an extremal weighting of $G$ for $f+\alpha p$, with maximum $\beta$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Every $\nu\in[0,\infty)^{V(G)}$ satisfies $2\Dt[2](G_\nu)+2\alpha\,e(G_\nu)\le\beta\bigl(\sum_v\nu_v\bigr)^2$.
\item For every $U\subseteq V(G)$ of mass $z=\mu(U)$, the graph $G_\mu[U]$ has a $2$-coloring of cost at most $\beta z^2-\alpha E(U)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\nu=0$, both sides vanish. Otherwise $m=\sum_v\nu_v>0$, and $\nu/m\in S_G$, so $f(G_\nu)+\alpha p(G_\nu)\le\beta$ by the maximality of $\beta$ and scale invariance; multiply by $m^2$.
(b) Let $\nu$ agree with $\mu$ on $U$ and vanish outside $U$. Vertices of mass zero contribute nothing to $\Dt[2]$ or $e$, so $2\Dt[2](G_\nu)=2\Dt[2](G_\mu[U])$ is the least cost of a $2$-coloring of $G_\mu[U]$, $2e(G_\nu)=E(U)$ and $\sum_v\nu_v=z$. Now apply~(a).
\end{proof}

A set $U$ of vertices that is colored by an optimal cut of $G[U]$ alone, without information from the rest of the graph, is called a \emph{residual part}. By~(b) its cost is at most $\beta z^2-\alpha E(U)$, which involves the unknown maximum $\beta$. Corollary~\ref{cor:flags:cut}(ii) charges it only a target value $b\le\beta$, and recovers the excess $(\beta-b)z^2$ from the fact that every coloring of the whole graph costs at least $\beta-\alpha p$. This is not circular, because both facts are used for the same extremal weighting.

\begin{lemma}[Degrees]\label{lem:ext:degree}
Let $G$ be a graph, $\alpha>-\frac12$, and let $\mu\in S_G$ be an extremal weighting of $G$ for $f+\alpha p$, with maximum $\beta$. Then every vertex $v$ with $\mu_v>0$ satisfies
\[
d_{G_\mu}(v)\ge\frac{2\beta}{1+2\alpha}.
\]
In particular $p(G_\mu)=\sum_v\mu_v\,d_{G_\mu}(v)\ge 2\beta/(1+2\alpha)$.
\end{lemma}

\begin{proof}
Write $d=d_{G_\mu}(v)$, the mass of $N(v)$ under $\mu$. Let $0<\varepsilon<\mu_v$ and $\nu=\mu-\varepsilon\one_v$, a weighting of total mass $1-\varepsilon$; since $v\notin N(v)$, the mass of $N(v)$ under $\nu$ is also $d$. Split $v$ into two twins $v'$ and $v''$ of masses $\mu_v-\varepsilon$ and $\varepsilon$. By Lemma~\ref{lem:prelim:twins}(a) the resulting weighted graph $G^+$ has the same $\Dt[2]$ and $e$ as $G_\mu$, and deleting $v''$ from $G^+$ gives $G_\nu$. Color $G_\nu$ by a $2$-coloring of cost $2\Dt[2](G_\nu)$ and give $v''$ a uniformly random color. Each edge from $v''$ to $N(v)$ is then monochromatic with probability $\frac12$, so the expected ordered cost of the edges at $v''$ is $2\cdot\frac12\varepsilon d=\varepsilon d$. Hence $2\Dt[2](G_\mu)=2\Dt[2](G^+)\le2\Dt[2](G_\nu)+\varepsilon d$. Moreover $2e(G_\mu)=2e(G_\nu)+2\varepsilon d$. By Lemma~\ref{lem:ext:residual}(a) applied to $\nu$,
\[
\beta=2\Dt[2](G_\mu)+2\alpha\,e(G_\mu)\le2\Dt[2](G_\nu)+2\alpha\,e(G_\nu)+(1+2\alpha)\varepsilon d\le(1-\varepsilon)^2\beta+(1+2\alpha)\varepsilon d .
\]
Thus $(2-\varepsilon)\beta\le(1+2\alpha)d$, and letting $\varepsilon\to0$ proves the lemma, since $1+2\alpha>0$.
\end{proof}

For Sudakov's bound, the reduction gives the equality case as well. Recall the constant $\kap$ from~\eqref{eq:intro:kappa}, and that $f\le2\kap$ is the bound $\Dt[2](G)\le\kap\abs{V(G)}^2$.

\begin{lemma}[Bound and equality from extremal weightings]\label{lem:ext:equality}
Let $t\ge2$. Suppose that every weighted graph $G$ of total mass $1$ with positive masses, with $\omega(G)\le t$, whose masses form an extremal weighting of its underlying graph for $f$ and which satisfies $f(G)\ge2\kap$, has $\Def(G)=0$. Then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Dt[2](J)\le\kap\abs{V(J)}^2$ for every weighted graph $J$ with $\omega(J)\le t$;
\item if $J$ is a weighted graph with $\omega(J)\le t$, all of whose masses are positive, with $m=\abs{V(J)}>0$ and $\Dt[2](J)=\kap m^2$, then $\Def(J)=0$;
\item a $K_{t+1}$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)=\kap n^2$ if and only if $t\mid n$ and $G=T_t(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) If $\abs{V(J)}=0$, both sides vanish. Otherwise suppose that $f(J)>2\kap$. Lemma~\ref{lem:ext:reduction} with $\alpha=0$ gives a weighted graph $G$ as in the hypothesis with $f(G)\ge f(J)>2\kap$, so $\Def(G)=0$. By Corollary~\ref{cor:prelim:furedi}, $0\le\Dt(G)\le\Def(G)=0$, so Corollary~\ref{cor:part:threshold} applies with $a=1$ and gives $\Dt[2](G)\le\kap$, that is, $f(G)\le2\kap$, a contradiction.

(b) Let $\mu$ be the masses of $J$ and $J_0$ its underlying graph. Since all masses are positive, $\omega(J_0)=\omega(J)\le t$, so every weighting $\nu$ of $J_0$ has $\omega((J_0)_\nu)\le\omega(J_0)\le t$, and by~(a) it satisfies $f((J_0)_\nu)\le2\kap$. The weighting $\mu/m$ has total mass $1$, positive masses and $f((J_0)_{\mu/m})=f(J)=2\Dt[2](J)/m^2=2\kap$, so it is an extremal weighting of $J_0$ for $f$, with $f\ge2\kap$. The hypothesis, applied to the weighted graph $(J_0)_{\mu/m}$, gives $\Def((J_0)_{\mu/m})=0$. As $\Def$ is homogeneous of degree two in the masses, $\Def(J)=m^2\,\Def((J_0)_{\mu/m})=0$.

(c) If $t\mid n$, then $\Dt[2](T_t(n))=\kap n^2$ by Lemma~\ref{lem:part:turan}. Conversely, let $\Dt[2](G)=\kap n^2$. If $n=0$, then $t\mid n$ and $G=T_t(0)$ is the empty graph. Otherwise~(b) with unit masses gives $\Def(G)=0$, and the case of equality in Lemma~\ref{lem:prelim:ms} gives $t\mid n$ and $G=T_t(n)$.
\end{proof}
\section{Sampling, flags and cut charges}\label{sec:flags}

Sections~\ref{sec:k5d}--\ref{sec:k11} reduce statements about weighted graphs to finitely many linear inequalities among the densities of graphs on at most nine vertices. This is the method of flag algebras~\cite{Razborov07}. We use it only in the following concrete form, in which every quantity is an expectation over independent samples from one fixed finite weighted graph, so that every identity is exact. This section introduces the terms used in all these sections: sampled positions, which are split into \emph{roots} and \emph{fresh positions}; \emph{types}, the graphs induced on the roots; the \emph{masks} of vertices relative to the roots; valid expressions; and \emph{cut rules}, which turn the masks into random $2$-colorings. These are steps~(3) and~(4) of the common pattern described in Section~\ref{sec:roadmap}, and Section~\ref{sec:flags:cert} explains how they are combined. Throughout the paper, constants written as terminating decimals, such as $0.80177$, denote exact rational numbers.

\subsection{Sampling with replacement}
In this section $G$ is a weighted graph of total mass $1$ whose vertices all have positive mass, and $k\ge1$ is an integer with $\omega(G)\le k$. The number of roots of a type is denoted by $s$. The quantities $p=p(G)$, $f=f(G)$ and $d(v)=d_G(v)$ are those of~\eqref{eq:ext:densities}. Recall that $u\sim v$ means that $u=v$ or $uv\notin E(G)$.

\begin{definition}[samples, types and masks]\label{def:flags:sample}
Let $N\ge1$, and let $X_0,\dots,X_{N-1}$ be independent random vertices of $G$ with $\Pr(X_i=v)=\mu_v$. The \emph{sampled graph} $G[X]$ is the graph on the \emph{positions} $0,\dots,N-1$ in which $i\ne j$ are adjacent if and only if $X_iX_j\in E(G)$. We write $W_{ij}\in\{0,1\}$ for this adjacency indicator; in particular $W_{ij}=0$ if $X_i=X_j$. For a graph $H$ on $N$ vertices let $\phi_G(H)=\Pr(G[X]\cong H)$.

A \emph{type} is a graph $\sigma$ on $\{0,\dots,s-1\}$, where $0\le s\le N$. The positions $0,\dots,s-1$ are its \emph{roots} and the positions $s,\dots,N-1$ are \emph{fresh}; for a set $C$ of roots, $\abs C$ denotes the number of its elements. A \emph{realization} of $\sigma$ is a tuple $x=(x_0,\dots,x_{s-1})$ of vertices of $G$ such that $x_ix_j\in E(G)$ if and only if $ij\in E(\sigma)$, for all $i\ne j$; repeated entries are allowed for nonadjacent roots. Given $x$, the \emph{mask} of a vertex $v$ is $I_x(v)=\{i<s: v\sim x_i\}$, the set of roots that are equal or nonadjacent to $v$, and the \emph{mask classes} $V_I(x)=\{v:I_x(v)=I\}$, $I\subseteq\{0,\dots,s-1\}$, partition $V(G)$.

A \emph{rooted expression} of type $\sigma$ on $N$ positions is a function $F$ from graphs on $\{0,\dots,N-1\}$ to $\mathbb R$. Its \emph{conditional evaluation} at a realization $x$ is $\phi^x(F)=\E\bigl[F(G[X])\bigm| X_i=x_i\ (i<s)\bigr]$, and its \emph{unlabeling} is $\unl{F}=\one_\sigma F$, where $\one_\sigma(H)=1$ if $H$ induces $\sigma$ on the roots (as a labeled graph) and $0$ otherwise.
\end{definition}

Given the roots, the fresh positions are independent samples. The mask of the vertex at a fresh position $j$ can be read off the sampled graph: it is $I(j)=\{i<s:W_{ij}=0\}$, because a fresh sample equal to $x_i$ is nonadjacent to position $i$. Thus $\Pr(I(j)=I\mid x)=\abs{V_I(x)}$. Similarly, for distinct fresh positions $j,j'$ and a root $i$,
\[
\phi^x(W_{jj'})=p,\qquad \phi^x(W_{ij})=d(x_i).
\]
\begin{lemma}\label{lem:flags:clique}
The sampled graph $G[X]$ is $K_{k+1}$-free. If $C$ is a clique of a type $\sigma$ and $x$ is a realization of $\sigma$, then the union of the mask classes $V_I(x)$ with $I\cap C=\emptyset$ induces a subgraph of clique number at most $k-\abs C$.
\end{lemma}

\begin{proof}
Pairwise adjacent positions carry pairwise adjacent, hence distinct, vertices of $G$. In the second statement the vertices $x_i$, $i\in C$, are distinct and pairwise adjacent, and they are adjacent to every vertex of a mask class $V_I(x)$ with $I\cap C=\emptyset$. Adding them to a clique of these classes gives a clique of $G$.
\end{proof}

\subsection{Expectations and averaging over relabelings}
Let $\mathcal F_N(k)$ be the set of $K_{k+1}$-free graphs on $N$ vertices up to isomorphism. For a function $F$ on graphs on $\{0,\dots,N-1\}$ and $H\in\mathcal F_N(k)$, let
\[
c_F(H)=\frac1{N!}\sum_{\theta}F(H^\theta),
\]
where $\theta$ runs over the $N!$ bijections $V(H)\to\{0,\dots,N-1\}$ and $H^\theta$ is the corresponding copy of $H$ on the positions.

\begin{lemma}\label{lem:flags:average}
Let $\sigma$ be a type with $s$ roots and $F$ a function on graphs on $\{0,\dots,N-1\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\E\unl{F}(G[X])=\E\bigl[\one_\sigma(G[X])\,\phi^{(X_0,\dots,X_{s-1})}(F)\bigr]$, that is, the sum of $\phi^x(F)$ over the realizations $x$ of $\sigma$, each weighted by $\prod_i\mu_{x_i}$.
\item If $F=\prod_lF_l$ is a finite product, where each $F_l$ depends only on the roots and on a block $B_l$ of fresh positions, and the blocks are pairwise disjoint, then $\phi^x(F)=\prod_l\phi^x(F_l)$ for every realization $x$.
\item $\displaystyle\E F(G[X])=\sum_{H\in\mathcal F_N(k)}c_F(H)\,\phi_G(H)$. In particular, if $c_F(H)<0$ for every $H\in\mathcal F_N(k)$, then $\E F(G[X])<0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is the definition of conditional expectation, and (b) holds because, given the roots, the samples on different blocks are independent. For (c), the samples are independent and identically distributed, so the law of $G[X]$ is invariant under permutations of the positions. Hence $\E F(G[X])=\E\bar F(G[X])$, where $\bar F$ is the average of $F$ over all relabelings of the positions. On a graph isomorphic to $H$ the function $\bar F$ takes the value $c_F(H)$, and $G[X]\in\mathcal F_N(k)$ by Lemma~\ref{lem:flags:clique}. The numbers $\phi_G(H)$, $H\in\mathcal F_N(k)$, form a probability distribution, which gives the last assertion.
\end{proof}

The sign condition in (c) must be checked for the symmetrized sum $c_F(H)$, not for the individual terms of $F$ or for individual labelings. A function of fewer than $N$ positions is regarded as a function of $N$ positions that ignores the others. Moving the terms of $F$ to other positions changes neither $\E F(G[X])$ nor $c_F$.

\subsection{Valid expressions and squares}

\begin{definition}\label{def:flags:valid}
A rooted expression $P$ of type $\sigma$ is \emph{valid} for $G$ if $\phi^x(P)\ge0$ for every realization $x$ of $\sigma$ in $G$. An expression with $s=0$ roots is valid if $\E P(G[X])\ge0$.
\end{definition}

Validity usually depends on hypotheses on $G$, such as a lower bound on its minimum degree; these are always stated. In a product of rooted expressions each factor is evaluated on its own block of fresh positions, the blocks being pairwise disjoint, and all factors share the roots.

\begin{lemma}[squares]\label{lem:flags:gram}
Let $\sigma$ be a type with $s$ roots, and let $B_0,B_1,B_2$ be disjoint sets of fresh positions with $\abs{B_1}=\abs{B_2}=j$. Let $P$ be a valid expression of type $\sigma$ depending only on the positions in $\{0,\dots,s-1\}\cup B_0$. Let $g_1,\dots,g_\ell$ be rooted expressions of type $\sigma$ on $s+j$ positions, and let $g_a^{(1)}$ and $g_a^{(2)}$ be $g_a$ evaluated on the roots together with $B_1$ and $B_2$, respectively. If $Q$ is a positive semidefinite $\ell\times\ell$ matrix, then
\[
S=P\sum_{a,b=1}^\ell Q_{ab}\,g_a^{(1)}g_b^{(2)}
\]
is valid, and $\E\unl{S}(G[X])\ge0$. More generally, a product of valid expressions on disjoint blocks of fresh positions is valid.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:flags:average}(b), $\phi^x(S)=\phi^x(P)\,v^{\mathsf T}Qv\ge0$, where $v=(\phi^x(g_1),\dots,\phi^x(g_\ell))$. The second claim follows by Lemma~\ref{lem:flags:average}(a), and the last one in the same way.
\end{proof}

Taking $P=1$ gives the ordinary flag squares. In all our certificates $Q$ is given as a sum of matrices $w\,cc^{\mathsf T}$ with rational $w>0$ and rational vectors $c$ (for instance $Q=R^{\mathsf T}R$ for an integer matrix $R$), so that positive semidefiniteness needs no verification beyond the signs of the weights $w$. The following expressions are valid under the stated hypotheses. In each of them $j\ne j'$ are fresh positions and $i$ is a root.

\begin{lemma}\label{lem:flags:basic}
Let $\sigma$ be a type with $s$ roots.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item \textup{(Tur\'an)} Let $C$ be a clique of $\sigma$ with $r=k-\abs C\ge1$, and let $w_I\ge0$, $I\subseteq\{0,\dots,s-1\}$, with $w_I=0$ whenever $I\cap C\ne\emptyset$. Then
$T_{C,w}=w_{I(j)}w_{I(j')}\bigl(\frac{r-1}r-W_{jj'}\bigr)$ is valid.
\item \textup{(density window)} If $\ell\le p\le h$, then $W_{jj'}-\ell$ and $h-W_{jj'}$ are valid.
\item \textup{(degree)} If $d(v)\ge\gamma$ for every vertex $v$, then $W_{ij}-\gamma$ is valid.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Fix a realization $x$ and give every vertex $v$ the new mass $\nu_v=\mu_v w_{I_x(v)}$. The resulting weighted graph $H$ has clique number at most $r$ by Lemma~\ref{lem:flags:clique}, and $\phi^x(T_{C,w})=\frac{r-1}r\abs{V(H)}^2-2e(H)=2\Def[r](H)\ge0$ by Lemma~\ref{lem:prelim:ms}.
(b) and (c) follow from $\phi^x(W_{jj'})=p$ and $\phi^x(W_{ij})=d(x_i)$.
\end{proof}

\subsection{Cut charges}
The most important valid expressions encode $2$-colorings of $G$ that are built from the mask classes of the roots. Such a coloring treats different groups of classes differently, so we first set up the bookkeeping. The grouping rule below uses a bound
\begin{equation}\label{eq:flags:qbound}
\Dt[r](J)\le q\,\Def[r](J)\qquad\text{for every weighted graph $J$ with }\omega(J)\le r
\end{equation}
with a constant $q$. By Corollary~\ref{cor:prelim:furedi}, \eqref{eq:flags:qbound} holds with $q=1$ for every $r\ge1$. By Theorem~\ref{thm:intro:C}(b) (proved as Theorem~\ref{thm:uniform:main}), since $\Def[r](J)\ge0$ and $\qval=0.801744<0.80177$, it also holds with
\begin{equation}\label{eq:flags:q0}
q=\qzero=\qzeroval=0.80177\qquad\text{for every }r\ge2 .
\end{equation}
The uses of Theorem~\ref{thm:intro:C} in the cut charges of Parts~IV and~V require only part~(b), in the form~\eqref{eq:flags:q0}, and $\qzero$ always denotes this constant. The Lean formalization (Appendix~\ref{app:lean}) proves~\eqref{eq:flags:qbound} with exactly this constant for natural-number masses; real masses follow by Corollary~\ref{cor:prelim:transfer}.

\begin{definition}[Cut rules]\label{def:flags:charge}
Let $\sigma$ be a type with $s$ roots and $k\ge1$. A \emph{cut rule} $\Pi$ for $(\sigma,k)$ consists of the following data.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A partition of the set of masks $I\subseteq\{0,\dots,s-1\}$ into \emph{parts}.
\item For every mask $I$, a clique $C_I$ of $\sigma$ with $C_I\cap I=\emptyset$ (possibly empty), and an integer \emph{priority} $o_I$.
\item For every part $P$, an integer \emph{rank} $r_P$ with $r_P\ge k-\abs{C_I}$ for all $I\in P$, and a \emph{coloring rule} with a probability $\pi_P$ and a \emph{charge} $(c_P,d_P)$, of one of the following kinds:
 \begin{itemize}[leftmargin=*]
 \item \emph{one side:} any $\pi_P\in[0,1]$, and $(c_P,d_P)=(0,1)$;
 \item \emph{grouping} with integer parameters $r=r_P\ge2$ and $0\le i\le r$, and a constant $q$ for which~\eqref{eq:flags:qbound} holds at rank $r$: $\pi_P=i/r$ and, with $\chi=\frac{2i(r-i)}{r(r-1)}$,
 \[
 c_P=q\,\chi\,\frac{r-1}r,\qquad d_P=1-(1+q)\chi ;
 \]
 \item \emph{affine:} $\pi_P=\frac12$, where $f(J)\le c_P+d_P\,p(J)$ for every weighted graph $J$ with $\omega(J)\le r_P$ and positive total mass;
 \item \emph{residual:} $\pi_P=\frac12$ and $d_P\le1$; at most one part is residual.
 \end{itemize}
\end{enumerate}
Two masks $I,I'$ of the same part are \emph{compatible} if $I\cap C_{I'}=\emptyset$ whenever $o_I\le o_{I'}$, and $I'\cap C_I=\emptyset$ whenever $o_{I'}\le o_I$; every mask is compatible with itself.
\end{definition}

A cut rule describes a random $2$-coloring of $G$, given a realization of the roots: the mask classes are grouped into the parts, and each part is colored by its coloring rule (see the proof of Lemma~\ref{lem:flags:cut}). For a one-side, grouping or affine part $P$, the charge $(c_P,d_P)$ bounds the expected cost of this coloring on the edges inside the part that join compatible masks by $c_Pz^2+d_PE$, where $z$ is the mass of the part and $E$ the ordered weight of these edges. For a residual part no such bound holds in general: the part is colored by a cut of its own, whose cost is a hypothesis of Lemma~\ref{lem:flags:cut}, and at an extremal weighting Corollary~\ref{cor:flags:cut}(ii) charges it only the target value, the excess being recovered from the cost of the coloring of the whole graph. Edges between masks that are not compatible are always paid in full. The \emph{charge} of the rule collects these terms into one rooted expression.

\begin{definition}[Charges and cut expressions]\label{def:flags:Lcharge}
Let $\Pi$ be a cut rule for $(\sigma,k)$. Its \emph{charge} is the rooted expression $L_\Pi$ on two fresh positions $j,j'$ given by
\[
L_\Pi=\begin{cases}
c_P+d_P\,W_{jj'} & \text{if $I(j),I(j')\in P$ are compatible},\\
c_P+W_{jj'} & \text{if $I(j),I(j')\in P$ are not compatible},\\
\bigl(\pi_P\pi_{P'}+(1-\pi_P)(1-\pi_{P'})\bigr)W_{jj'} & \text{if $I(j)\in P$ and $I(j')\in P'\ne P$}.
\end{cases}
\]
For real numbers $a,b$, the \emph{cut expression} of $\Pi$ is $C_\Pi=L_\Pi+a\,W_{jj'}-b$.
\end{definition}

If every part consists of a single mask, or if all masks of each part have the same clique, then all pairs of masks in a part are compatible and the priorities play no role. For example, the rule with a single part containing all masks, $C_I=\emptyset$, and the affine charge $(0,\frac12)$, which is valid for every graph by~\eqref{eq:prelim:half}, has the charge $L_\Pi=\frac12W_{jj'}$; it encodes a uniformly random coloring. The cut rules of Sections~\ref{sec:k7} and~\ref{sec:k9} are special cases. The grouping rules of Sections~\ref{sec:k5d} and~\ref{sec:k7}, and those of the formal version of the $K_9$ certificates, use $q=\qzero$; the $K_9$ certificates of Section~\ref{sec:k9} use $q=1$, so that their grouping parts need only Corollary~\ref{cor:prelim:furedi}. A certificate must be evaluated with the value of $q$ for which it was computed. For a grouping part $P$ of rank $r$ with parameter $\chi$, the two charges differ by $(1-\qzero)\chi\bigl(\frac{r-1}r-W_{jj'}\bigr)$ on a pair of compatible masks of $P$ and by $(1-\qzero)\chi\frac{r-1}r$ on an incompatible pair, so at a realization $x$ (in the notation of the proof of Lemma~\ref{lem:flags:cut}) the charge for $q=1$ exceeds the charge for $q=\qzero$ by
\[
(1-\qzero)\,\chi\Bigl(\frac{r-1}r\,z_P^2-E'_P\Bigr)\ge0 ,
\]
where the sign follows from $\omega(G'_P)\le r$ and Lemma~\ref{lem:prelim:ms} applied to $G'_P$, which has mass $z_P$ and ordered edge weight $E'_P$. The difference is negative, however, on a compatible pair of adjacent fresh positions, and the coefficients $c_F(H)$ of the difference, which average over the roots and over all relabelings, can take both signs: Appendix~\ref{app:cert:k9} works out an example in which they are negative on $K_7$ and positive on $K_7-e$. So neither family of coefficients bounds the other, and changing the grouping coefficient of a certificate requires a fresh coefficient check or an exact compensation, as in Appendix~\ref{app:cert:k9}.

\begin{remark}[A cut rooted at an edge]\label{ex:flags:edge}
Let $k\ge3$, let $\sigma$ be the edge on the roots $0,1$, and let $\tau\ge0$. Take the four masks as four parts: $\emptyset$ (the common neighborhood of the roots), $\{1\}$ (adjacent to root $0$ only), $\{0\}$ (adjacent to root $1$ only) and $\{0,1\}$. Give $\emptyset$ the clique $C_\emptyset=\{0,1\}$, rank $k-2$ and the affine charge $(\tau,0)$; give $\{1\}$ and $\{0\}$ the empty clique, rank $k$ and the one-side rule with $\pi_P=1$ and $\pi_P=0$, respectively; and give $\{0,1\}$ the empty clique, the affine charge $(0,\frac12)$ with rank $k$; all priorities are $0$. Every part consists of a single mask, so all the conditions of Definition~\ref{def:flags:charge} hold except possibly the one for the affine part $\emptyset$, and this data is a cut rule for $(\sigma,k)$ as soon as
\[
f(J)\le\tau\qquad\text{for every weighted graph $J$ of positive total mass with }\omega(J)\le k-2 .
\]
(The affine part $\{0,1\}$ is admissible by~\eqref{eq:prelim:half}.) For every $\tau\ge0$, $L_\Pi$ equals $\tau$ if both fresh positions lie in the common neighborhood, and otherwise $W_{jj'}$ times $1$ if both have mask $\{1\}$ or both have mask $\{0\}$, $0$ if one has mask $\{1\}$ and the other $\{0\}$, and $\frac12$ in all remaining cases. This is the charge of the rooted-edge certificates of Remark~\ref{rem:asm:k6}.
\end{remark}

\begin{lemma}\label{lem:flags:cut}
Let $x$ be a realization of $\sigma$ and $\Pi$ a cut rule for $(\sigma,k)$. If $\Pi$ has a residual part $P$, let $U$ be the union of its mask classes and suppose that $G[U]$ has a $2$-coloring of cost at most $c_Pz^2+d_PE(U)+\varepsilon$, where $z=\abs U$; otherwise put $\varepsilon=0$. Then $G$ has a $2$-coloring of cost at most $\phi^x(L_\Pi)+\varepsilon$. In particular, if $\Pi$ has no residual part, then $f(G)\le\phi^x(L_\Pi)$ for every realization $x$, and therefore $f(G)\,\E\one_\sigma(G[X])\le\E\unl{L_\Pi}(G[X])$.
\end{lemma}

\begin{proof}
\emph{Plan.} We first write $\phi^x(L_\Pi)$ as a sum over the parts, then color each part independently by its coloring rule, and finally compare the expected cost of this coloring with $\phi^x(L_\Pi)$, part by part.

For a part $P$ let $U_P$ be the union of its mask classes, $z_P=\abs{U_P}$, and let $G'_P$ be the weighted graph obtained from $G[U_P]$ by deleting the edges between vertices with incompatible masks. Let $E'_P$ be the ordered edge weight of $G'_P$ and $\bar E_P=E(U_P)-E'_P$ that of the deleted edges. Since $\phi^x$ integrates over two independent fresh samples,
\[
\phi^x(L_\Pi)=\sum_P\bigl(c_Pz_P^2+d_PE'_P+\bar E_P\bigr)+\sum_{P\ne P'}\bigl(\pi_P\pi_{P'}+(1-\pi_P)(1-\pi_{P'})\bigr)E(U_P,U_{P'}),
\]
where $E(U_P,U_{P'})$ is the weight of the edges between $U_P$ and $U_{P'}$, and the second sum runs over ordered pairs of distinct parts.

We claim that $\omega(G'_P)\le r_P$. Let $K$ be a clique of $G'_P$ and let $J$ be a mask of maximal priority among the masks of the vertices of $K$. Let $u\in K$ have mask $J$. For $v\in K$ with mask $I$, either $I=J$, or $o_I\le o_J$ and the edge $uv$ survived, so $I$ and $J$ are compatible; in both cases $I\cap C_J=\emptyset$. Hence $K$ lies in the common neighborhood of the vertices $x_i$, $i\in C_J$, and Lemma~\ref{lem:flags:clique} shows that $K$ has at most $k-\abs{C_J}\le r_P$ vertices.

Now color each part independently as follows. On a one-side part, all of $U_P$ receives color $1$ with probability $\pi_P$, and color $2$ otherwise. On a grouping part, take a partition of $G'_P$ into $r=r_P$ classes with internal weight $\Dt[r](G'_P)$ and give color $1$ to the vertices of $i$ classes chosen uniformly at random. On an affine part, take an optimal $2$-coloring of $G'_P$; on the residual part, the coloring of $G[U]$ from the hypothesis. In these two cases swap the two colors with probability $\frac12$. In every case each vertex of $U_P$ receives color $1$ with probability $\pi_P$, and different parts are independent, so an edge between $U_P$ and $U_{P'}$ is monochromatic with probability $\pi_P\pi_{P'}+(1-\pi_P)(1-\pi_{P'})$.

It remains to show that the expected cost inside $U_P$ is at most $c_Pz_P^2+d_PE'_P+\bar E_P$, plus $\varepsilon$ for the residual part. We pay in full for every deleted edge, which accounts for $\bar E_P$, and bound the cost in $G'_P$. For a one-side part it is $E'_P$. For a grouping part, two distinct classes receive the same color with probability $1-\chi$, so by~\eqref{eq:flags:qbound} and $\omega(G'_P)\le r$ the expected cost is
\[
2\Dt[r](G'_P)+(1-\chi)\bigl(E'_P-2\Dt[r](G'_P)\bigr)\le(1-\chi)E'_P+\chi q\Bigl(\frac{r-1}rz_P^2-E'_P\Bigr)=c_Pz_P^2+d_PE'_P .
\]
For an affine part with $z_P>0$ the cost is $z_P^2f(G'_P)\le c_Pz_P^2+d_PE'_P$. For the residual part the cost inside $U$ is at most $c_Pz^2+d_PE(U)+\varepsilon=c_Pz^2+d_PE'_P+d_P\bar E_P+\varepsilon$, and $d_P\bar E_P\le \bar E_P$. Some outcome costs at most the expectation, which proves the first statement. The second follows because every coloring of $G$ costs at least $f(G)$ (the total mass is $1$), and the last one by Lemma~\ref{lem:flags:average}(a).
\end{proof}

\begin{corollary}[Cut inequalities]\label{cor:flags:cut}
Let $a\ge0$ and $b$ be real numbers, $\sigma$ a type and $\Pi$ a cut rule for $(\sigma,k)$. Suppose that one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Every $2$-coloring of $G$ has cost at least $b-ap$, and $\Pi$ has no residual part.
\item The masses of $G$ form an extremal weighting of its underlying graph for $f+ap$, the maximum is at least $b$, and the residual part of $\Pi$, if any, has charge $(c_P,-a)$ with $c_P\ge b$.
\end{enumerate}
Then the cut expression $C_\Pi=L_\Pi+aW_{jj'}-b$ is valid. More precisely, in case~(ii) let $\xi\ge0$ be the excess of the maximum over $b$; then $\phi^x(C_\Pi)\ge\xi(1-z_x^2)$ for every realization $x$ of $\sigma$, where $z_x$ is the mass of the residual part ($z_x=0$ if there is none).
\end{corollary}

\begin{proof}
Fix a realization $x$; recall that $\phi^x(W_{jj'})=p$. In case (i), Lemma~\ref{lem:flags:cut} gives $b-ap\le\phi^x(L_\Pi)$. In case (ii) let $\beta=b+\xi$ be the maximum and write $z=z_x$. Since the total mass is $1$, $f(G)=\beta-ap$, so every $2$-coloring of $G$ has cost at least $b+\xi-ap$. By Lemma~\ref{lem:ext:residual}(b) the union $U$ of the mask classes of the residual part has a $2$-coloring of cost at most $\beta z^2-aE(U)=c_Pz^2-aE(U)+(b-c_P)z^2+\xi z^2\le c_Pz^2-aE(U)+\xi z^2$, as $c_P\ge b$. So the hypothesis of Lemma~\ref{lem:flags:cut} holds with $\varepsilon=\xi z^2$ (and with $\varepsilon=0$, $z=0$ if there is no residual part), and $G$ has a $2$-coloring of cost at most $\phi^x(L_\Pi)+\xi z^2$. Comparing the two bounds, $b+\xi-ap\le\phi^x(L_\Pi)+\xi z^2$, that is, $\phi^x(L_\Pi)+ap-b\ge\xi(1-z^2)\ge0$, as $0\le z\le1$. Thus the residual part is charged only $c_P$, possibly less than the unknown $\beta$, and the excess $\xi z^2$ is recovered from the excess $\xi$ of every coloring of the whole graph; both facts are used for the same extremal weighting.
\end{proof}

\subsection{Certificates}\label{sec:flags:cert}
All finite calculations in Sections~\ref{sec:k5d}--\ref{sec:k11} rest on the following principle. Let $F=\sum_iw_iF_i$ be a finite sum, with rational $w_i\ge0$, of functions $F_i$ on graphs on $N$ positions, each of which satisfies $\E F_i(G[X])\ge0$ for every weighted graph $G$ satisfying a given list of hypotheses, and let $F_0$ be a further function on graphs on $N$ positions, an \emph{objective}, which need not satisfy any sign condition. For every such $G$, Lemma~\ref{lem:flags:average}(c), applied to $F_0+F$, gives
\begin{equation}\label{eq:flags:principle}
\E F_0(G[X])\le\E F_0(G[X])+\E F(G[X])=\sum_{H\in\mathcal F_N(k)}c_{F_0+F}(H)\,\phi_G(H)\le\max_{H\in\mathcal F_N(k)}c_{F_0+F}(H),
\end{equation}
the last step because the $\phi_G(H)$ form a probability distribution on $\mathcal F_N(k)$. Hence:
\begin{itemize}[leftmargin=*]
\item if $c_{F_0+F}(H)\le0$ for every $H\in\mathcal F_N(k)$, then $\E F_0(G[X])\le0$ (the \emph{inequality form});
\item if $F_0=0$ and $c_F(H)<0$ for every $H\in\mathcal F_N(k)$, then~\eqref{eq:flags:principle} gives $0\le\E F(G[X])<0$, so no weighted graph satisfies the hypotheses (the \emph{contradiction form}).
\end{itemize}
We call $F$ (together with $F_0$) a \emph{certificate}. The terms $F_i$ are of two kinds.
\begin{itemize}[leftmargin=*]
\item \emph{Products of valid expressions.} $F_i=\unl{S}$, where $S$ is a product, on disjoint blocks of fresh positions, of a square as in Lemma~\ref{lem:flags:gram} (possibly trivial) and of expressions that are valid under the hypotheses, by Lemma~\ref{lem:flags:basic}, Corollary~\ref{cor:flags:cut} or a lemma of the section concerned (such as the joint cuts of Section~\ref{sec:k7}). Then $\E F_i(G[X])\ge0$ by Lemma~\ref{lem:flags:gram}. Here validity, that is, nonnegativity of $\phi^x$ at \emph{every} realization $x$, is essential: a square may multiply an expression only if that expression is valid.
\item \emph{Averaged inequalities.} Functions $F_i$ for which only $\E F_i(G[X])\ge0$ is proved, for instance by combining terms of several types, some of which need not be valid on their own. Such terms enter with nonnegative weights, but are never multiplied by squares. Section~\ref{sec:k9} uses two families of this kind (the expressions $\Lambda_2$ and $\Lambda_4$ there).
\end{itemize}
Sections~\ref{sec:k5d}, \ref{sec:k7} and~\ref{sec:k9} use the contradiction form with $N=7$ positions, Section~\ref{sec:k5u} uses it with $N=9$ positions. The two calculations of Section~\ref{sec:k11} (Appendix~\ref{app:cert:k11}) use a variant of the inequality form with at most six positions. Their objective terms involve the edge density, the class masses of a greedy partition and a potential, and the expectations are also taken over tuples from a subset $U$ of the vertices, without normalization. Each inequality there is split by the number $k$ of positions: for each order $k$, the whole order-$k$ expression (objective terms together with the order-$k$ terms of the expanded Gram squares) is taken as the objective $F_0$, with $F=0$, and its values, rounded up to integers and summed over the relabelings of each pattern, are checked to be nonpositive; the rounding only strengthens the condition. If $\abs U>0$, the resulting inequality for the samples from the masses normalized on $U$ is multiplied by $\abs U^k$; if $\abs U=0$, every sum over tuples from $U$ vanishes. Only then are the orders added, and only after that is the full Gram sum, which is nonnegative but whose individual orders need not be, dropped. Finally the inequalities obtained in this way are combined so that the potential cancels. Checking a certificate is a finite computation in rational arithmetic: one expands every term on the labeled graphs on $N$ positions ($2^{21}$ of them for $N=7$) and averages over relabelings, or bounds these averages from above. Appendix~\ref{app:encoding} fixes the encoding of graphs, masks and flags used in the certificate files; the files of Section~\ref{sec:k5u} use adjacency bits instead and are described in the companion document of the certificate archive (Section~\ref{sec:verification}). How the hypotheses of the certificates (extremality, degree bounds, density windows) are obtained follows the common pattern of Section~\ref{sec:roadmap}, and each section describes it in its outline.

\part{Savings in the \texorpdfstring{$t$}{t}-partite problem}
\section{The sharp bound and its examples}\label{sec:sharp}

In this section we state part~(a) of Theorem~\ref{thm:intro:C} in weighted form, and we show that its constant is best possible at every rank $2\le t\le34$, by examples that exist at every rank $t\ge2$. Theorem~\ref{thm:sharp:main} is proved in Section~\ref{sec:uniform}, together with Theorem~\ref{thm:uniform:main}; Section~\ref{sec:sharp:outline} describes where that proof uses the bound $t\le34$.

\begin{theorem}\label{thm:sharp:main}
For every integer $1\le t\le34$ and every weighted graph $G$ with $\omega(G)\le t$,
\[
\Dt(G)\le\frac45\,\Def(G).
\]
\end{theorem}

For unit masses this is Theorem~\ref{thm:intro:C}(a). For $t=1$ the vertices of positive mass are independent, so $\Dt[1](G)=e(G)=0=\Def[1](G)$. At the ranks $2\le t\le34$ the theorem is stronger than Theorem~\ref{thm:uniform:main}, since $\frac45<\qval$, for graphs with $\Def(G)>0$. Section~\ref{sec:part:assembly} uses it at the ranks $5\le t\le34$ with $t\ne6,8$. Only rank five requires it in our proof, since there the saving $\frac15$ is exactly the threshold of the conversion lemma; at rank ten it gives a second proof of the upper bound, and at the other ranks of this range the uniform saving of Theorem~\ref{thm:uniform:main} also suffices.

\subsection{Sharpness}
The next proposition proves the claims made after~\eqref{eq:intro:pentagon}: the constant $\frac45$ cannot be lowered at any rank $t\ge2$, even for graphs. The example is due to Hu, Lidick\'y, Martins, Norin and Volec~\cite{HLMNV21}.

\begin{proposition}\label{prop:sharp:pentagon}
Let $t\ge2$, and let $P_t$ be the weighted graph obtained by joining a five-cycle, with mass $2$ at each of its vertices, to a clique of order $t-2$, with mass $5$ at each of its vertices. Then
\[
\omega(P_t)=t,\qquad \abs{V(P_t)}=5t,\qquad \Def(P_t)=5,\qquad \Dt(P_t)=4 .
\]
Moreover, for every integer $k\ge1$ there is a graph $G_k$ on $5tk$ vertices with $\omega(G_k)=t$, $\Def(G_k)=5k^2$ and $\Dt(G_k)=4k^2=\frac45\Def(G_k)$.
\end{proposition}

\begin{proof}
Let $v_1,\dots,v_5$ be the vertices of the five-cycle, in cyclic order, and let $K$ be the clique. Every vertex has positive mass. A clique of $P_t$ contains at most two vertices of the five-cycle, which is triangle-free, and at most all $t-2$ vertices of $K$; conversely, an edge of the cycle together with $K$ is a clique of order $t$. Hence $\omega(P_t)=t$. The total mass is $5\cdot2+5(t-2)=5t$.

The edges of $P_t$ are the five edges of the cycle, of weight $2\cdot2=4$; the $5(t-2)$ edges between the cycle and $K$, of weight $2\cdot5=10$; and the $\binom{t-2}2$ edges of $K$, of weight $25$. Hence $2e(P_t)=40+100(t-2)+25(t-2)(t-3)$, and
\begin{align*}
2\Def(P_t)&=\frac{t-1}t(5t)^2-2e(P_t)=25t(t-1)-25(t-2)(t-3)-100(t-2)-40\\
&=(100t-150)-(100t-200)-40=10 ,
\end{align*}
so $\Def(P_t)=5$.

Let $c$ be a $t$-coloring of $P_t$. If two vertices of $K$ have the same color, the edge between them is monochromatic and has weight $25$. If some vertex of the cycle has the same color as some vertex of $K$, the edge between them is monochromatic and has weight $10$. Otherwise the $t-2$ vertices of $K$ have distinct colors, none of which appears on the cycle, so the five vertices of the cycle use at most $t-(t-2)=2$ colors; as the cycle is odd, one of its edges is monochromatic and has weight $4$. In every case $c$ costs at least $4$. Conversely, give the vertices of $K$ the colors $1,\dots,t-2$ and the vertices $v_1,\dots,v_5$ the colors $t-1,t,t-1,t,t-1$. The only monochromatic edge is $v_5v_1$, so this coloring costs $4$. Hence $\Dt(P_t)=4$.

Let $k\ge1$, let $H$ be the underlying graph of $P_t$, and let $m_v=k\mu_v$ for its masses $\mu$, that is, $m_v=2k$ on the cycle and $m_v=5k$ on $K$. Let $G_k=H[m]$ be the blow-up of Lemma~\ref{lem:prelim:twins}(b). By that lemma, $\omega(G_k)=\omega(H)=t$, since all $m_v\ge1$, and $\abs{V(G_k)}$, $e(G_k)$ and $\Dt(G_k)$ are the corresponding quantities of $H$ with the masses $k\mu$. Multiplying all masses by $k$ multiplies the weight of every edge, and hence $e$, $\Dt$ and $\Def$, by $k^2$, and multiplies the total mass by $k$. Hence $G_k$ has $5tk$ vertices, $\Def(G_k)=5k^2$ and $\Dt(G_k)=4k^2$.
\end{proof}

Hence, for every $t\ge2$, every $a$ such that $\Dt(G)\le(1-a)\Def(G)$ for all graphs $G$ with $\omega(G)\le t$ satisfies $a\le\frac15$, and by Theorem~\ref{thm:sharp:main} the value $a=\frac15$ is attained for $2\le t\le34$. For $t\ge35$ it is not known whether $a=\frac15$ is attained. We do not determine all graphs with $\Dt(G)=\frac45\Def(G)$.

\subsection{Where the proof uses the bound \texorpdfstring{$t\le34$}{t <= 34}}\label{sec:sharp:outline}
Theorems~\ref{thm:sharp:main} and~\ref{thm:uniform:main} are proved together in Section~\ref{sec:uniform} (outline in Section~\ref{sec:fu:overview}), by contradiction at the least rank $t$ at which one of them fails. The case $t\le34$, the \emph{sharp case}, aims at the coefficient $\frac45$. It differs from the uniform case in the parameters of Table~\ref{tab:fu:params}, in two additional families of constraints, and in the certificate.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{The rank ceiling.} The bound $t\le34$ enters three groups of estimates. First, it bounds the masses of closed non-neighborhoods at the extremal weighting by $s_x\le\frac{102}{47}$ (Lemma~\ref{lem:fu:extreme}), and it allows the induction to keep part of the square of the remaining imbalance of the class masses, through $\frac1{t-1}\ge\frac1{33}$ after inflating one neighbor and $\frac1{t-2}\ge\frac1{32}$ after reserving two colors (Lemma~\ref{lem:fu:localgain} and Section~\ref{sec:fu:two}); this changes the local overlap bound and hence the independent set extracted from a pair of vertices. Second, at the extremal weighting a uniformly random color costs at most $1-\frac1t\le\frac{33}{34}$ per unit of mass, which is used both for the first color and when recoloring towards a later pivot offers no saving (Lemmas~\ref{lem:fu:localgain} and~\ref{lem:fu:forward}). Third, a Poisson clock of rate $34$, including null ticks, can drive the whole process. Conditioning on its ticks gives refined forms of some flag squares, which subtract a lower bound for the conditional variance of $\chi=e^{-\nu\tau}$, and a transition square compares extensions that survived the latest tick with those removed at that tick (Lemmas~\ref{lem:fu:ticks} and~\ref{lem:fu:transition}, Appendix~\ref{app:fu:clock}). As both marked factors of a transition square use the same pivot, these squares still involve at most seven sampled positions. In the sharp certificate, $28$ of the $5857$ Gram blocks are transition blocks, replacing $28$ coupled blocks of the uniform certificate.
\item \emph{The five-cycle.} Normalize the graph $P_t$ of Proposition~\ref{prop:sharp:pentagon} to total mass $t$, so that the vertices of the clique have mass $1$, those of the five-cycle have mass $\frac25$, and $\Def(P_t)=\frac15$. In the random greedy partition (Definition~\ref{def:prelim:greedy}) every clique pivot removes a class of mass $1$, and the two cycle pivots remove classes of masses $\frac65$ and $\frac45$, in that order, independently of their interleaving with the clique pivots. Hence the imbalance saves exactly $\frac12\bigl((\frac15)^2+(\frac15)^2\bigr)=\frac1{25}=\frac15\Def(P_t)$ (Lemma~\ref{lem:prelim:symmetry}), and the greedy estimate alone has no slack at the sharp target. We add a necessary inequality for a strict counterexample that fails on the balanced five-cycle configuration, in which the five cycle classes have mass $\frac25$ each (Proposition~\ref{prop:fu:cycle}, proved in Appendix~\ref{app:fu:cycle}). Five roots spanning an induced five-cycle determine five canonical classes $C_1,\dots,C_5$, where $C_i$ consists of the vertices adjacent to exactly the two cycle-neighbors of root~$i$ among the roots. Let $C$ be their union, $B$ the set of vertices adjacent to all five roots, and $R$ the remaining vertices. If the classes are close to a balanced blow-up of the five-cycle and $R$ is small, then a selected core and its complement can be repaired and colored with disjoint palettes of sizes $2$ and $t-2$, by the induction hypothesis at lower ranks. The proof combines the three inequalities of Lemma~\ref{lem:fu:cycinduct}, which follow from the induction hypothesis, with a fractional matching on the five classes that tolerates some imbalance. Its outcome is one further linear inequality among flag densities on five roots.
\item \emph{The base ranks.} Rank one is trivial, and rank two is Lemma~\ref{lem:fu:ranktwo}, a flag algebra argument on five positions (Section~\ref{sec:fu:base}). The main argument applies at every rank $3\le t\le34$, the ranks three and four included. The only boundary case is $t=3$ in the proof of Proposition~\ref{prop:fu:cycle}: the common neighborhood of a triangle of vertices of positive mass contains no vertex of positive mass, so no coloring theorem at rank zero is needed. In particular, the proof does not use the results announced in~\cite{HLMNV21} for the ranks $2$, $3$ and~$4$.
\item \emph{The certificate.} As in the uniform case, a rational certificate combines the scalar and matrix inequalities into a linear identity (Finite calculation~\ref{calc:fu:exact}). It has $5520$ coordinates, $9304$ ordinary scalar multipliers, one further multiplier for the five-cycle inequality, and $5857$ Gram blocks, including the $28$ transition blocks. In the collected form, every coefficient is nonpositive and the coefficient of the constant coordinate is negative; exactly $5517$ coefficients are negative and three vanish. (In the uniform certificate all $5520$ coefficients are negative.)
\end{enumerate}
Remark~\ref{rem:sharp:lean} describes the formal verification of Theorem~\ref{thm:sharp:main}.
\newcommand{\fuB}{\mathcal B}
\newcommand{\fuM}{\mathcal M}
\newcommand{\fulab}[1]{\texttt{#1}}

\section{The uniform bound and the proof of both bounds}\label{sec:uniform}

In this section we state part~(b) of Theorem~\ref{thm:intro:C} in weighted form, and we prove it together with part~(a), Theorem~\ref{thm:sharp:main}.

\begin{theorem}\label{thm:uniform:main}
For every integer $t\ge1$ and every weighted graph $G$ with $\omega(G)\le t$,
\[
\Dt(G)\le\qval\,\Def(G).
\]
\end{theorem}

For unit masses this is Theorem~\ref{thm:intro:C}(b); the saving is $1-\qval=\frac{12391}{62500}=\aval$. For $2\le t\le34$ it is weaker than Theorem~\ref{thm:sharp:main}, and for $t=1$ both sides vanish. For every $t\ge2$ no saving larger than $\frac15$ is possible, by Proposition~\ref{prop:sharp:pentagon}. The rest of the paper uses Theorem~\ref{thm:uniform:main} only with the weaker coefficient $\qzero=\qzeroval$ of~\eqref{eq:flags:q0}, which is formally verified (Remark~\ref{rem:fu:lean}).

\para{Outline of the proof.}\label{sec:fu:overview}
We prove Theorems~\ref{thm:sharp:main} and~\ref{thm:uniform:main} by one argument by contradiction at the least rank $t$ at which one of them fails. Both hold at rank one trivially and at rank two by Lemma~\ref{lem:fu:ranktwo}, a flag algebra argument on five sampled positions whose finite part is Finite calculation~\ref{calc:fu:ranktwo} (Section~\ref{sec:fu:base}); so $t\ge3$. If $t\le34$, the failing bound is the sharp one, and we aim at $q=\frac45$ (the \emph{sharp case}); if $t\ge35$, we aim at $q=\qval$ (the \emph{uniform case}). In both cases the induction hypothesis is the bound with the same $q$ at every smaller rank. The two cases share one argument, with the parameters of Table~\ref{tab:fu:params}; the sharp case adds a five-cycle inequality and refinements of the time integrals, and each case has its own certificate.

The starting point is the random greedy partition of Definition~\ref{def:prelim:greedy}: the pivot $x$ and its closed non-neighborhood $\cnn{x}$ receive a fresh color, and the process continues on the neighborhood of $x$. By Lemma~\ref{lem:prelim:symmetry} its expected cost falls short of $\Def(G)$ by $\frac12\E\sum_i(c_i-1)^2$, where $c_1,\dots,c_t$ are the class masses (total mass $t$). An unbalanced partition thus already gives part of the saving; the rest must come from recoloring vertices of a class, either into the class of a later pivot or, when no suitable later pivot exists, into a uniformly random color. Both the cost of the greedy coloring and the opportunities to recolor are counted by one three-vertex pattern: a vertex $v$ with two adjacent vertices $x,y\in\cnn{v}$. If $v$ is the pivot, the edge $xy$ is paid for; if $x$ is the pivot, $v$ may move to the color of $y$. After the base ranks, the proof has five steps.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item \emph{An extremal counterexample} (Section~\ref{sec:fu:weights}). We compute the cost of giving one closed non-neighborhood its own color and coloring the rest by induction on $t$~\eqref{eq:fu:root}; in the sharp case we keep the square of the remaining imbalance. A counterexample of least rank can be taken at an extremal weighting for the ratio $\Dt/\Def$ (Lemma~\ref{lem:fu:max}); the dense range of Lemma~\ref{lem:dense:main} makes this maximum exist. Its first-order conditions bound the masses $s_x=\abs{\cnn{x}}$ by the cap $H$ and the overlaps of closed non-neighborhoods (Lemma~\ref{lem:fu:extreme}).
\item \emph{Static constraints} (Section~\ref{sec:fu:local}). Coloring $\cnn{x}$ and the neighborhood of $x$ separately, with two improvements, gives inequalities at each vertex (Lemma~\ref{lem:fu:localgain} and~\eqref{eq:fu:release}). Lemma~\ref{lem:fu:repair} bounds the mass of independent sets; its proof, an exchange argument, is in Appendix~\ref{app:fu:repair}. Further inequalities come from an independent set inside a common non-neighborhood (Section~\ref{sec:fu:common}) and from reserving two colors at an edge~\eqref{eq:fu:multi}. In the sharp case, Proposition~\ref{prop:fu:cycle} adds one inequality on five roots spanning an induced five-cycle; it is proved in Appendix~\ref{app:fu:cycle} by recoloring with the induction hypothesis at lower ranks.
\item \emph{The greedy coloring in continuous time} (Section~\ref{sec:fu:process}). Running the partition with exponential clocks gives the pivot formula~\eqref{eq:fu:pivot}, which expresses the greedy cost as an average over the process. Lemma~\ref{lem:fu:forward} bounds the gain of a random recoloring: a vertex moves to the class of a later pivot that is certain to occur (a targeted move), or, if there is no such pivot, to a uniformly random one of the $t$ colors.
\item \emph{Counting patterns along the process} (Section~\ref{sec:fu:moments}). The counts of small patterns among the available vertices satisfy linear identities~\eqref{eq:fu:gen}, time-weighted versions of them, and semidefinite moment conditions, because the expected counts are completely monotone functions of time (Lemma~\ref{lem:fu:survival}). In the sharp case, the process is also driven by a Poisson clock of rate $34$; conditioning on its ticks gives refined forms of some of these conditions (Lemmas~\ref{lem:fu:ticks} and~\ref{lem:fu:transition}, proved in Appendix~\ref{app:fu:clock}).
\item \emph{The finite calculation} (Section~\ref{sec:fu:finish}). The constraints above are not all finite or linear: the pattern identities involve patterns of every size, and the recoloring bound contains rational functions such as $W^2/D_*$. We use finitely many consequences of them: the identities for patterns on at most seven sampled vertices, polynomial minorants of the recoloring bound, and moments with additional weights or restricted to events. These are linear or semidefinite constraints on $5520$ coordinates, for every $t$ and every order of $G$. In each case a rational certificate combines them into an identity in which every coordinate has a nonpositive coefficient and the constant coordinate, which equals $1$, has a negative coefficient (Finite calculation~\ref{calc:fu:exact}). Since the coordinates are nonnegative, this is a contradiction.
\end{enumerate}
In the terms of Section~\ref{sec:roadmap}, steps (1) and~(5) are the extremal weighting and the certificate, the dense range enters only through Lemma~\ref{lem:fu:max}, and the cut charges are replaced by the recoloring estimates of steps (2)--(4). The computer-checked statements are Finite calculations~\ref{calc:fu:ranktwo} and~\ref{calc:fu:exact}, the latter in two versions, one for each case, together with the scalar and polynomial inequalities of Appendices~\ref{app:fu:scalar} and~\ref{app:fu:polynomials} and, in the sharp case, finitely many inequalities of the clock lemmas; all are checked in exact rational arithmetic. Appendix~\ref{app:furedi} specifies the calculations completely. Section~\ref{sec:sharp:outline} summarizes where the sharp case differs from the uniform case.

\para{Notation.} In this section $t$ is the rank of the deficit, $G$ has total mass $t$ (total mass $2$ in Section~\ref{sec:fu:base}), and $\cnn{x}=\{y:y\sim x\}$ is the closed non-neighborhood in $G$. The following letters have a meaning local to this section: the parameters $q,\epsilon,H,H_{\rm rep},\alpha,\eta,\delta,\delta_2,\gamma,c,c_2,\nu,\lambda_{\rm dir},\theta_{\rm he}$ of Table~\ref{tab:fu:params}, whose values depend on the case; the masses $p=p_x(v)$ of Section~\ref{sec:fu:local} and $p,r,d,j,u$ of the recoloring step (Section~\ref{sec:fu:process}), so $p$ is not the edge density of~\eqref{eq:ext:densities}; the time weights $\psi_0,\psi_1,\psi_2$ (Section~\ref{sec:fu:time}); and $k$, the number of positions of a pattern or of roots of a type.

\subsection{The ranks one and two}\label{sec:fu:base}
The proof by contradiction in the rest of this section starts at rank three. Here we prove both theorems at the ranks one and two. Rank one is trivial. For rank two, that is, for triangle-free graphs, we give a short flag algebra proof on five sampled positions, whose only computer-checked part is a finite calculation over the $388$ triangle-free graphs on five labelled vertices.

\para{Rank one.} If $\omega(G)\le1$, the vertices of positive mass are independent, so every edge has weight zero. Hence $\Dt[1](G)=e(G)=0$ and $\Def[1](G)=0\cdot\abs{V(G)}^2-e(G)=0$, and both theorems hold at rank one.

\begin{lemma}\label{lem:fu:ranktwo}
Every weighted graph $G$ with $\omega(G)\le2$ satisfies $\Dt[2](G)\le\frac45\,\Def[2](G)$.
\end{lemma}

This is Theorem~\ref{thm:sharp:main} at rank two. As $\Def[2](G)\ge0$ by Lemma~\ref{lem:prelim:ms} and $\frac45<\qval$, it also implies Theorem~\ref{thm:uniform:main} at rank two.

\para{A score for cuts.} In the rest of this subsection $G$ is a triangle-free weighted graph with positive masses and total mass $2$, and $y\sim z$ means that $y=z$ or $yz\notin E(G)$. For $B\subseteq V(G)$, let $c_B$ be the total weight of the edges with both ends in $B$ or both ends outside $B$, that is, the cost of the $2$-coloring with classes $B$ and $V(G)\setminus B$. Define a score on ordered pairs of vertices by
\[
m_B(y,z)=\begin{cases}
4&\text{if }y\sim z,\\
-4&\text{if }yz\in E(G)\text{ and exactly one of }y,z\text{ lies in }B,\\
-14&\text{if }yz\in E(G)\text{ and either both or none of }y,z\text{ lie in }B.
\end{cases}
\]
The ordered pairs with $y\sim z$ have total weight $\abs{V(G)}^2-2e(G)=4-2e(G)$, and the ordered pairs forming an edge have total weight $2e(G)$, of which $2c_B$ comes from monochromatic edges. Hence
\begin{equation}\label{eq:fu:cutscore}
\begin{split}
\int_{V^2}m_B(y,z)\,d\mu_y\,d\mu_z&=4\bigl(4-2e(G)\bigr)-4\bigl(2e(G)-2c_B\bigr)-28c_B\\
&=16-16e(G)-20c_B=20\Bigl(\frac45\Def[2](G)-c_B\Bigr),
\end{split}
\end{equation}
since $\Def[2](G)=\frac14\abs{V(G)}^2-e(G)=1-e(G)$. Thus the score of a cut integrates to $20$ times the slack of that cut in the inequality of Lemma~\ref{lem:fu:ranktwo}.

\para{Tables on five positions.} A \emph{table} is a symmetric matrix $A=(A_{pq})$ with entries in $\{0,1\}$, indexed by the positions $0,1,2,3,4$, with zero diagonal, and with no three positions $p,q,r$ such that $A_{pq}=A_{pr}=A_{qr}=1$. Positions $0,1,2$ are the \emph{roots}. The \emph{root type} of $A$ is the word $r(A)=A_{01}A_{02}A_{12}$ of three bits, and the \emph{code} of a position $y\in\{3,4\}$ is $a_A(y)=4A_{0y}+2A_{1y}+A_{2y}\in\{0,\dots,7\}$. For a function $\beta\colon\{3,4\}\to\{0,1\}$ put
\[
m_\beta(A)=\begin{cases}4&\text{if }A_{34}=0,\\-4&\text{if }A_{34}=1\text{ and }\beta(3)\ne\beta(4),\\-14&\text{if }A_{34}=1\text{ and }\beta(3)=\beta(4).\end{cases}
\]
We use two such functions, $\beta_1(y)=A_{0y}$ and $\beta_2(y)=\max(A_{0y},A_{1y})$. Let $(r_\ell,w_\ell,f_\ell)$, $1\le\ell\le6$, be the root types, weights and vectors $f_\ell=(f_\ell(0),\dots,f_\ell(7))$ of Table~\ref{tab:fu:twosquares}, and define
\begin{equation}\label{eq:fu:twoF}
\begin{split}
\Phi(A)={}&1008\,\one_{\{A_{01}=A_{12}=1\}}\,m_{\beta_1}(A)+252\,\one_{\{r(A)=011\}}\,m_{\beta_2}(A)\\
&-\sum_{\ell=1}^6w_\ell\,\one_{\{r(A)=r_\ell\}}\,f_\ell\bigl(a_A(3)\bigr)\,f_\ell\bigl(a_A(4)\bigr).
\end{split}
\end{equation}
For a permutation $\pi$ of $\{0,\dots,4\}$ let $A^\pi$ be the table with entries $A^\pi_{pq}=A_{\pi(p)\pi(q)}$.

\begin{table}[ht]
\centering
\caption{The six squares of Finite calculation~\ref{calc:fu:ranktwo}. The root type lists the bits $A_{01}A_{02}A_{12}$, and the entries of $f_\ell$ are indexed by the codes $0,\dots,7$.}\label{tab:fu:twosquares}
\begin{tabular}{crrl}
\toprule
$\ell$&$r_\ell$&$w_\ell$&$f_\ell(0),\dots,f_\ell(7)$\\
\midrule
1&000&560&$0,\ 1,\ -2,\ 2,\ -2,\ 2,\ -1,\ 0$\\
2&001&840&$0,\ 0,\ 2,\ 0,\ -1,\ -2,\ 0,\ 0$\\
3&001&105&$0,\ 2,\ -2,\ 0,\ -1,\ 2,\ -2,\ 0$\\
4&001&735&$0,\ 2,\ 2,\ 0,\ -1,\ -2,\ -2,\ 0$\\
5&011&960&$0,\ 2,\ -3,\ 0,\ 1,\ 0,\ -2,\ 0$\\
6&011&1200&$0,\ 1,\ -3,\ 0,\ 2,\ 0,\ -1,\ 0$\\
\bottomrule
\end{tabular}
\end{table}

\begin{calculation}\label{calc:fu:ranktwo}
For every table $A$,
\[
\sum_{\pi}\Phi(A^\pi)\ge0,
\]
where $\pi$ runs over the $120$ permutations of $\{0,\dots,4\}$.
\end{calculation}

Of the $2^{10}$ symmetric $\{0,1\}$-matrices with zero diagonal on five positions, $388$ are tables. The sum in Finite calculation~\ref{calc:fu:ranktwo} equals $0$ for $268$ tables, $20160$ for $60$ tables and $30240$ for the remaining $60$. It is checked by enumerating all $2^{10}$ matrices in integer arithmetic, and it is part of the formal proof (Remark~\ref{rem:sharp:lean}); see Section~\ref{sec:verification}.

\begin{proof}[Proof of Lemma~\ref{lem:fu:ranktwo}]
Deleting the vertices of mass zero changes neither side, and both sides are homogeneous of degree two in the masses. If no vertex is left, both sides vanish. So we may assume that $G$ has positive masses and total mass $2$; then $\omega(G)\le2$ means that $G$ is triangle-free. If $G$ has no edge, then $\Dt[2](G)=0\le\frac45\Def[2](G)$ by Lemma~\ref{lem:prelim:ms}. Suppose, for a contradiction, that $G$ has an edge $ab$ and that $\Dt[2](G)>\frac45\Def[2](G)$. Then $c_B\ge\Dt[2](G)>\frac45\Def[2](G)$ for every $B\subseteq V(G)$, so by~\eqref{eq:fu:cutscore}
\begin{equation}\label{eq:fu:twocutneg}
\int_{V^2}m_B(y,z)\,d\mu_y\,d\mu_z<0\qquad(B\subseteq V(G)).
\end{equation}

For $x=(x_0,\dots,x_4)\in V(G)^5$ let $A(x)$ be the matrix with $A(x)_{pq}=1$ if $x_px_q\in E(G)$ and $A(x)_{pq}=0$ otherwise. It is a table: it is symmetric, its diagonal is zero as $G$ has no loops, and three positions with $A(x)_{pq}=A(x)_{pr}=A(x)_{qr}=1$ would give three pairwise adjacent, hence distinct, vertices $x_p,x_q,x_r$, that is, a triangle in $G$. Coincidences $x_p=x_q$ with $p\ne q$ are allowed; they give $A(x)_{pq}=0$. Put $\Phi(x)=\Phi(A(x))$, and integrate against the product measure $\mu^{\otimes5}$ on $V(G)^5$, under which the five positions are independent.

For a permutation $\pi$ let $x\circ\pi=(x_{\pi(0)},\dots,x_{\pi(4)})$. Then $A(x\circ\pi)=A(x)^\pi$, and $\mu^{\otimes5}$ is invariant under $x\mapsto x\circ\pi$. Hence, by Finite calculation~\ref{calc:fu:ranktwo} applied to the table $A(x)$,
\[
120\int\Phi(x)\,d\mu^{\otimes5}(x)=\int\sum_\pi\Phi(x\circ\pi)\,d\mu^{\otimes5}(x)=\int\sum_\pi\Phi\bigl(A(x)^\pi\bigr)\,d\mu^{\otimes5}(x)\ge0 .
\]

We now show that $\int\Phi\,d\mu^{\otimes5}<0$, which is a contradiction. Integrate first over $x_3,x_4$ with the roots $x_0,x_1,x_2$ fixed; every indicator in~\eqref{eq:fu:twoF} depends on the roots only. For fixed roots, $\beta_1(y)=1$ means that $x_y\in B_1=N(x_0)$, and $\beta_2(y)=1$ means that $x_y\in B_2=N(x_0)\cup N(x_1)$. So $m_{\beta_i}(A(x))=m_{B_i}(x_3,x_4)$, whose integral over $x_3,x_4$ is negative by~\eqref{eq:fu:twocutneg}. Hence both cut terms of~\eqref{eq:fu:twoF} have nonpositive integral. Moreover the first cut term has negative integral, because the triples of roots with $A_{01}=A_{12}=1$ include $(x_0,x_1,x_2)=(a,b,a)$, of measure $\mu_a^2\mu_b>0$. In the $\ell$-th square, the code of the position $y\in\{3,4\}$ depends only on the roots and on $x_y$; for fixed roots write it $a(x_y)$. As the two factors are independent,
\[
\int_{V^2}f_\ell\bigl(a(x_3)\bigr)f_\ell\bigl(a(x_4)\bigr)\,d\mu_{x_3}\,d\mu_{x_4}=\Bigl(\int_Vf_\ell\bigl(a(y)\bigr)\,d\mu_y\Bigr)^2\ge0 .
\]
As $w_\ell\ge0$, the subtracted terms of~\eqref{eq:fu:twoF} have nonnegative integral. Altogether $\int\Phi\,d\mu^{\otimes5}<0$.
\end{proof}

\begin{remark}\label{rem:fu:egs}
For graphs, Lemma~\ref{lem:fu:ranktwo} can also be derived from a theorem of Erd\H{o}s, Gy\H{o}ri and Simonovits~\cite[Theorem~2]{EGS92}: if a triangle-free graph $G$ on $n$ vertices has $e(G)\ge n^2/5$, then there is a blow-up $H^*$ of the five-cycle on $n$ vertices with $e(G)\le e(H^*)$ and $\Dt[2](G)\le\Dt[2](H^*)$. Indeed, let $G$ be triangle-free on $n\ge1$ vertices, and let $p=e(G)/n^2$. If $p\le\frac15$, take the bipartition with one class $N(v)$ for a uniformly random vertex $v$. As $N(v)$ is independent, every edge at a vertex of $N(v)$ crosses, so the expected cost is $e(G)-\frac1n\sum_v\sum_{u\in N(v)}d(u)=e(G)-\frac1n\sum_ud(u)^2\le e(G)-4e(G)^2/n^2$. Thus $\Dt[2](G)/n^2\le p-4p^2$, and $\frac45(\frac14-p)-(p-4p^2)=4(p-\frac15)(p-\frac14)\ge0$.

If $p\ge\frac15$, then $\Def[2](H^*)\le\Def[2](G)$, so it suffices to prove $\Dt[2](H^*)\le\frac45\Def[2](H^*)$. Let the classes of $H^*$ have $na,nb,nc,nd,nf$ vertices in cyclic order, with $a$ the smallest of these five numbers. If $a=0$, then $H^*$ is bipartite. Otherwise let $T$ be the smallest of the five products of consecutive class sizes divided by $n^2$; we claim $\Dt[2](H^*)=Tn^2$. By Lemma~\ref{lem:prelim:twins} some optimal bipartition is constant on the classes, and a $2$-coloring of the five-cycle has a monochromatic edge, so $\Dt[2](H^*)\ge Tn^2$. Conversely, delete from the five-cycle an edge whose two classes have the product $Tn^2$; what remains is a path through all five classes. Give the first, third and fifth class of the path the first color and the other two the second color. Two classes of $H^*$ are joined only if they are consecutive on the five-cycle; among classes of the same color this happens only for the first and the fifth class of the path, which are the two classes of the deleted edge. So the only monochromatic edges are those between these two classes, and this coloring costs $Tn^2$, so $\Dt[2](H^*)=Tn^2$. As $T\ge a^2$, we may write $T=a^2u^2$ with $u\ge1$. Then $ab\ge T$ and $af\ge T$ give $b,f\ge au^2$, and $cd\ge T$ gives $c+d\ge2\sqrt{cd}\ge2au$; so $a(1+2u+2u^2)\le a+b+c+d+f=1$. The edges not meeting the class of size $na$ join the other four classes along the path $b,c,d,f$, a bipartite graph with sides of sizes $n(b+d)$ and $n(c+f)$ that misses the pair of classes of sizes $nb$ and $nf$. Hence $p^*=e(H^*)/n^2$ satisfies
\[
p^*\le\tfrac14(1-a)^2-bf+a(b+f)=\tfrac14(1-a)^2+a^2-(b-a)(f-a)\le\tfrac14(1-a)^2+a^2-a^2(u^2-1)^2,
\]
and therefore, using $\frac a2\ge\frac{a^2}2(1+2u+2u^2)$ in the second step,
\[
\frac54\Bigl(\frac45\Bigl(\frac14-p^*\Bigr)-T\Bigr)\ge\frac a2+a^2\Bigl(u^4-\frac{13}4u^2-\frac14\Bigr)\ge a^2\Bigl(u^4-\frac94u^2+u+\frac14\Bigr)=a^2\Bigl(\frac v2+\frac{15}4v^2+4v^3+v^4\Bigr)\ge0,
\]
where $v=u-1\ge0$. Corollary~\ref{cor:prelim:transfer} then gives the weighted statement. We use the self-contained proof above, which is also the one that is formally verified.
\end{remark}
\subsection{A counterexample at an extremal weighting}\label{sec:fu:weights}
This subsection sets up the proof by contradiction. We fix notation, compute what it costs to give one closed non-neighborhood its own color, define the two cases of the proof and their parameters, and then pass to a counterexample of least rank at an extremal weighting for the ratio $\Dt/\Def$, whose first-order conditions are recorded in Lemma~\ref{lem:fu:extreme}.

\para{Basic quantities.} Let $G$ be a weighted graph whose masses are all positive. For $U\subseteq V(G)$ we write $\int_Uh(x)\,d\mu_x=\sum_{x\in U}\mu_xh(x)$; thus $\abs U=\int_U d\mu_x$ is the mass of $U$. Recall that $u\sim v$ means $u=v$ or $uv\notin E(G)$, and that $\cnn{x}=\{y:y\sim x\}$ is the closed non-neighborhood of $x$; it contains $x$. For $x\in V(G)$ put
\[
s_x=\abs{\cnn{x}},\qquad w_x=s_x-1,\qquad M_x=e(\cnn{x}).
\]
Neighborhoods $N(x)$ are always taken in $G$. The edge weight $e(\cdot)$ counts every edge once, whereas a double integral runs over ordered pairs. In particular $\int_{U^2}\one_{\{y\sim z\}}\,d\mu_y\,d\mu_z=\abs U^2-2e(U)$, so for every $r\ge1$
\begin{equation}\label{eq:fu:deficit}
2\Def[r](G[U])=\int_{U^2}\one_{\{y\sim z\}}\,d\mu_y\,d\mu_z-\frac{\abs U^2}r .
\end{equation}
Inductive steps compare deficits of different ranks, and it is convenient to replace $\Def[r]$ by a quadratic upper bound that is affine in $r$. For a scale $\tau>0$ (here $\tau=1$; Appendix~\ref{app:fu:repair} uses other values) and every integer $r\ge0$ put
\begin{equation}\label{eq:fu:upper}
\Def[r]^+(G[U])=\frac12\int_{U^2}\one_{\{y\sim z\}}\,d\mu_y\,d\mu_z-\tau\abs U+\frac r2\tau^2 .
\end{equation}
By~\eqref{eq:fu:deficit}, $\Def[r](G[U])=\Def[r]^+(G[U])-\frac{(\abs U-r\tau)^2}{2r}$ for $r\ge1$, so $\Def[r]\le\Def[r]^+$, with equality when $\abs U=r\tau$. Hence, if $r\ge1$ and a weighted graph $G'$ with $\omega(G')\le r$ has an $r$-coloring of cost at most $q\Def[r](G')$ for some $q>0$, the cost is also at most $q\Def[r]^+(G')$. For the empty graph we use~\eqref{eq:fu:upper} also with $r=0$: the empty coloring costs $0\le q\Def[r]^+(\emptyset)=\frac q2r\tau^2$ for every $r\ge0$. Only $\Def[r]^+$, and never $\Dt[0]$ or $\Def[0]$, appears at $r=0$.

From now on the total mass is $\abs{V(G)}=t$, so that a color class has mass one on average, and $\Def(G)=\Def^+(G)$. An expectation $\E_x$ samples $x$ with probability $\mu_x/t$. Since $\int_{V^2}\one_{\{y\sim z\}}\,d\mu_y\,d\mu_z=\int_Vs_x\,d\mu_x$, \eqref{eq:fu:deficit} gives $2\Def(G)=t\,\E_xw_x$.

\para{The cost of one color.} Let $q>0$, assume that $t\ge2$ and $\omega(G)\le t$, take $\tau=1$ in~\eqref{eq:fu:upper}, and let $x\in V(G)$. Every clique of $G[N(x)]$ extends by $x$, so $\omega(G[N(x)])\le t-1$. Suppose that $G[N(x)]$ has a $(t-1)$-coloring of cost at most $q\Def[t-1](G[N(x)])$ (if $N(x)=\emptyset$ there is nothing to color), and give $\cnn{x}$ one further color. By the preceding paragraph, with $r=t-1\ge1$ or for the empty graph, the resulting $t$-coloring costs at most $q\Def[t-1]^+(G[N(x)])+M_x$. The excess of this upper bound (not of the actual cost) over $q\Def(G)$, divided by $q$, is
\begin{equation}\label{eq:fu:root}
\Def[t-1]^+(G[N(x)])+\frac{M_x}q-\Def(G)=R_x,\qquad
R_x=\Bigl(\frac1q-1\Bigr)M_x+w_x+\frac12w_x^2-\int_{\cnn{x}}w_y\,d\mu_y .
\end{equation}
Indeed, $\Def(G)=\Def^+(G)$, and to restrict the double integral in~\eqref{eq:fu:upper} from $V^2$ to $N(x)^2$ we subtract $2\int_{\cnn{x}}s_y\,d\mu_y$ and add back $\int_{\cnn{x}^2}\one_{\{y\sim z\}}\,d\mu_y\,d\mu_z=s_x^2-2M_x$, while the term $-\tau\abs U$ increases by $s_x$ and the last term decreases by $\frac12$. So the left side of~\eqref{eq:fu:root} is $\frac{M_x}q-M_x-\int_{\cnn{x}}s_y\,d\mu_y+\frac12s_x^2+s_x-\frac12$, which equals $R_x$ after substituting $s=w+1$. Since $\sim$ is symmetric, $\E_x\int_{\cnn{x}}w_y\,d\mu_y=\E_y(s_yw_y)=\E_x(w_x+w_x^2)$, and therefore
\begin{equation}\label{eq:fu:mean}
\E_xR_x=\Bigl(\frac1q-1\Bigr)\E_xM_x-\frac12\E_xw_x^2 .
\end{equation}

The bound~\eqref{eq:fu:root} discards the square in the relation between $\Def[t-1]$ and $\Def[t-1]^+$. Keeping it gives the exact excess: as $\abs{N(x)}=t-s_x=(t-1)-w_x$, the relation after~\eqref{eq:fu:upper} with $r=t-1\ge1$ and $\tau=1$ gives $\Def[t-1](G[N(x)])=\Def[t-1]^+(G[N(x)])-\frac{w_x^2}{2(t-1)}$, also when $N(x)=\emptyset$, and hence
\begin{equation}\label{eq:fu:rootexact}
\Def[t-1](G[N(x)])+\frac{M_x}q-\Def(G)=R_x-\frac{w_x^2}{2(t-1)} .
\end{equation}
Section~\ref{sec:fu:local} uses~\eqref{eq:fu:rootexact} through the weaker bound $\frac{w_x^2}{2(t-1)}\ge\frac\delta2w_x^2$, with the parameter $\delta$ of Table~\ref{tab:fu:params}; in the uniform case $\delta=0$, and this is~\eqref{eq:fu:root}.

\subsubsection{The setting of the proof}\label{sec:fu:setup}
We prove Theorems~\ref{thm:sharp:main} and~\ref{thm:uniform:main} together. Suppose that one of them fails, and let $t$ be the least integer such that Theorem~\ref{thm:sharp:main} (if $t\le34$) or Theorem~\ref{thm:uniform:main} fails at rank $t$ for some weighted graph. By Section~\ref{sec:fu:base}, both theorems hold at the ranks one and two, so $t\ge3$. We distinguish two cases.
\begin{itemize}
\item \emph{The sharp case}, $3\le t\le34$. Then Theorem~\ref{thm:sharp:main} fails at rank $t$: otherwise Theorem~\ref{thm:uniform:main} would hold at rank $t$ as well, because $\Def(G)\ge0$ for every weighted graph with $\omega(G)\le t$ (Lemma~\ref{lem:prelim:ms}) and $\frac45<\qval$. We put $q=\frac45$.
\item \emph{The uniform case}, $t\ge35$. Then Theorem~\ref{thm:uniform:main} fails at rank $t$, and we put $q=\qval$.
\end{itemize}
In both cases the following hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Some weighted graph $G_0$ with $\omega(G_0)\le t$ satisfies $\Dt(G_0)>q\Def(G_0)$.
\item For every integer $s$ with $1\le s<t$ and every weighted graph $G'$ with $\omega(G')\le s$, $\Dt[s](G')\le q\Def[s](G')$.
\end{enumerate}
Indeed, (ii) is Theorem~\ref{thm:sharp:main} at rank $s<t\le34$ in the sharp case, and Theorem~\ref{thm:uniform:main} at rank $s$ in the uniform case. We apply~(ii) to subgraphs of a fixed graph, with modified masses and after deleting edges; for the empty graph we use the convention after~\eqref{eq:fu:upper}. Statement~(ii) is used at rank $t-1$ for the first color, for the inflation of one vertex and in the independent set lemma (Section~\ref{sec:fu:local} and Appendix~\ref{app:fu:repair}), at rank $t-2$ when two colors are reserved at an edge (Section~\ref{sec:fu:two}), and, in the sharp case only, at the ranks $2$, $t-2$ and $t-3$ in the proof of Proposition~\ref{prop:fu:cycle} (Appendix~\ref{app:fu:cycle}), where rank $t-3$ is used only for a nonempty remainder. All these ranks lie between $1$ and $t-1$ for $t\ge3$. The greedy process, the pattern counts and the finite calculation use no further induction.

Besides $q$, the proof uses the parameters of Table~\ref{tab:fu:params}, taken from the column of the case at hand. In the sharp case they depend on the rank ceiling $N=34$; in the uniform case they are constants. The two columns are not related by a limit: each value is defined directly in the table.

\begin{table}[ht]
\centering
\caption{The parameters of the two cases. In the sharp case $N=34$.}\label{tab:fu:params}
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{lll}
\toprule
parameter&sharp case&uniform case\\
\midrule
$q$, the target coefficient&$\frac45$&$\frac{50109}{62500}$\\
$\epsilon=\frac1q-1$&$\frac14$&$\frac{12391}{50109}$\\
$H$, the cap on $s_x$&$1+\frac{N-1}{1+qN}=\frac{102}{47}$&$1+\frac1q=\frac{112609}{50109}$\\
$H_{\rm rep}=1+\frac1q$, the price of a deleted edge&$\frac94$&$\frac{112609}{50109}$\\
$\alpha$ and $\eta=1-\alpha$&$\frac1{34}$, $\frac{33}{34}$&$0$, $1$\\
$\delta$ and $\delta_2$, the retained inverse ranks&$\frac1{33}$, $\frac1{32}$&$0$, $0$\\
$\gamma=\frac1{1-\delta}$&$\frac{33}{32}$&$1$\\
$c$ and $c_2$, the independent set constants&$\frac{183}{250}$, $\frac{709}{1000}$&$\frac{14627}{20000}$, $\frac{35399}{50000}$\\
$\nu$, the decay rate of the time weights&$\frac{298341}{200000}$&$\frac{298341}{200000}$\\
$\lambda_{\rm dir}$, the divisor for direct minorants&$\frac49H=\frac{136}{141}$&$1$\\
$\theta_{\rm he}$, a coefficient in the moment tests of $E_x$&$1-\frac1H=\frac{55}{102}$&$\frac{1389}{2500}$\\
\bottomrule
\end{tabular}
\end{table}

The parameters $H$ and $H_{\rm rep}$ are equal in the uniform case but not in the sharp case: $H$ bounds the masses $s_x$ (Lemma~\ref{lem:fu:extreme}), and $H_{\rm rep}$ is the price of a deleted edge in the independent set lemma (Appendix~\ref{app:fu:repair}). The parameter $\nu$ enters in Section~\ref{sec:fu:time}, $\lambda_{\rm dir}$ in Section~\ref{sec:fu:finish} and Appendix~\ref{app:fu:polynomials}, and $\theta_{\rm he}$ in Appendix~\ref{app:fu:dictionary}. In the sharp case, a Poisson clock of rate $N$ is used in addition (Lemma~\ref{lem:fu:ticks}). Besides their definitions, the proof uses the following properties of the parameters:
\begin{equation}\label{eq:fu:paramprops}
\alpha\le\frac1t,\qquad \delta\le\frac1{t-1},\qquad \delta_2\le\frac1{t-2},\qquad
\frac H\eta\le\frac94,\qquad \frac H{\lambda_{\rm dir}}\le\frac94,\qquad 1-\frac1H\le\theta_{\rm he},
\end{equation}
together with the cap $s_x\le H$ of Lemma~\ref{lem:fu:extreme} and the values of $c$, $c_2$ and $\nu$, which enter only through the checked inequalities of Appendix~\ref{app:fu:repair} and the finite calculation. In the sharp case the first three inequalities of~\eqref{eq:fu:paramprops} are equivalent to $t\le34$, $t-1\le33$ and $t-2\le32$. Further, $H/\eta=\frac{3468}{1551}<\frac94$, $H/\lambda_{\rm dir}=\frac94$ and $1-\frac1H=\theta_{\rm he}$. In the uniform case the first three hold trivially, $H/\eta=H/\lambda_{\rm dir}=H<\frac94$, and $1-\frac1H=\frac{62500}{112609}<\frac{1389}{2500}$.

As in Section~\ref{sec:ext}, we replace a counterexample by one at an extremal weighting of its underlying graph, here for the ratio $\Dt/\Def$; Lemma~\ref{lem:dense:main} keeps the ratio away from the boundary $\Def=0$, so that the maximum exists.

\begin{lemma}\label{lem:fu:max}
There is a weighted graph $G$ with positive masses, total mass $t$ and $\omega(G)\le t$, and a number $\rho>q$, such that $\Dt(G)=\rho\Def(G)$, $\Def(G)>0$, and $\Dt(G')\le\rho\Def(G')$ for every weighted graph $G'$ obtained from $G$ by changing the masses to arbitrary nonnegative values.
\end{lemma}

\begin{proof}
Let $G_0$ be a weighted graph with $\omega(G_0)\le t$ and $\Dt(G_0)>q\Def(G_0)$. Deleting the vertices of mass zero changes neither $\Dt(G_0)$ nor $\Def(G_0)$, so we may assume that all masses of $G_0$ are positive; then the whole underlying graph of $G_0$ has clique number at most $t$. On this graph, consider mass vectors $\mu\ge0$ of total mass $t$; every such vector has $\omega\le t$ on its support, since the support is a subset of $V(G_0)$. For such $\mu$, Lemma~\ref{lem:prelim:ms} and Corollary~\ref{cor:prelim:furedi} give $0\le\Dt\le\Def$, so $\Dt=0$ whenever $\Def=0$. If $0<\Def\le\frac1{25}=\abs{V}^2/(25t^2)$, then Lemma~\ref{lem:dense:main} gives $\Dt\le\frac9{16}\Def<q\Def$, as $q\ge\frac45>\frac9{16}$ in both cases. Hence the rescaled masses of $G_0$ lie in the compact set $\{\mu\ge0:\sum\mu_v=t,\ \Def\ge\frac1{25}\}$, on which $\Dt/\Def$ is continuous, as $\Dt$ is a minimum of finitely many quadratic forms. Let $\mu^*$ maximize the ratio there, and let $\rho$ be the maximum; then $\rho\ge\Dt(G_0)/\Def(G_0)>q$. By the two observations above, $\Dt\le\rho\Def$ for all $\mu\ge0$ of total mass $t$, and hence, by homogeneity, for all $\mu\ge0$. Let $G$ be the subgraph induced by the support of $\mu^*$, with masses $\mu^*$. Mass vectors on $G$ extend by zero to the underlying graph of $G_0$ without changing $\Dt$ or $\Def$, so $G$ has all the stated properties.
\end{proof}

\para{Standing assumptions.} From now on $G$, $\rho$ are as in Lemma~\ref{lem:fu:max}; we refer to them as the \emph{extremal counterexample}. Every coloring of $G$ with at most $t$ colors, deterministic or random, has (expected) cost at least $\Dt(G)>q\Def(G)$. All quantities $\cnn{x},s_x,w_x,M_x,R_x$ refer to $G$.

\begin{lemma}\label{lem:fu:extreme}
For $x,y\in V(G)$ put $d_{xy}=\abs{\cnn{y}\setminus\cnn{x}}$. Then for all $x,y\in V(G)$,
\begin{equation}\label{eq:fu:dir}
1\le s_x\le H,\qquad d_{xy}\ge\rho(s_x-s_y)_+\ge q(s_x-s_y)_+ .
\end{equation}
Consequently, for every $v\in V(G)$,
\begin{equation}\label{eq:fu:unifcolor}
\frac{\abs{N(v)}}t=1-\frac{s_v}t\le1-\alpha s_v\le\eta .
\end{equation}
\end{lemma}

\begin{proof}
Write $\Dt(\lambda)$ and $\Def(\lambda)$ for the values of $\Dt$ and $\Def$ on the underlying graph of $G$ with masses $\lambda\ge0$, of any total mass, and $\abs U_\lambda$ for the $\lambda$-mass of a set $U$. By Lemma~\ref{lem:fu:max}, $\Dt(\lambda)\le\rho\Def(\lambda)$ for all $\lambda\ge0$, with equality at the masses $\mu$ of $G$. The deficit $\Def(\lambda)=\frac{t-1}{2t}\abs V_\lambda^2-e_\lambda(G)$ is a quadratic polynomial with $\partial_{\lambda_x}\Def=\frac{t-1}t\abs V_\lambda-\abs{N(x)}_\lambda$, which at $\mu$ equals $t-1-(t-s_x)=w_x$. We compare masses that differ at one or two vertices. Write $\one_x\in\mathbb R^{V(G)}$ for the coordinate unit vector at $x$. For $\lambda\ge0$, $\vartheta>0$ and $x,y\in V(G)$,
\begin{align}
\Dt(\lambda)\le\Dt(\lambda+\vartheta\one_x)&\le\Dt(\lambda)+\frac\vartheta t\abs{N(x)}_\lambda ,\label{eq:fu:addtwin}\\
\Dt(\lambda+\vartheta\one_x)&\le\Dt(\lambda+\vartheta\one_y)+\vartheta\abs{\cnn{y}\setminus\cnn{x}}_\lambda .\label{eq:fu:movetwin}
\end{align}
By Lemma~\ref{lem:prelim:twins}(a), the masses $\lambda+\vartheta\one_x$ describe the graph with masses $\lambda$ together with a twin $x'$ of $x$ of mass $\vartheta$. Deleting $x'$ from a coloring does not increase its cost, which gives the first inequality of~\eqref{eq:fu:addtwin}. Conversely, extend an optimal coloring for $\lambda$ by giving $x'$ a color in which the neighbors of $x$ have the least mass; this mass is at most $\abs{N(x)}_\lambda/t$, which gives the second. For~\eqref{eq:fu:movetwin}, take an optimal coloring for $\lambda$ together with a twin $y'$ of $y$ of mass $\vartheta$, and replace $y'$ by a twin $x'$ of $x$ with the same color. A neighbor of $x'$ of this color is either a neighbor of $y$, and so was already paid for at $y'$, or lies in $\cnn{y}\setminus\cnn{x}$.

Now let $0<\vartheta<\mu_x$. The first inequality of~\eqref{eq:fu:addtwin} at $\lambda=\mu$ gives $\rho\Def(\mu+\vartheta\one_x)\ge\Dt(\mu+\vartheta\one_x)\ge\Dt(\mu)=\rho\Def(\mu)$; dividing by $\vartheta$ and letting $\vartheta\to0$ gives $w_x\ge0$, that is, $s_x\ge1$. The second at $\lambda=\mu-\vartheta\one_x$ gives $\rho\Def(\mu)=\Dt(\mu)\le\rho\Def(\mu-\vartheta\one_x)+\frac\vartheta t\abs{N(x)}_\mu$, since the mass of $x$ does not affect $\abs{N(x)}$; in the limit $\rho w_x\le\abs{N(x)}/t=(t-1-w_x)/t$, so
\[
w_x\le\frac{t-1}{1+t\rho}<\frac{t-1}{1+tq}.
\]
In the uniform case the right side is less than $\frac1q=H-1$. In the sharp case, the right side is increasing in $t$, as its derivative in $t$ is $\frac{1+q}{(1+tq)^2}>0$, so by $t\le N$ it is at most $\frac{N-1}{1+Nq}=H-1$. In both cases $s_x=1+w_x\le H$. Finally,~\eqref{eq:fu:movetwin} at $\lambda=\mu-\vartheta\one_x$ gives $\rho\Def(\mu)\le\rho\Def(\mu-\vartheta\one_x+\vartheta\one_y)+\vartheta\abs{\cnn{y}\setminus\cnn{x}}_\mu$, and in the limit $\rho(w_x-w_y)\le\abs{\cnn{y}\setminus \cnn{x}}$. As the right side is nonnegative and $\rho>q$, this is the second assertion of~\eqref{eq:fu:dir}.

Finally, $\abs{N(v)}=t-s_v$, and~\eqref{eq:fu:unifcolor} follows from $\alpha\le\frac1t$ (by~\eqref{eq:fu:paramprops}) and $s_v\ge1$.
\end{proof}
\subsection{Constraints on the first color}\label{sec:fu:local}
Consider a vertex $x$ of the extremal counterexample as the first pivot. The coloring that gives $\cnn{x}$ one color and colors $N(x)$ by induction must cost more than $q\Def(G)$, even after two improvements: we may change the input to the induction on $N(x)$, and we may release some vertices of $\cnn{x}$ from their color. In this subsection we derive these and the other static constraints, for both columns of Table~\ref{tab:fu:params} at once.

\para{Where the rank ceiling enters.} Besides $q$, $\epsilon$ and $H$, we use the parameters $\alpha$, $\eta=1-\alpha$, $\delta$, $\gamma=1/(1-\delta)$, $\delta_2$, $c$ and $c_2$ of Table~\ref{tab:fu:params}. All that we need about $\alpha$, $\delta$ and $\delta_2$ is
\[
0\le\alpha\le\frac1t,\qquad 0\le\delta\le\frac1{t-1},\qquad 0\le\delta_2\le\frac1{t-2} .
\]
In the uniform case $\alpha=\delta=\delta_2=0$, so $\eta=\gamma=1$, and these inequalities are trivial. In the sharp case $\alpha=\frac1{34}$, $\delta=\frac1{33}$ and $\delta_2=\frac1{32}$, and they hold because $3\le t\le34$. This is where the sharp case uses the bound $t\le34$ in this subsection. The first consequence bounds the cost of a uniformly random color. For every vertex $v$ we have $\abs{N(v)}=t-s_v$, and $1\le s_v$ by~\eqref{eq:fu:dir}, so
\begin{equation}\label{eq:fu:unicost}
\frac{\abs{N(v)}}t=1-\frac{s_v}t\le1-\alpha s_v\le1-\alpha=\eta .
\end{equation}

\subsubsection{An overlap statistic}\label{sec:fu:overlap}
The first improvement increases the mass of one vertex of $N(x)$ before the induction is applied; how much this helps is measured by the following statistic.
For an edge $xy$ put $d_{xy}=\abs{\cnn{y}\setminus \cnn{x}}$, and define
\[
\begin{gathered}
S_x=\max\bigl(\{0\}\cup\{1-d_{xy}-\delta w_x:y\in N(x)\}\bigr),\qquad \sigma_x=S_x^2,\\
R'_x=R_x-\tfrac12\delta w_x^2,\qquad J_x=2R'_x-\gamma\sigma_x ,
\end{gathered}
\]
with $R_x$ as in~\eqref{eq:fu:root}. Thus $d_{xy}\ge1-\delta w_x-S_x$ for every $y\in N(x)$. In the uniform case $R'_x=R_x$ and $J_x=2R_x-\sigma_x$.
For $T\subseteq \cnn{x}$ let $e_x(T)=M_x-e(\cnn{x}\setminus T)$ be the weight of the edges inside $\cnn{x}$ that meet $T$, and put
\[
T_\alpha(T)=\int_T(1-\alpha s_v)\,d\mu_v-\alpha\,e(T) .
\]
Since $s_v\ge1$ and $e(T)\ge0$, we have $T_\alpha(T)\le\eta\abs T$.

\begin{lemma}\label{lem:fu:localgain}
For every vertex $x$,
\begin{equation}\label{eq:fu:chooseS}
qJ_x\ge2e_x(T)-2T_\alpha(T)\ge2e_x(T)-2\eta\abs T\qquad(T\subseteq \cnn{x}).
\end{equation}
In particular $2R'_x\ge\gamma\sigma_x\ge0$. Moreover, for every $y\in N(x)$ and $\lambda\ge0$,
\begin{align}
\gamma\sigma_x+2\lambda(d_{xy}-1+\delta w_x)+(1-\delta)\lambda^2&\ge0 ,\label{eq:fu:inflate}\\
\abs{\cnn{x}\cap\cnn{y}}&\le w_y+\delta w_x+S_x .\label{eq:fu:overlapbound}
\end{align}
\end{lemma}

\begin{proof}
We first prove~\eqref{eq:fu:inflate} and~\eqref{eq:fu:overlapbound}, which follow from the definition of $S_x$. Let $y\in N(x)$ and $\lambda\ge0$. Since $d_{xy}-1+\delta w_x\ge-S_x$ and $\gamma(1-\delta)=1$,
\[
\gamma\sigma_x+2\lambda(d_{xy}-1+\delta w_x)+(1-\delta)\lambda^2\ge\gamma S_x^2-2\lambda S_x+(1-\delta)\lambda^2=\gamma\bigl(S_x-(1-\delta)\lambda\bigr)^2\ge0 .
\]
Moreover $\cnn{y}$ is the disjoint union of $\cnn{y}\cap\cnn{x}$ and $\cnn{y}\setminus\cnn{x}$, so $\abs{\cnn{x}\cap\cnn{y}}=s_y-d_{xy}\le s_y-1+\delta w_x+S_x=w_y+\delta w_x+S_x$.

\emph{The first color and an inflated vertex.} Let $y\in N(x)$ and $\lambda\ge0$, and let $G_\lambda$ be the graph $G[N(x)]$ in which the mass of $y$ is increased by $\lambda$. Its vertices have positive masses and lie in $N(x)$, and every clique of $G[N(x)]$ extends by $x$, so $\omega(G_\lambda)\le t-1$. Since $t\ge3$ (Section~\ref{sec:fu:setup}), the induction hypothesis at rank $t-1\ge2$ gives a coloring of $G_\lambda$ with $t-1$ colors of cost at most $q\Def[t-1](G_\lambda)$. Returning to the original mass of $y$ does not increase its cost. Give $\cnn{x}$ one further color. The edges between $\cnn{x}$ and $N(x)$ are not monochromatic, so the resulting $t$-coloring $c_0$ of $G$ costs at most $q\Def[t-1](G_\lambda)+M_x$.

We compute $\Def[t-1](G_\lambda)$ with~\eqref{eq:fu:upper} at $\tau=1$. Since $\abs{\cnn{y}\cap N(x)}=d_{xy}$, increasing the mass of $y$ by $\lambda$ increases the double integral in~\eqref{eq:fu:upper} by $2\lambda d_{xy}+\lambda^2$ and the mass by $\lambda$, so
\[
\Def[t-1]^+(G_\lambda)=\Def[t-1]^+(G[N(x)])+\lambda(d_{xy}-1)+\tfrac12\lambda^2 .
\]
The mass of $G_\lambda$ is $\abs{N(x)}+\lambda=t-1-w_x+\lambda$, so by the identity after~\eqref{eq:fu:upper}, which also holds for the empty graph,
\[
\Def[t-1](G_\lambda)=\Def[t-1]^+(G_\lambda)-\frac{(w_x-\lambda)^2}{2(t-1)} .
\]
By~\eqref{eq:fu:root}, twice the excess of the upper bound $q\Def[t-1](G_\lambda)+M_x$ over $q\Def(G)$, divided by $q$, is therefore
\[
2R_x+2\lambda(d_{xy}-1)+\lambda^2-\frac{(w_x-\lambda)^2}{t-1}\le2R'_x+2\lambda(d_{xy}-1+\delta w_x)+(1-\delta)\lambda^2 ,
\]
where we used $\frac1{t-1}\ge\delta$ and $(w_x-\lambda)^2=w_x^2-2\lambda w_x+\lambda^2$. If $S_x>0$, choose $y\in N(x)$ with $1-d_{xy}-\delta w_x=S_x$ and $\lambda=\gamma S_x$; then
\[
2\lambda(d_{xy}-1+\delta w_x)+(1-\delta)\lambda^2=-2\gamma S_x^2+(1-\delta)\gamma^2S_x^2=-\gamma\sigma_x .
\]
If $S_x=0$, take $\lambda=0$ and make no change; this includes the case $N(x)=\emptyset$, where the empty coloring of the empty graph costs $0=q\Def[t-1](\emptyset)$. In both cases the cost $C_0$ of $c_0$ satisfies $C_0\le q\Def(G)+\frac q2J_x$.

\emph{Releasing vertices.} Let $T\subseteq\cnn{x}$, and recolor every vertex of $T$ independently with a uniformly random color from all $t$ colors. Only the edges meeting $T$ change their status. Before this step, those that were monochromatic had weight $e_x(T)$, since $\cnn{x}$ has its own color. Afterwards every edge meeting $T$ is monochromatic with probability exactly $\frac1t$, because at least one of its ends receives a uniform color independently of the other end. The edges meeting $T$ have total weight $\int_T\abs{N(v)}\,d\mu_v-e(T)$, since the edges inside $T$ are counted twice in the integral. As $\abs{N(v)}=t-s_v$ and $\alpha\le\frac1t$, their expected cost is
\[
\frac1t\Bigl(\int_T(t-s_v)\,d\mu_v-e(T)\Bigr)=\abs T-\frac1t\Bigl(\int_Ts_v\,d\mu_v+e(T)\Bigr)\le T_\alpha(T).
\]
The resulting random coloring has at most $t$ colors, so by the standing assumptions its expected cost exceeds $q\Def(G)$. Hence $q\Def(G)<C_0-e_x(T)+T_\alpha(T)\le q\Def(G)+\frac q2J_x-e_x(T)+T_\alpha(T)$, which is the first inequality of~\eqref{eq:fu:chooseS}; the second is $T_\alpha(T)\le\eta\abs T$. The case $T=\emptyset$ gives $J_x\ge0$, that is, $2R'_x\ge\gamma\sigma_x$.
\end{proof}

We do not claim that $\sigma_x>0$; only the inequalities of Lemma~\ref{lem:fu:localgain} are used, together with the fact that $S_x$ and $\sigma_x$ are functions of the vertex $x$ alone.

\para{From sets to a quadratic form.} For $v\in \cnn{x}$ write $p=p_x(v)=\abs{N(v)\cap \cnn{x}}$; thus $\int_{\cnn{x}}p_x(v)\,d\mu_v=2M_x$. Put
\[
g_\eta(p)=\frac{(p-\eta)_+^2}p\quad(p>0),\qquad g_\eta(0)=0 ,
\]
so that $g_\eta(p)=\eta\,g_1(p/\eta)$ with $g_1(p)=(p-1)_+^2/p$. We claim that, for all numbers $b_v\ge0$,
\begin{align}
qJ_x&\ge\int_{\cnn{x}}g_\eta(p)\,d\mu_v\ge\int_{\cnn{x}}\bigl(2(p-\eta)b_v-pb_v^2\bigr)\,d\mu_v ,\label{eq:fu:release}\\
qJ_x&\ge\int_{\cnn{x}}\bigl(2(p-1+\alpha s_v)b_v-\eta\,pb_v^2\bigr)\,d\mu_v .\label{eq:fu:releasedeg}
\end{align}
In the uniform case the two right sides agree. First let $b_v\in[0,1]$, and put every $v\in\cnn{x}$ into $T$ independently with probability $b_v$. An edge $vz$ inside $\cnn{x}$ meets $T$ with probability $b_v+b_z-b_vb_z$ and lies inside $T$ with probability $b_vb_z$. Hence, by~\eqref{eq:fu:chooseS} and $\alpha-1=-\eta$,
\[
qJ_x\ge\E\bigl(2e_x(T)-2T_\alpha(T)\bigr)=\sum_{vz}\mu_v\mu_z\bigl(2b_v+2b_z-2\eta\,b_vb_z\bigr)-2\int_{\cnn{x}}b_v(1-\alpha s_v)\,d\mu_v ,
\]
where the sum runs over the edges $vz$ inside $\cnn{x}$. For every function $h$ on $\cnn{x}$ we have $\sum_{vz}\mu_v\mu_z\bigl(h(v)+h(z)\bigr)=\int_{\cnn{x}}p_x(v)h(v)\,d\mu_v$. Hence $2b_vb_z\le b_v^2+b_z^2$ gives
\[
qJ_x\ge\int_{\cnn{x}}\bigl(2pb_v-\eta pb_v^2-2(1-\alpha s_v)b_v\bigr)\,d\mu_v ,
\]
which is~\eqref{eq:fu:releasedeg} for $b_v\in[0,1]$. The second inequality of~\eqref{eq:fu:chooseS} gives instead
\[
\begin{split}
qJ_x&\ge\E\bigl(2e_x(T)-2\eta\abs T\bigr)=\sum_{vz}\mu_v\mu_z\bigl(2b_v+2b_z-2b_vb_z\bigr)-2\eta\int_{\cnn{x}}b_v\,d\mu_v\\
&\ge\int_{\cnn{x}}\bigl(2(p-\eta)b_v-pb_v^2\bigr)\,d\mu_v ,
\end{split}
\]
the right side of~\eqref{eq:fu:release}, for $b_v\in[0,1]$.

It remains to allow arbitrary $b_v\ge0$. For $p>0$ the maximum of $2(p-\eta)b-pb^2$ over all $b\ge0$ is $g_\eta(p)$, attained at $b=(p-\eta)_+/p\in[0,1)$; for $p=0$ the expression is $-2\eta b$, with maximum $0=g_\eta(0)$ at $b=0$. Choosing these maximizers, which lie in $[0,1]$, proves the first inequality of~\eqref{eq:fu:release}, and the second follows pointwise. Similarly, for $p>0$ the maximum of $2(p-1+\alpha s_v)b-\eta pb^2$ over $b\ge0$ is attained at $b=(p-1+\alpha s_v)_+/(\eta p)$, and this is at most $1$: indeed $p-1+\alpha s_v\le\eta p$ is equivalent to $\alpha(p+s_v)\le1$, which holds since $p+s_v\le\abs{N(v)}+s_v=t$ and $\alpha t\le1$. For $p=0$ the expression is $-2(1-\alpha s_v)b\le0$, as $\alpha s_v\le\alpha t\le1$, with maximum $0$ at $b=0$. Choosing these maximizers proves~\eqref{eq:fu:releasedeg} for all $b_v\ge0$.

\subsubsection{Independent sets}
The statistic $S_x$ will give a criterion for non-adjacency, and so produce independent sets. The following lemma bounds their mass; it is proved in Appendix~\ref{app:fu:repair}.

\begin{lemma}\label{lem:fu:repair}
Let $c$ and $c_2$ be the constants of Table~\ref{tab:fu:params}, that is, $c=\frac{183}{250}$ and $c_2=\frac{709}{1000}$ in the sharp case and $c=\frac{14627}{20000}$ and $c_2=\frac{35399}{50000}$ in the uniform case. Every nonempty independent set $I$ of the extremal counterexample satisfies
\begin{equation}\label{eq:fu:indep}
\abs I<c\,s_x\quad(x\in I),\qquad \abs I^2\le c_2\int_Is_y\,d\mu_y .
\end{equation}
\end{lemma}

The first estimate compares $\abs I$ with the smallest $s_x$ in $I$, the second with their mean. The idea of the proof is as follows. If $I$ fills too much of $\cnn{x}$, reserve one color for $I$. Every vertex left in $\cnn{x}\setminus I$ is either put into this color too, or some of its edges are deleted so that induction at rank $t-1$ applies to the rest of the graph. Optimizing this choice and exchanging vertices with members of $I$ at all levels of a threshold yields~\eqref{eq:fu:indep}. The proof uses the affine upper deficit~\eqref{eq:fu:upper} throughout and no square of the imbalance, so it does not involve $\delta$; a deleted edge is paid for at the price $H_{\mathrm{rep}}=1+\frac1q$ of Table~\ref{tab:fu:params}, which in the sharp case differs from the mass cap $H$.

\subsubsection{An independent set in a common non-neighborhood}\label{sec:fu:common}
We now find such an independent set inside the common closed non-neighborhood of two vertices, and so make Lemma~\ref{lem:fu:repair} available to the calculation. Fix $x,v$ with $x\sim v$, and put $T=\cnn{x}\cap \cnn{v}$. For $y\in T$ let
\[
\ell_y=1-\abs{\cnn{y}\mathbin{\triangle}T}-\delta w_y,\qquad C=\{y\in T:\ell_y>S_y\},\qquad B=T\setminus C .
\]
We claim that $C$ is independent. Suppose that $y,z\in C$ were adjacent. Then $z\in N(y)$ and $y\in N(z)$, so the definitions of $S_y$ and $S_z$ give $d_{yz}\ge1-\delta w_y-S_y$ and $d_{zy}\ge1-\delta w_z-S_z$, and therefore
\[
\abs{\cnn{y}\mathbin\triangle\cnn{z}}=\abs{\cnn{z}\setminus\cnn{y}}+\abs{\cnn{y}\setminus\cnn{z}}=d_{yz}+d_{zy}\ge2-\delta(w_y+w_z)-S_y-S_z .
\]
On the other hand, the triangle inequality for the symmetric difference gives
\[
\abs{\cnn{y}\mathbin\triangle\cnn{z}}\le\abs{\cnn{y}\mathbin\triangle T}+\abs{T\mathbin\triangle\cnn{z}}=2-\delta(w_y+w_z)-\ell_y-\ell_z<2-\delta(w_y+w_z)-S_y-S_z ,
\]
a contradiction. Since $C\subseteq \cnn{x}$, no vertex of $C$ is adjacent to $x$, so $C\cup\{x\}$ is a nonempty independent set containing $x$. The first inequality of Lemma~\ref{lem:fu:repair}, applied to $C\cup\{x\}$ and the vertex $x$, gives $\abs C\le\abs{C\cup\{x\}}<c\,s_x$. If $C\ne\emptyset$, the second inequality of Lemma~\ref{lem:fu:repair}, applied to the independent set $C$ itself, gives $\abs C^2\le c_2\int_Cs_y\,d\mu_y$; if $C=\emptyset$, both sides of this inequality vanish. (The second inequality for $C\cup\{x\}$ would not imply the one for $C$.) Hence
\begin{equation}\label{eq:fu:bad}
\abs C\le c\,s_x,\qquad \abs C^2\le c_2\int_Cs_y\,d\mu_y .
\end{equation}
On $B$ we retain the inequality $\ell_y\le S_y$, in the following polynomial form: for every $y\in T$ and $\lambda\ge0$,
\begin{equation}\label{eq:fu:badpoly}
2R'_y+\one_{\{y\in B\}}\bigl(\lambda^2-2\lambda\ell_y\bigr)\ge0 .
\end{equation}
Indeed, $2R'_y\ge\gamma\sigma_y\ge0$ by Lemma~\ref{lem:fu:localgain}; if $y\in B$, then $\gamma\ge1$, $\lambda\ge0$ and $\ell_y\le S_y$ give $2R'_y+\lambda^2-2\lambda\ell_y\ge S_y^2-2\lambda S_y+\lambda^2\ge0$. The calculation uses moments on $B$ and on $C$ separately (Appendix~\ref{app:fu:overlap}). This is how the independent set lemma enters a calculation on the three roots $x,v,y$.

\subsubsection{Reserving two colors}\label{sec:fu:two}
The last static constraint of this kind treats two adjacent pivots at once. Fix an edge $xy$ and let $P=\cnn{x}\cup \cnn{y}$ and $l=\abs P$. Every vertex outside $P$ is adjacent to both $x$ and $y$, so every clique in $G-P$ extends by $x,y$, and $\omega(G-P)\le t-2$. Reserve two colors for $P$: color $\cnn{x}\setminus \cnn{y}$ with the first, $\cnn{y}\setminus \cnn{x}$ with the second, and each vertex of $\cnn{x}\cap \cnn{y}$ independently with the first color with probability $1-\theta$ and with the second with probability $\theta$, where $0\le\theta\le1$. Let $b(z)\in\mathbb R^2$ be the probability vector of the color of $z$ for $z\in P$, and $b(z)=0$ for $z\notin P$. We claim that
\begin{equation}\label{eq:fu:multi}
-2+2l-\delta_2(2-l)^2+\int_{V^2}\Bigl[\frac{1-\one_{\{z\sim u\}}}q\,b(z)\cdot b(u)-\one_{\{z\sim u\}}\one_{\{z\in P\text{ or }u\in P\}}\Bigr]\,d\mu_z\,d\mu_u\ge0 .
\end{equation}
Since $t\ge3$, the rank $t-2$ is positive, and the induction hypothesis gives a coloring of $G-P$ with $t-2$ colors of cost at most $q\Def[t-2](G-P)$; if $G-P$ is empty, the empty coloring costs $0=q\Def[t-2](\emptyset)$. The mass of $G-P$ is $t-l$, so by the identity after~\eqref{eq:fu:upper},
\[
\Def[t-2](G-P)=\Def[t-2]^+(G-P)-\frac{(2-l)^2}{2(t-2)} .
\]
Since $\Def(G)=\Def^+(G)$, and the double integrals over $V^2$ and over $(V\setminus P)^2$ differ by the integral over the pairs with $z\in P$ or $u\in P$, while the masses differ by $l$ and the last terms of~\eqref{eq:fu:upper} by $1$,
\[
2\bigl(\Def[t-2]^+(G-P)-\Def(G)\bigr)=-2+2l-\int_{V^2}\one_{\{z\sim u\}}\one_{\{z\in P\text{ or }u\in P\}}\,d\mu_z\,d\mu_u .
\]
The two palettes are disjoint, so no edge between $P$ and $V\setminus P$ is monochromatic. Two distinct vertices $z,u\in P$ receive the same color with probability $b(z)\cdot b(u)$, and the diagonal $z=u$ has $\one_{\{z\sim u\}}=1$; hence the expected cost of the coloring of $P$ is the integral of $\frac12(1-\one_{\{z\sim u\}})\,b(z)\cdot b(u)$ over $V^2$. Consequently twice the excess of the expected cost bound $q\Def[t-2](G-P)+(\text{expected cost on }P)$ over $q\Def(G)$, divided by $q$, equals the left side of~\eqref{eq:fu:multi} with $\frac1{t-2}$ in place of $\delta_2$. It is positive, since the random coloring has at most $t$ colors. As $0\le\delta_2\le\frac1{t-2}$, replacing $\frac1{t-2}$ by $\delta_2$ can only increase it, which proves~\eqref{eq:fu:multi}.

\subsubsection{A five-cycle constraint in the sharp case}\label{sec:fu:cyclelocal}
The sharp case needs one further static constraint. The blow-ups of Proposition~\ref{prop:sharp:pentagon} satisfy $\Dt=\frac45\Def$, and on them the basic inequality for the greedy coloring and the forward recoloring lemma of the next two subsections hold with equality (see the example in Section~\ref{sec:fu:moments}). A strict counterexample close to them has to be excluded by an inequality that uses the strict failure directly; this is Proposition~\ref{prop:fu:cycle}. Five roots spanning an induced five-cycle of $G$ determine five classes, the vertices whose neighbors among the roots are exactly the two cycle-neighbors of one root. The proposition bounds from below a fixed combination of quantities that vanish for a blow-up of the five-cycle with five classes of mass $\frac25$ each, completely joined to the rest of the graph: the signed deficiency $2-c$ of the total mass $c$ of the classes (which may be negative) and the imbalance of the class masses, the mass of the vertices outside the classes that do not see all five roots, the missing edges between consecutive classes, the edges between non-consecutive classes and within a class, and the non-neighbors of the class vertices among the common neighbors of the roots. Its proof, in Appendix~\ref{app:fu:cycle}, uses the induction hypothesis at the ranks $2$ and $t-2$, and at rank $t-3$ on a nonempty remainder. In the calculation it enters as one additional scalar row, an integral over the ordered induced five-cycles of $G$.
\subsection{A random clique and its coloring}\label{sec:fu:process}
We now turn to the dynamic constraints. Running the greedy partition in continuous time turns sums over pivots into averages over the set of available vertices (the pivot formula~\eqref{eq:fu:pivot}). In these terms we express the cost of the greedy coloring, and bound from below what is gained by moving vertices to the classes of later pivots (Lemma~\ref{lem:fu:forward}). The process and the lemma are the same in both columns of Table~\ref{tab:fu:params}; the column enters only through $q$ and through $\eta$, the bound~\eqref{eq:fu:unicost} on the cost of a uniformly random color. (In the sharp case, Lemma~\ref{lem:fu:ticks} describes the same process by a Poisson clock of fixed rate; this is used only for the moment constraints of Section~\ref{sec:fu:moments}.)

\subsubsection{Pivots in continuous time}
We run the random greedy partition of Definition~\ref{def:prelim:greedy} in continuous time. Initially every vertex is \emph{available}. If $U$ is the current set of available vertices, every $x\in U$ carries an independent exponential clock of rate $\mu_x$. When the first clock rings, at $x$, the vertex $x$ becomes a \emph{pivot}, the set $\cnn{x}\cap U$ receives a fresh color and is removed, and the process restarts on the remaining available vertices. It stops at the empty set. The pivots form a clique of $G$, so at most $t$ colors are used, and the sequence of pivots has the law of Definition~\ref{def:prelim:greedy}. We call the resulting coloring the \emph{greedy coloring} and write $D_{\mathrm{gr}}$ for its cost.

Let $U(\tau)$ be the available set at time $\tau$. For a bounded measurable $\psi\colon[0,\infty)\to\mathbb R$ and a function $h$ of sets with $h(\emptyset)=0$, put
\[
\fuB_\psi(h)=\frac1t\,\E\int_0^\infty \psi(\tau)\,h(U(\tau))\,d\tau,
\]
and write $\fuB$ for $\fuB_\psi$ with $\psi\equiv1$. (Once the time weights $\psi_0,\psi_1,\psi_2$ are introduced in Section~\ref{sec:fu:time}, an index $i\in\{0,1,2\}$ refers to $\psi_i$; the unweighted functionals carry no index.)
If the process is in state $U$ from time $\tau_0$ on, the next pivot is $x$ after a delay in $[a,a+da]$ with probability $\mu_xe^{-\abs Ua}da$, and the state is still $U$ after delay $a$ with probability $e^{-\abs Ua}$. Comparing the two and summing over the at most $t$ states visited gives the \emph{pivot formula}: for functions $\zeta_x(U)$,
\begin{equation}\label{eq:fu:pivot}
\frac1t\,\E\sum_{\text{pivots }x}\psi(\tau_x)\,\zeta_x(U_x)=\fuB_\psi\Bigl(\int_U\zeta_x(U)\,d\mu_x\Bigr),
\end{equation}
where $\tau_x$ is the time at which $x$ rings and $U_x$ the available set just before. All integrals converge absolutely, as every nonempty state has mean holding time at most $1/\min_v\mu_v$.

For triples $(v,x,y)$ with $v\sim x$, $v\sim y$ and $xy\in E(G)$, and for pairs $(v,x)$ with $v\sim x$, we use the functionals
\[
\begin{gathered}
\langle h\rangle_\psi=\fuB_\psi\Bigl(\int_{U^3}\one_{\{v\sim x\}}\one_{\{v\sim y\}}\one_{\{xy\in E(G)\}}\,h(v,x,y,U)\,d\mu_v\,d\mu_x\,d\mu_y\Bigr),\\
[h]_\psi=\fuB_\psi\Bigl(\int_{U^2}\one_{\{v\sim x\}}\,h(v,x,U)\,d\mu_v\,d\mu_x\Bigr),
\end{gathered}
\]
and we write $\langle h\rangle$ and $[h]$ for their values at $\psi\equiv1$. The same configuration has two uses, according to which vertex rings first. If $v$ is the pivot, the edge $xy$ lies inside the class of $v$ and is paid for; the two orders of $x,y$ count it twice. By~\eqref{eq:fu:pivot} and $2\Def(G)=t(\E_xs_x-1)$, therefore,
\begin{equation}\label{eq:fu:greedy}
\frac2t\,\E D_{\mathrm{gr}}=\langle1\rangle,\qquad
L:=\langle1\rangle-q(\E_xs_x-1)=\frac2t\bigl(\E D_{\mathrm{gr}}-q\Def(G)\bigr)>0 .
\end{equation}
If instead $x$ is the pivot, then $v$ is in the class of $x$ and may move to the color of $y$, provided $y$ becomes a later pivot. The quantity $L$ bounds, in the same units, every expected improvement over the greedy coloring.

\subsubsection{Moving towards a later pivot}
This is the second use of the configuration $(v,x,y)$: the pivot $x$ has $v$ in its class, and $v$ may join a later pivot $y$. Let $x$ be a pivot, $U$ the available set just before $x$ rings, $K=U\cap \cnn{x}$ the class of $x$, and $U'=U\setminus K$. For $v\in K$ and a \emph{potential target} $y\in U'\cap \cnn{v}$ put
\[
\begin{gathered}
p=\abs{K\cap N(v)},\qquad r=\abs{U'\cap \cnn{v}},\qquad d=\abs{U'\cap \cnn{y}\cap N(v)},\\
j=\abs{K\cap \cnn{y}\cap N(v)},\qquad u=\abs{U'\cap(\cnn{v}\cup \cnn{y})}=r+d .
\end{gathered}
\]
Moving $v$ to the color of $y$ saves at most $p$ and costs at most $d$; among the neighbors counted by $p$, only those counted by $j$ can follow $v$ to the same target. Set
\[
W=(p-d)_+,\qquad D_*=(p+j)u ,
\]
and recall the function $g_\eta(p)=(p-\eta)_+^2/p$, $g_\eta(0)=0$, of~\eqref{eq:fu:release}.
In terms of the triple $(v,x,y)$ and the available set $U$, these masses are functions of the masses $z_1,\dots,z_7$ of the vertices of $U$ whose set of $\sim$-related vertices among $v,x,y$ is encoded, with bits $1,2,4$ in this order, by the index $i$. For instance $z_6$ is the mass of the available vertices adjacent to $v$ and non-adjacent to $x$ and $y$. Then
\begin{equation}\label{eq:fu:cells}
p=z_2+z_6,\qquad d=z_4,\qquad j=z_6,\qquad r=z_1+z_5,\qquad u=z_1+z_4+z_5 .
\end{equation}

\begin{lemma}[forward recoloring]\label{lem:fu:forward}
With integrands equal to zero when $p=0$,
\begin{equation}\label{eq:fu:saved}
L\ge\Bigl\langle\frac{W^2}{D_*}\Bigr\rangle+\Bigl[g_\eta(p)\Bigl(1-\int_{U'\cap \cnn{v}}\frac{\one_{\{d<p\}}}{r+d}\,d\mu_y\Bigr)\Bigr],
\end{equation}
where inside the square bracket $U'=U\setminus \cnn{x}$, $p$ and $r$ refer to the pair $(v,x)$, and $d$ to the triple $(v,x,y)$; the integral is empty if $r=0$.
\end{lemma}

The proof constructs an explicit random recoloring. A vertex either follows a later pivot that is certain to occur (a targeted move) or takes a uniformly random color (a uniform move), and the cost is compared with that of the greedy coloring edge by edge.

\begin{proof}
Realize the process with one exponential clock $\xi_z$ of rate $\mu_z$ for every vertex, fixed in advance: the next pivot is always the available vertex with the earliest clock. Given the history up to a pivot time $\tau_0$, the clocks of the available vertices exceed $\tau_0$ and, by memorylessness, their excesses are independent exponentials of the right rates. So this is the same process.

Let $x$ be a pivot with notation as above. Say that $y\in U'\cap \cnn{v}$ \emph{qualifies} for $v$ if $\xi_y<\xi_z$ for every $z\in U'\cap(\cnn{v}\cup \cnn{y})$ other than $y$. Given the history up to $\xi_x$, this has probability $\mu_y/u$. A qualifying $y$ becomes a pivot: it can only be removed by a pivot in $\cnn{y}\cap U'$, and every other vertex of $\cnn{y}\cap U'$ has a clock later than $\xi_y$. At most one $y$ qualifies for $v$, since a qualifying $y$ is the earliest in $U'\cap \cnn{v}$. The pivot $x$ itself has $p=0$ and no potential target.

Generate the greedy coloring and all qualifications. Then, independently for each non-pivot $v$ given the clocks, with $x$ the pivot of its class: if a qualifying $y$ with $d<p$ exists, move $v$ to the color of $y$ with probability $(p-d)/(p+j)$ (a \emph{targeted} move); otherwise give $v$, with probability $(p-\eta)_+/p$ (zero if $p=0$), a uniformly random color from all $t$ colors (a \emph{uniform} move). Pivots do not move. Write $b_v\in[0,1]$ for the probability that $v$ moves, given the clocks. We compare the new coloring with the greedy coloring in two steps. First erase from the old cost every edge inside an old class that meets a moving vertex; given the clocks, the edge $vz$ is erased with probability $b_v+b_z-b_vb_z$. Then put back every edge that meets a moving vertex and is monochromatic in the new coloring:
\begin{itemize}[leftmargin=*]
\item An edge at a uniform mover $v$ is monochromatic with probability $\frac1t$, given the move decisions and the other colors. Charging all edges at $v$ to $v$, including the erased edges inside its old class, costs at most $\frac1t\abs{N(v)}\le\eta$ per unit mass of $v$, by~\eqref{eq:fu:unicost}. An edge between two uniform movers is charged twice, which only weakens the estimate.
\item Consider a monochromatic edge $vz$ being put back inside an old class, neither endpoint of which is a uniform mover. If only one endpoint moves, it leaves the color of the pivot of the class, so the edge is not monochromatic. Hence both endpoints make targeted moves to the same pivot. Given the clocks, this has probability $b_vb_z$ if $v$ and $z$ have the same qualifying target $y$ and both follow the targeted rule, that is, $d<p$ holds both for $(v,x,y)$ and for $(z,x,y)$; otherwise it has probability zero.
\item Consider a monochromatic edge being put back between two old classes, neither endpoint of which is a uniform mover, and let $v$ be its endpoint in the earlier class. Then $v$ made a targeted move to some $y$, since otherwise it keeps the color of its pivot, which no later vertex receives unless it is a uniform mover. The other endpoint lies in $U'\cap N(v)$ and ends with the color of $y$, either as a member of the class of $y$ or by a targeted move to $y$; in both cases it lies in $\cnn{y}$. This costs at most $b_vd$ per unit mass of $v$.
\end{itemize}
Apply $b_vb_z\le\frac12(b_v^2+b_z^2)$ to the product term of the erasure probability and to the probability in the second item, and charge each half to the corresponding endpoint. From the erasure, a vertex $v$ gains $b_v$ times the mass $p$ of its neighbors in its class, less $\frac12b_v^2p$. By the second item, if $v$ makes a targeted move to $y$, it is charged another $\frac12b_v^2$ times the mass of its neighbors in its class that also follow the targeted rule with the qualifying target $y$; these lie in $\cnn{y}$, so their mass is at most $j$. Together with the first and third items, the expected saving per unit mass of $v$ is at least
\[
b_v(p-d)-\tfrac12b_v^2(p+j)=\frac{W^2}{2(p+j)}\quad\text{(targeted)},\qquad
b_v(p-\eta)-\tfrac12b_v^2p=\tfrac12g_\eta(p)\quad\text{(uniform)}.
\]
Given the history up to $\xi_x$, the events that the individual $y$ qualify are disjoint, so $v$ follows the uniform rule with probability $1-\int_{U'\cap \cnn{v}}\one_{\{d<p\}}\,(r+d)^{-1}\,d\mu_y$. Since $W=0$ when $d\ge p$, the expected saving at $v$ is at least
\[
\int_{U'\cap \cnn{v}}\frac{W^2}{2D_*}\,d\mu_y+\frac12g_\eta(p)\Bigl(1-\int_{U'\cap \cnn{v}}\frac{\one_{\{d<p\}}}{r+d}\,d\mu_y\Bigr).
\]
Integrate over $v\in K=U\cap \cnn{x}$, sum over the pivots $x$ using~\eqref{eq:fu:pivot}, and multiply by $\frac2t$. Since the target $y$ ranges over $U\cap \cnn{v}\cap N(x)$, this gives the right side of~\eqref{eq:fu:saved}. The new coloring uses at most $t$ colors, so its expected cost exceeds $q\Def(G)$, and~\eqref{eq:fu:greedy} completes the proof.
\end{proof}
\subsection{Counting patterns throughout the process}\label{sec:fu:moments}
The quantities of Section~\ref{sec:fu:process} are averages over the process of functions of the available set. Here we introduce the counts of small patterns among the available vertices, which serve as the variables of the final calculation, and derive the linear and semidefinite relations they satisfy: an identity for each pattern~\eqref{eq:fu:gen}, its time-weighted refinements (Section~\ref{sec:fu:time}), and moment conditions coming from the complete monotonicity of the expected counts in time (Lemma~\ref{lem:fu:survival}). Everything in this subsection holds in both columns of Table~\ref{tab:fu:params}, with the respective $q$ and mass cap $H$; the decay rate $\nu$ is the same in both.

\subsubsection{Initial counts and occupation counts}
A \emph{pattern} is a connected graph $J$ on $k$ labeled positions $0,\dots,k-1$. For $U\subseteq V(G)$ and a tuple $\boldsymbol x=(x_0,\dots,x_{k-1})$ write $\operatorname{pat}(\boldsymbol x)=J$ if, for all distinct positions $a,b$, we have $x_a\sim x_b$ exactly when $ab\in E(J)$. Put
\[
I_J(U)=\int_{U^k}\one_{\{\operatorname{pat}(\boldsymbol x)=J\}}\,d\mu_{x_0}\cdots d\mu_{x_{k-1}},\qquad X_J=\frac{I_J(V)}t,\qquad Y_J=\fuB(I_J).
\]
The vertices are sampled independently and with replacement; since $\sim$ is reflexive, two positions occupied by the same vertex are joined in $J$. Every count refers to one labeling. Writing $\bullet$, $K_2$, $K_3$ and $P_3$ for the patterns on one, two and three positions, the last being the path with middle vertex at position~$0$, we have $X_\bullet=1$, $X_{K_2}=\E_xs_x$, $X_{P_3}=2\E_xM_x$ and $Y_{P_3}=\langle1\rangle$. By~\eqref{eq:fu:pivot}, $Y_\bullet$ is the expected number of pivots divided by $t$. Hence~\eqref{eq:fu:greedy} and the fact that the pivots form a clique give
\begin{equation}\label{eq:fu:fundamental}
Y_\bullet\le X_\bullet,\qquad L=Y_{P_3}-q(X_{K_2}-X_\bullet)\ge0 .
\end{equation}
The normalization by $t$ is useful because the patterns are connected: $X_J$ and $Y_J$ are at most $H^{k-1}$, where $H$ is the mass cap of~\eqref{eq:fu:dir}. To see this, keep a spanning tree of $J$, integrate the leaves one by one using $\abs{U\cap \cnn{x}}\le s_x\le H$, and finish with $X_\bullet=1$ or $Y_\bullet\le1$.

For $\emptyset\ne A\subseteq\{0,\dots,k-1\}$ let $J+A$ be the pattern obtained by adding a position joined exactly to the positions in $A$. An available tuple $\boldsymbol x$ is removed when a pivot first falls into $\bigcup_a\cnn{x_a}$, so its \emph{removal rate} is
\[
\Lambda(\boldsymbol x,U)=\Bigl\lvert U\cap\bigcup_a\cnn{x_a}\Bigr\rvert .
\]
Every tuple of $V^k$ is removed exactly once, so~\eqref{eq:fu:pivot}, applied with $\zeta_x(U)$ the mass of the tuples removed by $x$, gives
\begin{equation}\label{eq:fu:gen}
X_J=\sum_{\emptyset\ne A\subseteq V(J)}Y_{J+A}.
\end{equation}
For one and two positions this reads $Y_{K_2}=1$ and $X_{K_2}=Y_{K_3}+2Y_{P_3}$; the coefficient two counts the two ways in which the fresh position can be joined to exactly one of the old ones.

\para{Example.} Give every vertex of $C_5$ mass $\frac25$ and take $t=2$. If the first pivot is $0$, its class is $\{0,2,3\}$, containing the edge $23$ of weight $\frac4{25}$, and the second class is $\{1,4\}$. Here $\Def[2]=\frac15$, and the saving $\frac1{25}$ comes entirely from the imbalance of the class masses $\frac65$ and $\frac45$ (Lemma~\ref{lem:prelim:symmetry}); indeed $W=0$ for every available triple. To see this, note that the triples $(v,x,y)$ of Section~\ref{sec:fu:process} in the initial state are $(v,v+2,v+3)$ and $(v,v+3,v+2)$, indices modulo $5$, and the symmetries of the five-cycle act transitively on them. For $(v,x,y)=(0,2,3)$ the class of $x$ is $K=\{0,2,4\}$ and $U'=\{1,3\}$, so $p=\abs{K\cap N(0)}=\abs{\{4\}}=\frac25$ and $d=\abs{U'\cap\cnn{3}\cap N(0)}=\abs{\{1\}}=\frac25$, whence $W=(p-d)_+=0$. In the second state the two available vertices are not adjacent, so no triple remains. The process stays in its first state for an exponential time of rate $2$ and in its second for one of rate $\frac45$. The normalized counts of $K_2$ are $\frac65$ and $\frac8{25}$ in the two states, and those of $P_3$ are $\frac8{25}$ and $0$. The process is in the first state at time $\tau$ with probability $e^{-2\tau}$, and in the second with probability
\[
\int_0^\tau 2e^{-2u}e^{-4(\tau-u)/5}\,du=\tfrac53\bigl(e^{-4\tau/5}-e^{-2\tau}\bigr).
\]
Multiplying by the normalized counts and adding,
\[
\frac1t\E I_{K_2}(U(\tau))=\tfrac65e^{-2\tau}+\tfrac8{15}\bigl(e^{-4\tau/5}-e^{-2\tau}\bigr)=\tfrac23e^{-2\tau}+\tfrac8{15}e^{-4\tau/5},\qquad \frac1t\E I_{P_3}(U(\tau))=\tfrac8{25}e^{-2\tau}.
\]

\para{Equality in the example.} Integrating in time, $Y_{P_3}=\frac8{25}\cdot\frac12=\frac4{25}$, and $X_{K_2}=\frac65$. Hence, at $q=\frac45$,
\[
L=Y_{P_3}-q(X_{K_2}-X_\bullet)=\tfrac4{25}-\tfrac45\cdot\tfrac15=0 ,
\]
and also $Y_\bullet=X_\bullet=1$, as there are always two pivots; both inequalities of~\eqref{eq:fu:fundamental} hold with equality. Neither recoloring option of Lemma~\ref{lem:fu:forward} gains anything: $W=0$ on every available triple, and the uniform move has $p\le\frac25<\eta$, so $g_\eta(p)=0$; thus both sides of~\eqref{eq:fu:saved} vanish. The same happens for the weighted graph $P_t$ of Proposition~\ref{prop:sharp:pentagon} at every rank $t\ge2$, normalized to total mass $t$, so that the vertices of the clique have mass $1$ and those of the five-cycle mass $\frac25$. A vertex of the clique is adjacent to all other vertices, so as a pivot it forms a class of mass $1$ by itself; the first pivot on the five-cycle takes itself and its two non-neighbors on the cycle, of total mass $\frac65$, and the remaining two vertices of the cycle are not adjacent and form the next class, of mass $\frac45$. By Lemma~\ref{lem:prelim:symmetry}, the expected cost of the greedy coloring is $\Def[t](P_t)-\frac12\bigl((\frac15)^2+(\frac15)^2\bigr)=\frac15-\frac1{25}=\frac45\Def[t](P_t)$, so again $L=0$ at $q=\frac45$; the triples are as in the example, so that $W=0$, and $p\le\frac25<\eta$ on the five-cycle while $p=0$ on the clique. This is consistent with $\Dt(P_t)=\frac45\Def(P_t)$; but $P_t$ is not a strict counterexample. In the sharp case a strict counterexample close to $P_t$ must be excluded by a constraint that uses the strict failure directly, which is the role of Proposition~\ref{prop:fu:cycle} (Section~\ref{sec:fu:cyclelocal}).

\subsubsection{Keeping the time of removal}\label{sec:fu:time}
For bounded $\psi$ with bounded continuous derivative put $Y_J[\psi]=\fuB_\psi(I_J)$. The time-weighted form of~\eqref{eq:fu:gen} is
\begin{equation}\label{eq:fu:evolution}
\sum_{\emptyset\ne A\subseteq V(J)}Y_{J+A}[\psi]=\psi(0)X_J+Y_J[\psi'] .
\end{equation}
Indeed, by~\eqref{eq:fu:pivot} the left side is $\frac1t\E$ of the sum of $\psi(T_{\boldsymbol x})$ over the initial tuples, with mass weights, where $T_{\boldsymbol x}$ is the removal time of $\boldsymbol x$; and $\psi(T_{\boldsymbol x})=\psi(0)+\int_0^{T_{\boldsymbol x}}\psi'(\tau)\,d\tau$.

Put
\[
\nu=\frac{298341}{200000},\qquad \chi=e^{-\nu\tau},\qquad \psi_0=\chi^2,\quad \psi_1=2\chi(1-\chi),\quad \psi_2=(1-\chi)^2 .
\]
These time weights are nonnegative, sum to one, and $\psi_0'=-2\nu \psi_0$, $\psi_1'=2\nu \psi_0-\nu \psi_1$, $\psi_2'=\nu \psi_1$. Write $Y_{J,i}=Y_J[\psi_i]$, so that $Y_J=\sum_iY_{J,i}$. More generally, for a function $h$ of available tuples let
\[
[h]_{J,i}=\fuB_{\psi_i}\Bigl(\int_{U^k}\one_{\{\operatorname{pat}(\boldsymbol x)=J\}}\,h(\boldsymbol x,U)\,d\mu_{x_0}\cdots d\mu_{x_{k-1}}\Bigr),
\]
so that $[1]_{J,i}=Y_{J,i}$; the pair functional $[h]_{\psi_i}$ of Section~\ref{sec:fu:process} is $[h]_{K_2,i}$. Let $\Lambda_{J,i}=[\Lambda]_{J,i}$ be the time-weighted count at removal. Since $\Lambda=\sum_{A\ne\emptyset}z_A$, where $z_A$ is the mass of available vertices $\sim$-related to exactly the positions in $A$, \eqref{eq:fu:evolution} gives, with $Y_{J,-1}=0$,
\begin{equation}\label{eq:fu:loss}
\Lambda_{J,i}=\one_{\{i=0\}}X_J+\nu(3-i)Y_{J,i-1}-\nu(2-i)Y_{J,i}=\sum_{A\ne\emptyset}Y_{J+A,i}.
\end{equation}
For patterns with seven positions the middle expression still determines the count at removal, although the last would need eight positions.

\para{Squares with time-dependent coefficients.} If $M_0,M_1,M_2$ are the integrals of the same pointwise positive semidefinite matrix function against the time weights $\psi_0,\psi_1,\psi_2$, then
\begin{equation}\label{eq:fu:coupling}
M_1\succeq0,\qquad\begin{pmatrix}M_0&M_1/2\\M_1/2&M_2\end{pmatrix}\succeq0 .
\end{equation}
For an outer square $\Phi\Phi^\top$ the block matrix integrates the outer square of $(\chi\Phi^\top,(1-\chi)\Phi^\top)^\top$. On tuples with at most seven positions $0\le\Lambda\le7H$, so we may take the scalars $M_i=\Lambda_{J,i}$ or $M_i=7HY_{J,i}-\Lambda_{J,i}$.

\para{Comparing a tuple with its extensions.} Let $J$ have at most six positions. Adding a position can only increase the removal rate, whence $\Lambda_{J+A,i}\ge[\Lambda z_A]_{J,i}$. For a scalar $a$ and coefficients $h_A$, the Cauchy--Schwarz inequality $(\sum_Ah_Az_A)^2\le\Lambda\sum_Ah_A^2z_A$ gives
\begin{equation}\label{eq:fu:lifemat}
a^2Y_{J,i}+2a\sum_Ah_AY_{J+A,i}+\sum_Ah_A^2\Lambda_{J+A,i}\ge\Bigl[\Bigl(a+\sum_Ah_Az_A\Bigr)^2\Bigr]_{J,i}\ge0 .
\end{equation}
The same argument applies when $a$ and the $h_A$ are linear combinations of $\chi$ and $1-\chi$, which gives the analogue of~\eqref{eq:fu:coupling} for these quadratic forms.

\subsubsection{A moment representation of survival}\label{sec:fu:survival}
\begin{lemma}\label{lem:fu:survival}
For every pattern $J$ there is a positive measure $\pi_J$ with finite support in $(0,\infty)$ such that
\[
P_J(\tau):=\frac1t\,\E I_J(U(\tau))=\int e^{-z\tau}\,d\pi_J(z)\qquad(\tau\ge0).
\]
Moreover
\begin{equation}\label{eq:fu:differentiate}
-P_J'(\tau)=\sum_{\emptyset\ne A\subseteq V(J)}P_{J+A}(\tau).
\end{equation}
\end{lemma}

\begin{proof}
The process of Section~\ref{sec:fu:process} visits strictly decreasing sets, so it has finitely many possible sequences of states $V=U^0\supsetneq U^1\supsetneq\dots\supsetneq U^m$. In a state $U$ the process moves to a given next state $U'$ at the rate $\kappa(U,U')$, the total mass of the $x\in U$ with $U\setminus\cnn{x}=U'$, and it leaves $U$ at the total rate $\abs U$. For a sequence as above let $f_m(\tau)$ be the probability that the process makes exactly $m$ transitions by time $\tau$ and its successive states are $U^0,\dots,U^m$. Then $f_0(\tau)=e^{-\abs{U^0}\tau}$ and, conditioning on the time $u$ of the last transition,
\[
f_m(\tau)=\kappa(U^{m-1},U^m)\int_0^\tau f_{m-1}(u)\,e^{-\abs{U^m}(\tau-u)}\,du\qquad(m\ge1).
\]
For $a\ne b$,
\[
\int_0^\tau e^{-au}e^{-b(\tau-u)}\,du=\frac{e^{-a\tau}-e^{-b\tau}}{b-a}.
\]
As all masses are positive, the rates $\abs{U^0}>\abs{U^1}>\dots>\abs{U^m}$ are distinct, so by induction on $m$ each $f_m$ is a linear combination of $e^{-\abs{U^i}\tau}$, $0\le i\le m$. Now $P_J(\tau)$ is the sum of $f_m(\tau)I_J(U^m)/t$ over the finitely many sequences, and $I_J(\emptyset)=0$; hence $P_J$ is a finite linear combination $\sum_zc_ze^{-z\tau}$ with rates $z>0$.

Identity~\eqref{eq:fu:differentiate} is the forward equation of the process. Condition on $U(\tau)=U$ and let $h>0$. A tuple $\boldsymbol x$ of pattern $J$ in $U$ is lost before $\tau+h$ exactly when a pivot in $[\tau,\tau+h]$ lies in $U\cap\bigcup_a\cnn{x_a}$. The first pivot after $\tau$ is at most $\tau+h$ with probability $1-e^{-\abs Uh}$, and is then in this set with probability $\Lambda(\boldsymbol x,U)/\abs U$; two or more pivots occur in $[\tau,\tau+h]$ with probability $O(h^2)$, uniformly in the state, since the total rate is at most $t$. So the tuple is lost with probability $h\Lambda(\boldsymbol x,U)+O(h^2)$. Integrating over the tuples, which have total mass at most $t^k$, and using $\Lambda=\sum_{A\ne\emptyset}z_A$ (Section~\ref{sec:fu:time}), where integrating $z_A$ over the tuples adds a position related exactly to the positions in $A$, we get $\E\bigl[I_J(U(\tau+h))\mid U(\tau)=U\bigr]=I_J(U)-h\sum_{A\ne\emptyset}I_{J+A}(U)+O(h^2)$. Taking expectations and dividing by $th$ gives~\eqref{eq:fu:differentiate} for the right derivative, which is the derivative because $P_J$ is a finite sum of exponentials. Every extension of a pattern is a pattern, so iterating~\eqref{eq:fu:differentiate} gives $(-1)^nP_J^{(n)}\ge0$ for every $n$. For a fixed rate $w$,
\[
0\le\Bigl(\frac ew\Bigr)^n(-1)^nP_J^{(n)}\Bigl(\frac nw\Bigr)=\sum_zc_z\Bigl(\frac zwe^{1-z/w}\Bigr)^n\longrightarrow c_w\qquad(n\to\infty),
\]
because $\xi e^{1-\xi}<1$ for positive $\xi\ne1$. Hence all $c_z\ge0$, and $\pi_J$ is the measure with mass $c_z$ at each rate $z$.
\end{proof}

Comparing coefficients in~\eqref{eq:fu:differentiate} gives $z\,d\pi_J(z)=\sum_{A\ne\emptyset}d\pi_{J+A}(z)$, a refinement of~\eqref{eq:fu:gen}. In the five-cycle example the displayed formulas show that $\pi_{K_2}$ has mass $\frac23$ at the rate $2$ and mass $\frac8{15}$ at the rate $\frac45$, and that $\pi_{P_3}$ has mass $\frac8{25}$ at the rate $2$. The measures give two families of semidefinite constraints.

\para{Slowing down.} Let $\mathcal F_\varsigma=Y_J[e^{-\varsigma\tau}]=\int(z+\varsigma)^{-1}\,d\pi_J(z)$ for $\varsigma\ge0$. With $\mathcal F=\mathcal F_\varsigma$, $\mathcal D=\mathcal F_{\varsigma+\nu}$ and $\boldsymbol v=(\nu,z+\varsigma+\nu)^\top$,
\begin{equation}\label{eq:fu:slowing}
\begin{pmatrix}\nu(\mathcal F-\mathcal D)&\nu\mathcal F\\\nu\mathcal F&X_J+\nu\mathcal F\end{pmatrix}=\int\frac{\boldsymbol v\boldsymbol v^\top}{(z+\varsigma)(z+\varsigma+\nu)}\,d\pi_J(z)\succeq0,
\end{equation}
since $X_J=P_J(0)=\int d\pi_J$. For $\varsigma\in\{0,\nu\}$ this uses only $\mathcal F_0=Y_J$, $\mathcal F_\nu=Y_{J,0}+\frac12Y_{J,1}$ and $\mathcal F_{2\nu}=Y_{J,0}$.

\para{Hankel matrices.} For a pattern $J$ on $k\le7$ positions and $0\le n\le10-k$ let
\[
\upsilon_n=\int\frac{z^n}{z(z+\nu)(z+2\nu)}\,d\pi_J(z).
\]
A partial fraction computation gives $\upsilon_0=Y_{J,2}/(2\nu^2)$, $\upsilon_1=Y_{J,1}/(2\nu)$ and $\upsilon_2=Y_{J,0}-\frac12Y_{J,1}$, and for $n\ge3$
\[
\upsilon_n=(-1)^{n-3}P_J^{(n-3)}(0)-3\nu\upsilon_{n-1}-2\nu^2\upsilon_{n-2},
\]
since $z^{n-1}=z^{n-3}(z+\nu)(z+2\nu)-3\nu z^{n-2}-2\nu^2z^{n-3}$. By~\eqref{eq:fu:differentiate}, $(-1)^{n-3}P_J^{(n-3)}(0)$ is a sum of initial counts $X$ of patterns on $k+n-3\le7$ positions. Integrating the square of a polynomial in $z$, optionally times $z$, against the positive measure $\frac{d\pi_J(z)}{z(z+\nu)(z+2\nu)}$ gives
\begin{equation}\label{eq:fu:hank}
(\upsilon_{a+b+\iota})_{0\le a,b<m}\succeq0,\qquad\iota\in\{0,1\},\qquad m=1+\lfloor(10-k-\iota)/2\rfloor .
\end{equation}

\para{Conditioning on ticks (sharp case).} In the sharp case the calculation also uses refined forms of some of the time-weighted constraints, such as the coupled squares~\eqref{eq:fu:coupling}, together with transition squares that compare a state with the state after the next tick (Lemmas~\ref{lem:fu:ticks} and~\ref{lem:fu:transition}, proved in Appendix~\ref{app:fu:clock}). They describe the same process by a Poisson clock of rate $34\ge t$, at whose ticks a vertex $x$ of the available set becomes the pivot with probability $\mu_x/34$ and nothing happens otherwise. Conditioning on the number of ticks, the time weights $\psi_0,\psi_1,\psi_2$ become explicit functions of this number. The refined matrices use only coordinates that are already present: the entries of the transition squares are linear combinations of the counts $X_J$ and $Y_{J,i}$ of patterns on at most seven positions defined above, and the refined forms of the other constraints use existing time-weighted coordinates and, where required, initial coordinates, which for the recoloring matrices include the moments on events recorded in Section~\ref{sec:fu:recolor}. So no new coordinates arise. The ticks at which nothing happens play no role in Lemma~\ref{lem:fu:survival}, whose proof uses only the process of Section~\ref{sec:fu:process}. In the uniform case the constraints of this subsection are used as stated.
\subsection{The finite calculation}\label{sec:fu:finish}
We now combine the constraints of Sections~\ref{sec:fu:weights}--\ref{sec:fu:moments} into an identity in which no quantity has a positive coefficient and the constant has a negative one. First we write the semidefinite constraints as flag squares, then we treat the two quantities that are not pattern counts, the overlap statistic $S_x$ and the recoloring gain of Lemma~\ref{lem:fu:forward}. In the sharp case we then refine the time-weighted constraints by conditioning on the ticks of a clock of rate $34$ (Section~\ref{sec:fu:clock}). Finally we state the finite calculation for both cases at once and derive the contradiction. All parameters are those of the column of Table~\ref{tab:fu:params} for the case at hand.

\subsubsection{Flags and averaging}
We use the flags of Section~\ref{sec:flags}, sampled with replacement, with two differences: types, flags and patterns record the reflexive relation $\sim$ rather than adjacency, so that the patterns are connected in $\sim$, and integrals are taken over the available set $U$ with the mass normalization of this section rather than as probabilities.
A \emph{type} $\vartheta$ prescribes the relation $\sim$ on $k$ ordered \emph{roots}; the type need not be connected. A $\vartheta$-\emph{flag} $P$ prescribes the relation on the roots, as $\vartheta$ does, and on $r$ further positions. Two flags that differ by a permutation of their fresh positions have the same value $P_U(\boldsymbol x)$ below, and a column of flags contains one representative of each such class. For a root tuple $\boldsymbol x$ of type $\vartheta$ in $U$ put
\[
P_U(\boldsymbol x)=\int_{U^r}\one_{\{\operatorname{pat}(\boldsymbol x,\boldsymbol y)=P\}}\,d\mu_{y_1}\cdots d\mu_{y_r}.
\]
As before the extensions are sampled with replacement, vertices may coincide whenever the prescribed relations allow it, and we count one labeling without dividing by automorphisms. For two $\vartheta$-flags $P,Q$ identify their roots, keep their fresh positions separate, and let $P\cdot Q$ be the sum of the flags obtained by all choices of the relations between the fresh positions of $P$ and those of $Q$. Every pair of extensions has exactly one pattern of cross relations, even when vertices coincide, so
\[
(P\cdot Q)_U(\boldsymbol x)=P_U(\boldsymbol x)\,Q_U(\boldsymbol x)
\]
exactly, with no error term depending on the largest mass. Let
\[
\unl[\vartheta]{P}=\frac1t\int_{V^k}\one_{\{\operatorname{pat}(\boldsymbol x)=\vartheta\}}P_V(\boldsymbol x)\,d\mu_{\boldsymbol x},
\]
and let $\unl[\vartheta,i]{P}$ be the same root integral taken over $U(\tau)$, weighted by $\psi_i(\tau)$, integrated in time and averaged, that is, with $\fuB_{\psi_i}$ in place of $\frac1t$ at $U=V$. Up to normalization this is the unlabeling of Section~\ref{sec:flags}, evaluated on $G$: since the total mass is $t$, $\unl[\vartheta]{P}$ is $t^{k+r-1}$ times the probability-normalized unlabeling of a flag with $k$ roots and $r$ fresh positions. Forgetting the labels turns $\unl[\vartheta]{P}$ and $\unl[\vartheta,i]{P}$ into $X_J$ and $Y_{J,i}$ for the pattern $J$ formed by the roots and fresh positions of $P$. We only use flags for which $J$ is connected; in particular, for a disconnected type there is no flag without fresh positions. For a column $\Phi$ of $\vartheta$-flags and a nonnegative function $\varphi$ of the roots,
\begin{equation}\label{eq:fu:gram}
\unl[\vartheta]{\varphi\,\Phi\Phi^\top}\succeq0,
\end{equation}
and likewise with a time index. A matrix-valued weight $K\succeq0$ gives the analogous assertion for $K\otimes\Phi\Phi^\top$. A polynomial weight on the roots is expanded by the same product rule, with one fresh position for each factor.

For example, the flag with one fresh position $\sim$-related to the single root $x$ has value $s_x$; in its square the two fresh positions may be related or not, so
\[
\Bigl[\!\Bigl[\binom1{s_x}\begin{pmatrix}1&s_x\end{pmatrix}\Bigr]\!\Bigr]_\bullet=\begin{pmatrix}X_\bullet&X_{K_2}\\X_{K_2}&X_{K_3}+X_{P_3}\end{pmatrix}\succeq0 .
\]
With the weight $\varphi=2R'_x=2R_x-\delta w_x^2\ge0$ (Lemma~\ref{lem:fu:localgain}) instead, the top left entry becomes
\[
-(1+\delta)X_\bullet+2(1+\delta)X_{K_2}-(1+\delta)X_{K_3}+(\epsilon-1-\delta)X_{P_3}.
\]
Indeed, $\unl[\bullet]{2R_x}=-X_\bullet+2X_{K_2}-X_{K_3}+(\epsilon-1)X_{P_3}$ by~\eqref{eq:fu:mean} and $X_{P_3}=2\E_xM_x$, while $\unl[\bullet]{w_x^2}=X_{K_3}+X_{P_3}-2X_{K_2}+X_\bullet$ by the displayed matrix.

\subsubsection{Predicting the overlap statistic}\label{sec:fu:forecast}
The statistic $S_x$ is a maximum over neighbors and need not be a polynomial in pattern counts. We record its moments, and those of $\sigma_x=S_x^2$, on rooted patterns with at most five positions, while moments without these weights use up to seven. For a type $\vartheta$ with distinguished first root $x$ let $\Phi_s$ be the column of its connected flags with at most $s$ fresh positions. Integrating the outer square of $(\Phi_s^\top,S_x\Phi_r^\top)^\top$ gives
\begin{equation}\label{eq:fu:orders}
\Bigl[\!\Bigl[\begin{pmatrix}\Phi_s\Phi_s^\top&S_x\Phi_s\Phi_r^\top\\S_x\Phi_r\Phi_s^\top&\sigma_x\Phi_r\Phi_r^\top\end{pmatrix}\Bigr]\!\Bigr]_\vartheta\succeq0,
\qquad\text{provided}\qquad k+2s\le7,\quad k+s+r\le5,\quad k+2r\le5 .
\end{equation}
The same statistic $S_x$ is used at every occurrence: here, in the weights $J_x$ and $\sigma_x$, and in Section~\ref{sec:fu:common}. For instance, on the type of three roots forming a path in $\sim$, we may predict $S_x$ from all connected extensions by up to two positions, with only the constant flag in the second block. There is one flag without fresh positions and seven with one. With two fresh positions, either both are related to some root, giving $2\binom82=56$ flags up to exchanging the two, or one of them is related to no root, hence to the other, giving seven more. So the first block has order $71$ and the matrix has order $72$. These matrices couple the statistic $S_y$ used in Section~\ref{sec:fu:common} to the ordinary rooted squares: recording the moments of $S_y$ on the set $B$ there, we obtain those on $C$ by subtraction from the unrestricted moments (Appendix~\ref{app:fu:dictionary}).

\subsubsection{The recoloring matrices}\label{sec:fu:recolor}
We turn Lemma~\ref{lem:fu:forward} into linear and semidefinite constraints on integrals of polynomials in the cell masses $z_1,\dots,z_7$ of~\eqref{eq:fu:cells}. The polynomials integrated over the three roots $v,x,y$ have degree at most four, so that four further positions suffice; those integrated over the two roots $v,x$ have degree at most five. On available triples $(v,x,y)$ consider the events
\[
\mathcal N=\{p<d\}=\{z_2+z_6<z_4\},\qquad \mathcal Q=\{d+2j<p\}=\{z_4+z_6<z_2\},\qquad \mathcal T=(\mathcal N\cup\mathcal Q)^{\mathrm c}.
\]
They are disjoint, exchanging $x$ and $y$ interchanges $\mathcal N$ and $\mathcal Q$, $W=0$ on $\mathcal N$, and $W=p-d$ on $\mathcal Q\cup\mathcal T$. Write $\langle\cdot\rangle_i=\langle\cdot\rangle_{\psi_i}$ and $[\cdot]_i=[\cdot]_{K_2,i}$. Both cases use the same polynomials, specified in Appendix~\ref{app:fu:polynomials}; only the way they are applied depends on the case.

\para{The polynomial inputs.} Let $g_1(p)=(p-1)_+^2/p$, with $g_1(0)=0$, so that $g_\eta(p)=\eta\,g_1(p/\eta)$. For $i=0,1,2$ we are given polynomials $\Gamma_i(p,r)$ of degree at most five and $\Gamma_i'(p,r,d)$, $\Gamma_i''(p,r,d)$ of degree at most four such that
\begin{equation}\label{eq:fu:gfallback}
\Gamma_i+r\bigl(\Gamma_i'+\one_{\{d>p\}}\Gamma_i''\bigr)\le\begin{cases}g_1(p)\,d/(r+d)&d\le p,\\g_1(p)&d>p,\end{cases}
\qquad\text{for }0\le p,r,d\le\tfrac94,\ r+d>0 .
\end{equation}
We are also given polynomials $P_{h,i}(p,j,d,r)$ ($h=1,\dots,5$, $i=0,1,2$) of degree at most four such that
\[
P_{h,i}\le\frac{(p-d)^2}{(p+j)(r+d)}\qquad\text{whenever }0\le p\le\tfrac94,\ 0<r\le\tfrac94,\ d\ge0,\ j\ge0,\ d+2j<p,
\]
and rational weights $\beta_h\ge0$ with $\bar\beta=\sum_h\beta_h=\frac{17}{40}\le1$. On $\mathcal Q$ the right side is $W^2/D_*$, by~\eqref{eq:fu:cells}.

\para{Scaling.} Lemma~\ref{lem:fu:forward} uses the threshold $\eta$, that is, the function $g_\eta$, and the available masses $p,r,d,j$ are at most $H$ by~\eqref{eq:fu:dir}. Put
\begin{equation}\label{eq:fu:hat}
\begin{gathered}
\widehat\Gamma_i(p,r)=\eta\,\Gamma_i\Bigl(\frac p\eta,\frac r\eta\Bigr),\qquad \widehat\Gamma_i'(p,r,d)=\Gamma_i'\Bigl(\frac p\eta,\frac r\eta,\frac d\eta\Bigr),\qquad \widehat\Gamma_i''(p,r,d)=\Gamma_i''\Bigl(\frac p\eta,\frac r\eta,\frac d\eta\Bigr),\\
\widehat P_{h,i}(p,j,d,r)=P_{h,i}\Bigl(\frac p{\lambda_{\rm dir}},\frac j{\lambda_{\rm dir}},\frac d{\lambda_{\rm dir}},\frac r{\lambda_{\rm dir}}\Bigr).
\end{gathered}
\end{equation}
In both cases $H/\eta\le\frac94$ and $H/\lambda_{\rm dir}\le\frac94$, by~\eqref{eq:fu:paramprops}. Substituting $(p/\eta,r/\eta,d/\eta)$ into~\eqref{eq:fu:gfallback} and multiplying by $\eta$, the factor $r/\eta$ in front of $\Gamma_i'$ and $\Gamma_i''$ cancels the multiplier, and $d/(r+d)$ and the condition $d>p$ are invariant under scaling; hence
\[
\widehat\Gamma_i+r\bigl(\widehat\Gamma_i'+\one_{\{d>p\}}\widehat\Gamma_i''\bigr)\le\begin{cases}g_\eta(p)\,d/(r+d)&d\le p,\\g_\eta(p)&d>p,\end{cases}\qquad\text{for }0\le p,r,d\le H,\ r+d>0 .
\]
Similarly, the event $\mathcal Q$ and the function $W^2/D_*$ are invariant under a common positive scaling of $p,j,d,r$, so $\widehat P_{h,i}\le W^2/D_*$ on $\mathcal Q$. In the uniform case $\eta=\lambda_{\rm dir}=1$, and no scaling takes place.

\para{The uniform alternative.} If $r>0$, then $\abs{U'\cap\cnn{v}}=r$, and $1-\one_{\{d<p\}}r/(r+d)$ equals $d/(r+d)$ for $d<p$ and $1$ for $d\ge p$. So the integrand of the square bracket in~\eqref{eq:fu:saved} equals $\int_{U'\cap\cnn{v}}r^{-1}g_\eta(p)\bigl(1-\one_{\{d<p\}}r/(r+d)\bigr)\,d\mu_y$, which is at least $\widehat\Gamma_i+\int_{U'\cap\cnn{v}}(\widehat\Gamma_i'+\one_{\{d>p\}}\widehat\Gamma_i'')\,d\mu_y$; at $d=p$ the first branch discards part of the gain. If $r=0$, the integral in~\eqref{eq:fu:saved} is empty and the integrand is $g_\eta(p)$. If $p>0$, the scaled inequality at $r=0$ and $d=p$ gives $\widehat\Gamma_i(p,0)\le g_\eta(p)$; if $p=0$, the same inequality at $r=0$ and any $d\in(0,H]$ gives $\widehat\Gamma_i(0,0)\le0=g_\eta(0)$. Since $\psi_0+\psi_1+\psi_2=1$, the square bracket in~\eqref{eq:fu:saved} is at least
\[
\mathcal E=\sum_{i=0}^2\Bigl([\widehat\Gamma_i]_i+\bigl\langle\widehat\Gamma_i'+\one_{\mathcal N}\widehat\Gamma_i''\bigr\rangle_i\Bigr);
\]
here the target $y$ ranges over $U'\cap\cnn{v}=U\cap\cnn{v}\cap N(x)$, as in the triple functional.

\para{Direct minorants on $\mathcal Q$.} Put
\[
L'=L-\mathcal E-\sum_h\beta_h\sum_{i=0}^2\bigl\langle\one_{\mathcal Q}\widehat P_{h,i}\bigr\rangle_i,\qquad \varpi=\one_{\mathcal T}+(1-\bar\beta)\one_{\mathcal Q}.
\]
Since $W=0$ on $\mathcal N$ and $\widehat P_{h,i}\le W^2/D_*$ on $\mathcal Q$, Lemma~\ref{lem:fu:forward} gives
\[
L'\ge\Bigl\langle\varpi\,\frac{W^2}{D_*}\Bigr\rangle=\sum_{i=0}^2\Bigl\langle\varpi\,\frac{W^2}{D_*}\Bigr\rangle_i .
\]
The scalar row obtained from~\eqref{eq:fu:fundamental} still uses $L$.

\begin{lemma}\label{lem:fu:savings}
Let $Z=(1,z_1,\dots,z_7)^\top$, $Z_*=(\one_{\mathcal Q}Z^\top,\one_{\mathcal T}Z^\top)^\top$, $\boldsymbol v_i=\langle\varpi WZ_*\rangle_i$ and $B_i=\langle\varpi D_*Z_*Z_*^\top\rangle_i$. Then the matrices
\begin{equation}\label{eq:fu:savings}
\begin{pmatrix}L'&\boldsymbol v_0^\top&\boldsymbol v_1^\top&\boldsymbol v_2^\top\\\boldsymbol v_0&B_0&0&0\\\boldsymbol v_1&0&B_1&0\\\boldsymbol v_2&0&0&B_2\end{pmatrix}
\quad\text{and}\quad
\begin{pmatrix}L'&(\boldsymbol v_0+\frac12\boldsymbol v_1)^\top&(\boldsymbol v_2+\frac12\boldsymbol v_1)^\top\\\boldsymbol v_0+\frac12\boldsymbol v_1&B_0&\frac12B_1\\\boldsymbol v_2+\frac12\boldsymbol v_1&\frac12B_1&B_2\end{pmatrix}
\end{equation}
of orders $49$ and $33$ are positive semidefinite.
\end{lemma}

\begin{proof}
Let $a$ be a scalar and $\boldsymbol h_0,\boldsymbol h_1,\boldsymbol h_2$ vectors. Interpreting the square as zero where $D_*=0$ (then $p=0$ and $W=0$),
\[
L'a^2+\sum_{i=0}^2\bigl(2a\,\boldsymbol h_i^\top\boldsymbol v_i+\boldsymbol h_i^\top B_i\boldsymbol h_i\bigr)\ge\sum_{i=0}^2\Bigl\langle\varpi\Bigl(\frac{aW}{\sqrt{D_*}}+\sqrt{D_*}\,\boldsymbol h_i^\top Z_*\Bigr)^2\Bigr\rangle_i\ge0 .
\]
For the second matrix use instead the single vector $\chi\boldsymbol h+(1-\chi)\boldsymbol k$ in the square and integrate over all times, using $\chi=\psi_0+\frac12\psi_1$, $1-\chi=\psi_2+\frac12\psi_1$, $\chi^2=\psi_0$, $\chi(1-\chi)=\frac12\psi_1$ and $(1-\chi)^2=\psi_2$. The blocks of $\mathcal Q$ and $\mathcal T$ do not interact since the events are disjoint.
\end{proof}

Letting the test vector depend on the time of the pivot helps because a linear approximation of $W/D_*$ that is good early in the process need not be good when few vertices are left: compared with the first matrix at $(\boldsymbol h_0,\boldsymbol h_1,\boldsymbol h_2)=(\boldsymbol h,\frac12(\boldsymbol h+\boldsymbol k),\boldsymbol k)$, the quadratic form of the second is smaller by $\frac14(\boldsymbol h-\boldsymbol k)^\top B_1(\boldsymbol h-\boldsymbol k)$. In the sharp case the second matrix is replaced by the variant of Lemma~\ref{lem:fu:ticks}(d).

\subsubsection{Conditioning on the ticks of a clock (sharp case)}\label{sec:fu:clock}
In this subsection we are in the sharp case: $q=\frac45$ and $3\le t\le34$. Let $N=34$, a number unrelated to the neighborhoods $N(x)$. Since $\abs U\le t\le N$, the process of Section~\ref{sec:fu:process} can be driven by a single Poisson clock of rate $N$: at every tick a vertex $x$ of the current available set $U$ is chosen with probability $\mu_x/N$ and becomes the next pivot, and with probability $1-\abs U/N$ nothing happens (a \emph{null tick}). This realizes the same process, with the same exponential clocks of the vertices (Appendix~\ref{app:fu:clock}). Let $U_j$ be the available set after $j$ ticks, null ticks included, so that $U_0=V$. Given the choices at the ticks, the time spent with exactly $j$ ticks has expected length $\frac1N$, and on it the normalized means of $\chi=e^{-\nu\tau}$ and $\chi^2$ are $\mathsf a_{j+1}$ and $\mathsf b_{j+1}$, where
\[
\mathsf a_n=\Bigl(\frac N{N+\nu}\Bigr)^n,\qquad \mathsf b_n=\Bigl(\frac N{N+2\nu}\Bigr)^n,\qquad \mathsf g=1-\mathsf a_1=\frac\nu{N+\nu},
\]
and we put
\[
\bar\psi(n)=\bigl(\mathsf b_n,\ 2(\mathsf a_n-\mathsf b_n),\ 1-2\mathsf a_n+\mathsf b_n\bigr).
\]
So $\bar\psi_i(n)$ is the normalized mean of the time weight $\psi_i$. The conditional variance of $\chi$ on this time interval is $\mathsf b_n-\mathsf a_n^2$; the time-weighted constraints of Section~\ref{sec:fu:moments} do not use it. The refinements below subtract from certain matrices multiples of $\mathsf v_{\boldsymbol a}(n)$, a lower bound for this variance that can be negative; so they are further valid constraints, and a refined constraint need not imply the unrefined one. For a triple $\boldsymbol a\in\mathbb Q^3$ put $\mathsf v_{\boldsymbol a}(n)=\boldsymbol a\cdot\bar\psi(n)$. We use the three \emph{profiles}
\begin{equation}\label{eq:fu:profiles}
\begin{aligned}
\boldsymbol a^{\mathrm{early}}&=\Bigl(\tfrac{2561}{50000000},\ \tfrac{419727}{20000000},\ -\tfrac{662021}{50000000}\Bigr),\\
\boldsymbol a^{\mathrm{late}}&=\Bigl(\tfrac{18991}{20000000},\ \tfrac{1527583}{100000000},\ -\tfrac{362241}{100000000}\Bigr),\\
\boldsymbol a^{\mathrm{extra}}&=\Bigl(\tfrac{693}{6250000},\ \tfrac{2015459}{100000000},\ -\tfrac{261497}{25000000}\Bigr),
\end{aligned}
\end{equation}
and the parameters
\[
m_1=\tfrac{700259}{1000000},\qquad m_2=\tfrac{256909}{500000},\qquad w_0=e_0=\tfrac{199999}{200000},\qquad w_1=\tfrac{2291}{40000},
\]
all in $[0,1]$. A \emph{state test} is a real- or symmetric-matrix-valued function $T$ of the available set with $T(\emptyset)=0$; its raw time integrals are $Y_i=\fuB_{\psi_i}(T)$ ($i=0,1,2$) and its initial value is $X=T(V)/t$. It is a \emph{state square} if $T(U)$ is an integral, over roots in $U$, of $\varphi\,\Phi\Phi^\top$ with a weight $\varphi\ge0$ and a column $\Phi$ that depend only on the roots and on $U$. For matrices $Y_0,Y_1,Y_2,\Upsilon$ of equal order let
\begin{equation}\label{eq:fu:Cmatrix}
\mathcal C(Y;\Upsilon)=\begin{pmatrix}Y_0-\Upsilon&\frac12Y_1+\Upsilon\\\frac12Y_1+\Upsilon&Y_2-\Upsilon\end{pmatrix};
\end{equation}
thus $\mathcal C(Y;0)$ is the block matrix of~\eqref{eq:fu:coupling}.

\begin{lemma}[conditioning on ticks]\label{lem:fu:ticks}
In the sharp case, let $T$ be a state test with raw time integrals $Y_0,Y_1,Y_2$ and initial value $X$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $T$ is a state square, then $\mathcal C\bigl(Y;\sum_ia^{\mathrm{early}}_iY_i\bigr)\succeq0$ and $\mathcal C\bigl(Y;e_0\sum_ia^{\mathrm{extra}}_iY_i\bigr)\succeq0$.
\item If $T$ is a state square, then
\begin{equation}\label{eq:fu:late}
\mathcal C(Y;\Upsilon)-\frac1N\begin{pmatrix}\mathsf a_1\\1-\mathsf a_1\end{pmatrix}\begin{pmatrix}\mathsf a_1&1-\mathsf a_1\end{pmatrix}\otimes X\succeq0,\qquad \Upsilon=\sum_ia^{\mathrm{late}}_iY_i-\mathsf v_{\boldsymbol a^{\mathrm{late}}-\boldsymbol a^{\mathrm{early}}}(1)\,\frac XN .
\end{equation}
\item If $T$ takes nonnegative (respectively positive semidefinite) values, then so do
\[
Y_0,\qquad Y_1-2m_1\mathsf g\,Y_0,\qquad Y_2-m_2\frac\nu N\,Y_1,
\]
and, for $i=0,1,2$, $\ Y_i-w_0\bar\psi_i(1)\dfrac XN-\one_{\{i=1\}}w_1(4\mathsf g+2\mathsf g^2)\Bigl(Y_0-\bar\psi_0(1)\dfrac XN\Bigr)$.
\item The second matrix in~\eqref{eq:fu:savings} remains positive semidefinite when its lower right block $\mathcal C(B;0)$, of order $32$, is replaced by $\mathcal C\bigl(B;\sum_ia^{\mathrm{early}}_iB_i\bigr)$.
\end{enumerate}
\end{lemma}

All these matrices are linear in the raw integrals and the initial values, so they use no new coordinates. Part~(a) subtracts from a coupled square a lower bound for the conditional variance of the test. Part~(b) does the same with a different lower bound, given by the late profile and valid only for $n\ge2$, that is, after the first tick, and, in the first occupation interval, where the state is deterministic, removes the whole square of the conditional mean. Part~(c) uses that the three time weights are not independent on a single occupation interval. The proof is in Appendix~\ref{app:fu:clock}. It rests on the inequalities $\mathsf v_{\boldsymbol a}(n)\le\mathsf b_n-\mathsf a_n^2$ for $n\ge1$ (early and extra profiles) and $n\ge2$ (late profile), which are checked exactly up to $n=200$ and follow for larger $n$ from a monotonicity argument (Claim~\ref{clm:fu:varbound}).

\para{Squares across a tick.} The usual flag square samples two independent extensions of the roots in one state. The next matrices also involve the vertices removed at the latest tick; both factors of a product may refer to the same chosen vertex, which is therefore sampled only once. Let $\vartheta$ be a type on $k\ge1$ roots $x_0,\dots,x_{k-1}$, let $s\ge1$, and let the weight $g$ be either $1$ or $H-\abs{\cnn{x_0}\cap U}$; put $e=0$ or $e=1$ accordingly, and assume $k+2s+e\le7$. For $j\ge1$ and roots $\boldsymbol x$ of type $\vartheta$ in $U_j$ let
\begin{itemize}[leftmargin=*]
\item $Z_j$ be the column of the connected $\vartheta$-flags with at most $s$ fresh positions, evaluated in $U_j$, and $S_j$ its initial segment of flags with at most $s-1$ fresh positions;
\item $M_j=0$ if tick $j$ is null; otherwise let $\pi$ be the vertex chosen at tick $j$, let $\vartheta^+$ be the type on the $k+1$ roots $(\boldsymbol x,\pi)$ in which $\pi$ is related to none of the other roots, and let $M_j$ be the column of the connected $\vartheta^+$-flags with at most $s-1$ fresh positions, evaluated in $U_{j-1}$.
\end{itemize}
The entries of $M_j$ are \emph{marked} flags. Since the roots are still available after tick $j$, none of them is related to $\pi$, so $\vartheta^+$ is indeed the type of $(\boldsymbol x,\pi)$. With a variable $\chi$ put
\begin{equation}\label{eq:fu:clockcols}
\Phi_j(\chi)=\bigl(\chi Z_j^\top,\ (1-\chi)Z_j^\top,\ M_j^\top,\ \one_{\{j=1\}}S_j^\top,\ \chi M_j^\top,\ \one_{\{j=1\}}M_j^\top\bigr)^\top .
\end{equation}
Let $\mathsf y_n=\mathsf b_n-\mathsf v_{\boldsymbol a^{\mathrm{late}}}(n)$, and let $\mathcal L_j$ be the linear map on polynomials of degree at most two in $\chi$ with $\mathcal L_j(1)=1$, $\mathcal L_j(\chi)=\mathsf a_{j+1}$ and $\mathcal L_j(\chi^2)=\mathsf y_{j+1}$, applied entrywise. Define
\begin{equation}\label{eq:fu:transmatrix}
\mathcal T_{\mathrm{tr}}=\frac1{Nt}\sum_{j\ge1}\E\int_{U_j^k}\one_{\{\operatorname{pat}(\boldsymbol x)=\vartheta\}}\,g\,\mathcal L_j\bigl(\Phi_j(\chi)\Phi_j(\chi)^\top\bigr)\,d\mu_{\boldsymbol x}+\mathcal T_{\mathrm{tr},0},
\end{equation}
where the expectation is over the choices at the ticks, and $\mathcal T_{\mathrm{tr},0}$ vanishes outside the first two groups of rows and columns and equals $\bigl(\mathsf b_1-\mathsf a_1^2-\mathsf v_{\boldsymbol a^{\mathrm{early}}}(1)\bigr)\begin{pmatrix}1&-1\\-1&1\end{pmatrix}\otimes\frac XN$ on them, $X$ being the initial value of the state square $\int_{U^k}\one_{\{\operatorname{pat}(\boldsymbol x)=\vartheta\}}\,g\,ZZ^\top$, where $Z$ is the column $Z_j$ with $U_j$ replaced by $U$.

\begin{lemma}[transition squares]\label{lem:fu:transition}
In the sharp case the matrix $\mathcal T_{\mathrm{tr}}$ of~\eqref{eq:fu:transmatrix} is positive semidefinite. Its leading principal submatrix on the first two groups is the matrix~\eqref{eq:fu:late} for the state square $\int_{U^k}\one_{\{\operatorname{pat}(\boldsymbol x)=\vartheta\}}\,g\,ZZ^\top$. Every entry of $\mathcal T_{\mathrm{tr}}$ is a linear combination, with coefficients determined by $N$, $\nu$, $H$, $\boldsymbol a^{\mathrm{late}}$ and $\boldsymbol a^{\mathrm{early}}$ (the last through $\mathcal T_{\mathrm{tr},0}$), of the coordinates $X_J$ and $Y_{J,i}$ of connected patterns $J$ on at most seven positions.
\end{lemma}

The proof, including the explicit rule for the entries, is in Appendix~\ref{app:fu:clock}. For instance, if the three roots form a path of $\sim$ and $s=2$, each entry of $M_j$ has one fresh position, which must be related to $\pi$ and to some of the roots; so $M_j$ records the mass removed at tick $j$ from each of the seven nonempty cells of the roots, while $Z_j$ records the mass that remains there. A square containing both cases compares the two in the same realization of the process. The calculation uses $28$ transition squares, of orders between $33$ and $171$.

\subsubsection{The certificate and the contradiction}\label{sec:fu:certificate}
It remains to list the variables of the calculation and to state it. For each of the $996$ connected patterns $J$ on at most seven positions, up to isomorphism, we take the coordinates $X_J$ and $Y_{J,0},Y_{J,1},Y_{J,2}$; the numbers of connected patterns on at most $1,2,\dots,7$ positions are $1,2,4,10,31,143,996$. We also record moments with additional weights or on additional events, listed in Table~\ref{tab:fu:coords} and specified in Appendix~\ref{app:fu:dictionary}; among them $E_x=\int_{\cnn{x}}(p_x(v)-1)_+\,d\mu_v$, which enters through~\eqref{eq:fu:release}. Each coordinate includes the factor $\frac1t$, under the initial or the time integral as applicable. The same coordinates are used in both cases, evaluated with the parameters and the statistics $S_x$, $\sigma_x$ of the case.

\begin{table}[ht]\centering\small
\caption{The coordinates of the finite calculation.}\label{tab:fu:coords}
\begin{tabular}{@{}llr@{}}\toprule
roots or patterns & quantities recorded & number\\\midrule
connected patterns & initial count and three time integrals & $4\cdot996$\\
rooted pattern, at most five positions & weights $\sigma_x$, $E_x$ and $S_x$ & $3\cdot74$\\
ordered pair $x\sim v$ & moments of degree $\le5$ where $p_x(v)\ge1$ & $56$\\
triangle of $\sim$ & moments on $B$; moments of $S_y$ on $B$ & $194+74$\\
available triple & moments of degree $\le4$ on $\mathcal N$, each time weight & $3\cdot330$\\\midrule
& total & $5520$\\\bottomrule
\end{tabular}
\end{table}

All coordinates are integrals of nonnegative functions, hence nonnegative. Denote them by $\boldsymbol x=(x_i)$, with $x_0=X_\bullet=1$. The constraints derived above, specified in Appendix~\ref{app:fu:dictionary}, are \emph{scalar rows} $\ell_j(\boldsymbol x)\ge0$ and \emph{matrix blocks} $M_k(\boldsymbol x)\succeq0$, whose entries are linear forms in $\boldsymbol x$; identities may be used with either sign. The two cases use the same families and instances of rows and blocks, evaluated with the parameters of the case, with three differences in the sharp case: it has one additional scalar row, the five-cycle inequality of Proposition~\ref{prop:fu:cycle}; $28$ of its blocks are transition squares (Lemma~\ref{lem:fu:transition}), each in place of the coupled square of the same type, fresh-position cutoff $s$ and weight in the uniform case (the orders of the two matrices differ, for instance $64$ and $32$); and the time-weighted tests listed in Appendix~\ref{app:fu:dictionary} are replaced by their refinements from Lemma~\ref{lem:fu:ticks}.

\begin{calculation}\label{calc:fu:exact}
In each of the two cases of Table~\ref{tab:fu:params}, with its parameters, there are nonnegative integers $a_j$, one for each of the $9304$ ordinary scalar rows and, in the sharp case only, one for the five-cycle row of Proposition~\ref{prop:fu:cycle}, and lists of integer vectors $\boldsymbol v_{kh}$ for $5857$ matrix blocks, such that, as an identity of linear forms in the $5520$ coordinates,
\begin{equation}\label{eq:fu:certificate}
\sum_ja_j\,\ell_j(\boldsymbol x)+\sum_{k,h}\boldsymbol v_{kh}^\top M_k(\boldsymbol x)\,\boldsymbol v_{kh}=\sum_ir_ix_i,\qquad r_i\le0\text{ for all }i,\qquad r_0<0 .
\end{equation}
In the uniform case all $5520$ coefficients $r_i$ are negative. In the sharp case $5517$ are negative and three vanish: those of the integrals of $\sigma_x$, $E_x$ and $S_x$ over one rooted pattern on five positions.
Moreover, the scalar inequalities of Appendix~\ref{app:fu:scalar}, the polynomial inequalities of Appendix~\ref{app:fu:polynomials} and, in the sharp case, the inequalities of Claim~\ref{clm:fu:varbound} for $n\le200$ and the tail condition at $n=200$ hold for the data of the case.
\end{calculation}

Rows with $a_j=0$, and blocks whose vectors $\boldsymbol v_{kh}$ are all zero, contribute nothing, so only the rows and blocks that are actually used have to be justified. The checks are summarized in Appendix~\ref{app:fu:check}. Every matrix multiplier is given as a sum of integer outer products, so no numerical test of positive semidefiniteness is needed; and only $r_0$ has to be negative.

\begin{proof}[Proof of Theorems~\ref{thm:sharp:main} and~\ref{thm:uniform:main}]
Suppose that one of the theorems fails, let $t$ be the least failing rank, in the sharp or the uniform case as in Section~\ref{sec:fu:setup}, let $G$ be the extremal counterexample of Lemma~\ref{lem:fu:max}, and let $\boldsymbol x$ be its coordinates. Every scalar row with $a_j>0$ holds at $\boldsymbol x$, and every matrix block with a nonzero vector $\boldsymbol v_{kh}$ is positive semidefinite at $\boldsymbol x$: this was shown in Sections~\ref{sec:fu:weights}--\ref{sec:fu:finish}, in Lemma~\ref{lem:fu:repair} and in Appendix~\ref{app:fu:dictionary}, together with, in the sharp case, Proposition~\ref{prop:fu:cycle} and Lemmas~\ref{lem:fu:ticks} and~\ref{lem:fu:transition}. Hence the left side of~\eqref{eq:fu:certificate} is nonnegative. Since all $x_i\ge0$, all $r_i\le0$ and $x_0=1$, the right side is at most $r_0x_0=r_0<0$, a contradiction. Hence both theorems hold for all weighted graphs, and in particular for graphs with unit masses.
\end{proof}

\subsection{Formal verification}\label{sec:fu:lean}
The two theorems are formally verified, by separate Lean projects. All of them formalize natural-number masses; the extension to real masses is by Corollary~\ref{cor:prelim:transfer} and is not part of the formal proofs. The formal proofs follow the strategy of this section, but none is a line-by-line formalization of it.

\begin{remark}[The sharp bound]\label{rem:sharp:lean}
Theorem~\ref{thm:sharp:main} is proved in Lean~4.24.0, using only the libraries of the Lean distribution (the theorem \texttt{Deficit.weighted}; Appendix~\ref{app:lean}). Precisely: for every $1\le t\le34$ and every graph on $\{0,\dots,n-1\}$, for every $n\ge0$, given by a symmetric loopless Boolean adjacency matrix, with natural vertex weights, zero allowed, whose vertices of positive weight span no $K_{t+1}$, there is a coloring with at most $t$ colors such that
\[
5t\,I+4t\,E\le4(t-1)\,M^2 ,
\]
where $M$ is the total weight and $E$ and $I$ are the sums of $\mu_u\mu_v$ over the \emph{ordered} pairs $(u,v)$ that are edges, respectively monochromatic edges. As $E=2e(G)$ and $I$ is twice the weight of the monochromatic edges, dividing by $10t$ gives $\Dt(G)\le\frac45\Def(G)$. For real masses the statement follows by Corollary~\ref{cor:prelim:transfer}, applied with $s=t$ to the inequality $\Dt(G)+\frac45e(G)\le\frac{2(t-1)}{5t}\abs{V(G)}^2$, which is positively homogeneous of degree two; this step, the sharpness (Proposition~\ref{prop:sharp:pentagon}) and any discussion of equality are not part of the formal proof.

The formal proof is by strong induction on $t$. It proves rank one directly and rank two by the five-position calculation of Lemma~\ref{lem:fu:ranktwo}, and it excludes a counterexample at every rank $3\le t\le34$ by the certificate of the sharp case of Finite calculation~\ref{calc:fu:exact}, applying the theorem at smaller ranks as the induction hypothesis; no base rank is assumed. The formal proof also shows that the constraints of the calculation hold at the graph in question, including the five-cycle inequality and the $28$ transition blocks. It differs from this section in its reductions and auxiliary arguments: it uses an integer descent to a regular obstruction instead of the compactness argument of Lemma~\ref{lem:fu:max}, rational auxiliary weights, finite occupation profiles instead of exponential and Poisson clocks, and a rational covering argument in place of the fractional matching in the proof of Proposition~\ref{prop:fu:cycle}. Concrete Boolean calculations use \texttt{native\_decide}. The axiom report supplied with the project lists \texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}, \texttt{Lean.ofReduceBool} and \texttt{Lean.trustCompiler} for \texttt{Deficit.weighted}.
\end{remark}

\begin{remark}[The uniform bound]\label{rem:fu:lean}
A different Lean development (Appendix~\ref{app:lean}) proves the weaker inequality $\Dt(G)\le\qzero\,\Def(G)$, with $\qzero=\qzeroval$, for every $t\ge1$ and every graph with natural vertex weights, zero allowed, whose vertices of positive weight span no $K_{t+1}$ (the theorem \texttt{Deficit.weighted\_bound}). Precisely, if $M$, $E$ and $I$ are as in Remark~\ref{rem:sharp:lean}, then there is a coloring with at most $t$ colors such that $100000\,t\,I+80177\,t\,E\le80177\,(t-1)\,M^2$; dividing by $200000\,t$ gives the inequality. Corollary~\ref{cor:prelim:transfer} extends it to real weights; this extension is not part of the formal proof. The formal proof is by strong induction on $t$, starting at rank one, and it follows the strategy of the uniform case with a different reduction to an extremal weighting and a different certificate: its scalar rows carry the same labels, in the same order, but are evaluated with its own parameters ($q=\qzero$, time decay $\nu=\frac85$, and other minorant weights), its multipliers are different, and it uses smaller prediction matrices~\eqref{eq:fu:orders}. A third Lean project, \texttt{TheoremC} in the certificate archive, proves the inequality with the constant $\qval$ itself: with $M$, $E$ and $I$ as above, for every $t\ge1$ there is a coloring with at most $t$ colors such that $62500\,t\,I+50109\,t\,E\le50109\,(t-1)\,M^2$ (again the theorem \texttt{Deficit.weighted\_bound}). It uses the library of the development just described, with the coefficient changed and the certificate of the uniform case of Finite calculation~\ref{calc:fu:exact} read from the same file as the Python checker; its graph definitions and the form of its statement are those of that development.

The weaker coefficient suffices wherever Theorem~\ref{thm:intro:C}(b) is used in the proof of Theorem~\ref{thm:intro:A}. For the conversions of Section~\ref{sec:part:assembly} this is because $1-\qzero>\frac16$. The cut charges of Section~\ref{sec:flags} and the proof for rank $10$ in Section~\ref{sec:k11} use the specific coefficient $\qzero$ (a saving merely larger than $\frac16$ would not do), and this is exactly the formally proved constant. Section~\ref{sec:verification} lists what is formally verified.
\end{remark}
\part{The exceptional clique \texorpdfstring{$K_5$}{K5}}
\section{A \texorpdfstring{$K_5$}{K5}-free construction}\label{sec:k5c}

\para{Outline of the proof.} This section proves the lower bound of Theorem~\ref{thm:intro:B} by an explicit construction, with a proof by hand; no computer is needed. The graph is a blow-up of a template on fifteen vertices (Definition~\ref{def:k5c:template}), which is $K_5$-free (Lemma~\ref{lem:k5c:free}). Since the classes of a blow-up consist of twins, the bipartite distance is the least cost of a $2$-coloring of the template with weights. Proposition~\ref{prop:k5c:family} computes it exactly for a two-parameter family of blow-ups. After fixing the color of the apex $Z$, the cost of a coloring is a fixed number minus a \emph{saving} of the other red classes~\eqref{eq:k5c:cost}. Among the colorings of largest saving we take one with the fewest red classes; deleting a red class from it must lower the saving, and this restricts the red classes so much that a two-case count bounds the saving. The proportions $4:1:10$ give $\Dt[2]=\frac{17}{135}n^2$ (Theorem~\ref{thm:k5:construction}). Finally, Remark~\ref{rem:k5c:four} uses one partition into four classes both to compute $\Dt[4]$, which shows that the graph lies just beyond the reach of the conversion lemma, and to show that the proportions $4:1:10$ are optimal in the family. In this section $T$ denotes the template, not a Tur\'an graph, and $a,b,z$ are the sizes of the blown-up classes.

\begin{definition}\label{def:k5c:template}
The \emph{template} $T$ has the fifteen vertices $A_i,B_i$ ($i\in\Z_7$) and $Z$. Its edges are
\begin{itemize}[leftmargin=*,itemsep=1pt]
\item $A_iA_j$ for $j-i\in\{\pm2,\pm3\}$, so the $A$-vertices induce the complement of the cycle $A_0A_1\dots A_6$;
\item $B_iB_j$ for $j-i=\pm2$, so the $B$-vertices induce a $7$-cycle;
\item $B_jA_i$ for $i\in P_j=j+\{0,1,3,4\}$;
\item $ZX$ for every other vertex $X$.
\end{itemize}
For integers $a,b,z\ge0$ let $G(a,b,z)$ be the blow-up of $T$ in which every $A_i$ is replaced by an independent set of $a$ vertices, every $B_j$ by $b$ vertices and $Z$ by $z$ vertices, with two sets joined completely when the corresponding template vertices are adjacent.
\end{definition}

\begin{figure}[ht]\centering
\begin{tikzpicture}[x=1cm,y=1cm,
  va/.style={circle,draw,line width=.6pt,fill=white,inner sep=0pt,minimum size=5.8mm,font=\small},
  vb/.style={va,fill=black!7},lab/.style={font=\small},
  ea/.style={line width=.6pt},eb/.style={line width=.8pt,draw=black!60}]
 \foreach \i in {0,...,6}{
   \coordinate (a\i) at ({90-360*\i/7}:1.32);
   \coordinate (b\i) at ([xshift=10.4cm]{90-360*\i/7}:1.32);
   \coordinate (p\i) at ({2.95+.75*\i},-.80);
 }
 \foreach \i in {0,...,6}{
   \pgfmathtruncatemacro{\j}{mod(\i+2,7)}
   \pgfmathtruncatemacro{\k}{mod(\i+3,7)}
   \draw[ea] (a\i)--(a\j) (a\i)--(a\k);
   \draw[eb] (b\i)--(b\j);
 }
 \node[vb] (mid) at (5.20,1.05) {$B_0$};
 \foreach \i in {0,1,3,4} \draw[eb] (mid)--(p\i);
 \foreach \i in {0,...,6}{
   \node[va] at (a\i) {$A_{\i}$};
   \node[vb] at (b\i) {$B_{\i}$};
   \node[va] at (p\i) {$A_{\i}$};
 }
 \node[lab] at (0,-1.98) {$A_iA_j$ for $j-i=\pm2,\pm3$};
 \node[lab] at (5.2,-1.98) {$B_j$ and $P_j=j+\{0,1,3,4\}$};
 \node[lab] at (10.4,-1.98) {$B_iB_j$ for $j-i=\pm2$};
\end{tikzpicture}
\caption{The template without $Z$, which is adjacent to all fourteen vertices shown.}\label{fig:k5c:template}
\end{figure}

\begin{lemma}\label{lem:k5c:free}
The template $T$, and hence every blow-up $G(a,b,z)$, is $K_5$-free.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:prelim:twins}(b), $\omega(G(a,b,z))\le\omega(T)$, so it suffices to consider $T$, and since $Z$ is adjacent to everything we must show that $T-Z$ is $K_4$-free. The $A$-vertices contain no $K_4$, because the $7$-cycle has independence number $3$. The four $A$-neighbors of $B_j$ form the two consecutive pairs $\{j,j+1\}$ and $\{j+3,j+4\}$ of the cycle, so they span no triangle. Adjacent vertices $B_j,B_{j+2}$ have exactly one common $A$-neighbor, as $P_j\cap P_{j+2}=\{j+3\}$. Finally the $B$-vertices span no triangle.
\end{proof}

By Lemma~\ref{lem:prelim:twins}(b), $\Dt[2](G(a,b,z))$ is the least cost of a $2$-coloring of $T$ with masses $a$ on the $A_i$, $b$ on the $B_j$ and $z$ on $Z$; classes of size zero simply play no role. In this section the \emph{cost} of a coloring is the unordered weight of its monochromatic edges, as in the definition of $\Dt[2]$ (not the ordered cost of Section~\ref{sec:ext}).

\begin{proposition}\label{prop:k5c:family}
If $a\ge2b$ and $z=2(a+b)$, then $n=\abs{V(G(a,b,z))}=9(a+b)$ and
\[
\Dt[2]\bigl(G(a,b,z)\bigr)=10a^2+22ab+7b^2=\frac{17}{135}n^2-\frac{(a-4b)^2}5 .
\]
\end{proposition}

\begin{proof}
\emph{Plan.} We may color $Z$ red. We write the cost of a coloring as the cost of the coloring with only $Z$ red minus the saving of the other red classes, take an optimal coloring with as few red classes as possible, and bound its saving.

Let $H=T-Z$ with the masses $a$ and $b$. It has $14$ edges among the $A$-vertices, $28$ between the two groups and $7$ among the $B$-vertices, so its edge weight is $W=14a^2+28ab+7b^2$. For a set $R\subseteq V(H)$ let $c(R)$ be the cost of the coloring in which $Z$ and the vertices of $R$ are red and the other vertices of $H$ are blue, let $\mu(R)$ be the mass of $R$, $e(R)$ the edge weight inside $R$, and $s$ and $h$ the numbers of $A$-vertices and $B$-vertices in $R$. The monochromatic edges are those of $H-R$, those inside $R$ and those between $Z$ and $R$. Write $m_H(v)=\sum_{u\in N_H(v)}\mu_u$ for the mass of the neighborhood of $v$ in $H$ (not normalized by the total mass, unlike $d_G(v)$ in~\eqref{eq:ext:densities}). Every edge of $H$ with at least one end in $R$ is counted once in $\sum_{v\in R}\mu_vm_H(v)$ if it has one end in $R$ and twice if it lies inside $R$, so $e(H-R)=W-\sum_{v\in R}\mu_vm_H(v)+e(R)$. The edges between $Z$ and $R$ have weight $z\,\mu(R)$. Hence
\[
c(R)=W-\sum_{v\in R}\mu_v\bigl(m_H(v)-z\bigr)+2e(R).
\]
Every $A_i$ has four $A$-neighbors and the four $B$-neighbors $B_j$, $j\in i-\{0,1,3,4\}$, so $m_H(A_i)=4a+4b$; every $B_j$ has four $A$-neighbors and two $B$-neighbors, so $m_H(B_j)=4a+2b$. Writing $z=2(a+b)+d$, we have $a(4a+4b-z)=2a(a+b)-ad$ and $b(4a+2b-z)=2ab-bd$, hence
\begin{equation}\label{eq:k5c:cost}
c(R)=W+d\,\mu(R)-L(R),\qquad L(R)=2a(a+b)\,s+2ab\,h-2e(R).
\end{equation}
In this proof $z=2(a+b)$, so $d=0$, and since $W-2a(2a+3b)=10a^2+22ab+7b^2$ we must show that the largest saving $L(R)$ equals $2a(2a+3b)=4a^2+6ab$.

For $R=\{A_4,A_5,B_6\}$ we have $s=2$, $h=1$ and $e(R)=0$, since $A_4A_5$ is not an edge and the $A$-neighbors of $B_6$ have the indices $P_6=\{6,0,2,3\}$. So $L(R)=4a(a+b)+2ab=4a^2+6ab$.

Conversely, let $R$ maximize $L$, and among the maximizers have as few vertices as possible. For a vertex $v\in R$, removing $v$ from $R$ changes $L$ by $-\bigl(m_H(v)-z\bigr)\mu_v+2e(v,R\setminus\{v\})$, where $e(v,\cdot)$ is the weight of the edges from $v$. By the choice of $R$ this change is negative: otherwise $R\setminus\{v\}$ would be a maximizer with fewer vertices. (This also holds if $\mu_v=0$, and then it shows that $R$ contains no vertex of mass zero.) Here $m_H(A_i)-z=2(a+b)$ and $m_H(B_j)-z=2a$, and every edge of $H$ at an $A$-vertex has weight $a^2$ or $ab$. Hence:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item no $B_j\in R$ has an $A$-neighbor in $R$, since otherwise the change is at least $-2a\cdot b+2ab=0$;
\item no $A_i\in R$ has two $A$-neighbors in $R$, since otherwise the change is at least $-2(a+b)\cdot a+2\cdot2a^2=2a(a-b)\ge0$, as $a\ge2b\ge b$.
\end{enumerate}
Let $S$ be the set of indices of the $A$-vertices in $R$, so $s=\abs S$, and call two indices \emph{consecutive} if they differ by $\pm1$. Among the other $A$-vertices, only $A_{i\pm1}$ are not adjacent to $A_i$. So by~(ii), for every $i\in S$, at most one of the other $s-1$ elements of $S$ is not among $i\pm1$, that is, at least $s-2$ of them are among $i\pm1$. Thus $s-2\le2$ and $s\le4$. If $s=4$, every element of $S$ has both $i-1$ and $i+1$ in $S$, so $S$ is closed under adding $1$ and $S=\Z_7$, which is impossible. If $s=3$, every element of $S$ is consecutive to another element of $S$. In the cycle $0,1,\dots,6$, the subgraph induced by $S$ then has three vertices and minimum degree at least one, hence at least two edges, and two edges on three vertices form a path of length two. So $S=\{i,i+1,i+2\}$ for some $i$.

By~(i), every $B_j\in R$ satisfies $S\subseteq\Z_7\setminus P_j=j+\{2,5,6\}$. We use three facts about the seven translates $j+\{2,5,6\}$. Every index $i$ lies in exactly three of them, namely for $j\in i-\{2,5,6\}$. The only consecutive pair in $\{2,5,6\}$ is $\{5,6\}$ (the differences $5-2=3$ and $6-2=4\equiv-3$ are not $\pm1$), so a consecutive pair $\{i,i+1\}$ lies in $j+\{2,5,6\}$ only for $j=i-5$, that is, in exactly one translate. Finally, three consecutive indices would contain two different consecutive pairs, so no translate contains three consecutive indices.

\emph{Case 1: $S$ contains two consecutive indices.} Then $s\in\{2,3\}$. If $s=2$, then $S$ is a consecutive pair, which lies in exactly one translate, so $h\le1$. If $s=3$, then $S$ consists of three consecutive indices, which lie in no translate, so $h=0$. Thus $h\le3-s$. For $s=3$, $S=\{i,i+1,i+2\}$ and $A_iA_{i+2}$ is an edge, so $e(R)\ge(s-2)a^2$ in both cases. Hence $L(R)\le4a(a+b)+2ab=4a^2+6ab$ for $s=2$, and $L(R)\le6a(a+b)-2a^2=4a^2+6ab$ for $s=3$.

\emph{Case 2: otherwise.} Then $s\le2$, since $s\le3$ and for $s=3$ the set $S$ consists of consecutive indices. If $s=0$, then $h\le7$ and $L(R)\le14ab$. If $s\in\{1,2\}$, then $h\le3$, because for a fixed $i\in S$ every $B_j\in R$ satisfies $i\in j+\{2,5,6\}$, which holds for only three values of $j$; for $s=2$ the two indices are not consecutive, so the two $A$-vertices are adjacent and $e(R)\ge a^2$. Hence $L(R)\le2a(a+b)+6ab=2a^2+8ab$ for $s=1$ and $L(R)\le4a(a+b)+6ab-2a^2=2a^2+10ab$ for $s=2$. In all cases $L(R)\le2a\max\{7b,\ a+5b\}\le2a(2a+3b)$, because $7b\le2a+3b$ and $a+5b\le2a+3b$ follow from $a\ge2b$.

Therefore $\Dt[2](G(a,b,z))=W-2a(2a+3b)=10a^2+22ab+7b^2$. The second expression follows from $n=7(a+b)+z=9(a+b)$: indeed $\frac{17}{135}\cdot81(a+b)^2-\frac{(a-4b)^2}5=\frac{50a^2+110ab+35b^2}5$.
\end{proof}

\begin{theorem}\label{thm:k5:construction}
For every integer $k\ge1$ the graph $G(4k,k,10k)$ is $K_5$-free, has $n=45k$ vertices and $693k^2$ edges, and
\[
\Dt[2]\bigl(G(4k,k,10k)\bigr)=255k^2=\frac{17}{135}\,n^2=\Bigl(\frac18+\frac1{1080}\Bigr)n^2 .
\]
\end{theorem}

\begin{proof}
Lemma~\ref{lem:k5c:free} and Proposition~\ref{prop:k5c:family} with $a=4k$, $b=k$, $z=10k$. The template has $14$ edges among the $A$-vertices, $7$ among the $B$-vertices, $28$ between the two groups and $14$ at $Z$, so $G(a,b,z)$ has $14a^2+7b^2+28ab+7(a+b)z$ edges, which is $693k^2$.
\end{proof}

\begin{remark}[A smaller example]\label{rem:k5c:small}
Proposition~\ref{prop:k5c:family} with $(a,b)=(3,1)$ gives a $K_5$-free graph on $36$ vertices with $\Dt[2]=163>162=36^2/8$.
\end{remark}

\begin{remark}[Four classes and the proportions]\label{rem:k5c:four}
Let $a,b,z\ge0$ be arbitrary, and consider the partition of the template into
\[
X_1=\{A_0,A_1,A_2,B_2,B_3\},\quad X_2=\{A_3,A_4,B_1,B_4,B_5\},\quad X_3=\{A_5,A_6,B_0,B_6\},\quad\{Z\}.
\]
The template edges inside the classes are $A_0A_2$, $A_2B_2$, $A_0B_3$ in $X_1$, $A_4B_1$, $A_4B_4$ in $X_2$, and $A_6B_6$ in $X_3$, so the internal weights are $a^2+2ab$, $2ab$, $ab$ and $0$, of total $a^2+5ab$. For $R=X_1,X_2,X_3$ the triples $(s,h,e(R))$ are $(3,2,a^2+2ab)$, $(2,3,2ab)$ and $(2,2,ab)$, so $L(X_i)=4a^2+6ab$ in all three cases, and by~\eqref{eq:k5c:cost} the coloring with red side $X_i\cup\{Z\}$ has cost
\[
C_i=10a^2+22ab+7b^2+d\,\mu(X_i),\qquad d=z-2(a+b),
\]
where $\mu(X_1)=3a+2b$, $\mu(X_2)=2a+3b$ and $\mu(X_3)=2a+2b$.

\emph{The four-class distance.} Let $a\ge2b$ and $z=2(a+b)$, so $d=0$ and all three colorings are optimal by Proposition~\ref{prop:k5c:family}. The partition gives $\Dt[4](G(a,b,z))\le a^2+5ab$. Conversely, $e(G(a,b,z))=14a^2+28ab+7b^2+7(a+b)z=28a^2+56ab+21b^2$, and Lemma~\ref{lem:part:group}(a) with $t=4$, applied to an optimal $4$-partition, gives $\Dt[2]\le\frac13e+\frac23\Dt[4]$, so
\[
\Dt[4]\ge\tfrac12\bigl(3\Dt[2]-e\bigr)=\tfrac12\bigl(30a^2+66ab+21b^2-28a^2-56ab-21b^2\bigr)=a^2+5ab .
\]
Hence $\Dt[4](G(a,b,2(a+b)))=a^2+5ab$. For $G_{45}=G(4,1,10)$ this gives $\Dt[4](G_{45})=36$, while $\Def[4](G_{45})=\frac38\cdot45^2-693=\frac{531}8$. Thus $\Dt[4]/\Def[4]=\frac{32}{59}>\frac12$, while by Corollary~\ref{cor:part:threshold} every graph of clique number at most four with $\Dt[4]\le\frac12\Def[4]$ satisfies $\Dt[2]\le\frac18n^2$. The example lies just beyond this threshold.

\emph{The proportions.} Now let $a,b,z$ be arbitrary with $n=7(a+b)+z>0$, and put $u=a-4b$, so that $n=9(a+b)+d$. Expanding $1377(a+b)^2-27(a-4b)^2$ gives $135(10a^2+22ab+7b^2)=17\cdot81(a+b)^2-27u^2$ for arbitrary $a,b$. Since $\Dt[2]\le\frac13(C_1+2C_3)$ and $C_1+2C_3=3(10a^2+22ab+7b^2)+(7a+6b)d$,
\begin{align*}
17n^2-135\,\Dt[2]\ge17n^2-45(C_1+2C_3)&=27u^2+\bigl(306(a+b)-45(7a+6b)\bigr)d+17d^2\\
&=27u^2-9ud+17d^2 ,
\end{align*}
and $4(27u^2-9ud+17d^2)=3(6u-d)^2+65d^2$. Hence $\Dt[2](G(a,b,z))\le\frac{17}{135}n^2$ for all $a,b,z$, with equality only if $u=d=0$, that is, $a=4b$ and $z=10b$; as $n=45b>0$, this means exactly the proportions $a:b:z=4:1:10$. (If $n=0$, all parameters vanish and equality holds trivially.)
\end{remark}
\section{Density bounds for \texorpdfstring{$K_5$}{K5}-free graphs}\label{sec:k5d}

\para{Outline of the proof.} The two main results, Theorems~\ref{thm:k5d:affine} and~\ref{thm:k5d:quadratic}, bound the density $f$ of the bipartite distance in terms of the edge density $p$ for weighted graphs of clique number at most four. Their proofs use steps of the common pattern of Section~\ref{sec:roadmap}, but no dense range: the density windows of the affine certificates cover all values of $p$ up to $\frac34$, and those of the quadratic certificates all $p>0.68$, the smaller values being covered by the affine bound. For the affine bound we take a counterexample whose masses form an extremal weighting for $f+0.085\,p$ (Lemma~\ref{lem:ext:reduction}). This gives a lower bound on all degrees and allows a residual part to be charged at the target value. Four certificates on seven positions then exclude every density window. Their cut rules use grouping parts with the constant $\qzero$ of~\eqref{eq:flags:q0}, and parts of clique number two and three, which are charged by Lemma~\ref{lem:k5d:small}. The quadratic bound uses the affine bound to charge parts of clique number four; it needs neither extremality nor a degree condition, and three further certificates cover the densities above $0.68$. The existence of the seven certificates is Finite calculation~\ref{lem:k5d:cert}; it is checked in exact arithmetic and is part of the formal proof (Remark~\ref{rem:k5d:lean}). Corollary~\ref{cor:k5d:fallback} records the upper bound on $\Dt[2]$ for $K_5$-free graphs that follows from the affine bound and a random cut. It is weaker than Theorem~\ref{thm:k5:upper}, which is proved independently of this section, but both its inputs are formally verified for natural-number masses.

The proofs for $K_7$ and $K_9$ (Sections~\ref{sec:k7} and~\ref{sec:k9}) color parts of the graph by an optimal cut, among them the common neighborhood of an edge of a $K_7$-free graph and the common neighborhood of a four-clique of a $K_9$-free graph. These neighborhoods are $K_5$-free. (The common neighborhood of an edge of a $K_9$-free graph is only $K_7$-free.) We need bounds for their cost in terms of their edge density: bounds that are close to the value $\frac14$ attained by the balanced complete $4$-partite graph when the density is close to the Tur\'an density $\frac34$, and that grow only slowly as the density drops. Throughout this section we use the ordered quantities $p$ and $f$ of~\eqref{eq:ext:densities}. The letters $\delta$, $A$, $Q$ and $b_r$ have the following local meanings. For a weighted graph $J$ of positive mass with $\omega(J)\le4$ we write
\[
\delta=\delta(J)=\tfrac34-p(J)\ \ge0
\]
(Lemma~\ref{lem:prelim:ms}). We also put
\begin{equation}\label{eq:k5d:AQ}
A(\delta)=0.250008+0.085\,\delta,\qquad Q(\delta)=0.25002+0.028\,\delta+1.02\,\delta^2 .
\end{equation}
Note that $A(\frac34-p)=0.313758-0.085\,p$.

\begin{theorem}\label{thm:k5d:affine}
Every weighted graph $J$ of positive mass with $\omega(J)\le4$ satisfies
\[
f(J)+0.085\,p(J)\le0.313758,\qquad\text{that is,}\qquad f(J)\le A(\delta).
\]
Equivalently, $\Dt[2](G)+0.085\,e(G)\le0.156879\,n^2$ for every $K_5$-free graph $G$ on $n$ vertices.
\end{theorem}

\begin{theorem}\label{thm:k5d:quadratic}
Every weighted graph $J$ of positive mass with $\omega(J)\le4$ satisfies $f(J)\le Q(\delta)$.
\end{theorem}

Neither bound implies the other: $Q(\delta)<A(\delta)$ holds precisely where $0.057\,\delta-1.02\,\delta^2-0.000012>0$, which fails at $\delta=0$ and at $\delta=\frac14$ but holds, for instance, at $\delta=0.01$. Section~\ref{sec:k7} uses both bounds, through the positive part of this difference (see~\eqref{eq:k7:P}). Together with the random cut, the affine bound also bounds the bipartite distance of $K_5$-free graphs. This bound is weaker than Theorem~\ref{thm:k5:upper}; we record it because its two inputs, the affine bound and the random-cut inequality~\eqref{eq:prelim:half}, are formally verified for natural-number masses (Remark~\ref{rem:k5d:lean}).

\begin{corollary}\label{cor:k5d:fallback}
Every weighted graph $G$ with $\omega(G)\le4$ satisfies $\Dt[2](G)\le\frac{17431}{130000}\abs{V(G)}^2$. In particular, every $K_5$-free graph on $n\ge1$ vertices satisfies $\Dt[2](G)\le\frac{17431}{130000}\,n^2<0.13409\,n^2$.
\end{corollary}

\begin{proof}
We may assume that $G$ has positive mass. By~\eqref{eq:prelim:half}, $p\ge2f$, so $0.085\,p\ge0.17\,f$, and Theorem~\ref{thm:k5d:affine} gives
\[
1.17\,f\le f+0.085\,p\le0.313758,\qquad\text{so}\qquad f\le\frac{0.313758}{1.17}=\frac{17431}{65000}.
\]
Therefore
\[
\Dt[2](G)=\tfrac f2\abs{V(G)}^2\le\tfrac{17431}{130000}\abs{V(G)}^2 .\qedhere
\]
\end{proof}

\subsection{Small clique numbers}
The cut rules of Section~\ref{sec:flags} charge parts of clique number two, three and five by the following constants.

\begin{lemma}\label{lem:k5d:small}
Let $r\in\{2,3,5\}$ and put $b_2=0.154$, $b_3=0.255$ and $b_5=0.332$. Every weighted graph $J$ with $\omega(J)\le r$ has a $2$-coloring of ordered cost at most $b_r\abs{V(J)}^2$, that is, $f(J)\le b_r$ if $J$ has positive mass.
\end{lemma}

\begin{proof}
We may assume that $J$ has positive mass; deleting the vertices of mass zero and scaling, we may assume that all masses are positive and the total mass is $1$, so that Section~\ref{sec:flags} applies with $k=r$. Let $i=\lfloor r/2\rfloor$ and $\chi=\frac{2i(r-i)}{r(r-1)}$, so that $\chi=1,\frac23,\frac35$ for $r=2,3,5$. Take the type with no roots, so that every vertex has the mask $\emptyset$, and the cut rule with the single part $\{\emptyset\}$, clique $C_\emptyset=\emptyset$, rank $r$ and the grouping rule with parameters $r$, $i$ and $q=\qzero$, which is allowed by~\eqref{eq:flags:q0}. By Definition~\ref{def:flags:Lcharge} its charge is $L_\Pi=c_r+d_rW_{jj'}$ with
\[
c_r=\qzero\,\chi\,\frac{r-1}r,\qquad d_r=1-(1+\qzero)\chi ,
\]
and Lemma~\ref{lem:flags:cut} gives $f\le c_r+d_rp$, where $p=p(J)$. In all three cases $d_r<0$. By~\eqref{eq:prelim:half}, $p\ge2f$, so $-d_rp\ge-2d_rf$ and
\[
(1-2d_r)f\le f-d_rp\le c_r,\qquad\text{that is,}\qquad f\le\frac{c_r}{1-2d_r}.
\]
These values are
\[
\frac{80177}{520708}=0.15397\ldots,\qquad \frac{80177}{315531}=0.25410\ldots,\qquad \frac{481062}{1452655}=0.33116\ldots
\]
for $r=2,3,5$, and they are smaller than $b_2$, $b_3$ and $b_5$, respectively.
\end{proof}

For $r=2,3$ the sharp constant $\frac45$ in place of $\qzero$ holds by Theorem~\ref{thm:sharp:main}; we do not use it. For $r=5$ the lemma is weaker than the bound $f\le\frac8{25}$ that follows from Theorem~\ref{thm:intro:A}, but it depends only on~\eqref{eq:flags:q0}.

\subsection{The finite calculations}
The two theorems are proved by seven certificates on seven positions in the sense of Section~\ref{sec:flags:cert}, with $k=4$. Their hypotheses are listed in Table~\ref{tab:k5d:specs}, whose rows we call (A1)--(A4) and (Q1)--(Q3). In each row the hypotheses on a weighted graph $G$ of total mass $1$ with $\omega(G)\le4$ are:
\begin{enumerate}[label=\textup{(H\arabic*)},leftmargin=*]
\item $\ell\le p(G)\le h$;
\item $d_G(v)\ge\gamma$ for every vertex $v$;
\item in the rows (A1)--(A4): the masses of $G$ form an extremal weighting of its underlying graph for $f+a\,p$, and the maximum is at least $b$; in the rows (Q1)--(Q3): every $2$-coloring of $G$ has cost at least $b-a\,p$.
\end{enumerate}
The certificates use squares (Lemma~\ref{lem:flags:gram}), the valid expressions of Lemma~\ref{lem:flags:basic}, and cut expressions $C_\Pi=L_\Pi+aW_{jj'}-b$ (Definition~\ref{def:flags:Lcharge}) for cut rules $\Pi$ (Definition~\ref{def:flags:charge}) with the following kinds of parts: one side, grouping of rank $r\in\{2,3\}$ with $q=\qzero$, affine with the charges $(b_r,0)$ of Lemma~\ref{lem:k5d:small} on parts of rank $r\in\{2,3\}$, and in addition
\begin{itemize}[leftmargin=*]
\item in all rows: the uniformly random coloring, that is, the rule with a single affine part of charge $(0,\frac12)$, whose cut expression is $(\frac12+a)W_{jj'}-b$;
\item in the rows (A1)--(A4): a residual part with charge $(b,-a)=(0.313758,-0.085)$;
\item in the rows (Q1)--(Q3): affine parts of rank $4$ with charge $(0.317512,-0.09)$.
\end{itemize}

\begin{table}[ht]\centering\small
\caption{The seven calculations for $K_5$-free graphs. The last two columns give the charge $c+d\,e$ of the residual part and of the parts of rank four, where $e=W_{jj'}$. In the rows (A1)--(A4), $\gamma=2b/(1+2a)$.}\label{tab:k5d:specs}
\begin{tabular}{@{}lllllll@{}}\toprule
row & $[\ell,h]$ & $a$ & $b$ & $\gamma$ & residual part & rank-$4$ parts\\\midrule
(A1) & $[0,\,0.67]$ & $0.085$ & $0.313758$ & $\frac{17431}{32500}$ & $0.313758-0.085\,e$ & --\\
(A2) & $[0.67,\,0.681]$ & $0.085$ & $0.313758$ & $\frac{17431}{32500}$ & $0.313758-0.085\,e$ & --\\
(A3) & $[0.681,\,0.69]$ & $0.085$ & $0.313758$ & $\frac{17431}{32500}$ & $0.313758-0.085\,e$ & --\\
(A4) & $[0.69,\,0.75]$ & $0.085$ & $0.313758$ & $\frac{17431}{32500}$ & $0.313758-0.085\,e$ & --\\\midrule
(Q1) & $[0.68,\,0.70]$ & $0.1164$ & $0.335448$ & $0$ & -- & $0.317512-0.09\,e$\\
(Q2) & $[0.70,\,0.72]$ & $0.1096$ & $0.330588$ & $0$ & -- & $0.317512-0.09\,e$\\
(Q3) & $[0.72,\,0.75]$ & $0.028$ & $0.27102$ & $0$ & -- & $0.317512-0.09\,e$\\\bottomrule
\end{tabular}
\end{table}

\begin{calculation}\label{lem:k5d:cert}
For each row of Table~\ref{tab:k5d:specs} there is a certificate on seven positions, built from the expressions just listed, whose coefficients $c_F(H)$ are negative for every $K_5$-free graph $H$ on seven vertices.
\end{calculation}

The certificates, their data format and the exact check are described in Appendix~\ref{app:cert:k7}.

\subsection{Proofs of the two theorems}
Both proofs use the following consequence of Finite calculation~\ref{lem:k5d:cert}. Let $G$ be a weighted graph of total mass $1$ with positive masses and $\omega(G)\le4$ that satisfies the hypotheses (H1)--(H3) of one of the rows. Every factor of the corresponding certificate is then valid for $G$. Squares are valid by Lemma~\ref{lem:flags:gram}; the Tur\'an, window and degree expressions by Lemma~\ref{lem:flags:basic}. For the cut expressions we use Corollary~\ref{cor:flags:cut}: part~(ii) in the rows (A1)--(A4), whose residual part has the charge $(b,-a)$, and part~(i) in the rows (Q1)--(Q3), which have no residual part. Its hypotheses on the charges of the other parts hold: the grouping parts use~\eqref{eq:flags:q0}, which holds by Theorem~\ref{thm:intro:C}; the affine parts of rank $2$ and $3$ use Lemma~\ref{lem:k5d:small}; the affine charge $(0,\frac12)$ of the random coloring is valid by~\eqref{eq:prelim:half}; and in the rows (Q1)--(Q3) the affine charge $(0.317512,-0.09)$ of the parts of rank four is valid by~\eqref{eq:k5d:A0} below, that is, once Theorem~\ref{thm:k5d:affine} is proved. Hence the certificate has nonnegative expectation, which contradicts Lemma~\ref{lem:flags:average}(c) and Finite calculation~\ref{lem:k5d:cert}. We conclude:
\begin{equation}\label{eq:k5d:none}
\parbox{0.86\textwidth}{no such $G$ satisfies the hypotheses of a row (A1)--(A4), and, if Theorem~\ref{thm:k5d:affine} holds, none satisfies the hypotheses of a row (Q1)--(Q3).}
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:k5d:affine}]
The two statements are equivalent. If the first holds and $G$ is a $K_5$-free graph on $n$ vertices, then for $n=0$ both sides of the second inequality vanish, and for $n\ge1$ the first statement with unit masses, $f=2\Dt[2](G)/n^2$ and $p=2e(G)/n^2$, gives the second after multiplication by $n^2/2$. Conversely, the second statement is the inequality $\Dt[2]+0.085\,e\le0.156879\abs V^2$, which is closed and invariant under scaling of $(\abs V^2,e,\Dt[2])$; so by Corollary~\ref{cor:prelim:transfer} with $s=4$ it holds for every weighted graph $J$ with $\omega(J)\le4$, and dividing by $\abs{V(J)}^2/2>0$ gives the first statement.

We prove the first statement. Suppose that $J$ violates it. By Lemma~\ref{lem:ext:reduction} with $t=4$ and $\alpha=0.085$ there is a weighted graph $G$ of total mass $1$ with positive masses and $\omega(G)\le4$, whose masses form an extremal weighting of its underlying graph for $f+0.085\,p$, with maximum $\beta>0.313758=b$. By Lemma~\ref{lem:ext:degree} with $\alpha=0.085$ every vertex satisfies
\[
d_G(v)\ge\frac{2\beta}{1.17}>\frac{2\cdot0.313758}{1.17}=\frac{17431}{32500}=\gamma .
\]
By Lemma~\ref{lem:prelim:ms}, $p(G)\le\frac34$, so $p(G)$ lies in the interval of one of the rows (A1)--(A4), and $G$ satisfies the hypotheses of that row. This contradicts~\eqref{eq:k5d:none}.
\end{proof}

In the second proof the masses are not optimized, so no degree condition and no residual part are available. Instead, the affine bound itself is used to charge every part of rank four. Since $p\le\frac34$, Theorem~\ref{thm:k5d:affine} gives, for every weighted graph $J$ with $\omega(J)\le4$ and positive mass,
\begin{equation}\label{eq:k5d:A0}
f(J)\le0.313758-0.085\,p(J)\le0.317512-0.09\,p(J)=0.250012+0.09\,\delta ,
\end{equation}
because the difference of the two right-hand sides is $0.003754-0.005\,p\ge0.000004$. Thus the charge $(0.317512,-0.09)$ is an affine charge for rank four in the sense of Definition~\ref{def:flags:charge}.

\begin{proof}[Proof of Theorem~\ref{thm:k5d:quadratic}]
\emph{Plan.} On each of four density windows we have an affine bound $f\le b-ap$: from~\eqref{eq:k5d:A0} for $p\le0.68$, and from the rows (Q1)--(Q3) above. A single identity for the difference between $Q$ and an affine function then shows that each of these lines lies below $Q$ on its window.

Let $J$ have positive mass and $\omega(J)\le4$; we may delete its vertices of mass zero and normalize the total mass to $1$. Write $p=p(J)$ and $\delta=\frac34-p\ge0$.

If $p\le0.68$, then $f(J)\le b-ap$ with $(a,b)=(0.09,0.317512)$ by~\eqref{eq:k5d:A0}. Otherwise $0.68<p\le0.75$, and $p$ lies in the interval $[\ell,h]$ of one of the rows (Q1)--(Q3), with parameters $a,b$. We claim that $f(J)\le b-a\,p$. If not, every $2$-coloring of $J$ has cost greater than $b-ap$, so $J$ satisfies the hypotheses of the row with $\gamma=0$ (these rows contain no degree expressions), which contradicts~\eqref{eq:k5d:none}.

It remains to show $b-ap\le Q(\frac34-p)$ on each of the four windows $[0,0.68]$, $[0.68,0.70]$, $[0.70,0.72]$ and $[0.72,0.75]$, with the corresponding $a,b$. Let $F(p)=Q(\frac34-p)-(b-ap)$. As $F$ is a quadratic polynomial in $p$ with leading coefficient $1.02$, for every point $v$
\[
F(p)=F(v)+F'(v)(p-v)+1.02\,(p-v)^2,\qquad F'(v)=a-0.028-2.04\bigl(\tfrac34-v\bigr).
\]
For each window we choose $v$ as follows:
\[
\begin{array}{lllll}
\text{window} & (a,b) & v & F'(v) & F(v)\\\hline
{}[0,0.68] & (0.09,\ 0.317512) & 0.68 & -0.0808 & 0.000666\\
{}[0.68,0.70] & (0.1164,\ 0.335448) & 0.70 & -0.0136 & 0.000002\\
{}[0.70,0.72] & (0.1096,\ 0.330588) & 0.71 & 0 & 0\\
{}[0.72,0.75] & (0.028,\ 0.27102) & 0.75 & 0 & 0
\end{array}
\]
For instance, in the first row $Q(0.07)=0.25002+0.00196+0.004998=0.256978$ and $0.317512-0.09\cdot0.68=0.256312$. In the first two rows $v$ is the right endpoint of the window and $F'(v)<0$, so $F'(v)(p-v)\ge0$ for $p\le v$; in the last two $F'(v)=0$. In every row $F(v)\ge0$, so the identity gives $F(p)\ge0$ on the window. Hence $f(J)\le b-ap\le Q(\delta)$.
\end{proof}

\begin{remark}[Computations and formal verification]\label{rem:k5d:lean}
The rows (A1)--(A4) and (Q1)--(Q3) correspond to the data files \texttt{rank4-01}, \dots, \texttt{rank4-04} and \texttt{quad-01}, \dots, \texttt{quad-03} of Appendix~\ref{app:cert:k7}. Theorems~\ref{thm:k5d:affine} and~\ref{thm:k5d:quadratic} and Lemma~\ref{lem:k5d:small} are formally verified for weighted graphs with natural-number masses, with the constants above, along the same order of deduction; see Section~\ref{sec:verification} and Appendix~\ref{app:lean}. The statements for real masses follow by Corollary~\ref{cor:prelim:transfer} (with $s=4$, or $s=r$ for Lemma~\ref{lem:k5d:small}), which is not part of the formal proof. For this, each statement is first written as a closed condition on $P=(m^2,e,\Dt[2])$, with $m=\abs{V}$, that is invariant under scaling and is trivial for $m=0$: the affine bound as $\Dt[2]+0.085\,e\le0.156879\,m^2$, Lemma~\ref{lem:k5d:small} as $2\Dt[2]\le b_rm^2$, and the quadratic bound, with $u=\frac34m^2-2e$, as
\[
2\Dt[2]\,m^2\le0.25002\,m^4+0.028\,m^2u+1.02\,u^2 ,
\]
whose two sides are homogeneous of degree two in $P$. For $m>0$, dividing by $m^4/4$ gives back $f\le Q(\delta)$, since $u/m^2=\delta$ and $2\Dt[2]/m^2=f$. The formal statements for natural-number masses include ordinary graphs (unit masses), which is the hypothesis of Corollary~\ref{cor:prelim:transfer}. The random-cut inequality~\eqref{eq:prelim:half} is also proved in the same Lean project, for natural-number masses; the two-line deduction of Corollary~\ref{cor:k5d:fallback} from it and the affine bound is not part of the formal proof.
\end{remark}
\section{An upper bound for \texorpdfstring{$K_5$}{K5}-free graphs}\label{sec:k5u}

\para{Outline of the proof.} This section proves the upper bound of Theorem~\ref{thm:intro:B}. The proof is a single application of the contradiction form of Section~\ref{sec:flags:cert}, on nine sampled positions. In terms of the common pattern of Section~\ref{sec:roadmap} it uses only steps~(3) and~(4): there is no extremal weighting, no degree condition and no dense range, and no bound on graphs of smaller clique number enters. Suppose that a weighted graph $G$ with $\omega(G)\le4$ has $f(G)\ge2\beta$, where $\beta=0.126792$ is the target constant. A uniformly random cut and the theorem of Motzkin and Straus place the edge density $p$ in $[\frac12,\frac34]$. Every $2$-coloring of $G$ then costs at least $2\beta$. So for every cut rule that sends each mask class of the roots to one side, the indicator that a fresh pair carries a monochromatic edge, minus $2\beta$, is a valid expression: its conditional mean is the ordered cost of the coloring minus $2\beta$. Together with flag squares, products of squares with such cut expressions, density windows and expressions whose means are concave quadratics in $p$, these expressions (Definition~\ref{def:k5u:terms}, Lemma~\ref{lem:k5u:valid}) have nonnegative expectation. Seven closed windows cover $[\frac12,\frac34]$, and for each of them an explicit nonnegative combination of these expressions has negative coefficients on every $K_5$-free graph on nine vertices (Finite calculation~\ref{calc:k5u:cert}). This is a contradiction. Since the finitely many coefficients depend affinely on the thresholds of the cut expressions, the same calculation with slightly smaller thresholds gives a uniform improvement, so the supremum is strictly smaller than $\beta$. The finite calculation is checked in exact integer arithmetic but is not formally verified (Remark~\ref{rem:k5u:check}).

In this section $\beta$ denotes the constant $\frac{15849}{125000}=0.126792$, and we apply Section~\ref{sec:flags} with $k=4$ and $N=9$ positions $0,\dots,8$. For the evaluation of certificates (Lemma~\ref{lem:k5u:valid}) we take positive masses of total mass $1$, and $p=p(G)$, $f=f(G)$ are the ordered densities of~\eqref{eq:ext:densities}, so that $f=2\Dt[2](G)$.

\begin{theorem}\label{thm:k5:upper}
There is $\varepsilon>0$ such that every weighted graph $G$ with $\omega(G)\le4$, with arbitrary nonnegative masses, satisfies
\[
\Dt[2](G)\le\Bigl(\frac{15849}{125000}-\varepsilon\Bigr)\abs{V(G)}^2 .
\]
In particular, every $K_5$-free graph $G$ on $n\ge1$ vertices satisfies $\Dt[2](G)<\frac{15849}{125000}\,n^2=0.126792\,n^2$, and the supremum of $\Dt[2](G)/n^2$ over these graphs is smaller than $0.126792$.
\end{theorem}

\subsection{The expressions}
For a type $\sigma$ with $s$ roots and a map $\rho$ from the subsets of $\{0,\dots,s-1\}$ to $\{1,2\}$, let $\Pi_\rho$ be the cut rule for $(\sigma,4)$ (Definition~\ref{def:flags:charge}) in which every mask forms a part of its own, with the empty clique, priority $0$, rank $4$ and the one-side coloring rule with $\pi_{\{I\}}=1$ if $\rho(I)=1$ and $\pi_{\{I\}}=0$ if $\rho(I)=2$. All conditions of Definition~\ref{def:flags:charge} hold. Given a realization of the roots, $\Pi_\rho$ colors every vertex $v$ of $G$, the roots included, by $\rho(I_x(v))$. By Definition~\ref{def:flags:Lcharge} its charge is
\[
L_{\Pi_\rho}=W_{jj'}\,\one\{\rho(I(j))=\rho(I(j'))\},
\]
the indicator that the fresh positions $j,j'$ carry an edge that $\rho$ makes monochromatic. (Two masks of the same part are equal, so they get the same color; for masks in different parts $\pi_P\pi_{P'}+(1-\pi_P)(1-\pi_{P'})$ is the indicator that $\rho$ gives them the same color.) Which subsets of the roots are taken as masks, the non-neighbors as in Definition~\ref{def:flags:sample} or the neighbors, does not matter, since one determines the other.

\begin{definition}\label{def:k5u:terms}
Let $\sigma$ be a type with $s\le7$ roots and let $[\ell,h]\subseteq[0,1]$ be an interval, the \emph{window}. The \emph{expressions} of type $\sigma$ for the window $[\ell,h]$ are the following rooted expressions. The fresh positions are chosen separately for each expression, and every expression uses at most nine positions, the roots included. In (E2)--(E4), $j$ and $j'$ are distinct fresh positions. In (E5), $j_1,\dots,j_4$ are four distinct fresh positions, so this case requires $s\le5$.
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=*]
\item \emph{Squares} $g^{(1)}g^{(2)}$, where $g$ is a rooted expression of type $\sigma$ on the roots and a block of fresh positions, and $g^{(1)},g^{(2)}$ are its evaluations on two disjoint blocks, as in Lemma~\ref{lem:flags:gram}.
\item \emph{Cut expressions} $C_{\rho,\tau}=L_{\Pi_\rho}-2\tau$ on the fresh positions $j,j'$, for a map $\rho$ as above and a \emph{threshold} $\tau$.
\item \emph{Localized cut expressions} $g^{(1)}g^{(2)}\,C_{\rho,\tau}$, where the two blocks of the square and the pair $j,j'$ are pairwise disjoint.
\item \emph{Window expressions} $W_{jj'}-\ell$ and $h-W_{jj'}$.
\item \emph{The quadratic expression} with real parameters $\lambda_1,\lambda_2$,
\[
V_{\lambda_1,\lambda_2}=(W_{j_1j_2}-\lambda_1)(\lambda_2-W_{j_3j_4})-\min\{q(\ell),q(h)\},\qquad q(y)=(y-\lambda_1)(\lambda_2-y).
\]
\end{enumerate}
A \emph{certificate} for the window $[\ell,h]$ is a finite sum $\Phi=\sum_iw_i\unl[\sigma_i]{S_i}$ with rational $w_i\ge0$, where each $S_i$ is an expression of type $\sigma_i$ for this window. Each expression is regarded as a function of the graph on the nine positions that ignores the positions it does not use (Section~\ref{sec:flags}).
\end{definition}

The window expressions~(E4) and the quadratic expression~(E5) use only fresh positions, and unlabeling adds the indicator of the type; their roots play no role in the conditional evaluation. A single certificate can be evaluated for several windows: only its constants $-\ell$, $h$ and $-\min\{q(\ell),q(h)\}$ change.

\begin{lemma}\label{lem:k5u:valid}
Let $G$ be a weighted graph of total mass $1$ with positive masses and $\omega(G)\le4$, and let $\tau_*$ be a real number with $f(G)\ge2\tau_*$. If $\ell\le p(G)\le h$, then every expression (E1)--(E5) for the window $[\ell,h]$ whose thresholds are at most $\tau_*$ is valid for $G$ (Definition~\ref{def:flags:valid}). Consequently, $\E \Phi(G[X])\ge0$ for every certificate $\Phi$ for $[\ell,h]$ whose thresholds are at most $\tau_*$.
\end{lemma}

\begin{proof}
Fix a realization $x$ of the type. Squares are valid by Lemma~\ref{lem:flags:gram} with $P=1$ and the $1\times1$ matrix $Q=(1)$. Every $2$-coloring of $G$ costs at least $f(G)\ge2\tau_*\ge2\tau$, so the cut expression $C_{\rho,\tau}=L_{\Pi_\rho}+0\cdot W_{jj'}-2\tau$ is valid by Corollary~\ref{cor:flags:cut}(i) with $a=0$ and $b=2\tau$; note that $\Pi_\rho$ has no residual part. A localized cut expression is valid by Lemma~\ref{lem:flags:gram}, applied with the valid expression $P=C_{\rho,\tau}$, which depends only on the roots and the block $\{j,j'\}$. The window expressions are valid by Lemma~\ref{lem:flags:basic}(b). For the quadratic expression, the two factors depend on the disjoint blocks $\{j_1,j_2\}$ and $\{j_3,j_4\}$, and $\phi^x(W_{j_1j_2})=\phi^x(W_{j_3j_4})=p$, so by Lemma~\ref{lem:flags:average}(b)
\[
\phi^x(V_{\lambda_1,\lambda_2})=(p-\lambda_1)(\lambda_2-p)-\min\{q(\ell),q(h)\}=q(p)-\min\{q(\ell),q(h)\}\ge0,
\]
because $q$ is a concave quadratic polynomial and $p\in[\ell,h]$. The last assertion follows from Lemma~\ref{lem:flags:average}(a): each term $w_i\unl[\sigma_i]{S_i}$ has expectation $w_i\,\E\bigl[\one_{\sigma_i}(G[X])\,\phi^{(X_0,\dots,X_{s_i-1})}(S_i)\bigr]\ge0$.
\end{proof}

No hypothesis on $\lambda_1,\lambda_2$ is needed; in particular $p$ need not lie in $[\lambda_1,\lambda_2]$, and $\min\{q(\ell),q(h)\}$ may be negative. The products in~(E1) and~(E3) need not be pointwise nonnegative; only their conditional expectations are.

\subsection{The finite calculation}
We use six certificates, called \emph{lower}, \emph{left}, \emph{middle}, \emph{right}, \emph{transition} and \emph{upper}. Each is a fixed list of terms: types, weights, square vectors, maps $\rho$, thresholds and quadratic parameters. For a certificate $\Psi$ and a window $[\ell,h]$ we write $\Psi^{[\ell,h]}$ for the certificate for $[\ell,h]$ that it defines. All thresholds of all six certificates are at most $\beta$: they equal $\beta$, except in \emph{middle}, where all thresholds equal $0.126762$. The types have at most seven roots. In the terms on at most eight positions, the squares have $0$, $2$, $4$ or $6$ roots, the cut expressions $5$ or $6$, the localized cut expressions $2$, $3$ or $4$, the window expressions $6$, and the quadratic expressions $4$ roots; the terms on nine positions are squares with $5$ or $7$ roots, and cut expressions and window expressions with $7$ roots. The certificates \emph{transition} and \emph{upper} have the same terms on at most eight positions and differ only in their terms on nine positions. The six certificates are contained in the directory \texttt{k5-upper/jan} of the certificate archive (Section~\ref{sec:verification}). Their file format differs from that of Appendix~\ref{app:encoding}: graph codes and masks use adjacency bits instead of missing-edge bits. It is described, together with the flag indices and scales, in the subsection ``Nine positions'' of the companion document \texttt{certificates.tex} of the archive.

\begin{table}[ht]\centering\small
\caption{The seven windows and the certificates used on them. Each certificate in a row is evaluated with the window of that row, in all its window and quadratic expressions.}\label{tab:k5u:rows}
\begin{tabular}{@{}cll@{}}\toprule
row & window $[\ell_i,h_i]$ & certificate $\Phi_i$\\\midrule
1 & $[0.5,\,0.64]$ & $\mathrm{lower}^{[\ell_1,h_1]}$\\
2 & $[0.64,\,0.65]$ & $\mathrm{left}^{[\ell_2,h_2]}$\\
3 & $[0.65,\,0.66]$ & $\mathrm{middle}^{[\ell_3,h_3]}$\\
4 & $[0.66,\,0.67]$ & $\mathrm{right}^{[\ell_4,h_4]}$\\
5 & $[0.67,\,0.6701]$ & $464\,\mathrm{right}^{[\ell_5,h_5]}+536\,\mathrm{transition}^{[\ell_5,h_5]}$\\
6 & $[0.6701,\,0.67025]$ & $425\,\mathrm{right}^{[\ell_6,h_6]}+575\,\mathrm{transition}^{[\ell_6,h_6]}$\\
7 & $[0.67025,\,0.75]$ & $\mathrm{upper}^{[\ell_7,h_7]}$\\\bottomrule
\end{tabular}
\end{table}

The windows are closed, consecutive and cover $[\frac12,\frac34]$. Recall that $\mathcal F_9(4)$ is the set of $K_5$-free graphs on nine vertices up to isomorphism, and $c_\Phi(H)$ is the average of a function $\Phi$ over the $9!$ labelings of $H$ (Section~\ref{sec:flags}).

\begin{calculation}\label{calc:k5u:cert}
For each row $i=1,\dots,7$ of Table~\ref{tab:k5u:rows},
\[
c_{\Phi_i}(H)<0\qquad\text{for every }H\in\mathcal F_9(4),
\]
a set of $245440$ graphs. The largest values of the integers $10^{26}\cdot9!\cdot c_{\Phi_i}(H)$ over $H\in\mathcal F_9(4)$ are listed in Table~\ref{tab:k5u:max}.
\end{calculation}

\begin{table}[ht]\centering\small
\caption{The maxima in Finite calculation~\ref{calc:k5u:cert}. In rows 5 and 6 the certificate is the combination of Table~\ref{tab:k5u:rows}, with the multipliers as given (they are not divided by their sum).}\label{tab:k5u:max}
\begin{tabular}{@{}cr@{}}\toprule
row & $\max_H 10^{26}\cdot9!\cdot c_{\Phi_i}(H)$\\\midrule
1 & $-1088549304066129502016$\\
2 & $-1086589965071798714880$\\
3 & $-19762366735845456451200$\\
4 & $-22934250113458061935872$\\
5 & $-28183968244892632734775296$\\
6 & $-13405678867277066203785600$\\
7 & $-844660927727204248320$\\\bottomrule
\end{tabular}
\end{table}

In rows 5 and 6 the combination is formed before the maximum over $H$ is taken. This matters: the certificate \emph{transition} alone has nonnegative coefficients on some graphs in both rows, and so does \emph{right} alone in row 6. This is legitimate, because the symmetrization $\Phi\mapsto c_\Phi$ is linear and the combination is again a certificate for the window of the row.

\subsection{Proof of Theorem~\ref{thm:k5:upper}}
\begin{proof}[Proof of Theorem~\ref{thm:k5:upper}]
\emph{Plan.} Lowering all thresholds by a small $\varepsilon$ keeps the coefficients of Finite calculation~\ref{calc:k5u:cert} negative. Then Lemma~\ref{lem:k5u:valid} and Lemma~\ref{lem:flags:average}(c) exclude every weighted graph with $f\ge2(\beta-\varepsilon)$.

For $\varepsilon\ge0$ and $i=1,\dots,7$ let $\Phi_i(\varepsilon)$ be the certificate obtained from $\Phi_i$ by replacing every threshold $\tau$ by $\tau-\varepsilon$, both in the cut expressions and in the localized cut expressions, and leaving all other data unchanged. Since $C_{\rho,\tau-\varepsilon}=C_{\rho,\tau}+2\varepsilon$, we have $\Phi_i(\varepsilon)=\Phi_i+2\varepsilon \Psi_i$, where $\Psi_i$ is obtained from $\Phi_i$ by replacing every cut expression by $1$, every localized cut expression $g^{(1)}g^{(2)}C_{\rho,\tau}$ by $g^{(1)}g^{(2)}$, and deleting all other terms. Hence $c_{\Phi_i(\varepsilon)}(H)=c_{\Phi_i}(H)+2\varepsilon\,c_{\Psi_i}(H)$ is an affine function of $\varepsilon$ for every $H$. By Finite calculation~\ref{calc:k5u:cert} it is negative at $\varepsilon=0$, and there are only finitely many pairs $(i,H)$. So there is $\varepsilon$ with $0<\varepsilon<\beta-\frac18$ such that $c_{\Phi_i(\varepsilon)}(H)<0$ for all $i$ and all $H\in\mathcal F_9(4)$. Fix such an $\varepsilon$ and put $\theta=\beta-\varepsilon$; all thresholds of all $\Phi_i(\varepsilon)$ are at most $\theta$.

Let $G$ be a weighted graph with $\omega(G)\le4$. If $\abs{V(G)}=0$, both sides of the claimed inequality vanish. Otherwise we delete the vertices of mass zero and normalize the total mass to $1$; this changes neither $f$ nor $p$. Suppose, for a contradiction, that $f(G)\ge2\theta$. By~\eqref{eq:prelim:half}, $f\le p/2$, so
\[
p\ge2f\ge4\theta>4\cdot\tfrac18=\tfrac12 .
\]
By Lemma~\ref{lem:prelim:ms}, $p\le\frac34$. Hence $p$ lies in the window $[\ell_i,h_i]$ of some row $i$ of Table~\ref{tab:k5u:rows}. Lemma~\ref{lem:k5u:valid} with $\tau_*=\theta$ gives $\E \Phi_i(\varepsilon)(G[X])\ge0$, whereas Lemma~\ref{lem:flags:average}(c) and $c_{\Phi_i(\varepsilon)}(H)<0$ for all $H\in\mathcal F_9(4)$ give $\E \Phi_i(\varepsilon)(G[X])<0$. This contradiction shows $f(G)<2\theta$, that is, $\Dt[2](G)=\frac f2\abs{V(G)}^2<(\beta-\varepsilon)\abs{V(G)}^2$ before normalization. With unit masses this gives the statements about $K_5$-free graphs on $n\ge1$ vertices.
\end{proof}

The value of $\varepsilon$ is not needed, and we do not state one. Taking $\varepsilon=0$ in the proof, the same argument directly gives $\Dt[2](G)<\beta\abs{V(G)}^2$ for every weighted graph of positive mass with $\omega(G)\le4$; only the uniform statement needs the perturbation. The window $[\frac12,\frac34]$ is used only through the two elementary facts above. Together with Theorem~\ref{thm:k5:construction}, the theorem gives
\[
\frac{17}{135}\le\sup\Bigl\{\frac{\Dt[2](G)}{n^2}:\ G\text{ is $K_5$-free},\ n=\abs{V(G)}\ge1\Bigr\}<\frac{15849}{125000},
\]
and the two constants differ by $\frac{2923}{3375000}<0.00087$. Section~\ref{sec:k5d} gives the weaker bound $\frac{17431}{130000}$ of Corollary~\ref{cor:k5d:fallback}. It follows from the affine bound of Theorem~\ref{thm:k5d:affine} and a random cut, both of which are formally verified for natural-number masses.

\begin{remark}[Verification]\label{rem:k5u:check}
Finite calculation~\ref{calc:k5u:cert} was checked by the program supplied with the certificates. It enumerates $\mathcal F_9(4)$ up to isomorphism and, for each of the nine pairs of a certificate and a window that occur in Table~\ref{tab:k5u:rows}, computes the integers $10^{26}\cdot9!\cdot c_{\Psi^{[\ell,h]}}(H)$ for all $H$ exactly, in $128$-bit integer arithmetic with compiler-inserted checks that abort on signed overflow. It checks that every threshold is at most $\beta$. A driver then forms the seven combinations of Table~\ref{tab:k5u:rows} with arbitrary-precision integers, checks that all their entries are negative, and checks that the windows are consecutive and cover $[\frac12,\frac34]$. We reran this check; its output agrees with Table~\ref{tab:k5u:max}. In an independent audit the number $245440$ of isomorphism classes was recounted with a different canonical form, and the scaled sums $10^{26}\cdot9!\cdot c_{\Phi_i}(H)$ at the maximizing graph reported for each row were recomputed directly from Definition~\ref{def:k5u:terms}, by summing over all $9!$ labelings in exact rational arithmetic; they agree with Table~\ref{tab:k5u:max}. This checks the seven maxima at five distinct graphs, not the signs at all $245440$ graphs. No optimization software and no floating-point arithmetic are involved. Theorem~\ref{thm:k5:upper} is not formally verified. The data formats, the enumeration and the scaling are described in the companion document of the certificate archive.
\end{remark}

\part{The cliques \texorpdfstring{$K_7$, $K_9$ and $K_{11}$}{K7, K9 and K11}}
\section{\texorpdfstring{$K_7$}{K7}-free graphs}\label{sec:k7}

For $t=6$ we have $\kap[6]=\frac16$, and Corollary~\ref{cor:part:threshold} does not apply: it would need a saving $\frac13$ (Table~\ref{tab:part:thresholds}). We therefore argue directly.

\begin{theorem}\label{thm:k7:main}
Every $K_7$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le\frac16n^2$, with equality if and only if $6\mid n$ and $G$ is the balanced complete $6$-partite graph $T_6(n)$. More generally, $\Dt[2](G)\le\frac16\abs{V(G)}^2$ for every weighted graph $G$ with $\omega(G)\le6$.
\end{theorem}

\para{Outline of the proof.} The proof follows the common pattern of Section~\ref{sec:roadmap}; the aim is $f\le\frac13$. (1) We fix the underlying graph of a counterexample and choose an extremal weighting for $f$ (Lemma~\ref{lem:ext:reduction}). Its vertices have degree at least $\frac23$ (Lemma~\ref{lem:ext:degree}), and a residual part may be charged only the target cost $\frac13$ per unit of squared mass: the excess of its actual cost is recovered from the cost of the whole coloring (Lemma~\ref{lem:ext:residual} and Corollary~\ref{cor:flags:cut}(ii)). (2) If the edge density satisfies $p\ge\frac{187}{225}$, the dense range is settled by Corollary~\ref{cor:dense:density}, which combines Lemma~\ref{lem:dense:main} with the conversion lemma. (3) The cut charges are cut rules on at most five roots, called plans (Definition~\ref{def:k7:plan}). Their parts are charged by groupings with the coefficient $\qzero$ of~\eqref{eq:flags:q0}, by the bounds for $K_5$-free graphs of Section~\ref{sec:k5d}, and by the residual charge. Some certificates also use joint cuts (Lemma~\ref{lem:k7:joint}), which let two cuts share the optimal cut of the common neighborhood of an edge and so exploit the quadratic $K_5$ bound of Theorem~\ref{thm:k5d:quadratic}. (4) Fifteen certificates on seven positions, one for each interval of densities in Table~\ref{tab:k7:cert}, show that an extremal weighting with $f\ge\frac13$ has $p>\frac{104}{125}$; with~(2) this forces $f=\frac13$ and $p=\frac56$ (Proposition~\ref{prop:k7:force}), so that $\Def[6]=0$, and Lemma~\ref{lem:ext:equality} turns this into the bound and the equality case. The existence of the certificates is a finite computation (Finite calculation~\ref{lem:k7:cert}, Appendix~\ref{app:cert:k7}). The statement for graphs, including the equality case, and its version for natural-number masses are also proved in Lean; the version for real masses follows from the latter by Corollary~\ref{cor:prelim:transfer} (Remark~\ref{rem:k7:lean}).

\para{Standing hypotheses and notation.} Until the proof of Theorem~\ref{thm:k7:main}, $G$ is a weighted graph of total mass $1$ with $\omega(G)\le6$, all of whose vertices have positive mass, and its masses form an extremal weighting of its underlying graph for $f$ (Section~\ref{sec:ext}, with $\alpha=0$) whose maximum $\beta=\beta(G)=f(G)$ satisfies $\beta\ge\frac13$. In particular every realization of a type consists of vertices of positive mass, every $2$-coloring of $G$ has ordered cost at least $\beta$, and every vertex $v$ satisfies $d(v)\ge2\beta\ge\frac23$ by Lemma~\ref{lem:ext:degree} with $\alpha=0$. We use the ordered densities $p=p(G)$, $f=f(G)$ and degrees $d(v)$ of~\eqref{eq:ext:densities}, and the ordered cost of a $2$-coloring from Section~\ref{sec:ext}; thus $f$ is the least ordered cost. For a set $U$ of vertices, $\abs U$ is its mass and $G[U]$ carries the restricted masses. As in Section~\ref{sec:k5d}, $\delta(J)=\frac34-p(J)$ for a weighted graph $J$ with $\omega(J)\le4$, and $A(\delta)$, $Q(\delta)$ are the functions of~\eqref{eq:k5d:AQ}. The letter $Y$ always denotes a common neighborhood of two roots.

\subsection{Rooted cuts}\label{sec:k7:cuts}
We use the sampling of Definition~\ref{def:flags:sample} on the seven positions $0,\dots,6$, with $k=6$. For a type $\sigma$ and a realization $x$ of $\sigma$, the mask $I(v)=I_x(v)$ of a vertex $v$ is the set of roots that are equal or nonadjacent to $v$. For a mask $I$ let $M_I$ be the indicator that a fresh position has mask $I$, and let $d_i=W_{ij}$ be the indicator that a fresh position $j$ is adjacent to the root $i$; given the roots, $d_i$ evaluates to $d(x_i)$. For two fresh positions $j\ne j'$ we abbreviate their adjacency indicator $W_{jj'}$ to $W$; which positions are meant will be clear from the context. A \emph{pair expression} is a rooted expression on two fresh positions that depends only on their masks $I,J$ and on $W$. Its conditional evaluation at $x$ is
\[
\sum_{u,v\in V(G)}\mu_u\mu_v\,P\bigl(I(u),I(v),\one[uv\in E(G)]\bigr),
\]
the sum running over ordered pairs, including $u=v$.

The cut rules that we use are the cut rules of Definition~\ref{def:flags:charge} for $k=6$ with the following kinds of parts. For $2\le r\le6$ and $0\le j\le r$ put
\[
\chi_{r,j}=\frac{2j(r-j)}{r(r-1)} ,
\]
which is the quantity $\chi$ of Definition~\ref{def:flags:charge} for the grouping parameters $r$ and $i=j$.

\begin{definition}\label{def:k7:plan}
Let $\sigma$ be a type with $\abs\sigma\le5$ roots, and let $\rho\ge\frac13$. A \emph{plan} for $\sigma$ is a cut rule $\Pi$ for $(\sigma,6)$ whose parts, numbered $\mathcal P_0,\mathcal P_1,\dots$, each have one of the rules of Table~\ref{tab:k7:plan}, with the rank, probability and charge listed there; only $\mathcal P_0$ may have the residual rule. Its cut expression (Definition~\ref{def:flags:Lcharge}) with $a=0$ and $b=\frac13$ is denoted $\mathcal C(\Pi)=L_\Pi-\frac13$.
\end{definition}

\begin{table}[ht]\centering\small
\caption{The rules of the parts of a plan. The charge $(c_P,d_P)$ is that of Definition~\ref{def:flags:charge}; by Definition~\ref{def:flags:Lcharge}, on a compatible pair of fresh positions in the part it contributes $c_P+d_PW$.}\label{tab:k7:plan}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}\toprule
rule & rank & probability & charge $(c_P,d_P)$\\\midrule
fixed color $\epsilon\in\{0,1\}$ & $6$ & $\epsilon$ & $(0,1)$\\
grouping $(r,j)$, $2\le r\le6$, $0\le j\le r$ & $r$ & $j/r$ & $\bigl(\qzero\chi_{r,j}\frac{r-1}r,\ 1-(1+\qzero)\chi_{r,j}\bigr)$\\
small $r\in\{2,3,5\}$ & $r$ & $\frac12$ & $(b_r,0)$\\
affine & $4$ & $\frac12$ & $(0.313758,\,-0.085)$\\
residual & $6$ & $\frac12$ & $(\rho,0)$\\\bottomrule
\end{tabular}
\end{table}

In the terms of Definition~\ref{def:flags:charge}, fixed colors are one-side parts, the grouping rules are grouping parts with $q=\qzero$, the small and affine rules are affine parts, and the residual rule is the residual part. The constants $b_2=0.154$, $b_3=0.255$ and $b_5=0.332$ are those of Lemma~\ref{lem:k5d:small}, which shows that the small charges are valid affine charges; the affine charge is valid by Theorem~\ref{thm:k5d:affine}, and the grouping parts use~\eqref{eq:flags:q0}. Two masks of the same part are compatible in the sense of Definition~\ref{def:flags:charge} if the vertex of lower or equal priority is adjacent to every root in the clique of the other; at equal priorities both of these avoidance conditions are required. A pair of equal masks is always compatible.

Under the standing hypotheses, the cut expression $\mathcal C(\Pi)$ of every plan $\Pi$ is valid, and more precisely $\phi^x(\mathcal C(\Pi))\ge(\beta-\frac13)(1-z_x^2)\ge0$ for every realization $x$, where $z_x$ is the mass of the residual part ($z_x=0$ if there is none). This is Corollary~\ref{cor:flags:cut}(ii) with $a=0$ and $b=\frac13$: the masses form an extremal weighting for $f$ with maximum $\beta\ge b$, the residual charge is $(\rho,0)=(\rho,-a)$ with $\rho\ge b$, and the excess of the maximum over $b$ is $\beta-\frac13$.

\subsection{Two cuts sharing a common neighborhood}
Consider a type on three roots in which the roots $1$ and $2$ are adjacent, and a realization $x=(x_0,x_1,x_2)$ of it. The common neighborhood $Y=N(x_1)\cap N(x_2)$ consists of the vertices with mask $\emptyset$ or $\{0\}$. Its mass $\eta=\abs Y$ is positive: since $N(x_1)\cup N(x_2)$ has mass at most $1$,
\[
\eta\ge d(x_1)+d(x_2)-1\ge\tfrac23+\tfrac23-1=\tfrac13 .
\]
By Lemma~\ref{lem:flags:clique} with the clique $\{1,2\}$, $\omega(G[Y])\le4$, so $\delta_Y=\delta(G[Y])=\frac34-p(G[Y])\ge0$ by Lemma~\ref{lem:prelim:ms}. A plan pays for $Y$ with the affine bound $f(G[Y])\le A(\delta_Y)$ of Theorem~\ref{thm:k5d:affine}. Theorem~\ref{thm:k5d:quadratic} gives the alternative $f(G[Y])\le Q(\delta_Y)$, which is better exactly when
\begin{equation}\label{eq:k7:P}
P(\delta)=A(\delta)-Q(\delta)=0.057\,\delta-1.02\,\delta^2-0.000012
\end{equation}
is positive at $\delta=\delta_Y$. This improvement depends on the density of $Y$, which varies with the roots. The next lemma uses it without dividing by the mass of $Y$. Put
\[
S=\eta^2\max\{0,P(\delta_Y)\}.
\]

In flag terms, let $y=M_\emptyset+M_{\{0\}}$ be the indicator that a fresh position lies in $Y$, and let $B=y\,y'$ and $Z=y\,y'\,(\frac34-W)$ be pair expressions, where $y,y'$ refer to the two fresh positions. Given the roots, $y$ evaluates to $\eta$, $B$ to $\eta^2$, and $Z$ to $\frac34\eta^2-\eta^2p(G[Y])=\eta^2\delta_Y$. For $\tau\ge0$ let
\begin{equation}\label{eq:k7:H}
H_\tau=\tau Z+B\max\Bigl\{0,\ \frac{(0.057-\tau)^2}{4.08}-0.000012\Bigr\},
\end{equation}
a pair expression. Finally let $R$ be the expression on four fresh positions given by the product of $Z$ on the first two of them and $0.057\,B-1.02\,Z$ on the last two, minus $0.000012$ times the product of $B$ on the first two and $B$ on the last two. By Lemma~\ref{lem:flags:average}(b), given the roots $R$ evaluates to $\eta^2\delta_Y\cdot(0.057\,\eta^2-1.02\,\eta^2\delta_Y)-0.000012\,\eta^4=\eta^4P(\delta_Y)$.

We call a \emph{shared cut} either a pair expression $H_\tau$ with $\tau\ge0$, or the cut expression $\mathcal C(\Pi)$ of a plan $\Pi$ for this type with the following parts: the masks $\emptyset,\{0\}$ of $Y$ form one part, with the affine rule and the clique $C_I=\{1,2\}$; every other mask has the clique $C_I=\emptyset$ and lies in one of two parts with the fixed colors $1$ and $0$. (The ranks are admissible: $4=6-\abs{\{1,2\}}$ and $6=6-\abs\emptyset$.)

\begin{lemma}\label{lem:k7:joint}
Under the standing hypotheses, fix a realization $x$ of a type on three roots in which the roots $1$ and $2$ are adjacent, and let $\mathcal C_1,\mathcal C_2$ be shared cuts. For every rooted expression $\Phi$ on one fresh position, every rational $\lambda$ and every rational $\vartheta>0$, the expression
\begin{equation}\label{eq:k7:J}
\mathcal J=(1+\vartheta)\,\mathcal C_1\,\Phi\,\Phi'+\Bigl(1+\frac1\vartheta\Bigr)\mathcal C_2\,(\lambda y-\Phi)(\lambda y-\Phi)'-\lambda^2R
\end{equation}
on four fresh positions satisfies $\phi^x(\mathcal J)\ge0$. Here $\mathcal C_1,\mathcal C_2$ use the first two fresh positions, the primed and unprimed factors use the third and fourth, and $R$ uses all four.
\end{lemma}

\begin{proof}
\emph{Plan.} We show that every shared cut has conditional value at least the common saving $S$, and then complete a square.

First let $\mathcal C=\mathcal C(\Pi)$ for a plan $\Pi$ as in the definition of shared cuts. All masks of $Y$ have the clique $\{1,2\}$, which they avoid, so every pair inside $Y$ is compatible, and $\Pi$ has no residual part. The coloring in the proof of Lemma~\ref{lem:flags:cut} fixes the colors outside $Y$ and orients an optimal cut of $G[Y]$ by a fair coin. The conditional value of $L_\Pi$ counts $\eta^2(0.313758-0.085\,p(G[Y]))=\eta^2A(\delta_Y)$ for the pairs inside $Y$. The actual ordered cost inside $Y$ is $f(G[Y])\eta^2\le\eta^2\min\{A(\delta_Y),Q(\delta_Y)\}=\eta^2A(\delta_Y)-S$, by Theorems~\ref{thm:k5d:affine} and~\ref{thm:k5d:quadratic} applied to the $K_5$-free graph $G[Y]$ of positive mass $\eta$. All other pairs are charged exactly: a pair inside a part with a fixed color is charged $W$ and is monochromatic, and a pair in two different parts is charged $W$ times the probability that its ends receive the same color. So the expected cost is at most $\phi^x(L_\Pi)-S$. It is also at least $\beta\ge\frac13$, since every coloring costs at least $\beta$. Hence $\phi^x(\mathcal C(\Pi))\ge S$.

The conditional value of $H_\tau$ is $\eta^2\bigl(\tau\delta_Y+\max\{0,(0.057-\tau)^2/4.08-0.000012\}\bigr)$. It is nonnegative, because $\delta_Y\ge0$. Completing the square, $(0.057-\tau)\delta-1.02\delta^2\le(0.057-\tau)^2/4.08$, that is, $0.057\delta-1.02\delta^2\le\tau\delta+(0.057-\tau)^2/4.08$, so it is also at least $\eta^2P(\delta_Y)$. Hence it is at least $S$.

Now let $c_1,c_2\ge S$ be the conditional values of $\mathcal C_1,\mathcal C_2$, let $\psi$ be the conditional value of $\Phi$, and put $w=\lambda\eta$. Fresh positions are independent given the roots (Lemma~\ref{lem:flags:average}(b)), so $\mathcal J$ evaluates to
\[
(1+\vartheta)c_1\psi^2+\Bigl(1+\frac1\vartheta\Bigr)c_2(w-\psi)^2-\lambda^2\eta^4P(\delta_Y).
\]
Since $\eta^4P(\delta_Y)\le\eta^4\max\{0,P(\delta_Y)\}=\eta^2S$ and $\lambda^2\eta^2=w^2$, this is at least
\[
S\Bigl((1+\vartheta)\psi^2+\Bigl(1+\frac1\vartheta\Bigr)(w-\psi)^2-w^2\Bigr)=\frac S\vartheta\bigl((1+\vartheta)\psi-w\bigr)^2\ge0 .\qedhere
\]
\end{proof}

The factor $\eta^4$ in $R$ is what makes it an expression in flags: if $Z'$ is a copy of $Z$ on two further fresh positions, then $\phi^x(ZZ')=\phi^x(Z)^2=\eta^4\delta_Y^2$, whereas $\eta^2\delta_Y^2$ would need a division by $\eta^2$. The first two terms of~\eqref{eq:k7:J} split $\lambda y$ between two cuts, and the certificate can choose the split. For fixed $\vartheta$ the expression is a quadratic form in the coefficients of $\Phi$ and $\lambda$, so it can be written with a Gram matrix, just like a flag square. The certificates use $\mathcal C_1=\mathcal C(\Pi)$ for one fixed plan and five choices of $\mathcal C_2$, namely $H_0$, $H_{0.04275}$ and three further shared cuts $\mathcal C^{(5)},\mathcal C^{(6)},\mathcal C^{(7)}$, listed in Appendix~\ref{app:cert:k7}.

\subsection{The certificates}
For an interval $[\ell,h]$ let $g_0=W-\ell$ and $g_1=h-W$ be pair expressions. Given any roots they evaluate to $p-\ell$ and $h-p$. The \emph{generators} for $[\ell,h]$ and a constant $\rho\ge\frac13$ are the following functions on graphs on the positions $0,\dots,6$.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=*]
\item $\unl{F}$, where $\sigma$ is a type on at most six roots and $F$ is a product, on disjoint blocks of fresh positions, of a square $\Phi\Phi'$ as in Lemma~\ref{lem:flags:gram} (possibly trivial) and of factors of the following kinds: the Tur\'an expressions $T_{C,w}$ of Lemma~\ref{lem:flags:basic}(a) with $k=6$; $g_0$ and $g_1$; $d_i-\frac23$ for a root $i$; $\frac12W-\frac13$; the cut expressions $\mathcal C(\Pi)$ of plans $\Pi$ with the residual constant $\rho$; and, if $\sigma$ has three roots of which $1$ and $2$ are adjacent, the expressions $\mathcal J$ of~\eqref{eq:k7:J}.
\item $g_0g_1\unl[K_1]{(5d_0-4)(5d_0-4)'}$, where $K_1$ is the type with one root, the two factors $5d_0-4$ use two fresh positions, and $g_0$, $g_1$ use two further pairs of fresh positions.
\end{enumerate}
In~(G1), a square with a Gram matrix is a sum of such generators: if $g_1,\dots,g_m$ are $\sigma$-flags and $R$ is a rational matrix with $m$ columns and rows $r_i$, then $R^{\mathsf T}R=\sum_ir_i^{\mathsf T}r_i$, so $\sum_{a,b}(R^{\mathsf T}R)_{ab}\,g_ag_b'=\sum_i\Phi_i\Phi_i'$ with $\Phi_i=\sum_aR_{ia}g_a$. Appendix~\ref{app:cert:k7} (Table~\ref{tab:ck7:rows}) lists the products that the certificates actually use and the positions of their factors.

\begin{lemma}\label{lem:k7:gen}
Under the standing hypotheses, if moreover $\ell\le p\le h$, then every generator for $[\ell,h]$ and $\rho$ has nonnegative expectation.
\end{lemma}

\begin{proof}
For (G1), by Lemma~\ref{lem:flags:gram} it suffices to show that the factors other than the square are valid (Definition~\ref{def:flags:valid}). The expressions $g_0,g_1$, $d_i-\frac23$ and $T_{C,w}$ are valid by Lemma~\ref{lem:flags:basic}(b), (c) and~(a), using $\ell\le p\le h$ and $d(v)\ge2\beta\ge\frac23$. For $\mathcal C(\Pi)$ validity is Corollary~\ref{cor:flags:cut}(ii), as shown after Table~\ref{tab:k7:plan}, and for $\mathcal J$ it is Lemma~\ref{lem:k7:joint}. The expression $\frac12W-\frac13$ evaluates to $\frac p2-\frac13\ge f-\frac13\ge0$ by~\eqref{eq:prelim:half}. Finally, the generator (G2) has no roots, and by Lemma~\ref{lem:flags:average}(a) and~(b) its expectation is $(p-\ell)(h-p)\,\E_x\bigl(5d(x)-4\bigr)^2\ge0$.
\end{proof}

A \emph{certificate} for an interval $[\ell,h]$ and a constant $\rho\ge\frac13$ is a finite combination $F$ of generators with these parameters and nonnegative rational multipliers. For a labeled graph $H$ on the positions $0,\dots,6$, let $\bar F(H)=c_F(H)$ be the average of $F$ over the $7!$ relabelings of $H$ (Section~\ref{sec:flags}).

\begin{calculation}\label{lem:k7:cert}
For each row of Table~\ref{tab:k7:cert} there is a certificate $F$ with the given parameters such that $\bar F(H)<0$ for every labeled graph $H$ on seven positions with $\omega(H)\le6$.
\end{calculation}

\begin{table}[ht]\centering\small
\caption{The fifteen rank-six certificates, with their intervals for $p$ and residual charges $\rho$. The intervals cover $[0,\frac{104}{125}]$; certificates $12$ and $13$ overlap on $[0.823,0.825]$.}\label{tab:k7:cert}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}\toprule
certificates & consecutive endpoints of the intervals & $\rho$\\\midrule
$1$ & $0,\ 0.76565$ & $0.335$\\
$2$--$5$ & $0.76565,\ 0.78,\ 0.79,\ 0.794,\ 0.797$ & $0.33344$\\
$6$--$9$ & $0.797,\ 0.8,\ 0.803,\ 0.806,\ 0.81$ & $\frac13$\\
$10$--$12$ & $0.81,\ 0.812,\ 0.815,\ 0.825$ & $0.33344$\\
$13$--$15$ & $0.823,\ 0.827,\ 0.83,\ 0.832$ & $0.33344$\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}
The certificates, and the exact check that proves the inequality (it rounds subtotals of rows upward, which only strengthens it), are described in Appendix~\ref{app:cert:k7}. Rows with a factor $d_i-\frac23$ and joint rows occur only in certificates $6$--$9$; the generator~(G2), which also involves degrees, occurs in every certificate except the first.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:k7:main}}

\begin{proposition}\label{prop:k7:force}
Let $G$ be a $K_7$-free weighted graph of total mass $1$ with positive masses that form an extremal weighting for $f$. If $f(G)\ge\frac13$, then $f(G)=\frac13$ and $p(G)=\frac56$.
\end{proposition}

\begin{proof}
Then $G$ satisfies the standing hypotheses. Suppose first that $p\le\frac{104}{125}$. By Table~\ref{tab:k7:cert} some row has $\ell\le p\le h$; let $F$ be its certificate. By Lemma~\ref{lem:k7:gen}, $\E F(G[X])\ge0$. On the other hand, $\E F(G[X])<0$ by Finite calculation~\ref{lem:k7:cert} and Lemma~\ref{lem:flags:average}(c), as in Section~\ref{sec:flags:cert}. This is a contradiction, so
\[
p>\tfrac{104}{125}>\tfrac{187}{225}=\tfrac56-\tfrac2{25\cdot6^2},
\]
the difference of the two fractions being $\frac1{1125}$. Corollary~\ref{cor:dense:density} with $t=6$ and $c_6=\frac1{16}$ now gives
\[
\tfrac13\le\beta=f(G)\le\tfrac13-\tfrac1{16}\bigl(\tfrac56-p\bigr)\le\tfrac13 ,
\]
since $p\le\frac56$ by Lemma~\ref{lem:prelim:ms}. Hence equality holds throughout: $f(G)=\beta=\frac13$ and $p=\frac56$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k7:main}]
We verify the hypothesis of Lemma~\ref{lem:ext:equality} with $t=6$, where $2\kap[6]=\frac13$. Let $G$ be a weighted graph of total mass $1$ with positive masses and $\omega(G)\le6$, whose masses form an extremal weighting of its underlying graph for $f$, and suppose that $f(G)\ge\frac13$. Then Proposition~\ref{prop:k7:force} gives $p(G)=\frac56$. Since the total mass is $1$,
\[
\Def[6](G)=\tfrac5{12}-e(G)=\tfrac12\bigl(\tfrac56-p(G)\bigr)=0 .
\]
So the hypothesis holds. Part~(a) of Lemma~\ref{lem:ext:equality} is the weighted statement $\Dt[2](J)\le\frac16\abs{V(J)}^2$ for $\omega(J)\le6$; with unit masses it gives $\Dt[2](G)\le\frac16n^2$ for $K_7$-free graphs $G$ on $n$ vertices. Part~(c) is the equality statement: $\Dt[2](G)=\frac16n^2$ if and only if $6\mid n$ and $G=T_6(n)$.
\end{proof}

The extremal weighting enters only through the degree bound $d(v)\ge2\beta$, through Corollary~\ref{cor:flags:cut}(ii) for the cut expressions of plans, and through the lower bound $\beta$ on the cost of every coloring in Lemma~\ref{lem:k7:joint}. The equality case is reduced to extremal weightings by Lemma~\ref{lem:ext:equality}(b), which uses the weighted bound to see that the uniform masses of an extremal graph form an extremal weighting.

\begin{remark}[Formal verification]\label{rem:k7:lean}
Theorem~\ref{thm:k7:main} for graphs, including the equality case, is proved in Lean, together with the inequality for weighted graphs with natural-number masses; Section~\ref{sec:verification} and Appendix~\ref{app:lean} give the precise statements. The inequality for real masses follows from the latter by Corollary~\ref{cor:prelim:transfer}, which is not part of the formal proof. The formal proof evaluates the same fifteen certificates and the seven certificates of Section~\ref{sec:k5d}, with the upward rounding of Appendix~\ref{app:cert:k7}. It differs from the argument above in three ways: it replaces the extremal weighting by a counterexample with integer masses of least total mass; it obtains the degree condition at equality by first doubling the masses; and in the range $p\ge\frac{104}{125}$ it uses an elementary argument different from Lemma~\ref{lem:dense:main}.
\end{remark}
\newcommand{\kNq}{q_6^{+}}

\section{\texorpdfstring{$K_9$}{K9}-free graphs}\label{sec:k9}

\begin{theorem}\label{thm:k9:main}
Every $K_9$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le\frac3{16}n^2$, with equality if and only if $8\mid n$ and $G$ is the balanced complete $8$-partite graph $T_8(n)$. More generally, $\Dt[2](G)\le\frac3{16}\abs{V(G)}^2$ for every weighted graph $G$ with $\omega(G)\le8$.
\end{theorem}

Since $\kap[8]=\frac3{16}$, the balanced complete $8$-partite graph attains the bound when $8\mid n$ (Lemma~\ref{lem:part:turan}).

\para{Outline of the proof.} The proof follows the common pattern of Section~\ref{sec:roadmap} and has the same structure as the proof for $K_7$ in Section~\ref{sec:k7}. First, a counterexample is replaced by an extremal weighting (Lemma~\ref{lem:ext:reduction}), in which every vertex has degree at least $\frac34$; by Lemma~\ref{lem:ext:equality}, the bound and the equality case follow once every such weighting with $f\ge\frac38$ has Tur\'an deficit zero, and Proposition~\ref{prop:k9:flag} reduces this to the dense range (Section~\ref{sec:k9:reduction}). Second, if the edge density exceeds $0.874$, Corollary~\ref{cor:dense:density} finishes the proof directly. Third, for smaller densities we use cut charges rooted at an edge or at a copy of $K_4$ (Section~\ref{sec:k9:cuts}). The common neighborhood of the roots is cut using the bounds for $K_7$-free and $K_5$-free graphs (Theorems~\ref{thm:k7:main} and~\ref{thm:k5d:affine}), vertices that miss both halves of the root clique are placed on their cheaper side, and the resulting gain is bounded from below by moments of an imbalance (Lemmas~\ref{lem:k9:two} and~\ref{lem:k9:four}). Further cut charges and the usual valid expressions of Section~\ref{sec:flags} are collected in Lemma~\ref{lem:k9:valid}. Finally, three flag algebra certificates on seven vertices, one for each of three intervals of the edge density, combine these inequalities into a contradiction (Finite calculation~\ref{lem:k9:cert}). The certificates are checked in exact rational arithmetic (Appendix~\ref{app:cert:k9}); an independent formal proof is described in Remark~\ref{rem:k9:lean}.

\subsection{Reduction to a statement about weighted graphs}\label{sec:k9:reduction}

Throughout this section a weighted graph (Definition~\ref{def:prelim:weighted}) has total mass $1$, unless said otherwise. Put $W_{xy}=1$ if $xy\in E(G)$ and $W_{xy}=0$ otherwise; in particular $W_{xx}=0$. Letters such as $x,y,z,v$ denote independent random vertices, each with law $\mu$; distinct letters may take the same value. The ordered densities $p$, $f$ and the degree $d(x)=d_G(x)$ of~\eqref{eq:ext:densities} are then
\[
p=\E\,W_{xy},\qquad d(x)=\E_y W_{xy},\qquad f=\min_c\E\bigl[W_{xy}\one_{c(x)=c(y)}\bigr],
\]
where $c$ ranges over the $2$-colorings of $V(G)$. For a weighted graph $J$ of positive total mass, $f(J)$ and $p(J)$ are computed after normalizing the total mass of $J$ to $1$. Theorem~\ref{thm:k9:main} asserts $f\le\frac38$. In this section, $s$ denotes the number of roots of a type; the other local symbols are defined where they first occur.

\begin{proposition}\label{prop:k9:flag}
There is no weighted graph $G$ of total mass $1$ with all masses positive such that
\begin{equation}\label{eq:k9:ob}
\omega(G)\le8,\qquad f(G)\ge\tfrac38,\qquad d(x)\ge\tfrac34\ \text{for every }x\in V(G),\qquad p(G)\le0.874 .
\end{equation}
\end{proposition}

The proof of Proposition~\ref{prop:k9:flag} occupies the rest of this section. We first deduce the theorem from it.

\begin{proof}[Proof of Theorem~\ref{thm:k9:main}]
We verify the hypothesis of Lemma~\ref{lem:ext:equality} with $t=8$; its conclusions~(a) and~(c) are the two assertions of the theorem. Let $G$ be a weighted graph of total mass $1$ with positive masses and $\omega(G)\le8$, whose masses form an extremal weighting of its underlying graph for $f$ (Section~\ref{sec:ext}, with $\alpha=0$), and suppose that $\beta=f(G)\ge2\kap[8]=\frac38$. We must show $\Def[8](G)=0$. By Lemma~\ref{lem:ext:degree} with $\alpha=0$, every vertex $x$ of $G$ satisfies $d(x)\ge2\beta\ge\frac34$. So $G$ satisfies the first three conditions of~\eqref{eq:k9:ob}, and Proposition~\ref{prop:k9:flag} gives
\[
p(G)>0.874>\tfrac78-\tfrac2{25\cdot8^2}=0.87375 .
\]
Hence Corollary~\ref{cor:dense:density} with $t=8$ applies and gives
\[
\tfrac38\le\beta=f(G)\le2\kap[8]-c_8\bigl(\tfrac78-p(G)\bigr)=\tfrac38-c_8\bigl(\tfrac78-p(G)\bigr)
\]
with $c_8>0$, so $p(G)\ge\frac78$. Since also $p(G)\le\frac78$ by Lemma~\ref{lem:prelim:ms}, we get $p(G)=\frac78$. As the total mass is $1$, $\Def[8](G)=\frac7{16}-e(G)=\frac12\bigl(\frac78-p(G)\bigr)=0$.
\end{proof}

\subsection{Flags and two inputs on smaller cliques}

We use the set-up of Section~\ref{sec:flags} for weighted graphs of total mass $1$ whose vertices all have positive mass: samples with replacement, types, roots, fresh positions, realizations and masks (Definition~\ref{def:flags:sample}), conditional evaluations, unlabelings $\unl{F}$, and validity (Definition~\ref{def:flags:valid}). A rooted expression of type $\sigma$ is called a \emph{$\sigma$-flag}. We write a realization of $\sigma$ as $\mathbf x=(x_0,\dots,x_{s-1})$, and $\phi^{\mathbf x}(F)$ for the conditional evaluation of $F$ at $\mathbf x$; if $\sigma$ is complete, the vertices $x_i$ are distinct. We describe flags by formulas in letters $y,z,\dots$ that are averaged by $\E$: each letter stands for the vertex at its own fresh position, and $W_{yz}$ and $W_{iz}=W_{x_iz}$ are the adjacency indicators of the corresponding positions, for a root $i$. Then $\phi^{\mathbf x}(F)$ is the displayed expectation, with the letters independent random vertices of law $\mu$. For example, $\mathsf e=\E_{y,z}W_{yz}$ is the adjacency indicator of two fresh positions, and $\phi^{\mathbf x}(\mathsf e)=p$. In a product of $\sigma$-flags every factor uses its own block of fresh positions, so conditional evaluations multiply (Lemma~\ref{lem:flags:average}(b)). For a function $F$ of the sampled graph write $\phi(F)=\E F(G[X])$. By Lemma~\ref{lem:flags:average}(a),
\[
\phi\bigl(\unl F\bigr)=\E_{\mathbf x}\bigl[\one_{\{\mathbf x\text{ realizes }\sigma\}}\,\phi^{\mathbf x}(F)\bigr],
\]
where $x_0,\dots,x_{s-1}$ are independent with law $\mu$; in particular the probability of the root type is included. For a realization $\mathbf x$, the mask of a vertex $z$ is $I(z)=\{i:z\sim x_i\}$, the set of roots that $z$ equals or misses, and the one-vertex flag $F_I=\one_{\{I(z)=I\}}$ selects a mask.

By Lemma~\ref{lem:flags:gram}, $\phi(\unl{FQ^2})\ge0$ for every valid $\sigma$-flag $F$ and every $\sigma$-flag $Q$.

We use two results on smaller cliques. Let $J$ be a weighted graph of positive total mass. If $\omega(J)\le6$ then
\[
f(J)\le\tfrac13
\]
by the weighted form of Theorem~\ref{thm:k7:main}, and if $\omega(J)\le4$ then
\[
f(J)+0.085\,p(J)\le0.313758
\]
by Theorem~\ref{thm:k5d:affine}. Define the affine functions
\[
q_6(e)=\tfrac13,\qquad \kNq(e)=0.333335+0.01\bigl(\tfrac56-e\bigr),\qquad q_4(e)=0.250028+0.094\bigl(\tfrac34-e\bigr).
\]

\begin{lemma}\label{lem:k9:prices}
Let $r\in\{4,6\}$ and let $J$ be a weighted graph of positive total mass with $\omega(J)\le r$. Then $f(J)\le q_r(p(J))$. If $r=6$, then also $f(J)\le\kNq(p(J))$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:prelim:ms}, $p(J)\le1-\frac1r$. For $r=6$ this gives $\kNq(p(J))\ge0.333335>\frac13\ge f(J)$. For $r=4$,
$q_4(p)-(0.313758-0.085p)=0.00002+0.009(\frac34-p)\ge0$ for $p=p(J)$.
\end{proof}

Since the functions $q$ are affine, Lemma~\ref{lem:k9:prices} has the following form for a set $Y\subseteq V(G)$ with $\omega(G[Y])\le r$, where $G[Y]$ carries the masses of $G$ and $2\Dt[2](G[Y])$ is the least ordered monochromatic weight of a $2$-coloring of $G[Y]$:
\begin{equation}\label{eq:k9:pricecut}
2\Dt[2](G[Y])\le\E_{y,z}\bigl[\one_Y(y)\one_Y(z)\,q(W_{yz})\bigr],
\end{equation}
for $q=q_r$, and also for $q=\kNq$ if $r=6$. Indeed, if $\abs Y>0$, then the left side is $\abs Y^2f(G[Y])$ by~\eqref{eq:ext:densities}. Since $W_{yz}\in\{0,1\}$ and $q$ is affine, $q(W_{yz})=q(0)+(q(1)-q(0))W_{yz}$, and $\E_{y,z}[\one_Y(y)\one_Y(z)W_{yz}]=2e(Y)=\abs Y^2p(G[Y])$ because $W_{yy}=0$; so the right side is $\abs Y^2q(0)+(q(1)-q(0))\abs Y^2p(G[Y])=\abs Y^2q(p(G[Y]))$, and~\eqref{eq:k9:pricecut} is Lemma~\ref{lem:k9:prices} for $J=G[Y]$ multiplied by $\abs Y^2$. If $\abs Y=0$, then every edge inside $Y$ has weight $0$ and $\one_Y(y)=0$ almost surely, so both sides of~\eqref{eq:k9:pricecut} are $0$.

\subsection{Cuts around a root clique}\label{sec:k9:cuts}

In this subsection $G$ is a weighted graph of total mass $1$ whose vertices all have positive mass, with $\omega(G)\le8$ and $f(G)\ge\frac38$. (Positivity matters: the clique number counts only vertices of positive mass, and roots of mass zero could have a common neighborhood of larger clique number.) Let $s\in\{2,4\}$, let $\sigma_s$ be the complete type on the roots $0,\dots,s-1$, and split the roots into the halves $L_1=\{0,\dots,\frac s2-1\}$ and $L_2=\{\frac s2,\dots,s-1\}$. Fix $\mathbf x$ realizing $\sigma_s$, and partition $V(G)$ according to which halves the mask meets:
\[
Y:\ I(z)=\emptyset,\qquad A:\ \text{only }L_1,\qquad B:\ \text{only }L_2,\qquad S:\ \text{both}.
\]
Put $\varepsilon(z)=\one_A(z)-\one_B(z)$. The set $Y$ is the common neighborhood of the $s$ roots, which form a clique, so $\omega(G[Y])\le8-s$. For an affine function $q$ define the two-vertex $\sigma_s$-flag
\[
C_s(q)=\E_{y,z}c_s(y,z),\qquad
c_s(y,z)=\begin{cases}q(W_{yz})&y,z\in Y,\\[2pt]
\tfrac12W_{yz}\bigl(1+\varepsilon(y)\varepsilon(z)+\one_S(y)\one_S(z)\bigr)&\text{otherwise,}\end{cases}
\]
and the one-vertex flag $U_s(v)=8\E_z\,\varepsilon(z)W_{vz}$. Thus $U_s(v)/8$ is the mass of the neighbors of $v$ in $A$ minus that in $B$.

\begin{lemma}\label{lem:k9:saving}
Let $q$ be one of the functions of Lemma~\ref{lem:k9:prices} with index $r=8-s$. Then for every $\mathbf x$ realizing $\sigma_s$,
\[
\phi^{\mathbf x}\bigl(C_s(q)\bigr)-\tfrac38\ \ge\ \tfrac18\,\E_v\bigl[\one_S(v)\,\abs{U_s(v)}\bigr].
\]
\end{lemma}

\begin{proof}
Consider the following random $2$-coloring. Vertices of $A$ get color $1$ and vertices of $B$ get color $2$. On $Y$ use a $2$-coloring of $G[Y]$ of ordered cost $2\Dt[2](G[Y])$, with the two colors exchanged according to an independent fair coin. A vertex $v\in S$ gets color $1$ if its neighbors in $A$ have at most the mass of its neighbors in $B$, and color $2$ otherwise. We bound the expected ordered monochromatic weight by pairs.
Pairs inside $Y$ contribute $2\Dt[2](G[Y])\le\E[\one_Y(y)\one_Y(z)q(W_{yz})]$ by~\eqref{eq:k9:pricecut}. A pair with exactly one vertex in $Y$ is monochromatic with probability $\frac12$, which is its charge. A pair inside $A\cup B$ is monochromatic exactly when $\varepsilon(y)=\varepsilon(z)$, which is its charge. A pair inside $S$ is charged $W_{yz}$, an upper bound. Finally, for $v\in S$ let $a_v$ and $b_v$ be the masses of its neighbors in $A$ and in $B$. The ordered pairs consisting of $v$ and a vertex of $A\cup B$ contribute $2\mu_v\min(a_v,b_v)$, and they are charged $2\mu_v\cdot\frac12(a_v+b_v)$. The difference is $\mu_v\abs{a_v-b_v}=\mu_v\abs{U_s(v)}/8$. Hence the expected cost is at most $\phi^{\mathbf x}(C_s(q))-\frac18\E_v[\one_S(v)\abs{U_s(v)}]$. Every outcome costs at least $f(G)\ge\frac38$.
\end{proof}

The right side of Lemma~\ref{lem:k9:saving} is not a flag. We bound it from below by polynomials in flags that fit on seven vertices, using two scalar inequalities.

\begin{lemma}\label{lem:k9:scalar}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $\theta\ge0$ and $2b\ge\theta^3$, then $\abs x\ge\frac{3\theta}2x^2-bx^4$ for all real $x$.
\item Let $c\ge0$, $\lambda,y>0$, $\alpha\in\mathbb R$ and $\gamma,\eta\ge0$ satisfy
\[
c^2\le4y(1-y\alpha),\qquad y^2\le4\lambda\gamma ,
\]
and put $\Pi(h)=\gamma(h^2-\alpha)^2+\eta$. Then $\abs x\ge cxh-\lambda x^2-\Pi(h)$ for all real $x,h$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) It suffices to take $b=\theta^3/2$. With $u=\theta\abs x$ we have $u^3-3u+2=(u-1)^2(u+2)$, so
$\abs x-\frac{3\theta}2x^2+\frac{\theta^3}2x^4=\frac12\abs x(\theta\abs x-1)^2(\theta\abs x+2)\ge0$.

(b) The quadratic $yw^2-cw+1-y\alpha$ in $w$ has nonpositive discriminant, so $c\abs h\le1+y(h^2-\alpha)$. Multiply by $\abs x$, and use $y\abs x\,(h^2-\alpha)\le\lambda x^2+\gamma(h^2-\alpha)^2$, which follows from $y^2\le4\lambda\gamma$. This gives $cxh\le c\abs{x}\abs{h}\le\abs x+\lambda x^2+\Pi(h)-\eta$.
\end{proof}

\para{An edge as root.}
Let $\tau$ be the type on the roots $0,1,2$ in which $01$ is an edge and $2$ is adjacent to neither. For $s=2$, a vertex $v$ lies in $S$ exactly when $(x_0,x_1,v)$ realizes $\tau$, and then $\varepsilon(z)=W_{1z}-W_{0z}$. So we regard $U_2=8\E_z\,W_{2z}(W_{1z}-W_{0z})$ as a one-vertex $\tau$-flag.

\begin{lemma}\label{lem:k9:two}
Let $\theta\ge0$ and $2b\ge\theta^3$, and let $q\in\{q_6,\kNq\}$. Then
\[
\Lambda_2(q)=\unl[\sigma_2]{C_2(q)-\tfrac38}-\tfrac18\unl[\tau]{\tfrac{3\theta}2U_2^2-bU_2^4}
\]
satisfies $\phi(\Lambda_2(q))\ge0$. Both terms use at most seven positions.
\end{lemma}

\begin{proof}
For $\mathbf x$ realizing $\sigma_2$, Lemma~\ref{lem:k9:saving} and Lemma~\ref{lem:k9:scalar}(a) give
\[
\phi^{\mathbf x}\bigl(C_2(q)\bigr)-\tfrac38\ge\tfrac18\E_v\Bigl[\one_{\{(x_0,x_1,v)\text{ realizes }\tau\}}\bigl(\tfrac{3\theta}2U_2(v)^2-bU_2(v)^4\bigr)\Bigr],
\]
and $U_2(v)^2$ and $U_2(v)^4$ are the conditional evaluations of the flags $U_2^2$ and $U_2^4$. Take the expectation over $\mathbf x$ with the indicator that $\mathbf x$ realizes $\sigma_2$; this indicator is implied by the one on the right. The flag $U_2^4$ uses four fresh positions besides three roots.
\end{proof}

\para{Four roots.}
For $s=4$ the analogue of $U_2^4$ would need nine positions. We keep the gain only for vertices $v$ whose mask is $\{i,j\}$ with $i\in\{0,1\}$ and $j\in\{2,3\}$. Let $\tau_{ij}$ be the type on the roots $0,\dots,4$ in which $0,1,2,3$ form a clique and $4$ is adjacent exactly to the two roots other than $i,j$. Then $I(v)=\{i,j\}$ if and only if $(\mathbf x,v)$ realizes $\tau_{ij}$; the four events are disjoint and contained in $\{v\in S\}$. We regard $U_4$ as a one-vertex $\tau_{ij}$-flag of the vertex $v$ at root $4$. Its partner is the one-vertex $\tau$-flag
\[
\Psi=8\E_z(1-W_{2z})(W_{0z}-W_{1z}),
\]
an imbalance among the \emph{non-neighbors} of root $2$ that uses only three roots. For a $\tau$-flag $F$ let $F^{ij}$ be the $\tau_{ij}$-flag obtained by reading the roots $0,1,2$ of $\tau$ as the roots $i,j,4$ of $\tau_{ij}$; for example $\Psi^{ij}=8\E_z(1-W_{4z})(W_{iz}-W_{jz})$. (With the roots of $\sigma_2$, $W_{0z}-W_{1z}=-\varepsilon(z)$ and $\Psi=U_2-8\E_z\varepsilon(z)$, so $\Psi$ is the part of the two-root imbalance that depends on the vertex at root~$2$.)

\begin{lemma}\label{lem:k9:projection}
Let $F$ be a $\tau$-flag with $\phi^{\mathbf y}(F)\ge0$ for every $\mathbf y$ realizing $\tau$. Then
$\phi\bigl(\unl[\tau_{ij}]{F^{ij}}\bigr)\le\frac56\,\phi\bigl(\unl[\tau]F\bigr)$.
\end{lemma}

\begin{proof}
Let $i',j'$ be the roots with $\{i,i'\}=\{0,1\}$ and $\{j,j'\}=\{2,3\}$, and expose $\mathbf y=(x_i,x_j,x_4)$ first. The tuple $(x_0,\dots,x_4)$ realizes $\tau_{ij}$ if and only if $\mathbf y$ realizes $\tau$ and $x_{i'},x_{j'}$ are adjacent vertices of $N=N(x_i)\cap N(x_j)\cap N(x_4)$. Given $\mathbf y$, this has probability at most the ordered edge weight of $N(x_i)\cap N(x_j)$, which is at most $\frac56$ by Lemma~\ref{lem:prelim:ms}, since $x_ix_j$ is an edge and therefore $\omega(G[N(x_i)\cap N(x_j)])\le6$. The conditional evaluation of $F^{ij}$ equals $\phi^{\mathbf y}(F)\ge0$ and does not depend on $x_{i'},x_{j'}$.
\end{proof}

\begin{lemma}\label{lem:k9:four}
Let $c,\lambda,y,\alpha,\gamma,\eta$ and $\Pi$ be as in Lemma~\ref{lem:k9:scalar}(b). Then
\[
\Lambda_4=\unl[\sigma_4]{C_4(q_4)-\tfrac38}-\frac18\sum_{\substack{i\in\{0,1\}\\ j\in\{2,3\}}}\unl[\tau_{ij}]{cU_4\Psi^{ij}-\lambda U_4^2}+\frac5{12}\unl[\tau]{\Pi(\Psi)}
\]
satisfies $\phi(\Lambda_4)\ge0$. Here $\Pi(\Psi)=\gamma(\Psi^2-\alpha)^2+\eta$, and every term uses at most seven positions.
\end{lemma}

\begin{proof}
By Lemmas~\ref{lem:k9:prices} and~\ref{lem:k9:saving}, and since the four events $I(v)=\{i,j\}$ are disjoint subsets of $\{v\in S\}$, for every $\mathbf x$ realizing $\sigma_4$
\[
\phi^{\mathbf x}\bigl(C_4(q_4)\bigr)-\tfrac38\ge\tfrac18\sum_{i,j}\E_v\Bigl[\one_{\{(\mathbf x,v)\text{ realizes }\tau_{ij}\}}\abs{U_4(v)}\Bigr].
\]
At such $(\mathbf x,v)$ apply Lemma~\ref{lem:k9:scalar}(b) to the conditional evaluations $U_4(v)$ and $\Psi^{ij}(v)$. Unlabeling,
\[
\phi\bigl(\unl[\sigma_4]{C_4(q_4)-\tfrac38}\bigr)\ge\tfrac18\sum_{i,j}\Bigl(\phi\bigl(\unl[\tau_{ij}]{cU_4\Psi^{ij}-\lambda U_4^2}\bigr)-\phi\bigl(\unl[\tau_{ij}]{\Pi(\Psi)^{ij}}\bigr)\Bigr).
\]
Since $\gamma,\eta\ge0$, the flag $\Pi(\Psi)$ has nonnegative conditional evaluations, and Lemma~\ref{lem:k9:projection} bounds each of the four penalty terms by $\frac56\phi(\unl[\tau]{\Pi(\Psi)})$. The coefficient is $4\cdot\frac18\cdot\frac56=\frac5{12}$. As for the positions, $\tau_{ij}$ has five roots and $U_4\Psi^{ij}$ two fresh positions, while $\tau$ has three roots and $(\Psi^2-\alpha)^2$ four fresh positions.
\end{proof}

In Lemma~\ref{lem:k9:four} the penalty enters with a plus sign, so an \emph{upper} bound on the probability of completing $\tau$ to $\tau_{ij}$ is what is needed. This is the only place where a moment is moved to a smaller type.

\subsection{Further valid expressions}

Fix an interval $[p_-,p_+]$, and let $G$ be a weighted graph of total mass $1$ whose vertices all have positive mass, satisfying~\eqref{eq:k9:ob} and $p_-\le p\le p_+$. Besides the averaged inequalities of Lemmas~\ref{lem:k9:two} and~\ref{lem:k9:four}, the certificates use the valid expressions of Section~\ref{sec:flags} with $k=8$, for the following cut rules. Call a cut rule $\mathcal D$ for $(\sigma,8)$ (Definition~\ref{def:flags:charge}) \emph{admissible} if all masks of each part $g$ have the same clique $C_g$, and every part is of one of the following three kinds:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item a one-side part of rank $8$ with $\pi_g\in\{0,1\}$ (a \emph{fixed color}), with charge $(0,1)$;
\item an affine part of rank $6$ with charge $(c_g,d_g)$ given by $c_g+d_ge=\kNq(e)$;
\item a grouping part of rank $r$, $2\le r\le6$, with $q=1$ in~\eqref{eq:flags:qbound}; with $\chi=\frac{2i(r-i)}{r(r-1)}$ for its parameter $i$, its charge satisfies $c_g+d_ge=\chi\frac{r-1}r+(1-2\chi)e$.
\end{enumerate}

\begin{lemma}\label{lem:k9:valid}
Under the assumptions above, the following rooted expressions are valid: the Tur\'an expressions $T_{C,w}$, the density-window expressions $W_{jj'}-p_-$ and $p_+-W_{jj'}$, and the degree expressions $W_{ij}-\frac34$ of Lemma~\ref{lem:flags:basic}; the product $(W_{jj'}-p_-)(p_+-W_{j''j'''})$ of the two density-window expressions on disjoint pairs of fresh positions; and the cut expression $L_{\mathcal D}-\frac38$ (Definition~\ref{def:flags:Lcharge} with $a=0$ and $b=\frac38$) of every admissible cut rule $\mathcal D$.
\end{lemma}

\begin{proof}
The Tur\'an, density-window and degree expressions are the cases~(a), (b) and~(c) of Lemma~\ref{lem:flags:basic}, with $k=8$, the density window $[p_-,p_+]$, and the degree bound $\frac34$ of~\eqref{eq:k9:ob}. The product of the two density-window expressions is a product of valid expressions on disjoint blocks of fresh positions, which is valid by Lemma~\ref{lem:flags:gram}.

Let $\mathcal D$ be admissible. All masks of a part $g$ have the clique $C_g$, which is disjoint from each of them, so any two masks of a part are compatible and the priorities play no role. The three kinds of parts are allowed in Definition~\ref{def:flags:charge}: a fixed color is a one-side part; the hypothesis $f(J)\le\kNq(p(J))$ for every weighted graph $J$ of positive total mass with $\omega(J)\le6$ of an affine part of rank $6$ is Lemma~\ref{lem:k9:prices}; and~\eqref{eq:flags:qbound} with $q=1$ holds at every rank by Corollary~\ref{cor:prelim:furedi}, so that the grouping charge of Definition~\ref{def:flags:charge} is $c_g+d_ge=\chi\frac{r-1}r+(1-2\chi)e$. There is no residual part. Every $2$-coloring of $G$ costs at least $f(G)\ge\frac38$, so $L_{\mathcal D}-\frac38$ is valid by Corollary~\ref{cor:flags:cut}(i) with $a=0$ and $b=\frac38$.
\end{proof}

The certificates of Finite calculation~\ref{lem:k9:cert} use the grouping charge with $q=1$, so that their grouping parts need only Corollary~\ref{cor:prelim:furedi}; their formal version uses $q=\qzero$. Changing the grouping coefficient requires a fresh coefficient check or an exact compensation as in Appendix~\ref{app:cert:k9}. Remark~\ref{ex:flags:edge} gives an example of a cut rule rooted at an edge; the admissible rules are of the same nature, with fixed colors, the affine charge $\kNq$ of rank $6$ and groupings.

\subsection{The certificates and the proof of Proposition~\ref{prop:k9:flag}}

The \emph{ordinary part} $\mathcal O$ of a certificate is a nonnegative integer combination of terms $\unl{F}$ on at most seven positions, where $F$ is one of the valid expressions of Lemma~\ref{lem:k9:valid}, or a square $\sum_{a,b}(R^{\mathsf T}R)_{ab}\,g_a^{(1)}g_b^{(2)}$ of Lemma~\ref{lem:flags:gram} with an integer matrix $R$, or the product of such a square with one of these valid expressions on disjoint blocks of fresh positions. By Lemmas~\ref{lem:flags:gram} and~\ref{lem:k9:valid}, every such term has nonnegative expectation $\phi(\unl F)$. The kinds of terms that occur, with their numbers of roots, are listed in Appendix~\ref{app:cert:k9}.

At the edge type $\sigma_2$ we use, in addition, the one-vertex flag $Y_0=F_\emptyset$ and the two-vertex flag
\[
B_0=\E_{y,z}\,\one_Y(y)\one_Y(z)\,(0.815-W_{yz}),
\]
a centered density of the common neighborhood $Y$ of the two roots.

\begin{calculation}\label{lem:k9:cert}
Let $[p_-,p_+]$ be one of the three intervals
\[
[0.75,0.861],\qquad[0.861,0.867],\qquad[0.867,0.874].
\]
There are rational parameters $\theta,b$ as in Lemma~\ref{lem:k9:two}, $c,\lambda,y,\alpha,\gamma,\eta$ as in Lemma~\ref{lem:k9:scalar}(b), $J\in\mathbb Q$, nonnegative rationals $w_1,\dots,w_5$, and an ordinary part $\mathcal O$, such that the function $\mathcal Z$ on graphs on seven positions defined by
\begin{equation}\label{eq:k9:total}
N\mathcal Z=\mathcal O+w_1\Lambda_2(\kNq)+w_2\Lambda_2(q_6)+w_3\Lambda_4+w_4\unl[\sigma_2]{(Y_0+JB_0)^2}+w_5\unl[\sigma_2]{B_0^2},\qquad N=9\cdot10^{32},
\end{equation}
satisfies $c_{\mathcal Z}(H)<-2\cdot10^{-7}$ for every $H\in\mathcal F_7(8)$.
\end{calculation}

Here $c_{\mathcal Z}(H)$ is the average over relabelings of Lemma~\ref{lem:flags:average}(c), and $\mathcal F_7(8)$ consists of all $1044$ isomorphism classes of graphs on seven vertices. Thus $N\mathcal Z$ is a certificate in the sense of Section~\ref{sec:flags:cert}: the terms of $\mathcal O$ and the two unlabeled squares are products of valid expressions and squares, while $\Lambda_2$ and $\Lambda_4$ are averaged inequalities, which combine several root types and are not multiplied by squares. The data and the way they are checked are described in Appendix~\ref{app:cert:k9}.

\begin{proof}[Proof of Proposition~\ref{prop:k9:flag}]
Suppose that $G$ has positive masses of total $1$ and satisfies~\eqref{eq:k9:ob}. Then $p=\E_xd(x)\ge\frac34$, so $p$ lies in one of the three intervals of Finite calculation~\ref{lem:k9:cert}; take the corresponding $\mathcal Z$. Every term on the right of~\eqref{eq:k9:total} has nonnegative expectation: the terms of $\mathcal O$ as shown above, $\Lambda_2$ and $\Lambda_4$ by Lemmas~\ref{lem:k9:two} and~\ref{lem:k9:four}, and the last two terms by Lemma~\ref{lem:flags:gram}, being unlabeled squares. Hence $\phi(\mathcal Z)\ge0$. On the other hand, $\phi(\mathcal Z)<0$ by Lemma~\ref{lem:flags:average}(c), since $c_{\mathcal Z}(H)<0$ for every $H\in\mathcal F_7(8)$. This is a contradiction.
\end{proof}

\begin{remark}\label{rem:k9:lean}
Theorem~\ref{thm:k9:main} for graphs, including the characterization of equality, has also been proved in Lean, together with the inequality for weighted graphs with natural-number masses (Section~\ref{sec:verification} and Appendix~\ref{app:lean}); the inequality for real masses follows from the latter by Corollary~\ref{cor:prelim:transfer}, which is not part of the formal proof. The formal proof evaluates three related witnesses, which are separate data files: they contain the rows of the three certificates of Finite calculation~\ref{lem:k9:cert}, evaluated with the grouping charge for $q=\qzero$, together with additional rows described in Appendix~\ref{app:cert:k9}. It treats the dense range by an argument of its own. Neither finite check is derived from the other.
\end{remark}
\section{\texorpdfstring{$K_{11}$}{K11}-free graphs}\label{sec:k11}

\begin{theorem}\label{thm:k11:main}
Every $K_{11}$-free graph $G$ on $n$ vertices satisfies $\Dt[2](G)\le\frac15n^2$. If $10\mid n$, the balanced complete $10$-partite graph attains equality.
\end{theorem}

Since $\kap[10]=\frac15$, the balanced complete $10$-partite graph $T_{10}(n)$ attains the bound when $10\mid n$ (Lemma~\ref{lem:part:turan}). Conversely, equality holds only if $10\mid n$ and $G=T_{10}(n)$ (Corollary~\ref{cor:k11:equality}): the proof of the bound also characterizes equality. The bound itself also follows from Theorem~\ref{thm:intro:C}(a) and the conversion lemma (Section~\ref{sec:part:assembly}), since the saving $\frac15$ equals the threshold at rank $10$. That argument does not characterize equality, and this section is needed for the equality case. Of the two parts of Theorem~\ref{thm:intro:C}, its proof uses only part~(b), in the form~\eqref{eq:flags:q0}; it also uses the cases $K_7$ and $K_9$. Its bound is formally verified.

\para{Outline of the proof.} Rank ten lies exactly at the threshold of Corollary~\ref{cor:part:threshold}. Indeed, Lemma~\ref{lem:part:group}(a) with $t=10$, applied to an optimal $10$-partition of a weighted graph $G$ with $\abs{V(G)}=m$, gives
\begin{equation}\label{eq:k11:ten}
\Dt[2](G)\le\tfrac49e(G)+\tfrac59\Dt[10](G)=\tfrac15m^2+\tfrac59\bigl(\Dt[10](G)-\tfrac45\Def[10](G)\bigr).
\end{equation}
With the weighted form of Theorem~\ref{thm:intro:C}(a) (Theorem~\ref{thm:sharp:main}), \eqref{eq:k11:ten} gives the bound, and equality $\Dt[2](G)=m^2/5$ forces $\Dt[10](G)=\frac45\Def[10](G)$ and equality in the grouping average. The identity $\Dt[10](G)=\frac45\Def[10](G)$ alone does not force $\Def[10](G)=0$, as the graph $P_{10}$ of Proposition~\ref{prop:sharp:pentagon} shows, and the strictness argument used at odd ranks (Lemma~\ref{lem:asm:five}) is not available here. We use instead the coefficient $\qzero$ of~\eqref{eq:flags:q0}, which is slightly larger than $\frac45$, so that~\eqref{eq:k11:ten} falls just short, and we recover the small loss as follows. In the terms of the common pattern of Section~\ref{sec:roadmap}, we work with an extremal weighting. We prove that an extremal weighting with $f\ge\frac25$ has Tur\'an deficit $\Def[10]=0$ (Proposition~\ref{prop:k11:main}); this gives the bound and the characterization of equality at once. So we consider such a weighting of total mass $10$ with $\Def[10]>0$ (Section~\ref{sec:k11:setup}, Lemma~\ref{lem:k11:basic}) and derive a contradiction. There is no separate dense range. Instead, two flag algebra calculations on six vertices, whose cut charges use the bounds for $K_7$-free and $K_9$-free graphs, bound the Tur\'an deficit and the spread of the random greedy partition (Finite calculation~\ref{lem:k11:calc}). With them, some outcome of the random greedy partition of Definition~\ref{def:prelim:greedy} has ten pivots, forming a clique $C$, such that the independent sets $I_x$ of vertices missing exactly the member $x$ of $C$ have a positive total surplus $\sum_{x\in C}(\abs{I_x}-\frac34s_x)_+>0.2725$ (Lemma~\ref{lem:k11:surplus}); in particular some $I_x$ is large compared with $s_x$. We then choose two independent sets $K_1,K_2$, each with a distinguished vertex $v$ and maximizing $\abs K/s_v$ among all such sets, the second under a restriction on its overlap with $K_1$. The surplus shows that both maxima are large, and an exchange argument (Lemma~\ref{lem:k11:exchange}) shows that $K_1$ and $K_2$ have mass close to $\frac1{10}$ of the total and very few nonadjacent pairs to their complements. Finally (Section~\ref{sec:k11:proof}), we choose adjacent representatives $x_1,x_2$ of the two sets and put all their non-neighbors on one side of the cut. The common neighborhood of $x_1$ and $x_2$ is $K_9$-free, and an eight-partition of it is split three against five. Two distinct classes among eight end up on the same side with probability $\frac{13}{28}$, so the final estimate contains the term $-\frac{13-15q}{28}\Def[8]$, where $q$ is the coefficient available at rank eight. It is negative as soon as $q<\frac{13}{15}$, and with $q=\qzero$ its coefficient exceeds $\frac1{30}$ in absolute value. Retaining only $-\frac1{30}\Def[8]$ of it and substituting the edge count of the common neighborhood, in terms of $e(G)$, produces the term $-\frac\delta{60}$, which is proportional to the Tur\'an deficit of $G$ and absorbs the error terms of the construction. Only Finite calculation~\ref{lem:k11:calc} is computer-checked (Appendix~\ref{app:cert:k11}); the formalization of the bound in Lean is described in Remark~\ref{rem:k11:lean}.

From Section~\ref{sec:k11:setup} on, the weighted graph $G$ under consideration has total mass $10$, and the following symbols have a meaning local to the section: $\delta=2\Def[10](G)$, the masses $s_x$ of closed non-neighborhoods, the slack $\varepsilon$ of~\eqref{eq:k11:slack}, the quantity $\mathcal L$ of Finite calculation~\ref{lem:k11:calc}, the independent sets $I_x$ of Section~\ref{sec:k11:surplus}, and, in Section~\ref{sec:k11:exchange}, the mass $k=\abs K$ of an independent set and the constant $H=\frac94$. The other letters are introduced where they are used.

\subsection{Setup}\label{sec:k11:setup}

Throughout this section we use the following inputs. By~\eqref{eq:flags:q0}, with $\qzero=\qzeroval$, every weighted graph $J$ with $\omega(J)\le t$ satisfies $\Dt(J)\le\qzero\Def(J)$; we use this for $t=8,9,10$. By Theorems~\ref{thm:k7:main} and~\ref{thm:k9:main} and Corollary~\ref{cor:prelim:transfer}, every weighted graph $J$ satisfies
\begin{equation}\label{eq:k11:small}
\omega(J)\le6\ \Longrightarrow\ 2\Dt[2](J)\le\tfrac13\abs{V(J)}^2,\qquad
\omega(J)\le8\ \Longrightarrow\ 2\Dt[2](J)\le\tfrac38\abs{V(J)}^2 .
\end{equation}
The inequalities~\eqref{eq:k11:small} are used only inside Finite calculation~\ref{lem:k11:calc}. We use the coefficient $\qzero$ at the ranks $8$, $9$ and $10$; a uniform saving of $\frac16$ in $\Dt\le(1-a)\Def$ would not suffice for the calculations below.

We prove Theorem~\ref{thm:k11:main} and its equality case (Corollary~\ref{cor:k11:equality}) through the following statement about extremal weightings.

\begin{proposition}\label{prop:k11:main}
Let $G_0$ be a weighted graph of total mass $\abs{V(G_0)}=1$ with positive masses and $\omega(G_0)\le10$ whose masses form an extremal weighting of its underlying graph for $f=2\Dt[2]/m^2$, with maximum $f(G_0)\ge\frac25$. Then $\Def[10](G_0)=0$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:k11:main}, assuming Proposition~\ref{prop:k11:main}]
As $\kap[10]=\frac15$, the proposition is the hypothesis of Lemma~\ref{lem:ext:equality} for $t=10$. Part~(a) of that lemma, applied to a $K_{11}$-free graph with unit masses, gives $\Dt[2](G)\le\frac15n^2$, and the balanced complete $10$-partite graph attains equality when $10\mid n$ by Lemma~\ref{lem:part:turan}.
\end{proof}

From now on until the end of Section~\ref{sec:k11:proof}, let $G_0$ be as in Proposition~\ref{prop:k11:main}, with masses $\mu_0$. By Lemma~\ref{lem:prelim:ms}, $\Def[10](G_0)\ge0$. Suppose that $\Def[10](G_0)>0$; we derive a contradiction. Let $G$ be the weighted graph with the same underlying graph and the masses $\mu=10\mu_0$. Then $\omega(G)\le10$, all masses $\mu_x$ are positive, $\abs{V(G)}=10$, $f(G)=f(G_0)\ge\frac25$, that is, $\Dt[2](G)=100\Dt[2](G_0)\ge20$, and $\Def[10](G)=100\Def[10](G_0)>0$. The masses of $G$ are not themselves a weighting in the sense of Section~\ref{sec:ext} (their total is $10$); the extremality is used only through the masses $\mu_0=\mu/10$.

\para{Notation.} We write $\int \psi\,d\mu=\sum_x\mu_x\psi(x)$ and $\int_A\psi\,d\mu=\sum_{x\in A}\mu_x\psi(x)$ for a function $\psi$ on $V(G)$. Recall that $u\sim v$ means $u=v$ or $uv\notin E(G)$, and that $\cnn{x}=\{y:y\sim x\}$ is the closed non-neighborhood of $x$. Let $N(x)$ be the neighborhood, and put
\[
s_x=\abs{\cnn{x}}=10-\abs{N(x)} .
\]
Let $p=2e(G)/100$ be the ordered edge density, and
\[
\delta=2\Def[10](G)=90-2e(G)=100\bigl(\tfrac9{10}-p\bigr).
\]
Since $\int s_x\,d\mu$ counts the ordered pairs $(x,y)$ with $x\sim y$, we have $\int s_x\,d\mu=100-2e(G)$, that is,
\[
\delta=\int(s_x-1)\,d\mu_x .
\]
Splitting a vertex into two nonadjacent twins with the same neighborhood and the same total mass changes neither $\Dt$ nor $\Def$ for any $t$ (Lemma~\ref{lem:prelim:twins}(a)), nor the clique number or any of the masses $s_x$. We use this freely.

\begin{lemma}\label{lem:k11:basic}
The weighted graph $G$ satisfies:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\Dt[10](G)\ge\frac45\Def[10](G)=\frac25\delta$, and $\delta>0$;
\item $\frac45\le p<\frac9{10}$;
\item $s_x\le2$ for every vertex $x$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By~\eqref{eq:k11:ten}, $20\le\Dt[2](G)\le20+\frac59(\Dt[10](G)-\frac45\Def[10](G))$, and $\delta>0$ by assumption.
(b) The upper bound is $\delta>0$. The masses $\mu_0=\mu/10$ form an extremal weighting for $f$ with maximum $f(G_0)=f(G)=2\Dt[2](G)/100\ge\frac25$. Lemma~\ref{lem:ext:degree}, applied to $\mu_0$ and the functional $f$ (that is, with $\alpha=0$), gives $p=p(G_0)\ge2f(G_0)\ge\frac45$.
(c) By the same lemma, every vertex $x$ has degree $d_{G_0}(x)=\abs{N(x)}/10\ge2f(G_0)\ge\frac45$ in the masses $\mu_0$. Hence $s_x=10-\abs{N(x)}\le2$.
\end{proof}

The bound~\eqref{eq:flags:q0} at rank ten and part~(a) leave only a small slack: the number
\begin{equation}\label{eq:k11:slack}
\varepsilon=\Def[10](G)-\frac{\Dt[10](G)}{\qzero}\qquad\text{satisfies}\qquad 0\le\varepsilon\le\Bigl(1-\frac4{5\qzero}\Bigr)\Def[10](G)=\frac{177}{160354}\,\delta<0.00111\,\delta .
\end{equation}
Indeed, $\Dt[10](G)\le\qzero\Def[10](G)$ gives $\varepsilon\ge0$, and $\Dt[10](G)\ge\frac45\Def[10](G)$ gives the upper bound; the last inequality holds because $\delta>0$. Lemmas~\ref{lem:k11:lower} and~\ref{lem:k11:exchange} compare $\Def[10](G)$ with the deficits of modified graphs through~\eqref{eq:k11:slack}.

Let $V_1,\dots,V_{10}$ be the classes of the random greedy partition of $G$ (Definition~\ref{def:prelim:greedy}), with pivots $u_1,u_2,\dots$ and empty classes added so that there are exactly ten. As the total mass is $10$, the quantity $\Var$ defined before Lemma~\ref{lem:prelim:symmetry} (with $t=10$) is $\Var=\sum_{j=1}^{10}(\abs{V_j}-1)^2=\sum_{j=1}^{10}\abs{V_j}^2-10$. Put
\[
\mathcal L=\delta+\frac7{12}\Bigl(\E\Var+\int\bigl(s_x-\tfrac98\bigr)^2\,d\mu_x\Bigr).
\]
The two correction terms measure the spread of the ten class masses about $1$ and the spread of $s_x$ about $\frac98$. In Section~\ref{sec:k11:surplus} we write $\tilde s_x=s_x-\frac98$.

\begin{calculation}\label{lem:k11:calc}
The weighted graph $G$ satisfies:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\delta\le1.278$; in particular $p\ge0.9-0.01278=0.88722>0.8872$;
\item $\mathcal L\le1.2695$.
\end{enumerate}
\end{calculation}

Both parts are flag algebra calculations on six sampled vertices, combined with an exact analysis of the greedy partition. They are described in Appendix~\ref{app:cert:k11}. The order matters: calculation~(a) uses the lower density bound $p\ge\frac45$, and calculation~(b) uses the lower bound $p\ge0.8872$ supplied by~(a). Both use Lemma~\ref{lem:k11:basic}, the inequality $\Dt[2](G)\ge20$ through cut inequalities, the rank-nine case of~\eqref{eq:flags:q0} through a pivot inequality, and~\eqref{eq:k11:small} through cut inequalities on common neighborhoods of root cliques. In the rest of this section, part~(a) is used only in the weaker form $\delta<1.28$.

\begin{lemma}\label{lem:k11:lower}
Every vertex $x$ of $G$ satisfies $s_x\ge0.94$.
\end{lemma}

\begin{proof}
Suppose that $s_x<0.94$, and increase the mass of $x$ by $0.06$. The clique number does not change, and the new value $\Dt[10]'$ of $\Dt[10]$ satisfies $\Dt[10]'\ge\Dt[10](G)$, since every coloring costs at least as much as before. The total mass becomes $10.06$, and the neighbors of $x$ have total mass $10-s_x$, so the edge weight increases by $0.06(10-s_x)$ and the new deficit is
\[
\Def[10]'=\tfrac9{20}(10.06)^2-e(G)-0.06(10-s_x)=\Def[10](G)+0.06(s_x-1)+0.45\cdot0.06^2<\Def[10](G)-0.00198 .
\]
Here we used $\frac9{20}(10.06)^2=45+0.54+0.45\cdot0.06^2$, $\Def[10](G)=45-e(G)$ and $0.54-0.6=-0.06$; and $s_x<0.94$ gives $0.06(s_x-1)<-0.0036$, while $0.45\cdot0.06^2=0.00162$.
By~\eqref{eq:flags:q0} at rank ten, applied to the new weighted graph, $\Dt[10](G)\le\Dt[10]'\le\qzero\Def[10]'$, so $\Def[10]'\ge\Dt[10](G)/\qzero=\Def[10](G)-\varepsilon$. Hence $\varepsilon>0.00198$. On the other hand, \eqref{eq:k11:slack} and $\delta<1.28$ give $\varepsilon<0.00111\cdot1.28<0.0015$, a contradiction.
\end{proof}

\subsection{A clique with a large surplus}\label{sec:k11:surplus}

For a clique $C$ of order $10$ and $x\in C$ let
\[
I_x=\{y\in V(G):\cnn{y}\cap C=\{x\}\},
\]
the set of vertices adjacent to all members of $C$ except $x$. It contains $x$. It is independent, since an edge inside $I_x$ together with $C\setminus\{x\}$ would form a $K_{11}$.

\begin{lemma}\label{lem:k11:surplus}
There is a clique $C$ of order $10$ in $G$ such that
\[
\sum_{x\in C}\bigl(\abs{I_x}-\tfrac34s_x\bigr)_+\ \ge\ \tfrac52-\tfrac74\mathcal L\ >\ 0.2725 .
\]
\end{lemma}

\begin{proof}
We first show that for reals $0\le d\le s\le2$ and $\tilde s=s-\frac98$,
\begin{equation}\label{eq:k11:point}
(1-d)\tilde s-\tfrac47\bigl(\tfrac34s-d\bigr)_+\le\tfrac7{12}\bigl((1-d)^2+d\tilde s^2\bigr).
\end{equation}
If $d\ge\frac34$, then $\frac7{12}\cdot2\sqrt d\ge1$ (as $\frac34\ge\frac{36}{49}$), and~\eqref{eq:k11:point} follows from the inequality between the arithmetic and geometric means: the right side is at least $\frac7{12}\cdot2\abs{1-d}\sqrt d\,\abs{\tilde s}\ge\abs{1-d}\abs{\tilde s}$. If $d<\frac34$ and $\tilde s\le0$, the left side is at most $0$. Let $d<\frac34$ and $\tilde s>0$. Since $\frac7{12}\cdot2\sqrt{3/4}=\frac{7\sqrt3}{12}>1$, the same inequality gives $(1-d)\tilde s\le\frac7{12}\bigl((1-d)^2+\frac34\tilde s^2\bigr)$, so the left side of~\eqref{eq:k11:point} minus the right side is at most
\[
\tfrac7{12}\bigl(\tfrac34-d\bigr)\tilde s^2-\tfrac47\bigl(\tfrac34s-d\bigr)_+\le\bigl(\tfrac34-d\bigr)\Bigl(\tfrac7{12}\cdot\tfrac{49}{64}-\tfrac47\Bigr)<0,
\]
because $0<\tilde s\le\frac78$, and $s>1$ gives $(\frac34s-d)_+\ge\frac34-d>0$.

Run the random greedy partition. The pivots form a clique $C$; let $n_C\le10$ be the \emph{number} of pivots (not the mass of $C$). For $x=u_j\in C$ put $d_x=\abs{V_j}$. Then $d_x\le s_x$, since $V_j\subseteq \cnn{x}$, and $s_x\le2$ by Lemma~\ref{lem:k11:basic}(c). Let
\[
B_x=s_x-d_x-\tfrac47\bigl(\tfrac34s_x-d_x\bigr)_+\qquad(x\in C).
\]
Then $B_x\ge0$: if $\frac34s_x\ge d_x$, then $B_x=\frac17(4s_x-3d_x)\ge\frac17s_x$, and otherwise $B_x=s_x-d_x$. Since $(1-d_x)\tilde s_x=(s_x-d_x)-d_x(s_x-1)-\frac98(1-d_x)$, inequality~\eqref{eq:k11:point} for $d=d_x$, $s=s_x$ reads
\[
B_x\le d_x(s_x-1)+\tfrac98(1-d_x)+\tfrac7{12}\bigl((1-d_x)^2+d_x\tilde s_x^2\bigr).
\]
We sum over $x\in C$ and take expectations. By Lemma~\ref{lem:prelim:pivot}, $\E\sum_Cd_x(s_x-1)=\int(s-1)\,d\mu=\delta$ and $\E\sum_Cd_x\tilde s_x^2=\int\tilde s_x^2\,d\mu_x$. Also $\sum_Cd_x=10$, so $\sum_C(1-d_x)=-(10-n_C)$; and $\sum_C(1-d_x)^2=\Var-(10-n_C)$, because each of the $10-n_C$ empty classes contributes $1$ to $\Var$. As $\frac98+\frac7{12}=\frac{41}{24}$, we obtain
\[
\E\Bigl[\sum_{x\in C}B_x+\tfrac{41}{24}(10-n_C)\Bigr]\le\delta+\tfrac7{12}\Bigl(\E\Var+\int\tilde s_x^2\,d\mu_x\Bigr)=\mathcal L,
\]
and we fix an outcome of the process with $\sum_CB_x+\frac{41}{24}(10-n_C)\le\mathcal L\le1.2695$. Since $B_x\ge0$ and $\frac{41}{24}>1.2695$, this forces $n_C=10$, and then $\sum_CB_x\le\mathcal L$.

Let $\gamma(y)$ be the number of $x\in C$ with $y\in \cnn{x}$. Every vertex lies in some class $V_j\subseteq\cnn{u_j}$, so $\gamma(y)\ge1$ for every $y$, and $\gamma(y)=1$ exactly when $y$ lies in one of the disjoint sets $I_x$. Therefore
\[
\sum_{x\in C}s_x=\int \gamma\,d\mu\ge20-\sum_{x\in C}\abs{I_x}.
\]
A vertex $y\in I_x$ is adjacent to the pivots chosen before $x$ and lies in $\cnn{x}$, so it belongs to the class removed at $x$. Thus $\abs{I_x}\le d_x$. Writing $(a-c)_+=a-\min\{a,c\}$, we get
\[
\sum_{x\in C}\bigl(\abs{I_x}-\tfrac34s_x\bigr)_+=\sum_{x\in C}\abs{I_x}-\sum_{x\in C}\min\bigl\{\abs{I_x},\tfrac34s_x\bigr\}\ge20-\sum_{x\in C}\bigl(s_x+\min\{d_x,\tfrac34s_x\}\bigr).
\]
By the definition of $B_x$ and $(\frac34s_x-d_x)_+=\frac34s_x-\min\{d_x,\frac34s_x\}$,
\[
\tfrac74(d_x+B_x)=\tfrac74s_x-\bigl(\tfrac34s_x-d_x\bigr)_+=s_x+\min\bigl\{d_x,\tfrac34s_x\bigr\}.
\] Since $\sum_Cd_x=10$ and $\sum_CB_x\le\mathcal L$,
\[
\sum_{x\in C}\bigl(\abs{I_x}-\tfrac34s_x\bigr)_+\ge20-\tfrac74\Bigl(10+\sum_{x\in C}B_x\Bigr)\ge\tfrac52-\tfrac74\mathcal L .
\]
Finally $\frac52-\frac74\cdot1.2695=0.278375>0.2725$.
\end{proof}

\subsection{From a large independent set to a nearly isolated one}\label{sec:k11:exchange}

For an independent set $K$ of mass $k=\abs K$ let
\[
\lambda(K)=\int_K(s_y-k)\,d\mu_y=\sum_{\substack{y\in K,\ z\notin K\\ y\sim z}}\mu_y\mu_z ,
\]
the weight of the nonadjacent pairs between $K$ and its complement. Note that $K\subseteq \cnn{y}$ for $y\in K$.

The argument of this subsection is the rank-ten analogue of the exchange argument for independent sets in the proof of Theorem~\ref{thm:intro:C} (Appendix~\ref{app:furedi}, Section~\ref{app:fu:repair}); here the induction step uses~\eqref{eq:flags:q0} at rank nine and the constants are adapted to rank ten.

\begin{lemma}\label{lem:k11:exchange}
Let $K$ be an independent set of mass $k$ and $v\in K$ a vertex with $k\ge\frac34s_v$ such that
\begin{equation}\label{eq:k11:local}
\abs I\le\frac k{s_v}\,s_z\qquad\text{for every independent set }I\ni v\text{ and every }z\in I .
\end{equation}
Then $\lambda(K)<0.0067\,\delta$ and $\abs{k-1}<0.055\sqrt\delta$.
\end{lemma}

\emph{Plan.} We bound the cost of giving one color to a set $P$ containing $K$~\eqref{eq:k11:cap}, choose $P$ as $K$ together with a fraction of $L=\cnn{v}\setminus K$, and bound the resulting loss~\eqref{eq:k11:main} by an exchange argument on the levels of the excesses $h_y$ and $\eta_z$~\eqref{eq:k11:key}; two rounds of estimates then bound $R=\abs L$, and the conclusion follows.

\begin{proof}
\emph{The cost of one color.} Let $P\subseteq V(G)$ have mass $\ell$, and suppose that deleting a set of edges of total weight $Q$ from $G-P$ leaves a weighted graph $J$ with $\omega(J)\le9$. We claim that
\begin{equation}\label{eq:k11:cap}
\Gamma:=\int_Ps\,d\mu-\ell^2+\tfrac12(\ell-1)^2-\tfrac14e(P)-\tfrac94Q<0.00111\,\delta .
\end{equation}
Indeed, giving $P$ one color and $J$ an optimal $9$-coloring shows $\Dt[10](G)\le e(P)+Q+\Dt[9](J)$, and $\Dt[9](J)\le\qzero\Def[9](J)$ by~\eqref{eq:flags:q0} at rank nine. Divide by $\qzero$ and use $\frac1\qzero<\frac54$ and $e(P)+Q\ge0$: $\Dt[10](G)/\qzero\le\frac54(e(P)+Q)+\Def[9](J)$. Put $\Gamma_0=\Def[10](G)-\Def[9](J)-\frac54(e(P)+Q)$. Then $\Gamma_0\le\Def[10](G)-\Dt[10](G)/\qzero=\varepsilon<0.00111\,\delta$ by~\eqref{eq:k11:slack}. On the other hand, $e(J)=e(G)-e(P)-e(P,V\setminus P)-Q$, and $e(P,V\setminus P)=\int_P(10-s)\,d\mu-2e(P)$ because every $y\in P$ has neighbors of total mass $10-s_y$. Hence $e(J)=e(G)+e(P)-10\ell+\int_Ps\,d\mu-Q$. With $\Def[10](G)=45-e(G)$ and $\Def[9](J)=\frac49(10-\ell)^2-e(J)$ this gives
\[
\Gamma_0=\int_Ps\,d\mu+45-\tfrac49(10-\ell)^2-10\ell+\bigl(1-\tfrac54\bigr)e(P)+\bigl(-1-\tfrac54\bigr)Q .
\]
Expanding, $45-\frac49(10-\ell)^2-10\ell=\frac59-\frac{10}9\ell-\frac49\ell^2=-\ell^2+\frac59(\ell-1)^2$. Therefore
\[
\Gamma_0=\int_Ps\,d\mu-\ell^2+\tfrac59(\ell-1)^2-\tfrac14e(P)-\tfrac94Q\ \ge\ \Gamma ,
\]
since $\frac59(\ell-1)^2\ge\frac12(\ell-1)^2$.

\emph{Notation.} Let $L=\cnn{v}\setminus K$, $R=\abs L$, $b=1-k$ and $H=\frac94$. Then $s_v=k+R$, and $k\ge\frac34s_v$ gives $k\ge3R$. For $y\in K$, applying~\eqref{eq:k11:local} to $I=K$ gives $s_y\ge s_v$. Put $h_y=s_y-s_v\ge0$ and $Z=\int_Kh\,d\mu$. Then $\lambda(K)=kR+Z$.

If $R=0$, then $K=\cnn{v}$ and $G-K$ is the neighborhood of $v$, which is $K_{10}$-free. Taking $P=K$ and $Q=0$ in~\eqref{eq:k11:cap} gives $\Gamma=\lambda(K)+\frac12b^2<0.00111\,\delta$, and the lemma follows. From now on let $R>0$.

\emph{Two choices on $L$.} For $z\in L$ put $\nu_z=\abs{N(z)\cap K}$ and $\chi_z=\abs{\cnn{z}\setminus K}-R$, so that $s_z=s_v+\chi_z-\nu_z$. We have $\nu_z>0$, since otherwise $K\cup\{z\}$ would violate~\eqref{eq:k11:local} at $v$. For $y\in K$ we have $\abs{\cnn{y}\setminus K}=R+h_y$. For each $z\in L$ choose a neighbor $w(z)\in K\cup L$ of $z$ minimizing $\abs{\cnn{w}\setminus K}$, and write this minimum as $R+r_z$. Then
\begin{equation}\label{eq:k11:offers}
\nu_zr_z\le Z,\qquad r_{w}\le\chi_z\quad\text{for }w\in L\cap N(z).
\end{equation}
Indeed $r_z\le h_y$ for every $y\in N(z)\cap K$, and $z$ itself is a candidate for $w(w)$.

Fix numbers $\pi_z\in[0,1]$, $z\in L$. Let $G'$ be obtained from $G$ by splitting every $z\in L$ into two nonadjacent twins $z'$ and $z''$, both with the neighborhood of $z$, of masses $\pi_z\mu_z$ and $(1-\pi_z)\mu_z$, and deleting a twin if its mass is zero (so $z$ is not split if $\pi_z\in\{0,1\}$). Every vertex of $G'$ is a \emph{copy} of a vertex of $G$, and has positive mass. For a vertex $w$ of $G$ let $\cnn{w}'$ be the set of copies of the vertices of $\cnn{w}$; it is the closed non-neighborhood in $G'$ of every copy of $w$, and its mass is $s_w$. As noted before Lemma~\ref{lem:k11:basic} (by Lemma~\ref{lem:prelim:twins}(a)), $G'$ has the same $\Dt[10]$, $\Def[10]$ and slack $\varepsilon$ as $G$, $\omega(G')\le10$, and every copy of $x$ has the value $s_x$; so~\eqref{eq:k11:cap} holds for $G'$ in place of $G$, with the same proof. Let $T$ be the set of the first twins $z'$, so $\abs T=\int_L\pi\,d\mu$, and let $P=K\cup T$. For every second twin $z''$ delete all edges of $G'$ between $z''$ and $\cnn{w(z)}'\setminus P$, simultaneously for all $z$. As $K\subseteq P$, the edges deleted at $z''$ have weight at most $(1-\pi_z)\mu_z\abs{\cnn{w(z)}\setminus K}=(1-\pi_z)\mu_z(R+r_z)$, so the total weight of the deleted edges is $Q\le\int_L(1-\pi_z)(R+r_z)\,d\mu_z$. Let $J$ be the remaining weighted graph on $V(G')\setminus P$; all its vertices have positive mass. We show $\omega(J)\le9$. Let $X$ be a clique of $J$. If $X$ contains no second twin, then $X\subseteq V(G)\setminus(K\cup L)=N(v)$, so $X\cup\{v\}$ is a clique of $G$ and $\abs X\le9$. Otherwise let $z''\in X$. Every other member of $X$ lies outside $P$ and is adjacent to $z''$ in $J$, so it lies outside $\cnn{w(z)}'$, that is, it is adjacent in $G'$ to every copy of $w(z)$; and $z''$ itself is adjacent to every copy of $w(z)$, since $w(z)\in N(z)$. In particular $X$ contains no copy of $w(z)$. As $\mu_{w(z)}>0$, some copy $w'$ of $w(z)$ is a vertex of $G'$ (possibly in $P$), and $X\cup\{w'\}$ is a clique of $G'$, because $J$ is a subgraph of $G'$. Copies of the same vertex are nonadjacent, so the members of a clique of $G'$ are copies of distinct, pairwise adjacent vertices of $G$; hence $\abs X+1\le\omega(G)\le10$. Thus $\omega(J)\le9$, and~\eqref{eq:k11:cap} applies to $P$, $Q$ and $J$.

We now bound $\Gamma$ from below. Here $e(P)=\int_T\nu\,d\mu+e(T)\le\int_T\nu\,d\mu+\frac12\abs T^2$, $\int_Ks\,d\mu=k(k+R)+Z$ and $\int_Ts\,d\mu=\abs T(k+R)+\int_T(\chi-\nu)\,d\mu$. Substituting into~\eqref{eq:k11:cap} and using $1-k=b$,
\[
\Gamma\ge kR+Z+\tfrac12b^2-\Psi(\pi),\qquad
\Psi(\pi)=\int_L\bigl(\pi_zc_z+(1-\pi_z)H(R+r_z)\bigr)\,d\mu_z+\tfrac58\abs T^2,
\]
where $c_z=1-R+\frac54\nu_z-\chi_z$. Choose $\pi\in[0,1]^L$ minimizing the continuous function $\Psi$, and let $T$ be the corresponding set. If $\pi_z>0$, decreasing $\pi_z$ does not help, so $c_z+\frac54\abs T\le H(R+r_z)$; if $\pi_z<1$ the reverse inequality holds. Hence each $z$ pays $\min\{c_z+\frac54\abs T,\,H(R+r_z)\}$ per unit of mass, and
\[
\Psi(\pi)=\int_L\min\bigl\{c_z+\tfrac54\abs T,\ H(R+r_z)\bigr\}\,d\mu_z-\tfrac58\abs T^2 .
\]
Put $\theta=b+\frac54\abs T$, so that $c_z+\frac54\abs T=k+\theta-R+\frac54\nu_z-\chi_z$. For every $a\le k-HR$ the minimum is at most $k-a+H\eta_z$, where
\[
\eta_z=\min\Bigl\{r_z,\ \frac{a+\theta-R+\frac54\nu_z-\chi_z}{H}\Bigr\}.
\]
Therefore, for every $a\le k-HR$,
\begin{equation}\label{eq:k11:main}
\Gamma\ge aR+Z+\tfrac12b^2+\tfrac58\abs T^2-H\int_L\eta\,d\mu .
\end{equation}

\emph{The exchange.} Fix $a\le k-HR$. We claim that the largest root $S$ of~\eqref{eq:k11:root} below is nonnegative and satisfies~\eqref{eq:k11:key}:
\begin{align}
(1+H)S^2&=(a+\theta-R)S+\tfrac54Z,\label{eq:k11:root}\\
\int_L\eta\,d\mu&\le RS+\min\Bigl\{\tfrac1{12}S^2+\tfrac1{50}Z,\ \tfrac1{1+H}Z\Bigr\}.\label{eq:k11:key}
\end{align}
If $Z=0$, then $S=0$ is a root of~\eqref{eq:k11:root}, so the largest root is nonnegative; and $r_z\le0$ for all $z\in L$ by~\eqref{eq:k11:offers}, so $\eta\le0$ and~\eqref{eq:k11:key} holds for every $S\ge0$. Let $Z>0$. Then the product of the two roots of~\eqref{eq:k11:root} is negative, so its largest root is its only positive root. If $\eta_z>0$, then $\nu_z\le Z/r_z\le Z/\eta_z$, and so
\[
\chi_z\le\xi(\eta_z),\qquad \xi(r)=a+\theta-R-Hr+\frac{5Z}{4r}.
\]
The function $\xi$ is strictly decreasing on $(0,\infty)$, and multiplying $\xi(r)=r$ by $r$ gives~\eqref{eq:k11:root}; so $S$ is the unique solution of $\xi(S)=S$ in $(0,\infty)$. Let $U=\max_{z\in L}\eta_z$. If $U\le S$, then~\eqref{eq:k11:key} is clear. Otherwise fix $z\in L$ with $\eta_z=U>S$, and for $S\le r<U$ let
\[
L_r=\{w\in L:\eta_w>r\},\qquad K_r=\{y\in K:h_y>r\}.
\]
Every $w\in L_r$ has $\chi_w\le\xi(\eta_w)<\xi(S)=S$. By~\eqref{eq:k11:offers}, every neighbor $w'\in L$ of $w$ has $\eta_{w'}\le r_{w'}\le\chi_w<S$, so $w'\notin L_r$; and every neighbor $y\in K$ of $w$ has $h_y\ge r_w\ge\eta_w>r$, so $y\in K_r$. Hence $(K\setminus K_r)\cup L_r$ is independent. It contains $v$ and $z$. Applying~\eqref{eq:k11:local} at $v$ and at $z$, and using $s_z=s_v+\chi_z-\nu_z$ and $\frac34\le k/s_v\le1$,
\[
\abs{L_r}-\abs{K_r}\le\min\bigl\{0,\tfrac k{s_v}(\chi_z-\nu_z)\bigr\}\le\tfrac34(\chi_z-\nu_z).
\]
Now $\nu_z\le Z/U$, as shown above for $\eta_z>0$. By the definition of $\eta_z$, $HU=H\eta_z\le a+\theta-R+\frac54\nu_z-\chi_z$, that is, $\chi_z\le\xi(U)-\frac{5Z}{4U}+\frac54\nu_z$. Hence
\[
\chi_z-\nu_z\le\xi(U)-\frac{5Z}{4U}+\frac14\nu_z\le\xi(U)-\frac ZU .
\]
Moreover, for $y\in K$ we have $(\min\{h_y,U\}-S)_+\le(1-S/U)h_y$: if $h_y\le S$ the left side is $0$; if $S<h_y\le U$ it is $h_y-S\le h_y-Sh_y/U$; and if $h_y>U$ it is $U-S=(1-S/U)U<(1-S/U)h_y$. Hence
\[
\int_S^U\abs{K_r}\,dr=\int_K\bigl(\min\{h,U\}-S\bigr)_+\,d\mu\le\Bigl(1-\frac SU\Bigr)Z .
\]
Integrating the bound on $\abs{L_r}-\abs{K_r}$ over $S\le r<U$, and noting that $L_r=\emptyset$ for $r\ge U$, we obtain
\[
\int_L(\eta-S)_+\,d\mu=\int_S^U\abs{L_r}\,dr\le(U-S)\Bigl[\frac ZU+\frac34\Bigl(\xi(U)-\frac ZU\Bigr)\Bigr].
\]
Write $U=(1+\rho)S$ with $\rho>0$. Subtracting $\xi(S)=S$ from $\xi(U)$ eliminates $a+\theta-R$:
\[
\xi(U)=S-H(U-S)+\frac{5Z}4\Bigl(\frac1U-\frac1S\Bigr)=S(1-H\rho)-\frac{5\rho Z}{4U}.
\]
Substituting this, $U-S=\rho S$ and $S/U=1/(1+\rho)$,
\[
(U-S)\Bigl[\frac14\cdot\frac ZU+\frac34\xi(U)\Bigr]=\rho S\Bigl[\frac34S(1-H\rho)+\frac ZU\Bigl(\frac14-\frac{15}{16}\rho\Bigr)\Bigr]
=\frac34S^2\rho(1-H\rho)+Z\,\frac{\rho(\frac14-\frac{15}{16}\rho)}{1+\rho}.
\]
The first term is at most $\frac1{12}S^2$, since $\rho(1-H\rho)\le\frac1{4H}=\frac19$. The fraction is at most $\frac1{50}$, since its numerator satisfies $\rho(\frac14-\frac{15}{16}\rho)\le\frac{(1/4)^2}{4\cdot15/16}=\frac1{60}<\frac1{50}$ and its denominator is $1+\rho>1$. If $\rho>1/H$, both terms would be negative, while the left side is positive. Hence $\rho\le1/H$, and using only $\abs{L_r}\le\abs{K_r}$ we get $\int_L(\eta-S)_+\,d\mu\le(1-S/U)Z=\frac\rho{1+\rho}Z\le\frac Z{1+H}$. Since $\int_L\eta\,d\mu\le RS+\int_L(\eta-S)_+\,d\mu$, this proves~\eqref{eq:k11:key}.

\emph{First bound on $R$.} By the Cauchy--Schwarz inequality,
\[
\theta^2=\Bigl(b+\tfrac54\abs T\Bigr)^2\le\Bigl(\frac1H+\frac{25/16}{5H/4}\Bigr)\Bigl(Hb^2+\tfrac{5H}4\abs T^2\Bigr)=Hb^2+\tfrac{5H}4\abs T^2,
\]
since $\frac1H+\frac5{4H}=\frac9{4H}=1$; that is, $\frac12b^2+\frac58\abs T^2\ge\theta^2/(2H)$. Use this and the first bound of~\eqref{eq:k11:key} in~\eqref{eq:k11:main}:
\[
\Gamma\ge aR-HRS-\tfrac H{12}S^2+\bigl(1-\tfrac H{50}\bigr)Z+\frac{\theta^2}{2H}.
\]
As $Z\ge0$ and $1-\frac H{50}=\frac{191}{200}>\frac{15}{16}$, we may keep only $\frac{15}{16}Z$, and by~\eqref{eq:k11:root}, $\frac{15}{16}Z=\frac34\cdot\frac54Z=\frac34\bigl((1+H)S^2-(a+\theta-R)S\bigr)$. Thus
\[
\Gamma\ge aR-\bigl(HR+\tfrac34(a-R)\bigr)S+\Bigl(\tfrac34(1+H)-\tfrac H{12}\Bigr)S^2+\frac{\theta^2}{2H}-\tfrac34\theta S .
\]
The last two terms equal $\frac{(\theta-3HS/4)^2}{2H}-\frac{9H}{32}S^2\ge-\frac{9H}{32}S^2$, and
\[
\tfrac34(1+H)-\tfrac H{12}-\tfrac{9H}{32}=\tfrac{39}{16}-\tfrac3{16}-\tfrac{81}{128}=\tfrac{207}{128}=:B_0 .
\]
Hence
\[
\Gamma\ge aR-\bigl(HR+\tfrac34(a-R)\bigr)S+B_0S^2 .
\]
Write $a=dR$ and $\tau_d=H+\frac34(d-1)$, so that $HR+\frac34(a-R)=\tau_dR$. Completing the square in $S$,
\[
aR-\tau_dRS+B_0S^2=B_0\Bigl(S-\frac{\tau_dR}{2B_0}\Bigr)^2+\Bigl(d-\frac{\tau_d^2}{4B_0}\Bigr)R^2\ge\Bigl(d-\frac{\tau_d^2}{4B_0}\Bigr)R^2 .
\]
For $d=\frac34$, which is allowed because $a=\frac34R\le k-HR$ is equivalent to $k\ge3R$, we have $\tau_d=\frac{33}{16}$ and $d-\frac{\tau_d^2}{4B_0}=\frac34-\frac{1089\cdot32}{256\cdot207}=\frac34-\frac{121}{184}=\frac{17}{184}>0.09$. So $0.09R^2<\Gamma<0.00111\,\delta<0.00111\cdot1.28=0.0014208$ by~\eqref{eq:k11:cap} and $\delta<1.28$. Since $0.09\cdot0.126^2=0.00142884>0.0014208$, this gives $R<0.126$. By Lemma~\ref{lem:k11:lower}, $k=s_v-R>0.94-0.126=0.814>0.756=6\cdot0.126>6R$, so we may take $d=\frac{15}4$, as $a=\frac{15}4R\le k-HR$ is equivalent to $k\ge6R$. Then $\tau_d=\frac{69}{16}$ and $d-\frac{\tau_d^2}{4B_0}=\frac{15}4-\frac{4761\cdot32}{256\cdot207}=\frac{15}4-\frac{23}8=\frac78$. So $\frac78R^2<0.0014208<\frac78\cdot0.041^2=0.001470875$, whence $R<0.041$.

\emph{Conclusion.} Take $a=k-HR$ and put $u=\abs T\le R$. Since $b=1-k$ and $1+H=\frac{13}4$,
\[
A:=a+\theta-R=k-HR+b+\tfrac54u-R=1+\tfrac54u-\tfrac{13}4R>0,
\]
because $R<0.041$. The roots of~\eqref{eq:k11:root} are $\bigl(A\pm\sqrt{A^2+\frac{65}4Z}\bigr)/\frac{13}2$, so the largest root satisfies $S\ge\frac4{13}A\ge\frac4{13}-R>0$, and dividing~\eqref{eq:k11:root} by $S$ gives $\frac{13}4S=A+\frac{5Z}{4S}$. In particular $\frac RS<\frac{0.041}{4/13-0.041}<\frac4{25}$. Use the second bound of~\eqref{eq:k11:key} in~\eqref{eq:k11:main}:
\[
\Gamma\ge(k-HR-HS)R+\frac{4}{13}Z+\tfrac12b^2+\tfrac58u^2 .
\]
Substituting $HS=\frac9{13}\cdot\frac{13}4S=\frac9{13}A+\frac{45Z}{52S}$ and $\frac9{13}A=\frac9{13}+\frac{45}{52}u-HR$ gives
\[
\Gamma\ge\Bigl(k-\frac9{13}-\frac{45}{52}u\Bigr)R+\Bigl(\frac4{13}-\frac{45}{52}\cdot\frac RS\Bigr)Z+\tfrac12b^2+\tfrac58u^2 .
\]
By Lemma~\ref{lem:k11:lower}, $k=s_v-R>0.94-0.041=0.899$, and $u\le R<0.041$, so $\frac9{13}+\frac{45}{52}u<0.73<\frac56k$; and $\frac4{13}-\frac{45}{52}\cdot\frac4{25}=\frac{11}{65}>\frac16$. Hence $\Gamma\ge\frac16(kR+Z)+\frac12b^2=\frac16\lambda(K)+\frac12b^2$. Now~\eqref{eq:k11:cap} gives $\lambda(K)<0.00666\,\delta$ and $b^2<0.00222\,\delta<0.055^2\delta$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:k11:main}}\label{sec:k11:proof}

We continue with the weighted graph $G$ of Section~\ref{sec:k11:setup}, and derive a contradiction. Fix the clique $C$ of Lemma~\ref{lem:k11:surplus}. Call a pair $(K,v)$ a \emph{candidate} if $K$ is independent, $v\in K$ and $\abs K>\frac34s_v$. For $x\in C$ with $\abs{I_x}>\frac34s_x$ the pair $(I_x,x)$ is a candidate, and there is such an $x$.

\para{The first set.} Among all pairs $(K,v)$ with $K$ independent and $v\in K$, choose $(K_1,v_1)$ maximizing $\abs K/s_v$. It is a candidate, and~\eqref{eq:k11:local} holds by maximality. By Lemma~\ref{lem:k11:exchange}, $k_1=\abs{K_1}$ satisfies
\begin{equation}\label{eq:k11:size}
\abs{k_1-1}<0.055\sqrt\delta\le0.0623,\qquad 0.93<k_1<1.07,\qquad\lambda(K_1)<0.0067\,\delta<0.0086 .
\end{equation}

\para{A candidate avoiding $K_1$.} We claim that some candidate $(I_x,x)$ with $x\in C$ has $\abs{K_1\cap I_x}\le0.58$. If two distinct $x,x'\in C$ have $\abs{I_x}>\frac34s_x$ and $\abs{I_{x'}}>\frac34s_{x'}$, then $I_x$ and $I_{x'}$ are disjoint, and one of them meets $K_1$ in mass at most $\frac12k_1<0.58$. Otherwise only one $x$ contributes to the sum in Lemma~\ref{lem:k11:surplus}, so $\abs{I_x}-\frac34s_x>0.2725$. As $s_x\ge\abs{I_x}$, this gives $\abs{I_x}>1.09$. Let $\beta_0=\abs{K_1\cap I_x}$. Since $I_x$ is independent, all pairs between $K_1\cap I_x$ and $I_x\setminus K_1$ are nonadjacent, so $\beta_0(\abs{I_x}-\beta_0)\le\lambda(K_1)<0.0086$. If $\beta_0>0.58$, then $\abs{I_x}-\beta_0>1.09-1.07$, and $\beta_0(\abs{I_x}-\beta_0)>0.0116$, a contradiction.

\para{The second set.} Among all pairs $(K,v)$ with $K$ independent, $v\in K$ and $\abs{K\cap K_1}\le0.58$, choose $(K_2,v_2)$ maximizing $\abs K/s_v$. By the claim it is a candidate. Let $k_2=\abs{K_2}$ and $\beta=\abs{K_1\cap K_2}$. Then $k_2>\frac34s_{v_2}\ge0.705$ by Lemma~\ref{lem:k11:lower}. All pairs between $K_1\cap K_2$ and $K_2\setminus K_1$ are nonadjacent, so
\[
\beta(k_2-\beta)\le\lambda(K_1)<0.0067\,\delta<0.0086 .
\]
As $\beta\le0.58$, we have $k_2-\beta>0.705-0.58=0.125$, so $\beta<0.0086/0.125<0.07$. Every independent set $I\ni v_2$ lies in $\cnn{v_2}$, so $\abs{I\cap K_1}\le\abs{\cnn{v_2}\setminus K_2}+\beta =s_{v_2}-k_2+\beta<\frac14s_{v_2}+0.07\le0.57$ by Lemma~\ref{lem:k11:basic}(c). Thus every such $I$ competed in the choice of $(K_2,v_2)$, and~\eqref{eq:k11:local} holds for $(K_2,v_2)$. By Lemma~\ref{lem:k11:exchange}, $K_2$ also satisfies~\eqref{eq:k11:size}. Since now $k_2-\beta>0.86$, we also get $\beta<0.0067\,\delta/0.86<0.008\,\delta$.

\para{Two adjacent representatives.} Choose $x_1\in K_1$ and $x_2\in K_2$ independently, with $\Pr(x_i=y)=\mu_y/k_i$ for $y\in K_i$, and put $g_i=\abs{\cnn{x_i}\setminus K_i}$. As $K_i\subseteq\cnn{x_i}$, we have $s_{x_i}=k_i+g_i$ and $\E[k_ig_i]=\int_{K_i}(s_y-k_i)\,d\mu_y=\lambda(K_i)$. Since $K_1\subseteq\cnn{x_1}$, we have $x_1\sim x_2$ only if $x_2\in K_1\cap K_2$ or $x_2\in \cnn{x_1}\setminus K_1$. The first event has probability $\beta/k_2$, and, given $x_1$, the second has probability at most $g_1/k_2$. By~\eqref{eq:k11:size} for $K_1$ and $K_2$ ($k_i>0.93$ and $\lambda(K_i)<0.0067\,\delta$), the bound $\beta<0.008\,\delta$ above and $\delta<1.28$,
\[
\Pr(x_1\sim x_2)\le\frac\beta{k_2}+\frac{\lambda(K_1)}{k_1k_2}<1.28\Bigl(\frac{0.008}{0.93}+\frac{0.0067}{0.93^2}\Bigr)=\frac{22624}{1081125}<0.04 .
\]
Let $X=k_1g_1+k_2g_2\ge0$. Then $\E X=\lambda(K_1)+\lambda(K_2)<0.0134\,\delta$, and since $X\ge0$,
\[
\E\bigl[X\bigm| x_1\not\sim x_2\bigr]\le\frac{\E X}{\Pr(x_1\not\sim x_2)}<\frac{0.0134\,\delta}{0.96}<0.014\,\delta .
\]
The event $x_1\not\sim x_2$, that is, $x_1x_2\in E(G)$, has positive probability, so some outcome in it satisfies $X\le\E[X\mid x_1\not\sim x_2]$. Fix such adjacent $x_1,x_2$. Then $X<0.014\,\delta$, and as $k_1,k_2>0.93$, $g_1+g_2\le X/0.93<0.016\,\delta$. Let $P=\cnn{x_1}\cup \cnn{x_2}$, $\ell=\abs P$ and $\Lambda=e(\cnn{x_1})+e(\cnn{x_2})$. Since $K_1\cup K_2\subseteq P$, $\abs{K_1\cup K_2}=k_1+k_2-\beta$ and $\abs{\cnn{x_i}}=k_i+g_i$,
\[
k_1+k_2-\beta\le\ell\le k_1+k_2+g_1+g_2 .
\]
By~\eqref{eq:k11:size}, $\abs{k_1+k_2-2}<0.11\sqrt\delta$, so $\ell-2>-0.11\sqrt\delta-0.008\,\delta$ and $\ell-2<0.11\sqrt\delta+0.016\,\delta$. Since $K_i$ is independent, the edges inside $\cnn{x_i}$ join $\cnn{x_i}\setminus K_i$ to $\cnn{x_i}$, so $e(\cnn{x_i})\le k_ig_i+\frac12g_i^2$. With $\delta<1.28$, that is, $\delta<\sqrt{1.28}\sqrt\delta$, and $0.11+0.016\sqrt{1.28}<0.14$, $0.014+\frac12\cdot0.016^2\cdot1.28<0.0142$, this gives
\[
\abs{\ell-2}<0.11\sqrt\delta+0.016\,\delta<0.14\sqrt\delta,\qquad\Lambda\le X+\tfrac12(g_1+g_2)^2<0.014\,\delta+\tfrac12(0.016\,\delta)^2<0.0142\,\delta .
\]
Also $e(P)\le e(\cnn{x_1})+e(\cnn{x_2}\setminus \cnn{x_1})+\abs{\cnn{x_1}}\abs{\cnn{x_2}\setminus \cnn{x_1}}\le\Lambda+\frac14\ell^2$.

\para{The cut.} Let $J=G-P$, the common neighborhood of the adjacent vertices $x_1,x_2$. Then $\omega(J)\le8$ and $\abs{V(J)}=10-\ell$. Put $T_J=\frac7{16}(10-\ell)^2$, so that $\Def[8](J)=T_J-e(J)\ge0$ by Lemma~\ref{lem:prelim:ms}. Put all of $P$ on one side together with three uniformly random color classes of an optimal $8$-coloring of $J$, and the other five classes on the other side. The edges inside $P$ and inside the classes are monochromatic. An edge between $P$ and $J$ is monochromatic with probability $\frac38$, and an edge between two distinct classes of $J$ with probability $\frac3{8}\cdot\frac27+\frac58\cdot\frac47=\frac{13}{28}$. Hence
\begin{align*}
\Dt[2](G)&\le e(P)+\tfrac38e(P,V(J))+\Dt[8](J)+\tfrac{13}{28}\bigl(e(J)-\Dt[8](J)\bigr)\\
&=e(P)+\tfrac38e(P,V(J))+\tfrac{13}{28}e(J)+\tfrac{15}{28}\Dt[8](J).
\end{align*}
By~\eqref{eq:flags:q0} at rank eight, $\Dt[8](J)\le\qzero\Def[8](J)$. As $\frac{13-15\qzero}{28}>\frac1{30}$ and $\Def[8](J)\ge0$,
\[
\tfrac{13}{28}e(J)+\tfrac{15}{28}\Dt[8](J)\le\tfrac{13}{28}T_J-\tfrac{13-15\qzero}{28}\Def[8](J)\le\tfrac{13}{28}T_J-\tfrac1{30}\Def[8](J)=\bigl(\tfrac{13}{28}-\tfrac1{30}\bigr)T_J+\tfrac1{30}e(J).
\]
Insert this, and then $e(J)=e(G)-e(P)-e(P,V(J))$, $\frac38-\frac1{30}=\frac{41}{120}$ and $\frac{13}{28}-\frac1{30}=\frac{181}{420}$:
\[
\Dt[2](G)\le\tfrac1{30}e(G)+\tfrac{29}{30}e(P)+\tfrac{41}{120}e(P,V(J))+\tfrac{181}{420}T_J .
\]
Now $e(G)=45-\frac\delta2$, $e(P)\le\Lambda+\frac14\ell^2$, $e(P,V(J))\le\ell(10-\ell)$ and $\frac{181}{420}T_J=\frac{181}{960}(10-\ell)^2$, and all coefficients are positive, so
\[
\Dt[2](G)\le\tfrac32-\tfrac\delta{60}+\tfrac{29}{30}\Lambda+g(\ell),\qquad g(\ell)=\tfrac{29}{120}\ell^2+\tfrac{41}{120}\ell(10-\ell)+\tfrac{181}{960}(10-\ell)^2 .
\]
The quadratic $g$ has leading coefficient $\frac{29}{120}-\frac{41}{120}+\frac{181}{960}=\frac{17}{192}$, value $g(2)=\frac{29}{30}+\frac{82}{15}+\frac{181}{15}=\frac{37}2$ and derivative $g'(2)=\frac{29}{30}+\frac{41}{20}-\frac{181}{60}=0$ at $\ell=2$. So $g(\ell)=\frac{37}2+\frac{17}{192}(\ell-2)^2$. With $\Lambda<0.0142\,\delta$ and $(\ell-2)^2<0.0196\,\delta$,
\[
\Dt[2](G)<20-\Bigl(\tfrac1{60}-\tfrac{29}{30}\cdot0.0142-\tfrac{17}{192}\cdot0.0196\Bigr)\delta=20-\tfrac{2891}{2400000}\,\delta<20,
\]
because $\delta>0$. This contradicts $\Dt[2](G)\ge20$ and proves Proposition~\ref{prop:k11:main}, and with it Theorem~\ref{thm:k11:main}.\qed

\subsection{Equality}\label{sec:k11:equality}

\begin{corollary}\label{cor:k11:equality}
Let $G$ be a $K_{11}$-free graph on $n\ge1$ vertices with $\Dt[2](G)=\frac15n^2$. Then $10\mid n$ and $G=T_{10}(n)$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:k11:main} and $\kap[10]=\frac15$, the hypothesis of Lemma~\ref{lem:ext:equality} holds for $t=10$, and part~(c) of that lemma is the assertion.
\end{proof}

\begin{remark}\label{rem:k11:lean}
The proof of Theorem~\ref{thm:k11:main}, including both parts of Finite calculation~\ref{lem:k11:calc} and the inputs~\eqref{eq:flags:q0} (at ranks eight, nine and ten) and~\eqref{eq:k11:small}, has been formalized in Lean (Section~\ref{sec:verification} and Appendix~\ref{app:lean}), with the constants $\qzero$, $1.278$ and $1.2695$ used here. The formal proof differs from the text in several places, each time by proving a weaker but sufficient intermediate statement: it proves the bound directly, starting from a counterexample of least integer total mass, instead of proving Proposition~\ref{prop:k11:main} for extremal weightings; it proves the surplus bound of Lemma~\ref{lem:k11:surplus} in the form $1000\sum_{x\in C}(4\abs{I_x}-3s_x)_+>109\abs{V(G)}$; it replaces the exact real root used in Section~\ref{sec:k11:exchange} by a rational approximation with explicit slack; it uses the overlap bound $\beta\le0.02\delta$ and an adjacency probability of at least $\frac{479}{500}$ where the text proves stronger estimates; and it exports the first calculation in the weaker form $\delta\le1.28$. The characterization of equality, Corollary~\ref{cor:k11:equality}, is a hand proof and is not formalized.
\end{remark}

\part{Conclusion}
\section{Proof of Theorem~\ref{thm:intro:A}}\label{sec:part:assembly}
We now collect the results of Parts~II--V. Ranks with a large enough saving are handled by the conversion lemma and Theorem~\ref{thm:intro:C}, and the ranks $t=6,8$ by Part~V; at rank $10$, Part~V supplies the characterization of equality. At rank five the saving of Theorem~\ref{thm:intro:C}(a) equals the threshold of the conversion lemma, and the characterization of equality needs the following strict form of the argument.

\begin{lemma}\label{lem:asm:five}
Let $G$ be a weighted graph with $\omega(G)\le5$ and $\Dt[5](G)\le\frac45\Def[5](G)$. If $\Dt[2](G)=\frac4{25}\abs{V(G)}^2$, then $\Def[5](G)=0$; that is, the vertices of positive mass induce a complete $5$-partite graph whose five parts all have mass $\abs{V(G)}/5$. In particular, if $G$ is a graph on $n$ vertices with $\omega(G)\le5$ and $\Dt[2](G)=\frac4{25}n^2$, then $5\mid n$ and $G=T_5(n)$.
\end{lemma}

\begin{proof}
Write $m=\abs{V(G)}$, and let $s=\Dt[5](G)$ be the weight of the edges inside the classes of an optimal partition into five classes. As $\Def[5](G)=\frac25m^2-e(G)$, Lemma~\ref{lem:part:group}(b) with $t=5$ and the hypothesis $s\le\frac45\Def[5](G)$ give
\[
\frac4{25}m^2=\Dt[2](G)\le\frac25e(G)+\frac12s\le\frac25e(G)+\frac25\Def[5](G)=\frac25e(G)+\frac25\Bigl(\frac25m^2-e(G)\Bigr)=\frac4{25}m^2 .
\]
So equality holds throughout; in particular $\Dt[2](G)=\frac25e(G)+\frac12s$, and since the inequality of Lemma~\ref{lem:part:group}(b) is strict when $s>0$, we get $s=0$. Then the first inequality reads $\frac4{25}m^2\le\frac25e(G)$, that is, $\Def[5](G)=\frac25m^2-e(G)\le0$. Since $\omega(G)\le5$, Lemma~\ref{lem:prelim:ms} gives $\Def[5](G)\ge0$, so $\Def[5](G)=0$, and the case of equality in Lemma~\ref{lem:prelim:ms} gives the structure of $G$. For a graph $G$ on $n$ vertices with $\omega(G)\le5$, Theorem~\ref{thm:intro:C}(a) gives $\Dt[5](G)\le\frac45\Def[5](G)$, and the same case of equality gives $5\mid n$ and $G=T_5(n)$ (for $n=0$ as well).
\end{proof}

For even ranks the grouping of Lemma~\ref{lem:part:group}(a) splits no class and has no strict form, so this argument does not apply at rank $10$.

\medskip
Let $t\ge3$, $t\ne4$, and let $G$ be a $K_{t+1}$-free graph on $n$ vertices, with unit masses. Recall the threshold $h_t$ of Corollary~\ref{cor:part:threshold}: $h_t=\frac1t$ for odd $t$ and $h_t=\frac2t$ for even $t$.

\para{The upper bound.}
\begin{itemize}[leftmargin=*]
\item $t=3$: this is Sudakov's theorem~\cite{Sudakov07}.
\item $t=6$ and $t=8$: Theorems~\ref{thm:k7:main} and~\ref{thm:k9:main}.
\item $5\le t\le34$ and $t\notin\{6,8\}$: by Theorem~\ref{thm:intro:C}(a), $\Dt(G)\le(1-a)\Def(G)$ with $a=\frac15$. For odd $t\ge5$ we have $h_t=\frac1t\le\frac15$, and for even $t\ge10$ we have $h_t=\frac2t\le\frac15$, so $a\ge h_t$, and Corollary~\ref{cor:part:threshold} gives
\begin{equation}\label{eq:part:strict}
\Dt[2](G)\le\kap n^2-b_t(a-h_t)\Def(G)\le\kap n^2 ,
\end{equation}
as $\Def(G)\ge0$ by Lemma~\ref{lem:prelim:ms}. For $t=10$ the bound is also Theorem~\ref{thm:k11:main}.
\item $t\ge35$: by Theorem~\ref{thm:intro:C}(b) in the form~\eqref{eq:flags:q0}, $\Dt(G)\le(1-a)\Def(G)$ with $a=1-\qzero=\frac{19823}{100000}>\frac16$. Here $h_t\le\frac1{35}$ for odd $t$ and $h_t\le\frac2{36}=\frac1{18}$ for even $t$, so $a>\frac16>h_t$, and Corollary~\ref{cor:part:threshold} gives~\eqref{eq:part:strict} with this $a$.
\end{itemize}
The argument using Theorem~\ref{thm:intro:C}(b) also applies to all odd $t\ge7$ and all even $t\ge12$, since then $h_t\le\frac17$ or $h_t\le\frac16$, respectively. So Theorem~\ref{thm:intro:C}(a) is needed only at rank $t=5$; at rank $t=10$ it gives a second proof of the bound of Theorem~\ref{thm:k11:main}.

\para{Attainment.} If $t\mid n$, then $\Dt[2](T_t(n))=\kap n^2$ by Lemma~\ref{lem:part:turan}.

\para{Equality.} Suppose that $\Dt[2](G)=\kap n^2$. If $n=0$, then $t\mid n$ and $G=T_t(0)$ is the empty graph, so let $n\ge1$. For $t=3$, Sudakov~\cite{Sudakov07} proved that $G$ is the complete tripartite graph with parts of size $n/3$, that is, $3\mid n$ and $G=T_3(n)$. For $t=5$ the conclusion that $5\mid n$ and $G=T_5(n)$ is Lemma~\ref{lem:asm:five}, as $\kap[5]=\frac4{25}$. For $t=6$, $8$ and $10$ it is part of Theorem~\ref{thm:k7:main}, Theorem~\ref{thm:k9:main} and Corollary~\ref{cor:k11:equality}, respectively. In the remaining cases, that is, for odd $t\ge7$ and even $t\ge12$, inequality~\eqref{eq:part:strict} holds with some $a>h_t$: with $a=\frac15$ if $t\le34$, because $h_t\le\frac17$ for odd $t\ge7$ and $h_t\le\frac16$ for even $t\ge12$, and with $a=1-\qzero$ if $t\ge35$. As $b_t>0$, equality in~\eqref{eq:part:strict} and $\Def(G)\ge0$ give $\Def(G)=0$, and the case of equality in Lemma~\ref{lem:prelim:ms} gives $t\mid n$ and $G=T_t(n)$. This proves Theorem~\ref{thm:intro:A}. \qed

\begin{remark}[Rooted-edge certificates for $K_6$ and $K_4$]\label{rem:asm:k6}
The case $t=5$ of Theorem~\ref{thm:intro:A}, including its equality case, also has a proof that does not use Theorem~\ref{thm:intro:C}. It uses the cut rooted at an edge of Remark~\ref{ex:flags:edge} with $k=5$, in which the common neighborhood of the edge, a $K_4$-free graph, is cut with Sudakov's bound, and a flag algebra certificate on six positions that also has positive slack on the graph $K_{2,2}\sqcup2K_1$, which forces the extremal graphs to be complete multipartite: if $ab$ is an edge and $c$ is adjacent to neither $a$ nor $b$, then sampling $(a,b,a,b,c,c)$ gives this graph with positive probability, so at equality reflexive nonadjacency is transitive. A second certificate of the same kind, with $k=3$ and the trivial bound $\Dt[2]=0$ for edgeless graphs, gives a self-contained proof of Sudakov's theorem for $K_4$-free graphs, including its equality case. We do not use these proofs. Both certificates are part of the certificate archive (Section~\ref{sec:verification}), where two independent exact programs check them; a Lean program also evaluates their finite checks, but the reduction from these finite checks to the graph theorems is not formalized.
\end{remark}
\section{Computations and formal verification}\label{sec:verification}

Several proofs in this paper end in a finite inequality checked by computer. This section lists them, says how each was checked, and records what has been formalized in Lean. Every certificate consists of exact rational (in fact mostly integer) data; checking it needs no optimization software and no floating-point arithmetic. The data formats are described in Appendices~\ref{app:encoding}, \ref{app:cert:k7}, \ref{app:cert:k9}, \ref{app:cert:k11} and~\ref{app:furedi}, and, for Sections~\ref{sec:k5u} and~\ref{sec:sharp} and Remark~\ref{rem:asm:k6}, in the companion document of the certificate archive (see the paragraph \emph{Data} below).

\paragraph{Checkers.}
Table~\ref{tab:verification} lists, for each result that depends on a computation, the certificates it uses and how they were checked. ``Python'' means an exact checker using rational arithmetic only. ``Lean'' means that the statement of the theorem, not only the finite inequality, is proved in Lean~4, for graphs and for natural-number masses (real masses then follow by Corollary~\ref{cor:prelim:transfer}); see Appendix~\ref{app:lean} for the precise statements and the trusted base.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}p{3.2cm}p{4.7cm}p{6.2cm}@{}}
\toprule
result & certificates & checked by \\
\midrule
Theorem~\ref{thm:k5:construction} ($K_5$, lower bound) & none (hand proof) & exact Python computation of $D_2=255$ for $k=1$ over all class colorings ($2^{14}$ up to exchanging the two colors); Lean for every $k\ge1$, including the reduction from arbitrary colorings to colorings constant on the classes and the check of the $2^{14}$ class colorings \\
Theorem~\ref{thm:k5:upper} ($K_5$, upper bound of Theorem~\ref{thm:intro:B}) & six nine-position certificates in seven density windows (Finite calculation~\ref{calc:k5u:cert}) & exact program supplied with the certificates (C++ with $128$-bit integers and overflow checks, and an integer driver), rerun by us; independent recount of the $245440$ graphs and direct evaluation at the maximizing graphs (Remark~\ref{rem:k5u:check}); no second exhaustive checker; not in Lean \\
Corollary~\ref{cor:k5d:fallback} (weaker $K_5$ upper bound) & the four affine rank-four certificates of Section~\ref{sec:k5d} & the four affine certificates, in Lean (as part of the $K_7$ proof); the final deduction from the affine bound and a random cut by hand \\
Theorem~\ref{thm:k7:main} ($K_7$) & 15 rank-six and 7 rank-four certificates (Appendix~\ref{app:cert:k7}) & Lean, including the equality case \\
Theorem~\ref{thm:k9:main} ($K_9$) & three order-seven certificates (Appendix~\ref{app:cert:k9}) & exact Python checker; Lean, including the equality case, with a related but different finite calculation (Appendix~\ref{app:cert:k9}) \\
Theorem~\ref{thm:k11:main} ($K_{11}$) & two six-position calculations (Appendix~\ref{app:cert:k11}) & Lean (bound and attainment; the equality case, Corollary~\ref{cor:k11:equality}, by hand) \\
Theorem~\ref{thm:uniform:main} (Theorem~\ref{thm:intro:C}(b)) & one certificate with 5520 coordinates (Appendix~\ref{app:furedi}) & exact Python checker and Lean for the constant $\qval$; Lean also for the weaker constant $\tfrac{80177}{100000}$ \\
Theorem~\ref{thm:sharp:main} (Theorem~\ref{thm:intro:C}(a)) & one certificate with 5520 coordinates for the ranks $3\le t\le34$ and one five-position certificate for rank two (Sections~\ref{sec:sharp} and~\ref{sec:uniform}) & Lean, for natural-number masses; exact Python program supplied with the certificates, rerun by us \\
Remark~\ref{rem:asm:k6} (alternative proofs for $K_6$ and $K_4$, not used) & two six-position rooted-edge certificates & two independent exact Python checkers; Lean evaluation of the finite checks only \\
\bottomrule
\end{tabular}
\caption{Computer-assisted steps. Apart from Sudakov's case $t=3$, the remaining cases of Theorem~\ref{thm:intro:A} follow from Theorem~\ref{thm:intro:C} by Lemma~\ref{lem:part:group}, which is proved by hand: the case $t=5$, with the equality case of Lemma~\ref{lem:asm:five}, from Theorem~\ref{thm:sharp:main}, and all odd ranks $t\ge7$ and all even ranks $t\ge12$ (that is, $K_8$, $K_{10}$ and $K_{t+1}$ for $t\ge11$) from Theorem~\ref{thm:uniform:main} (for $t\le34$ also from Theorem~\ref{thm:sharp:main}). At $t=10$ the bound follows both from Theorem~\ref{thm:sharp:main} and from Theorem~\ref{thm:k11:main}.}
\label{tab:verification}
\end{table}

\paragraph{Formal verification.}
The Lean proofs of Theorems~\ref{thm:k7:main}, \ref{thm:k9:main} and~\ref{thm:k11:main} are unconditional: the final graph theorems are proved in Lean from first principles. The formal proofs follow the arguments of Sections~\ref{sec:ext}--\ref{sec:k11} but not line by line: they replace the extremal weightings of Section~\ref{sec:ext} by counterexamples of least integral mass, and some of their finite expressions differ from the ones checked by the Python programs and described in the appendices (for $K_9$ the Lean certificates use the grouping coefficient $\qzero$ where the Python ones use $1$, with compensating rows for all grouping parts of \texttt{pairM} rows, leaving five uncompensated \texttt{plain} rows in the third file). The Python and Lean checks of the $K_9$ certificates are carried out separately: for the first two files the unrounded functions agree, and for the third the two functions differ by terms whose coefficients take both signs, so neither finite check implies the other. Each check, together with its own reduction to the finite inequality (in Section~\ref{sec:k9} for the Python check, in Lean for the formal one), proves the graph theorem, and the numerical margins of the $K_9$ certificates reported in Appendix~\ref{app:cert:k9} refer to the Python evaluation. They include their own versions of the auxiliary inequalities of Sections~\ref{sec:ext}--\ref{sec:k5d}, a proof of Theorem~\ref{thm:uniform:main} for natural-number vertex weights with the constant $\frac{80177}{100000}$ in place of $\qval$ (the extension to real weights is Corollary~\ref{cor:prelim:transfer}), and the evaluation of all their certificates. They use Lean's \texttt{native\_decide} for the large finite checks, so the trusted base includes the Lean compiler (Appendix~\ref{app:lean}). A fourth project proves Theorem~\ref{thm:sharp:main} for natural-number masses and every rank $1\le t\le34$, with the same trusted base. The formal arguments for Theorem~\ref{thm:intro:C} prove all their own base cases: the sharp proof uses a separate five-position certificate at rank two and its main certificate from rank three on (Remark~\ref{rem:sharp:lean}), and the uniform proofs start at rank one and use their general step from rank two on. Neither assumes the results of~\cite{HLMNV21}. A fifth project proves Theorem~\ref{thm:uniform:main} itself, with the constant $\qval$, for natural-number masses (Remark~\ref{rem:fu:lean}). The $K_7$ project also proves the random-cut inequality~\eqref{eq:prelim:half} and the affine bound of Theorem~\ref{thm:k5d:affine}, the two inputs of Corollary~\ref{cor:k5d:fallback}; the short deduction of the corollary is by hand. A separate small Lean project verifies Theorem~\ref{thm:k5:construction} for every $k\ge1$: the blow-up $G(4k,k,10k)$ is $K_5$-free and has $45k$ vertices and $693k^2$ edges, every $2$-coloring of its vertices has at least $255k^2$ monochromatic edges, counted by pairs of classes, an explicit coloring has exactly $255k^2$, and $255k^2=\frac{17}{135}(45k)^2$. The general formula of Proposition~\ref{prop:k5c:family} is proved only by hand. Not yet formalized are the reduction of Lemma~\ref{lem:part:group} (and hence the cases of Theorem~\ref{thm:intro:A} that rest on it, among them the case $t=5$ and Lemma~\ref{lem:asm:five}), the equality case of the $K_{11}$ bound (Corollary~\ref{cor:k11:equality}), and the upper bound of Theorem~\ref{thm:k5:upper}.

\paragraph{Data.}
The certificates, the checkers, the Lean projects and a companion document are collected in a certificate archive, available at \archiveref. The companion document (the file \texttt{certificates.tex} of the archive) defines the encodings, signs, normalizations and file formats of all certificates, and relates them to the statements of this paper.
\section{Open problems}\label{sec:open}

\paragraph{The exceptional clique.} By Theorem~\ref{thm:intro:B},
\[
\frac{17}{135}\le\sup\Bigl\{\frac{\Dt[2](G)}{n^2}:\ \omega(G)\le4,\ n=\abs{V(G)}\ge1\Bigr\}<\frac{15849}{125000}=0.126792 ,
\]
and the gap between the two bounds is $\frac{15849}{125000}-\frac{17}{135}=\frac{2923}{3375000}$. We do not know whether the blow-ups of the $45$-vertex graph of Theorem~\ref{thm:k5:construction} are optimal. Under the additional assumption that the independence number is $o(n)$, the answer is $\frac1{18}$, by a theorem of Balogh, Chen and Lidick\'y~\cite{BCC26}.

\begin{question}
Determine $\sup\Dt[2](G)/n^2$ over all $K_5$-free graphs $G$. Is it $\frac{17}{135}$?
\end{question}

\paragraph{The multipartite saving.} By Theorem~\ref{thm:intro:C}(a) and Proposition~\ref{prop:sharp:pentagon}, the largest saving $a$ in $\Dt\le(1-a)\Def$ is exactly $\frac15$ at every rank $2\le t\le34$. For $t\ge35$ we only know that it lies between $\aval$ and $\frac15$. The proof of Theorem~\ref{thm:sharp:main} uses the bound $t\le34$ in three estimates (Section~\ref{sec:sharp:outline}), and we do not know how to remove it. For Theorem~\ref{thm:intro:A}, a saving larger than $\frac1{18}$ suffices at all ranks $t\ge35$, by Corollary~\ref{cor:part:threshold}.

\begin{question}[Hu, Lidick\'y, Martins, Norin and Volec~\cite{HLMNV21}]
Is it true that $\Dt(G)\le\frac45\Def(G)$ for every $t\ge35$ and every $K_{t+1}$-free graph $G$?
\end{question}

At rank five the sharp saving gives both the bound of Theorem~\ref{thm:intro:A} and its equality case (Lemma~\ref{lem:asm:five}). At rank $10$ it gives the bound, but the grouping of Lemma~\ref{lem:part:group}(a) splits no class, so the argument of Lemma~\ref{lem:asm:five} does not apply, and our proof of the equality case for $K_{11}$ (Corollary~\ref{cor:k11:equality}) needs the analysis of Section~\ref{sec:k11}. We do not know whether the equality case for $K_{11}$ can be derived from Theorem~\ref{thm:intro:C}(a) directly, for instance by a characterization of the graphs with $\Dt[10]=\frac45\Def[10]$.

\paragraph{Triangle-free graphs.} Erd\H{o}s's conjecture $\Dt[2](G)\le n^2/25$ for triangle-free graphs remains open; the best known general bound is $\Dt[2](G)\le 2n^2/47$, due to Balogh, Clemen and Lidick\'y~\cite{BCL21}. The conjecture lies outside the range of Conjecture~\ref{conj:intro:sudakov}, since $\kap[2]=0$, and our methods give nothing new there: at rank two the $t$-partite problem is the bipartite problem itself, and the partition step of Lemma~\ref{lem:part:group} is void.

\paragraph{Finite statements.} Theorem~\ref{thm:intro:A} concerns the quadratic bound $\kap n^2$, which the Tur\'an graph attains when $t\mid n$. It would be interesting to determine, for each $t\ge3$ with $t\ne4$ and all $n$, the largest bipartite distance of a $K_{t+1}$-free graph on $n$ vertices, and to decide whether it is always attained by a complete $t$-partite graph.

\paragraph{Formalization.} The proofs of the cases $K_7$, $K_9$ and $K_{11}$ are formally verified (Section~\ref{sec:verification}), except the characterization of equality for $K_{11}$ (Corollary~\ref{cor:k11:equality}), and so are Theorem~\ref{thm:intro:C}(a) and Theorem~\ref{thm:intro:C}(b) with the coefficient $\frac{80177}{100000}$. Formalizing the equality case for $K_{11}$ and, for the ranks obtained by conversion, the partition lemma together with the strict deficit deduction, Lemma~\ref{lem:asm:five}, the Tur\'an equality criterion and balanced attainment used in Section~\ref{sec:part:assembly}, would make all of Theorem~\ref{thm:intro:A} except the case $t=3$, which is Sudakov's theorem, formally verified. The upper bound alone gives no classification of the cases of equality. The constant $\qval$ is not needed for this: the formalized coefficient $\frac{80177}{100000}$ already gives a saving larger than $\frac16$, which suffices at all ranks $t\ge7$ with $t\ne8,10$, and the formalized Theorem~\ref{thm:intro:C}(a) covers the ranks $5$ and~$10$. For $t=3$, the finite check of the rooted-edge certificate of Remark~\ref{rem:asm:k6} is evaluated in Lean, but its reduction to the graph theorem is not formalized. For Theorem~\ref{thm:intro:B}, Lean verifies the lower bound for the graphs $G(4k,k,10k)$ of Theorem~\ref{thm:k5:construction}, for every $k\ge1$, counting monochromatic edges by pairs of classes; the general formula for the family $G(a,b,z)$ is proved only by hand, and the upper bound is not formally verified.

\appendix
\section{Encodings of graphs and flags}\label{app:encoding}

This appendix fixes the conventions that the certificate files and their checkers use for the objects of Section~\ref{sec:flags}. They apply in full to the seven-position certificates of rank four, six and eight (Sections~\ref{sec:k5d}, \ref{sec:k7} and~\ref{sec:k9}). The six-position calculations of Appendix~\ref{app:cert:k11} use the same graph codes and masks, with their own evaluator. The certificate of Theorem~\ref{thm:uniform:main} has its own encoding (Appendix~\ref{app:furedi}). The nine-position certificates of Section~\ref{sec:k5u} use triangular \emph{adjacency} bits $W_{ij}$, rather than the missing-edge bits below, both in graph codes and in masks, together with their own flag indices and scales; their format is described in the subsection ``Nine positions'' of the companion document of the certificate archive (Section~\ref{sec:verification}). Since a mask determines its complement, this changes only the indexing, but a rule or a Gram factor must be read with the encoding of its own file. By Lemma~\ref{lem:flags:average}(c), the coefficients $c_F(H)$ do not depend on where the terms of $F$ are placed among the positions. The indexing of flags in squares, on the other hand, is part of the data: a Gram factor $R$ refers to extensions by their index, so a certificate must be evaluated with the conventions below.

\para{Labeled graphs.} A graph on the positions $0,\dots,N-1$ (in the certificates $N=7$, or $N=6$ in Appendix~\ref{app:cert:k11}) is encoded by the integer
\begin{equation}\label{eq:enc:code}
z=\sum_{0\le i<j<N}(1-W_{ij})\,2^{\binom j2+i},
\end{equation}
where $W_{ij}$ is the adjacency indicator. Thus a bit equal to one records a \emph{missing} edge, and the pairs are ordered $01,02,12,03,13,23,\dots$, that is, by the larger position first. For $N=7$ there are $21$ bits and $2^{21}$ codes. Because the sampling is with replacement, two positions that carry the same vertex of $G$ are nonadjacent, and their bit is one; no other convention for repeated vertices is needed. The code of the type induced on the roots $0,\dots,s-1$ consists of the lowest $\binom s2$ bits of $z$.

\para{Masks.} For a type with $s$ roots, the mask of a fresh position $j\ge s$ is
\begin{equation}\label{eq:enc:mask}
\sum_{i<s}(1-W_{ij})\,2^i ,
\end{equation}
the integer whose binary digits are the bits $\binom j2,\dots,\binom j2+s-1$ of $z$. It encodes the set $I(j)$ of Definition~\ref{def:flags:sample}, the roots that are nonadjacent or equal to the vertex at position $j$.

For example, let $N=3$ with $W_{01}=W_{12}=1$ and $W_{02}=0$, as happens when $X_0=X_2$ and $X_0X_1\in E(G)$. Then $z=2$, the type on the roots $0,1$ (an edge) has code $0$, and the mask of position $2$ is $1$, that is, $\{0\}$.

\para{Unlabeled graphs and averaging.} The code of an unlabeled graph is the least code of its labelings. Let $\mathcal O_H$ be the set of codes of the labelings of a graph $H$; it has $N!/\abs{\mathrm{Aut}(H)}$ elements, and each of them arises from exactly $\abs{\mathrm{Aut}(H)}$ of the $N!$ permutations of the positions. Hence
\[
c_F(H)=\frac1{\abs{\mathcal O_H}}\sum_{z\in\mathcal O_H}F(z).
\]
Codes of graphs containing $K_{k+1}$ have probability zero and need not be evaluated. How each checker evaluates or bounds these averages is described in the appendix of the certificate concerned. For $N=7$ there are $1044$ orbits; $1043$ of them are $K_7$-free and $986$ are $K_5$-free.

\para{Flags in squares.} A square term of Lemma~\ref{lem:flags:gram} with $s$ roots and blocks of $j$ fresh positions is specified by the type code and an integer matrix $R$; it contributes $\sum_{a,b}(R^{\mathsf T}R)_{ab}\,g_a^{(1)}g_b^{(2)}$, where $g_a$ is the indicator that the block induces, together with the roots, the extension with index $a$. Each factor of a product occupies its own consecutive block of positions after the roots, and the two blocks of a square follow each other. The flags are indexed as follows.
\begin{itemize}[leftmargin=*]
\item $j=1$: the index is the mask~\eqref{eq:enc:mask} of the fresh position ($2^s$ flags).
\item $j=2$: if $u\le v$ are the two masks in increasing order and $e$ is the \emph{adjacency} bit of the two fresh positions, the index is $v(v+1)+2u+e$. For $s$ roots this numbers the $2^s(2^s+1)$ unordered extensions consecutively; for $s=3$ there are $72$.
\item $j=3$ and $s=1$: relabel the three fresh positions so as to minimize the four-position code, keeping the root first; the index is the rank, starting at $0$, of this minimum in the increasing list of the $20$ possible minima.
\end{itemize}
\section{The savings in the \texorpdfstring{$t$}{t}-partite problem: the remaining proofs}\label{app:furedi}
This appendix completes the joint proof of Theorems~\ref{thm:sharp:main} and~\ref{thm:uniform:main} given in Section~\ref{sec:uniform}. As there, every statement holds in both columns of Table~\ref{tab:fu:params} unless it is marked as belonging to the sharp case.
\begin{itemize}[leftmargin=*]
\item Appendix~\ref{app:fu:repair} proves the independent set lemma, Lemma~\ref{lem:fu:repair}, by one argument for both cases, reduced to finitely many exact polynomial inequalities.
\item Appendix~\ref{app:fu:clock} (sharp case) proves the two refinements of the moment constraints that come from driving the process by a Poisson clock of rate $34$: conditioning on the number of ticks (Lemma~\ref{lem:fu:ticks}) and the transition squares (Lemma~\ref{lem:fu:transition}).
\item Appendix~\ref{app:fu:cycle} (sharp case) proves the five-cycle inequality, Proposition~\ref{prop:fu:cycle}.
\item Appendix~\ref{app:fu:dictionary} specifies every coordinate of Finite calculation~\ref{calc:fu:exact} and every family of scalar rows and matrix blocks that contributes to its certificates, in both cases, and proves the auxiliary inequalities not derived in Section~\ref{sec:uniform}.
\item Appendix~\ref{app:fu:polynomials} states the polynomial inequalities used in the recoloring estimate and shows why the finite checks prove them.
\item Appendix~\ref{app:fu:check} summarizes the exact verification of Finite calculation~\ref{calc:fu:exact}.
\end{itemize}
The first three parts prove mathematical statements used in Section~\ref{sec:uniform}; the finitely many numerical inequalities that occur in these proofs are exact rational computations. Those of the first two parts are part of the verification summarized in Appendix~\ref{app:fu:check}. For the third part, the checker of Appendix~\ref{app:fu:check} verifies the conclusion of the scalar argument for the five-cycle inequality independently on the range supplied by the mass cap $H$, by exact minimization of quadratic functions over polyhedral regions; the six supporting lines used in Appendix~\ref{app:fu:cycle} are those of the Lean proof. The certificates, their data formats and the checkers belong to the accompanying data (Section~\ref{sec:verification}).

\subsection{Proof of the independent set lemma}\label{app:fu:repair}
We prove the two inequalities of Lemma~\ref{lem:fu:repair} for the extremal counterexample $G$. The plan is as follows. If an inequality fails, we choose an extremal independent set $K$ and a vertex $v\in K$, reserve one color for $K$ and part of the rest of $\cnn{v}$, and make induction applicable to the remaining graph by deleting a few edges; optimizing this choice gives~\eqref{eq:fu:Rmean}. Exchanging vertices with members of $K$ at all levels of a threshold gives the opposite inequality~\eqref{eq:fu:exchange}, and a finite list of exact polynomial checks (Appendix~\ref{app:fu:scalar}) shows that the two are incompatible. The construction, its optimization and the exchange do not use the extremal counterexample; we state them as Lemma~\ref{lem:fu:exchange}. Section~\ref{sec:k11} proves a rank-ten analogue of this construction separately.

The letters $B,C,D,K,P,Q,R,S,T,U,X,Z$, and $a,b,k,u,\tau,\iota,p,y$, as well as $\eta_z$ and $\delta_{\mathrm{rep}}$, have a meaning local to this appendix; in particular $S$ and $\eta_z$ are unrelated to the statistic $S_x$ and the parameter $\eta$ of Section~\ref{sec:fu:local}. The argument is the same in both columns of Table~\ref{tab:fu:params}; only the constants $q$, $c$, $c_2$ and $H_{\mathrm{rep}}$ differ. It uses the induction hypothesis only at rank $t-1$, and only in the affine form~\eqref{eq:fu:upper}, so the parameter $\delta$ of Section~\ref{sec:fu:local} does not occur. A deleted edge is paid for at the price $H_{\mathrm{rep}}=1+\frac1q$ of Table~\ref{tab:fu:params}. In the uniform case this equals the mass cap $H$; in the sharp case $H_{\mathrm{rep}}=\frac94$, whereas $H=\frac{102}{47}$.

\subsubsection{A reserved color and exchanges at all levels}\label{app:fu:exchange}
Let $t\ge2$, let $G$ be a weighted graph with positive masses and $\omega(G)\le t$, and let $s_x=\abs{\cnn{x}}$ and $e(P)$ be as in Section~\ref{sec:fu:weights}. Fix $\tau>0$ and $\zeta\ge1$, and put $H_{\mathrm{rep}}=1+\zeta$ (in the application below $\zeta=1/q$). A \emph{repair} consists of a weighted graph $G'$ obtained from $G$ by splitting vertices into twins, a set $P\subseteq V(G')$, and a set of edges of $G'-P$, of total weight $Q$, whose deletion leaves a graph of clique number at most $t-1$. Its \emph{value} is
\begin{equation}\label{eq:fu:Xi}
\Xi_\zeta(P,Q)=\int_Ps_z\,d\mu_z-\ell^2+\tfrac12(\ell-\tau)^2-(\zeta-1)\,e(P)-H_{\mathrm{rep}}Q,\qquad \ell=\abs P,
\end{equation}
where $s$ and $e$ are computed in $G'$. A twin has the same closed non-neighborhood mass as the original vertex, and splitting does not change the clique number (Lemma~\ref{lem:prelim:twins}(a)). In the applications every repair has a value below a given bound, since otherwise reserving one color for $P$ and coloring the rest by induction would be too cheap.

\begin{lemma}\label{lem:fu:exchange}
Let $K$ be a nonempty independent set of $G$, let $v\in K$ satisfy $s_v=\min_{y\in K}s_y$, and put
\[
k=\abs K,\quad B=\cnn{v}\setminus K,\quad R=\abs B,\quad b=\tau-k,\quad h_y=s_y-k-R\ \ (y\in K),\quad Z=\int_Kh_y\,d\mu_y .
\]
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item If $R=0$, there is a repair with value $Z+\frac12b^2$.
\end{enumerate}
Suppose $R>0$. For $z\in B$ put $d_z=\abs{N(z)\cap K}$ and $x_z=\abs{\cnn{z}\setminus K}-R$, so that $s_z=k+R+x_z-d_z$, and let $R+r_z$ be the minimum of $\abs{\cnn{w}\setminus K}$ over the neighbors $w\in K\cup B$ of $z$, with $r_z=+\infty$ if $z$ has no such neighbor.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*,resume]
\item For every $z\in B$,
\begin{equation}\label{eq:fu:offer}
d_zr_z\le Z\quad\text{if }d_z>0,\qquad r_w\le x_z\quad\text{for }w\in B\cap N(z).
\end{equation}
\item There are a repair and a number $u\in[0,R]$ such that, with $\theta=b+\zeta u$, for every $a\le k-H_{\mathrm{rep}}R$,
\begin{equation}\label{eq:fu:cost}
\Xi_\zeta(P,Q)\ge aR+Z+\tfrac12b^2+\tfrac\zeta2u^2-H_{\mathrm{rep}}\int_B\eta_z\,d\mu_z,\qquad \eta_z=\min\Bigl\{r_z,\ \frac{a+\theta-R+\zeta d_z-x_z}{H_{\mathrm{rep}}}\Bigr\}.
\end{equation}
\item Let $a$, $\theta$ and $\eta_z$ be as in~\textup{(c)}, let $\bar Z>0$ with $\bar Z\ge Z$, and let $S>0$ be the solution of $X(S)=S$, where $X(r)=a+\theta-R-H_{\mathrm{rep}}r+\zeta\bar Z/r$ for $r>0$. Put $U=\max(\{S\}\cup\{\eta_z:z\in B\})$ and $D=\bar Z/U$. Suppose that there are numbers $c'\ge0$ and $\delta'$ such that every independent set $I\ni v$ satisfies $\abs I\le k+\delta'-c'(d_z-x_z)$ for every $z\in I\cap B$. Then
\begin{equation}\label{eq:fu:tail}
\int_B(\eta_z-S)_+\,d\mu_z\le(U-S)\bigl(D+\delta'-c'(D-X(U))\bigr).
\end{equation}
Moreover, if $U>S$, then every $z\in B$ with $\eta_z=U$ satisfies $d_z\le D$ and $x_z\le X(U)-\zeta(D-d_z)$, and every neighbor $w\in B$ of $z$ satisfies $\eta_w\le x_z\le X(U)<S$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $K$ is independent, $K\subseteq\cnn{y}$ for every $y\in K$, so $\abs{\cnn{y}\setminus K}=s_y-k=R+h_y$; and $h_y\ge h_v=0$ by the choice of $v$.

(a) If $R=0$, then $K=\cnn{v}$, and $G-K$ is the neighborhood of $v$, which has clique number at most $t-1$. The repair with $G'=G$, $P=K$ and no deleted edges has $e(P)=0$, $\ell=k$, and value $\int_Ks_y\,d\mu_y-k^2+\frac12(k-\tau)^2=Z+\frac12b^2$.

(b) Let $d_z>0$. Then $z$ has a neighbor in $K$, so $r_z<\infty$. Every neighbor $y\in K$ of $z$ has $\abs{\cnn{y}\setminus K}=R+h_y$, so $r_z\le h_y$; integrating over the neighbors of $z$ in $K$, which have total mass $d_z$, gives $d_zr_z\le\int_{N(z)\cap K}h_y\,d\mu_y\le Z$, as $h\ge0$. If $w\in B\cap N(z)$, then $z$ is a neighbor of $w$ in $K\cup B$, so $R+r_w\le\abs{\cnn{z}\setminus K}=R+x_z$.

(c) \emph{The construction.} Fix numbers $\pi_z\in[0,1]$, $z\in B$, with $\pi_z=1$ whenever $r_z=+\infty$; we call such $z$ \emph{forced}. Split every $z\in B$ into twins of masses $\pi_z\mu_z$ and $(1-\pi_z)\mu_z$, the \emph{first} and the \emph{second twin} of $z$; this is $G'$. A twin may have mass zero; in particular the second twin of a forced vertex has mass zero. Let $T$ consist of the first twins, so that $u=\abs T=\int_B\pi_z\,d\mu_z\le R$, and let $P=K\cup T$. For every $z\in B$ with $r_z<\infty$ fix a neighbor $w(z)\in K\cup B$ attaining the minimum in the definition of $r_z$, and delete the edges from the second twin of $z$ to $\cnn{w(z)}\setminus P$. Their weight is at most $(1-\pi_z)\mu_z(R+r_z)$, since $\cnn{w(z)}\setminus P\subseteq\cnn{w(z)}\setminus K$, so in total
\[
Q\le\int_B(1-\pi_z)(R+r_z)\,d\mu_z .
\]
The remaining graph $J$ on $V(G')\setminus P$ has clique number at most $t-1$. Recall that the clique number refers to the vertices of positive mass, and that $\omega(G')=\omega(G)\le t$ by Lemma~\ref{lem:prelim:twins}(a). Consider a clique of $J$ with $t$ vertices, all of positive mass. It is also a clique of $G'$, and we extend it to a clique of $G'$ with $t+1$ vertices of positive mass, which is impossible:
\begin{itemize}[leftmargin=*]
\item a clique containing no second twin lies outside $\cnn{v}=K\cup B$, so in $N(v)$, and extends by $v$;
\item if the clique contains the second twin of some $z\in B$, this twin has positive mass, so $\pi_z<1$, the vertex $z$ is not forced, $r_z<\infty$, and $w=w(z)$ is defined. At least one copy $w'$ of $w$ in $G'$ has positive mass (if $w\in K$, then $w'=w$; if $w\in B$, one of its two twins). The clique extends by $w'$: the vertex $w$ is adjacent to $z$, and the other members are adjacent to the second twin of $z$ in $J$, so lie outside $\cnn{w}\setminus P$ and, not being in $P$, outside $\cnn{w}$, and are therefore adjacent to $w$; twins have the same neighbors, so the same holds for $w'$.
\end{itemize}
The extending vertex is taken in $G'$, before the deletions and before removing $P$: in the second case $w'$ may lie in $P$, or its edges may have been deleted for another twin. No copy of $w$ belongs to the clique, since all copies of $w$ lie in $\cnn{w}$ (in $G'$, twins are not adjacent). Hence $w'$ is a new vertex, and the extended set is a clique of $G'$ with $t+1$ vertices of positive mass.

\emph{The value.} We have $\int_Ks_y\,d\mu_y=k(k+R)+Z$ and $\int_Ts_z\,d\mu_z=u(k+R)+\int_B\pi_z(x_z-d_z)\,d\mu_z$. As $K$ is independent, $e(P)=\int_B\pi_zd_z\,d\mu_z+e(T)\le\int_B\pi_zd_z\,d\mu_z+\frac12u^2$. Moreover $\ell=k+u$ and $\ell-\tau=u-b$. Substituting into~\eqref{eq:fu:Xi} and using $\zeta\ge1$ and the bound on $Q$,
\begin{align*}
\Xi_\zeta(P,Q)&\ge k(k+R)+Z+u(k+R)+\int_B\pi_z(x_z-d_z)\,d\mu_z-(k+u)^2+\tfrac12(u-b)^2\\
&\qquad-(\zeta-1)\Bigl(\int_B\pi_zd_z\,d\mu_z+\tfrac12u^2\Bigr)-H_{\mathrm{rep}}\int_B(1-\pi_z)(R+r_z)\,d\mu_z\\
&=kR+Z+\tfrac12b^2-\Psi(\pi),\qquad\text{where}\\
\Psi(\pi)&=\int_B\bigl(\pi_z(\tau-R+\zeta d_z-x_z)+(1-\pi_z)H_{\mathrm{rep}}(R+r_z)\bigr)\,d\mu_z+\tfrac\zeta2u^2 ,
\end{align*}
with the convention $0\cdot\infty=0$. For the equality, the terms in $k^2$, $ku$ and $u^2$ in the first line combine to $-ku-\frac12u^2$; together with $uR-ub$ and $-\frac12(\zeta-1)u^2$ they give $-u(\tau-R)-\frac\zeta2u^2$, since $k+b=\tau$; moreover $u(\tau-R)=\int_B\pi_z(\tau-R)\,d\mu_z$, and the two integrals containing $d_z$ combine to $-\int_B\pi_z(\zeta d_z-x_z)\,d\mu_z$.

\emph{The optimization.} The forced coordinates are fixed at $\pi_z=1$, where the integrand of $\Psi$ is finite; the other coordinates range over $[0,1]$. Choose $\pi$ minimizing the continuous function $\Psi$ on this compact set of allowed vectors. Put $c_z=\tau-R+\zeta d_z-x_z+\zeta u$, which includes the derivative $\zeta u$ of the quadratic term. For a coordinate $z$ that is not forced, including more of $z$ changes $\Psi$ at the rate $\mu_z(c_z-H_{\mathrm{rep}}(R+r_z))$; at a minimum, therefore, $c_z\le H_{\mathrm{rep}}(R+r_z)$ if $\pi_z>0$, and $c_z\ge H_{\mathrm{rep}}(R+r_z)$ if $\pi_z<1$, so in all cases $\pi_zc_z+(1-\pi_z)H_{\mathrm{rep}}(R+r_z)=\min\{c_z,\ H_{\mathrm{rep}}(R+r_z)\}$. A forced coordinate has no allowed variation: it has $\pi_z=1$, its term $\pi_zc_z+(1-\pi_z)H_{\mathrm{rep}}(R+r_z)$ equals $c_z$ by the convention $0\cdot\infty=0$, and this is again $\min\{c_z,\ H_{\mathrm{rep}}(R+r_z)\}$ since $r_z=+\infty$. Since $\int_B\pi_z\zeta u\,d\mu_z=\zeta u^2$, we get
\[
\Psi(\pi)=\int_B\bigl(\pi_zc_z+(1-\pi_z)H_{\mathrm{rep}}(R+r_z)\bigr)\,d\mu_z-\tfrac\zeta2u^2=\int_B\min\{c_z,\ H_{\mathrm{rep}}(R+r_z)\}\,d\mu_z-\tfrac\zeta2u^2 .
\] Here $c_z=k+\theta-R+\zeta d_z-x_z$. If $a\le k-H_{\mathrm{rep}}R$, then $H_{\mathrm{rep}}(R+r_z)\le k-a+H_{\mathrm{rep}}r_z$, so
\[
\min\{c_z,\ H_{\mathrm{rep}}(R+r_z)\}\le\min\{c_z,\ k-a+H_{\mathrm{rep}}r_z\}=k-a+H_{\mathrm{rep}}\eta_z .
\]
Integrating over $B$ gives $\Psi(\pi)\le(k-a)R+H_{\mathrm{rep}}\int_B\eta_z\,d\mu_z-\frac\zeta2u^2$, and~\eqref{eq:fu:cost} follows. The repair and $u$ do not depend on $a$.

(d) The function $X$ decreases strictly from $+\infty$ to $-\infty$, so $S$ is well defined. Let $\eta_w>0$; note that $\eta_w$ is finite, since the second entry in its definition is. If $d_w>0$, then $d_w\eta_w\le d_wr_w\le Z\le\bar Z$ by~\eqref{eq:fu:offer}; if $d_w=0$, then $d_w\eta_w=0<\bar Z$. In both cases $\zeta d_w\le\zeta\bar Z/\eta_w$, and the second entry in the definition of $\eta_w$ gives
\[
x_w\le a+\theta-R-H_{\mathrm{rep}}\eta_w+\zeta d_w\le X(\eta_w).
\]
In particular $\eta_w>S$ implies $x_w<X(S)=S$.

If $U=S$, then $\eta_w\le S$ for all $w\in B$ and~\eqref{eq:fu:tail} is trivial. Let $U>S$ and fix $z\in B$ with $\eta_z=U$. Then $d_z\le\bar Z/U=D$, and the first inequality of the display above gives $x_z\le X(U)-\zeta D+\zeta d_z$, as claimed. For every neighbor $w\in B$ of $z$, \eqref{eq:fu:offer} gives $\eta_w\le r_w\le x_z\le X(U)<X(S)=S$. Since $\zeta\ge1$ and $d_z\le D$,
\[
d_z-x_z\ge D-X(U)+(\zeta-1)(D-d_z)\ge D-X(U).
\]
For $S\le r<U$ let
\[
I_r=\{w\in B:\eta_w>r\},\qquad Y_r=\{y\in K:h_y>r\}.
\]
The set $(K\setminus Y_r)\cup I_r$ is independent. Indeed, a vertex $w\in I_r$ has $x_w<S$, so its neighbors $w'\in B$ have $\eta_{w'}\le r_{w'}\le x_w<S\le r$ by~\eqref{eq:fu:offer}, and its neighbors $y\in K$ have $h_y\ge r_w\ge\eta_w>r$ by the definition of $r_w$. The set contains $v$, since $h_v=0$, and it contains $z$. Hence the hypothesis gives
\[
\abs{I_r}\le\abs{Y_r}+\delta'-c'(d_z-x_z)\le\abs{Y_r}+\delta'-c'(D-X(U)) .
\]
Integrate over $S\le r<U$. The left side gives $\int_B(\eta_w-S)_+\,d\mu_w$, since $\eta_w\le U$. A vertex $y\in K$ contributes $(\min(h_y,U)-S)_+\le(1-S/U)h_y$ to the integral of $\abs{Y_r}$, so this integral is at most $(1-S/U)Z\le(U-S)D$. This proves~\eqref{eq:fu:tail}. We exchange at every level because using only the set above $S$ would give $\bar Z/S$ in place of $D=\bar Z/U$.
\end{proof}

\subsubsection{Selecting an independent set}
We return to the extremal counterexample $G$ and apply Lemma~\ref{lem:fu:exchange} with $\zeta=1/q$, so that $H_{\mathrm{rep}}=1+\frac1q$ is the repair price of Table~\ref{tab:fu:params}. Let $k_+=c/(1-c)$ and $k_-=c_2/(1-c_2)$. In the sharp case $k_+=\frac{183}{67}$, $k_-=\frac{709}{291}$ and $H_{\mathrm{rep}}=\frac94$; in the uniform case $k_+=\frac{14627}{5373}$, $k_-=\frac{35399}{14601}$ and $H_{\mathrm{rep}}=\frac{112609}{50109}$. In both cases $H_{\mathrm{rep}}<k_-<k_+<H_{\mathrm{rep}}+1$. We treat two possible failures by one argument.
\begin{enumerate}[label=\textup{(\Roman*)},leftmargin=*]
\item If the first inequality of~\eqref{eq:fu:indep} fails, let $K$ and $v\in K$ maximize $\abs K/s_v$ over all independent sets $K$ and $v\in K$.
\item If the first inequality holds for all independent sets but the second fails for $K$, let $v\in K$ minimize $s_v$ on $K$.
\end{enumerate}
In both cases $s_v=\min_{y\in K}s_y$. In this appendix we rescale the masses: we write $t\tau$ for the total mass. Then~\eqref{eq:fu:dir} reads $s_x\ge\tau$ and $\abs{\cnn{y}\setminus \cnn{x}}\ge q(s_x-s_y)_+$; the inequalities~\eqref{eq:fu:indep}, the bound $\Dt(G)>q\Def(G)$ and the minimality of $t$ are not affected, and we use~\eqref{eq:fu:upper} with this $\tau$.

\para{Every repair has negative value.} Take a repair as in Appendix~\ref{app:fu:exchange}, and let $J$ be the graph that remains. Give $P$ one color, color $J$ with $t-1$ further colors by the induction hypothesis at rank $t-1\ge2$, and restore the deleted edges. By~\eqref{eq:fu:upper}, the coloring of $J$ costs at most $q\Def[t-1]^+(J)=q\bigl(\Def[t-1]^+(G'-P)+Q\bigr)$, since deleting edges of weight $Q$ raises the double integral by $2Q$; this also holds if $J$ is empty. The edges between $P$ and $J$ are not monochromatic, so the resulting $t$-coloring of $G'$ costs at most $e(P)+Q+q\Def[t-1]^+(J)$; this is an upper bound, not the actual cost. The actual cost is at least $\Dt(G')$, and by Lemma~\ref{lem:prelim:twins}(a), $\Dt(G')=\Dt(G)>q\Def(G)=q\Def^+(G')$. Hence the upper bound also exceeds $q\Def^+(G')$, that is,
\[
\Def^+(G')-\Def[t-1]^+(G'-P)<\frac1q\,e(P)+H_{\mathrm{rep}}Q .
\]
Here the deleted edges are paid for twice, once when they are restored and once through the deficit of $J$, at the total price $Q+qQ=qH_{\mathrm{rep}}Q$; this is why the price $H_{\mathrm{rep}}$ appears.
The double integrals in the two terms on the left differ by $\int_{V^2}\one_{\{y\sim z\}}\one_{\{y\in P\text{ or }z\in P\}}\,d\mu_y\,d\mu_z=2\int_Ps_z\,d\mu_z-(\ell^2-2e(P))$, the masses by $\ell$, and the last terms by $\frac12\tau^2$. Hence the left side is $\int_Ps_z\,d\mu_z-\frac12\ell^2+e(P)-\tau\ell+\frac12\tau^2=\int_Ps_z\,d\mu_z-\ell^2+e(P)+\frac12(\ell-\tau)^2$, and since $1-\frac1q=-(\zeta-1)$,
\begin{equation}\label{eq:fu:repaircost}
\Xi_{1/q}(P,Q)<0\qquad\text{for every repair}.
\end{equation}

By Lemma~\ref{lem:fu:exchange}(a), $R=0$ would give a repair of value $Z+\frac12b^2\ge0$, contradicting~\eqref{eq:fu:repaircost}. Hence $R>0$, and we may scale so that $R=\abs B=1$. Then $s_v=k+1$, $b=\tau-k$, $h_y=s_y-k-1$ and $Z=\int_Kh_y\,d\mu_y\ge0$. The two failures imply, respectively,
\begin{equation}\label{eq:fu:avginterval}
\text{(I)}\quad k\ge k_+,\qquad\qquad \text{(II)}\quad k_-<k<k_+,\quad Z<\frac{k(k-k_-)}{k_-}.
\end{equation}
Indeed, in (I) we have $k\ge c(k+1)$, and in (II) we have $k<c(k+1)$ and $k^2>c_2(k(k+1)+Z)$.

For $z\in B$ let $d'_z=\abs{N(z)\cap B}$, and let $d_z$ and $x_z$ be as in Lemma~\ref{lem:fu:exchange}, so that $s_z=k+1+x_z-d_z$. Since $\abs{\cnn{z}\setminus \cnn{v}}=x_z+d'_z$, \eqref{eq:fu:dir} applied to $v,z$ gives
\begin{equation}\label{eq:fu:internal}
d'_z\ge qd_z-(1+q)x_z .
\end{equation}

\subsubsection{Two opposite inequalities}
In case (I) let $\underline{k}=k_+$. In case (II) let $[\underline{k},\overline{k}]\subseteq[k_-,k_+]$ be any interval containing $k$. Put $a_0=\underline{k}-H_{\mathrm{rep}}$; then $a_0\ge k_--H_{\mathrm{rep}}>0$ and $a_0\le k-H_{\mathrm{rep}}$. Lemma~\ref{lem:fu:exchange}(c) with $a=a_0$ and~\eqref{eq:fu:repaircost} give $a_0+Z+\frac12b^2+\frac1{2q}u^2<H_{\mathrm{rep}}\int_B\eta_z\,d\mu_z$, where $\theta=b+u/q$. By the Cauchy--Schwarz inequality, $\theta^2=(b+\frac1qu)^2\le(1+\frac1q)(b^2+\frac1qu^2)$, so $\frac12b^2+\frac1{2q}u^2\ge\mathsf h\,\theta^2$, where $\mathsf h=1/(2H_{\mathrm{rep}})$. Therefore
\begin{equation}\label{eq:fu:Rmean}
a_0+Z+\mathsf h\,\theta^2<H_{\mathrm{rep}}\int_B\eta_z\,d\mu_z .
\end{equation}
This inequality and, in case (II), the last inequality of~\eqref{eq:fu:avginterval} are strict, so they remain true if $Z$ is replaced by a slightly larger positive number. Explicitly, write $Z_0=\int_Kh_y\,d\mu_y\ge0$ for the value defined above, and fix $\iota>0$ smaller than the slack $H_{\mathrm{rep}}\int_B\eta_z\,d\mu_z-a_0-Z_0-\mathsf h\,\theta^2$ of~\eqref{eq:fu:Rmean} and, in case (II), also smaller than $k(k-k_-)/k_--Z_0$. Put $\widehat Z=Z_0+\iota$. The repair, the minimizer $\pi$ and the numbers $u$, $\theta$ and $\eta_z$ of Lemma~\ref{lem:fu:exchange}(c) do not involve $Z$ and stay fixed. Then~\eqref{eq:fu:Rmean} and~\eqref{eq:fu:avginterval} hold with $\widehat Z$ in place of $Z$, and $\widehat Z>0$, $\widehat Z\ge Z_0$. From now on we write $Z$ for $\widehat Z$, and we apply Lemma~\ref{lem:fu:exchange}(d) with $a=a_0$ and $\bar Z=Z$. Thus
\[
X(r)=a_0+\theta-1-H_{\mathrm{rep}}r+\frac Z{qr}\qquad(r>0),
\]
$S>0$ solves $X(S)=S$, $U=\max(\{S\}\cup\{\eta_z:z\in B\})$ and $D=Z/U$.

The hypothesis of Lemma~\ref{lem:fu:exchange}(d) holds with $c'=c$ and $\delta'=\delta_{\mathrm{rep}}$, where
\begin{equation}\label{eq:fu:exchangelevel}
\abs I\le k+\delta_{\mathrm{rep}}-c(d_z-x_z)\quad(I\text{ independent},\ v,z\in I,\ z\in B),\qquad \delta_{\mathrm{rep}}=\begin{cases}0&\text{in (I)},\\c-(1-c)\underline{k}&\text{in (II)}.\end{cases}
\end{equation}
Indeed, in (I), maximality with the vertex $v$ gives $\abs I\le k$, and maximality with the vertex $z$ gives
\[
\abs I\le\frac k{k+1}s_z=k-\frac k{k+1}(d_z-x_z).
\]
Use the first bound if $d_z<x_z$ and the second otherwise, noting $k/(k+1)\ge c$. In (II), the first inequality of~\eqref{eq:fu:indep} for $I$ and $z$ bounds $\abs I$ by $c(k+1+x_z-d_z)$, which gives~\eqref{eq:fu:exchangelevel} since $k\ge\underline{k}$.

Suppose first that $U>S$, and fix $z\in B$ with $\eta_z=U$. By Lemma~\ref{lem:fu:exchange}(d), $d_z\le D$ and $x_z\le X(U)-(D-d_z)/q$. As $q<1$, substituting in~\eqref{eq:fu:internal} gives
\[
d'_z\ge qd_z+\frac{1+q}q(D-d_z)-(1+q)X(U)\ge qD-(1+q)X(U).
\]
Every neighbor $w$ of $z$ in $B$ has $\eta_w\le X(U)<S$, and these neighbors have total mass $d'_z$. Hence, for every $0\le\phi\le1$, using also $d'_z\ge0$, $\abs B=1$ and~\eqref{eq:fu:tail},
\begin{align}
\int_B\eta_w\,d\mu_w&\le S+\int_B(\eta_w-S)_+\,d\mu_w-(S-X(U))d'_z\notag\\
&\le S+(U-S)\bigl(D-c(D-X(U))+\delta_{\mathrm{rep}}\bigr)-\phi\,(S-X(U))\bigl(qD-(1+q)X(U)\bigr).\label{eq:fu:exchange}
\end{align}
If $U=S$, the final bound holds directly with $D=Z/U$, because $\eta_w\le S$ for all $w\in B$ and both correction terms vanish, as $X(U)=X(S)=S$.

\subsubsection{The scalar checks}\label{app:fu:scalar}
It remains to show that~\eqref{eq:fu:exchange} and~\eqref{eq:fu:Rmean} are incompatible. Put $p=U/S-1\ge0$ and $y=D/S\ge0$, and
\[
\begin{gathered}
L_0=p\Bigl(H_{\mathrm{rep}}+\frac yq\Bigr),\qquad B_0=(1+p)y,\qquad A=1+H_{\mathrm{rep}}-\frac{B_0}q,\\
W_0=y-c(y-1+L_0),\qquad F_0=qy-(1+q)(1-L_0).
\end{gathered}
\]
From $X(S)=S$ we obtain
\[
Z=B_0S^2,\qquad X(U)=S(1-L_0),\qquad \theta=1-a_0+AS,
\]
and the upper bound in~\eqref{eq:fu:exchange} becomes $(1+p\delta_{\mathrm{rep}})S+S^2(pW_0-\phi L_0F_0)$. In case (I) take $\phi=\frac7{20}$, $\lambda=0$ and $\overline{k}=\underline{k}$. In case (II) take $\phi=\frac25$ and use the additional information from~\eqref{eq:fu:avginterval},
\[
\overline{k}-k_--\frac{k_-}{\overline{k}}Z\ge0 .
\]
Divide $[k_-,k_+]$ into $96$ closed intervals of equal length, numbered $0,\dots,95$ from left to right, and on the interval $[\underline{k},\overline{k}]$ with number $n$ choose the multiplier $\lambda\ge0$ from the following table.
\begin{center}\small
\begin{tabular}{@{}crrrrrrr@{}}\toprule
$n$&0--47&48--55&56--61&62--67&68--75&76--83&84--95\\\midrule
$20\lambda$&16&14&12&10&9&7&6\\\bottomrule
\end{tabular}
\end{center}
Subtract $\lambda(\overline{k}-k_--(k_-/\overline{k})Z)$ from the left side of~\eqref{eq:fu:Rmean} and apply the upper bound. We obtain $C_0+J_0S+Q_0S^2<0$, where
\begin{align*}
C_0&=a_0+\mathsf h(1-a_0)^2-\lambda(\overline{k}-k_-),\\
J_0&=2\mathsf h(1-a_0)A-H_{\mathrm{rep}}(1+p\delta_{\mathrm{rep}}),\\
Q_0&=\mathsf hA^2+B_0\Bigl(1+\frac{\lambda k_-}{\overline{k}}\Bigr)-H_{\mathrm{rep}}pW_0+\phi H_{\mathrm{rep}}L_0F_0 .
\end{align*}
In each case, and in both columns of Table~\ref{tab:fu:params}, $C_0>0$, and
\[
C_0+J_0S+Q_0S^2=C_0\Bigl(1+\frac{J_0S}{2C_0}\Bigr)^2+S^2\Bigl(Q_0-\frac{J_0^2}{4C_0}\Bigr).
\]
Write $Q_0-J_0^2/(4C_0)=P_2(y)p^2+P_1(y)p+P_0(y)$, where each $P_i$ is a polynomial of degree at most two, and $P=4P_2P_0-P_1^2$. In each case the three coefficients of $P_2$ are positive, and so are the five coefficients of each of the polynomials in $z$
\[
P(4+z),\qquad (1+z)^4P\Bigl(\frac j8+\frac z{8(1+z)}\Bigr)\quad(0\le j<32).
\]
As $z$ ranges over $[0,\infty)$, these substitutions cover all $y\ge0$. Hence $P_2(y)>0$ and $P(y)>0$ for $y\ge0$, so $Q_0-J_0^2/(4C_0)>0$ for all $p$, and $C_0+J_0S+Q_0S^2>0$. This contradiction proves Lemma~\ref{lem:fu:repair}.

All these tests are exact rational computations: one in case (I) and one for each of the $96$ intervals in case (II), each with $33$ quartic polynomials. They are carried out separately in the two cases, with the respective values of $q$, $c$, $c_2$ and $H_{\mathrm{rep}}$ and with the same choices of $\phi$, $\lambda$ and intervals; no monotonicity in these constants is used. The verification programs of both cases carry out all of them (Section~\ref{sec:verification}). The checker interpolates $Q_0-J_0^2/(4C_0)$ in $p$ at $0,1,2$ and then $P$ in $y$ at $0,\dots,4$. If $P(j/8+z)=\sum_i\varrho_iz^i$, the coefficient of $z^l$ after the substitution for the bounded interval is $\sum_{i\le l}\varrho_i8^{-i}\binom{4-i}{l-i}$.
\subsection{Conditioning on the ticks of a clock}\label{app:fu:clock}
This subsection proves Lemmas~\ref{lem:fu:ticks} and~\ref{lem:fu:transition}. Both concern the sharp case only, so throughout $q=\frac45$, the rank $t$ satisfies $3\le t\le34$, and $N=34$ is the rate of the clock of Section~\ref{sec:fu:clock}; $N$ is a number and has nothing to do with the neighborhoods $N(x)$. We keep the notation $\mathsf a_n$, $\mathsf b_n$, $\bar\psi(n)$, $\mathsf g$, $\mathsf v_{\boldsymbol a}(n)$, $\mathsf y_n$ and $\mathcal C(Y;\Upsilon)$ of Section~\ref{sec:fu:clock}, and write $\chi=e^{-\nu\tau}$.

\subsubsection{The clock and the conditional moments of time}
Recall the process of Section~\ref{sec:fu:process} in the form used in the proof of Lemma~\ref{lem:fu:forward}: every vertex $x$ carries an exponential clock $\xi_x$ of rate $\mu_x$, fixed in advance, the clocks are independent, and the next pivot is always the available vertex with the earliest clock. We realize these clocks by a single Poisson process. Let the ticks form a Poisson process of rate $N$ on $[0,\infty)$. Independently of the tick times and of each other, \emph{mark} every tick by a vertex $x\in V$ with probability $\mu_x/N$, or by a dummy mark with the remaining probability $1-t/N$; this is possible since the total mass is $t\le N$. By the thinning property of Poisson processes, the ticks marked by $x$ form a Poisson process of rate $\mu_x$, and these processes are independent for different $x$. Let $\xi_x$ be the first tick marked by $x$. Then the $\xi_x$ are independent exponential random variables of rates $\mu_x$, and we use them as the clocks of Section~\ref{sec:fu:process}.

Now run the process on the ticks. At a tick marked by a vertex $x$ of the current available set $U$, the vertex $x$ is \emph{chosen}: it becomes the next pivot, and $\cnn{x}\cap U$ receives a fresh color and is removed. Dummy marks and marks of unavailable vertices are ignored; such a tick is a \emph{null tick}. Given the marks of the earlier ticks, a tick chooses $x\in U$ with probability $\mu_x/N$ and is null with probability $1-\abs U/N$. We claim that at every pivot time $\tau_0$, and at $\tau_0=0$, every available vertex $z$ has $\xi_z>\tau_0$. This holds at $\tau_0=0$, since almost surely no tick occurs at time $0$. If it holds at a time $\tau_0$ with available set $U$, then the marks of $z\in U$ after $\tau_0$ begin with $\xi_z$, so the next chosen vertex is the $z\in U$ with the earliest clock $\xi_z$, chosen at the time $\xi_z$; almost surely no two clocks coincide, so the vertices that remain available have later clocks, and the claim holds at the new pivot time. Thus, in both descriptions, the next pivot is the available vertex with the earliest clock, at the time of that clock. Hence
\begin{equation}\label{eq:fu:thinning}
\text{the pivots, their times and the available sets }(U(\tau))_{\tau\ge0}\text{ coincide in both descriptions,}
\end{equation}
for the same clocks $\xi_x$. Every quantity of Sections~\ref{sec:fu:process} and~\ref{sec:fu:moments} is therefore unchanged, including those, such as the qualifying targets in the proof of Lemma~\ref{lem:fu:forward}, that depend on the clocks and not only on the law of the available sets.

Let $U_j$ be the available set after $j$ ticks, null ticks included, so $U_0=V$. We call the chosen vertex of a tick, or the fact that the tick is null, the \emph{choice} at that tick. The sequence $(U_j)$ and the chosen vertices are determined by the choices at the ticks, which are functions of the marks and hence independent of the tick times. Let $\mathcal I_j$ be the $j$-th \emph{occupation interval}, the set of times $\tau$ with exactly $j$ ticks in $[0,\tau]$. The probability that $\tau\in\mathcal I_j$ is $e^{-N\tau}(N\tau)^j/j!$, so for $k=0,1,2$, conditionally on all choices,
\begin{equation}\label{eq:fu:condmoments}
\E\int_{\mathcal I_j}\chi^k\,d\tau=\int_0^\infty e^{-k\nu\tau}e^{-N\tau}\frac{(N\tau)^j}{j!}\,d\tau=\frac{N^j}{(N+k\nu)^{j+1}}=\frac1N\Bigl(\frac N{N+k\nu}\Bigr)^{j+1}.
\end{equation}
Thus each occupation interval has expected length $\frac1N$, and after normalizing the time measure on $\mathcal I_j$ by this factor, $\chi$ and $\chi^2$ have the means $\mathsf a_{j+1}$ and $\mathsf b_{j+1}$. Consequently the time weights $\psi_0=\chi^2$, $\psi_1=2\chi(1-\chi)$, $\psi_2=(1-\chi)^2$ have the normalized means $\bar\psi_0(j+1)$, $\bar\psi_1(j+1)$, $\bar\psi_2(j+1)$.

A \emph{state test} is a function $T$ of the available set, with values in the real numbers or in the symmetric matrices of a fixed order, such that $T(\emptyset)=0$. Its raw time integrals and its initial value are
\[
Y_i=\fuB_{\psi_i}(T)=\frac1t\,\E\int_0^\infty\psi_i(\tau)\,T(U(\tau))\,d\tau\quad(i=0,1,2),\qquad X=\frac1t\,T(V).
\]
Since $U(\tau)=U_j$ for $\tau\in\mathcal I_j$, \eqref{eq:fu:condmoments} gives
\begin{equation}\label{eq:fu:rawclock}
Y_i=\frac1{Nt}\sum_{j\ge0}\bar\psi_i(j+1)\,\E\,T(U_j)\qquad(i=0,1,2).
\end{equation}
The interchange of summation, expectation and integration is justified because $T$ takes finitely many values and the number of ticks before the available set becomes empty has finite mean: every tick in a nonempty state chooses a vertex with probability at least $\min_v\mu_v/N$, each choice removes at least the chosen vertex, and after absorption $T(U_j)=0$. The $j=0$ term of~\eqref{eq:fu:rawclock} is $\bar\psi_i(1)X/N$.

Now let $T$ be a \emph{state square}, that is, $T(U)=\int\varphi\,\Phi\Phi^\top$, where $\Phi$ is a column and $\varphi\ge0$ a weight, both functions of some roots and of $U$, and the integral runs over the roots with a positive measure depending on $U$. All ordinary squares of the calculation with available roots, restricted to an event or not, have this form. The block matrix $\begin{pmatrix}Y_0&Y_1/2\\Y_1/2&Y_2\end{pmatrix}$ of~\eqref{eq:fu:coupling} is the integral of the outer square of $(\chi\Phi^\top,(1-\chi)\Phi^\top)^\top$. For coefficient vectors $\boldsymbol h,\boldsymbol k$ we have $\boldsymbol h^\top\chi\Phi+\boldsymbol k^\top(1-\chi)\Phi=A+\chi D$ with $A=\boldsymbol k^\top\Phi$ and $D=(\boldsymbol h-\boldsymbol k)^\top\Phi$, which do not depend on the time once the state and the roots are fixed. On $\mathcal I_j$, with $n=j+1$, the normalized mean of $(A+\chi D)^2$ is
\begin{equation}\label{eq:fu:condsquare}
A^2+2\mathsf a_nAD+\mathsf b_nD^2=(A+\mathsf a_nD)^2+(\mathsf b_n-\mathsf a_n^2)D^2 .
\end{equation}
The last term is the conditional variance of the test. The refinements below subtract $\mathsf v_{\boldsymbol a}(n)D^2$ for the early or late profile, or $e_0\mathsf v_{\boldsymbol a}(n)D^2$ for the extra profile, and Claim~\ref{clm:fu:varbound} shows $\mathsf v_{\boldsymbol a}(n)\le\mathsf b_n-\mathsf a_n^2$ on the range of $n$ where it is used. The numbers $\mathsf v_{\boldsymbol a}(n)$ can be negative, so the subtracted matrix need not be positive semidefinite, and a refined constraint need not imply the unrefined one; the refinements are further valid constraints.

\subsubsection{The variance bounds}
\begin{claim}\label{clm:fu:varbound}
For $\boldsymbol a=\boldsymbol a^{\mathrm{early}}$ and $\boldsymbol a=\boldsymbol a^{\mathrm{extra}}$ and every $n\ge1$, and for $\boldsymbol a=\boldsymbol a^{\mathrm{late}}$ and every $n\ge2$,
\begin{equation}\label{eq:fu:varbound}
\mathsf v_{\boldsymbol a}(n)\le\mathsf b_n-\mathsf a_n^2 .
\end{equation}
\end{claim}

\begin{proof}
For $n\le200$, starting at the indicated index, this is a comparison of explicit rational numbers, checked by exact substitution (Appendix~\ref{app:fu:check}). For general $n$ write $\boldsymbol a=(a_0,a_1,a_2)$; by the definition of $\bar\psi(n)$,
\begin{equation}\label{eq:fu:clocktail}
\mathsf v_{\boldsymbol a}(n)-\mathsf b_n+\mathsf a_n^2=(a_0-2a_1+a_2-1)\,\mathsf b_n+\bigl(2(a_1-a_2)\mathsf a_n+a_2+\mathsf a_n^2\bigr).
\end{equation}
For each of the three profiles~\eqref{eq:fu:profiles} one has $a_0-2a_1+a_2\le1$ and $a_1\ge a_2$, so the first term is nonpositive, and the second is a nondecreasing function of $\mathsf a_n\ge0$. Since $\mathsf a_n$ decreases in $n$, the second term is at most its value at $n=200$ for all $n\ge200$, and this value is negative for each profile, again by exact substitution. Hence~\eqref{eq:fu:varbound} holds for $n\ge200$ as well.
\end{proof}

At $n=1$ the late profile violates~\eqref{eq:fu:varbound}; this is why the first occupation interval is treated separately in Lemma~\ref{lem:fu:ticks}(b).

\subsubsection{Proof of Lemma~\ref{lem:fu:ticks}}
\para{Part (a).} Let $T$ be a state square, $\boldsymbol a$ one of the profiles $\boldsymbol a^{\mathrm{early}},\boldsymbol a^{\mathrm{extra}}$, and $\Upsilon=\sum_ia_iY_i$. By~\eqref{eq:fu:rawclock}, $\Upsilon=\frac1{Nt}\sum_{j\ge0}\mathsf v_{\boldsymbol a}(j+1)\E\,T(U_j)$. For vectors $\boldsymbol h,\boldsymbol k$, the quadratic form of $\mathcal C(Y;\Upsilon)$ is
\[
\boldsymbol h^\top(Y_0-\Upsilon)\boldsymbol h+\boldsymbol h^\top(Y_1+2\Upsilon)\boldsymbol k+\boldsymbol k^\top(Y_2-\Upsilon)\boldsymbol k
=\boldsymbol h^\top Y_0\boldsymbol h+\boldsymbol h^\top Y_1\boldsymbol k+\boldsymbol k^\top Y_2\boldsymbol k-(\boldsymbol h-\boldsymbol k)^\top\Upsilon(\boldsymbol h-\boldsymbol k).
\]
Evaluating both terms by~\eqref{eq:fu:rawclock} and~\eqref{eq:fu:condsquare}, with $A$, $D$ as above, this equals
\[
\frac1{Nt}\sum_{j\ge0}\E\int\varphi\Bigl((A+\mathsf a_{j+1}D)^2+\bigl(\mathsf b_{j+1}-\mathsf a_{j+1}^2-\mathsf v_{\boldsymbol a}(j+1)\bigr)D^2\Bigr),
\]
the inner integral being over the roots in $U_j$. Every summand is nonnegative by~\eqref{eq:fu:varbound}, so $\mathcal C(Y;\Upsilon)\succeq0$. This is the assertion for $\boldsymbol a^{\mathrm{early}}$. Since $\Upsilon\mapsto\mathcal C(Y;\Upsilon)$ is affine and $0\le e_0\le1$, $\mathcal C(Y;e_0\Upsilon)=(1-e_0)\,\mathcal C(Y;0)+e_0\,\mathcal C(Y;\Upsilon)$ with $\mathcal C(Y;0)\succeq0$ by~\eqref{eq:fu:coupling}; this is the assertion for $\boldsymbol a^{\mathrm{extra}}$. Positivity holds after the conditional averaging over time; the corrected time functions $\psi_0-\sum_ia_i\psi_i$ and so on need not be nonnegative pointwise.

\para{Part (b).} Split every raw integral into its term $j=0$ and the rest, $Y_i=Y_i^{(0)}+Y_i^{(+)}$, where $Y_i^{(0)}=\bar\psi_i(1)X/N$ by~\eqref{eq:fu:rawclock}. Since $\mathsf v_{\boldsymbol a}(1)=\sum_ia_i\bar\psi_i(1)$, the matrix $\Upsilon$ of~\eqref{eq:fu:late} is
\[
\Upsilon=\Upsilon^{(+)}+\mathsf v_{\boldsymbol a^{\mathrm{early}}}(1)\,\frac XN,\qquad \Upsilon^{(+)}=\sum_ia^{\mathrm{late}}_iY^{(+)}_i ,
\]
that is, the late profile acts on the terms $j\ge1$ and the early profile on the term $j=0$. As $\mathcal C$ is additive, the matrix of Lemma~\ref{lem:fu:ticks}(b) is $\mathcal C(Y^{(+)};\Upsilon^{(+)})+\mathcal C_0$ with
\[
\mathcal C_0=\mathcal C\Bigl(\bar\psi(1)\tfrac XN;\ \mathsf v_{\boldsymbol a^{\mathrm{early}}}(1)\tfrac XN\Bigr)-\frac1N\begin{pmatrix}\mathsf a_1^2&\mathsf a_1(1-\mathsf a_1)\\\mathsf a_1(1-\mathsf a_1)&(1-\mathsf a_1)^2\end{pmatrix}\otimes X .
\]
The argument of part (a), applied to the terms $j\ge1$ only and using~\eqref{eq:fu:varbound} for the late profile at $n=j+1\ge2$, gives $\mathcal C(Y^{(+)};\Upsilon^{(+)})\succeq0$. Inserting $\bar\psi(1)=(\mathsf b_1,2(\mathsf a_1-\mathsf b_1),1-2\mathsf a_1+\mathsf b_1)$, each of the four blocks of $\mathcal C_0$ is $\pm\bigl(\mathsf b_1-\mathsf a_1^2-\mathsf v_{\boldsymbol a^{\mathrm{early}}}(1)\bigr)X/N$; precisely,
\begin{equation}\label{eq:fu:onetick}
\mathcal C_0=\bigl(\mathsf b_1-\mathsf a_1^2-\mathsf v_{\boldsymbol a^{\mathrm{early}}}(1)\bigr)\begin{pmatrix}1&-1\\-1&1\end{pmatrix}\otimes\frac XN\succeq0,
\end{equation}
by~\eqref{eq:fu:varbound} at $n=1$ and because $X=\frac1t\int\varphi\,\Phi\Phi^\top$ at $U=V$ is positive semidefinite. In words: in the first occupation interval the state $U_0=V$ is deterministic, so the whole square of the conditional mean, $(A+\mathsf a_1D)^2$, may be removed, and what remains is a multiple of $D^2$. Only this first interval is singled out; after a null first tick the state is again $V$, but it is treated like any later state.

\para{Part (c).} Let $T$ be a state test with nonnegative (respectively positive semidefinite) values. For $n\ge1$, since $\mathsf a_n/\mathsf b_n=(\mathsf a_1/\mathsf b_1)^n$ and $\mathsf a_1/\mathsf b_1=(N+2\nu)/(N+\nu)=1+\mathsf g$,
\[
\frac{\bar\psi_1(n)}{\bar\psi_0(n)}=2\bigl((1+\mathsf g)^n-1\bigr)\ge2\mathsf g,\qquad\text{and}\qquad\frac{\bar\psi_1(n)}{\bar\psi_0(n)}\ge2\bigl((1+\mathsf g)^2-1\bigr)=4\mathsf g+2\mathsf g^2\quad\text{if }n\ge2 .
\]
Moreover $\mathsf a_{n-1}=(1+\nu/N)\mathsf a_n$ and $\mathsf b_{n-1}=(1+2\nu/N)\mathsf b_n$, so
\[
\bar\psi_2(n)-\frac\nu N\,\bar\psi_1(n)=1-2\mathsf a_n+\mathsf b_n-\frac{2\nu}N(\mathsf a_n-\mathsf b_n)=1-2\mathsf a_{n-1}+\mathsf b_{n-1}\ge(1-\mathsf a_{n-1})^2\ge0,
\]
where $\mathsf b_m\ge\mathsf a_m^2$ because $N(N+2\nu)\le(N+\nu)^2$. By~\eqref{eq:fu:rawclock},
\[
Y_1-2m_1\mathsf gY_0=\frac1{Nt}\sum_{j\ge0}\bigl(\bar\psi_1(n)-2m_1\mathsf g\,\bar\psi_0(n)\bigr)\E\,T(U_j),\qquad n=j+1,
\]
and the coefficients are nonnegative since $0\le m_1\le1$ and $\bar\psi_0\ge0$; similarly $Y_2-m_2\frac\nu NY_1$ has the nonnegative coefficients $\bar\psi_2(n)-m_2\frac\nu N\bar\psi_1(n)$, as $0\le m_2\le1$ and $\bar\psi_1\ge0$. Clearly $Y_0\succeq0$. For the second family, the subtracted term $w_0\bar\psi_i(1)X/N$ is the fraction $w_0\in[0,1]$ of the term $j=0$ of $Y_i$, and $Y_0-\bar\psi_0(1)X/N=Y_0^{(+)}$. So for $i=0,2$ the matrix is $(1-w_0)Y_i^{(0)}+Y_i^{(+)}$, and for $i=1$ it is
\[
(1-w_0)\,\bar\psi_1(1)\frac XN+\frac1{Nt}\sum_{j\ge1}\bigl(\bar\psi_1(n)-w_1(4\mathsf g+2\mathsf g^2)\bar\psi_0(n)\bigr)\E\,T(U_j),
\]
whose coefficients are nonnegative because $n=j+1\ge2$ and $0\le w_1\le1$. Hence all these matrices are positive semidefinite (nonnegative in the scalar case).

\para{Part (d).} Recall the proof of Lemma~\ref{lem:fu:savings}. For a scalar $a$ and vectors $\boldsymbol h,\boldsymbol k$, the quadratic form of the second matrix in~\eqref{eq:fu:savings} is at least the integral, over the triples and over time, of
\[
\varpi\bigl(\tilde A+\chi\tilde D\bigr)^2,\qquad \tilde A=\frac{aW}{\sqrt{D_*}}+\sqrt{D_*}\,\boldsymbol k^\top Z_*,\quad \tilde D=\sqrt{D_*}\,(\boldsymbol h-\boldsymbol k)^\top Z_* ,
\]
the inequality coming only from the top left entry $L'\ge\langle\varpi W^2/D_*\rangle$. At a fixed state and fixed roots, $\tilde A$ and $\tilde D$ do not depend on time, so by~\eqref{eq:fu:rawclock} and~\eqref{eq:fu:condsquare} the integral is a sum of nonnegative multiples of $(\tilde A+\mathsf a_n\tilde D)^2+(\mathsf b_n-\mathsf a_n^2)\tilde D^2$. Subtracting $\mathsf v_{\boldsymbol a^{\mathrm{early}}}(n)\tilde D^2$ in every term keeps it nonnegative by~\eqref{eq:fu:varbound}. Since $\varpi\tilde D^2=\varpi D_*\bigl((\boldsymbol h-\boldsymbol k)^\top Z_*\bigr)^2$ and $B_i=\langle\varpi D_*Z_*Z_*^\top\rangle_i$, the total subtraction is $(\boldsymbol h-\boldsymbol k)^\top\Upsilon(\boldsymbol h-\boldsymbol k)$ with $\Upsilon=\sum_ia^{\mathrm{early}}_iB_i$, which is exactly the change from the lower right block of the second matrix to $\mathcal C(B;\Upsilon)$. The subtracted form involves only $\boldsymbol h-\boldsymbol k$ and not $a$, so the first row and column, and the top left entry $L'$, are not changed. This proves part (d) and completes the proof of Lemma~\ref{lem:fu:ticks}.\qed

\subsubsection{Proof of Lemma~\ref{lem:fu:transition}: positivity}
Fix $j\ge1$ and all choices at the ticks. The roots range over $U_j$, and every entry of $\Phi_j(\chi)$ is affine in $\chi$, with a coefficient vector that depends on the state but not on time. So for every coefficient vector the product of $\Phi_j(\chi)$ with it has the form $u+\chi v$, and
\begin{equation}\label{eq:fu:condvar}
\mathcal L_j\bigl((u+\chi v)^2\bigr)=u^2+2\mathsf a_{j+1}uv+\mathsf y_{j+1}v^2=(u+\mathsf a_{j+1}v)^2+\bigl(\mathsf y_{j+1}-\mathsf a_{j+1}^2\bigr)v^2\ge0,
\end{equation}
because $\mathsf y_n-\mathsf a_n^2=\mathsf b_n-\mathsf a_n^2-\mathsf v_{\boldsymbol a^{\mathrm{late}}}(n)\ge0$ for $n=j+1\ge2$ by~\eqref{eq:fu:varbound}. The root weight $g$ is nonnegative: for $g=H-\abs{\cnn{x_0}\cap U_j}$ this is $\abs{\cnn{x_0}\cap U_j}\le s_{x_0}\le H$, by~\eqref{eq:fu:dir}. Integrating over the roots, taking expectations and summing over $j\ge1$ preserves positivity, and the added initial matrix is positive semidefinite by~\eqref{eq:fu:onetick}. Hence $\mathcal T_{\mathrm{tr}}\succeq0$.

Restricted to the first two groups, $\Phi_j(\chi)$ is $(\chi Z_j^\top,(1-\chi)Z_j^\top)^\top$. Its outer square has the blocks $\chi^2$, $\chi(1-\chi)$, $(1-\chi)^2$ times $Z_jZ_j^\top$, to which $\mathcal L_j$ assigns the factors
\[
\mathsf y_n=\bar\psi_0(n)-\mathsf v,\qquad \mathsf a_n-\mathsf y_n=\tfrac12\bar\psi_1(n)+\mathsf v,\qquad 1-2\mathsf a_n+\mathsf y_n=\bar\psi_2(n)-\mathsf v,
\]
with $n=j+1$ and $\mathsf v=\mathsf v_{\boldsymbol a^{\mathrm{late}}}(n)$. Comparing with~\eqref{eq:fu:rawclock} for the state square $T(U)=\int_{U^k}\one_{\{\operatorname{pat}(\boldsymbol x)=\vartheta\}}\,g\,ZZ^\top$, the sum over $j\ge1$ is $\mathcal C(Y^{(+)};\Upsilon^{(+)})$ in the notation of the proof of Lemma~\ref{lem:fu:ticks}(b), and the added initial matrix is $\mathcal C_0$. So the leading principal submatrix of $\mathcal T_{\mathrm{tr}}$ on the first two groups is the matrix of Lemma~\ref{lem:fu:ticks}(b) for this state square, as claimed.

\subsubsection{Proof of Lemma~\ref{lem:fu:transition}: the expansion}
It remains to express the entries outside the first two groups. First expand the root weight: $g=1$, or $g=H-\abs{\cnn{x_0}\cap U_j}$, where the second term is integrated by one further position in $U_j$ related to $x_0$; this position is treated like a fresh position of an ordinary flag. Every remaining entry is, at the fixed state, a product of two flag values multiplied by a polynomial of degree at most two in $\chi$. Recall that a \emph{marked} flag is an entry of $M_j$, and that $\pi$ denotes the vertex chosen at tick $j$.

\para{Rule 1: a marked factor.} If at least one factor is marked, the entry vanishes at a null tick, and the two marked factors of a product of two entries of $M_j$ refer to the same vertex $\pi$. Given $U_{j-1}$, the vertex $\pi$ is chosen at tick $j$ with probability $\mu_\pi/N$, so the expectation over tick $j$ is $\frac1N\int_{U_{j-1}}\,\cdot\,d\mu_\pi$. After tick $j$, a vertex of $U_{j-1}$ is available exactly if it is not related to $\pi$. So the roots, the position of the weight $g$ and the fresh positions of ordinary flags are positions in $U_{j-1}$ that are required to be unrelated to $\pi$, while the private positions of a marked flag lie in $U_{j-1}$ and keep exactly the relations to $\pi$ that the flag prescribes. Summing over all relations between positions of different factors that are not prescribed (the \emph{free cross pairs}), the entry becomes $\frac1N$ times a sum of pattern counts $I_J(U_{j-1})$ over patterns on the positions
\[
k\ \text{roots},\quad \pi,\quad e\ \text{position of }g,\quad\text{the fresh positions of both factors},
\]
the factor $\frac1N$ being used once, also in a product of two marked flags. This is the product rule of~\eqref{eq:fu:gram}: sampling is with replacement, and coinciding vertices are counted under the pattern of relations they induce.

\para{Rule 2: no marked factor and a first-tick factor.} Such an entry contains an entry of $\one_{\{j=1\}}S_j$ and no marked flag. Expand it at $U_1$ into pattern counts $I_J(U_1)$. Since $U_0=V$ is deterministic and $\pi$ is chosen with probability $\mu_\pi/N$,
\begin{equation}\label{eq:fu:removal}
\frac1t\,\E\,I_J(U_1)=X_J-\frac1N\sum_{\emptyset\ne A\subseteq V(J)}X_{J+A}.
\end{equation}
Indeed, $I_J(V)-I_J(V\setminus\cnn{\pi})$ is the mass of the tuples of pattern $J$ in $V$ with at least one position related to $\pi$, and integrating over $\pi$ this is $\sum_{A\ne\emptyset}I_{J+A}(V)$, where $A$ is the set of positions related to $\pi$, as in~\eqref{eq:fu:gen}. A null tick leaves $U_1=V$ and is accounted for by the term $X_J$.

\para{Rule 3: time factor of a first-tick entry.} If a factor carries the indicator $\one_{\{j=1\}}$, only $j=1$ contributes. The other factor belongs to a group with at most one factor $\chi$, and the first-tick groups contain no $\chi$, so the product is $uu'+(uv'+u'v)\chi$, to which $\mathcal L_1$ assigns $uu'+(uv'+u'v)\mathsf a_2$. The occupation interval $\mathcal I_1$ has weight $\frac1N$, so the entry is $\frac1{Nt}\bigl(uu'+(uv'+u'v)\mathsf a_2\bigr)$ times the expected count at the first tick, computed by rule 1 (in $U_0=V$) or by~\eqref{eq:fu:removal}. It is a linear combination of initial counts $X_J$. The occupation factor $\frac1N$ and the factor $\frac1N$ of the chosen vertex in rule 1 are different factors, and both occur.

\para{Rule 4: shifting the time of a marked entry.} The remaining entries have a marked factor and no first-tick indicator; they are summed over all $j\ge1$. By rule 1 each is a count in the state $U_{j-1}$ before the tick, with a time factor $\mathcal L_j(uu'+(uv'+u'v)\chi+vv'\chi^2)=uu'+(uv'+u'v)\mathsf a_{j+1}+vv'\mathsf y_{j+1}$. We express these functions of $j+1$ as linear combinations of $\bar\psi(j)$, the normalized time weights of the state $U_{j-1}$. With $\boldsymbol1=(1,1,1)$ put
\[
\boldsymbol\lambda=\mathsf a_1\bigl(1,\tfrac12,0\bigr),\qquad \boldsymbol\zeta=\mathsf b_1(1,0,0),\qquad \boldsymbol\xi=\boldsymbol\zeta-a_0\boldsymbol\zeta-2a_1(\boldsymbol\lambda-\boldsymbol\zeta)-a_2(\boldsymbol1-2\boldsymbol\lambda+\boldsymbol\zeta),
\]
where $(a_0,a_1,a_2)=\boldsymbol a^{\mathrm{late}}$. Since $\bar\psi(j)=(\mathsf b_j,2(\mathsf a_j-\mathsf b_j),1-2\mathsf a_j+\mathsf b_j)$, we get $\boldsymbol1\cdot\bar\psi(j)=1$, $\boldsymbol\lambda\cdot\bar\psi(j)=\mathsf a_1\mathsf a_j=\mathsf a_{j+1}$ and $\boldsymbol\zeta\cdot\bar\psi(j)=\mathsf b_1\mathsf b_j=\mathsf b_{j+1}$, and hence $\boldsymbol\xi\cdot\bar\psi(j)=\mathsf b_{j+1}-\mathsf v_{\boldsymbol a^{\mathrm{late}}}(j+1)=\mathsf y_{j+1}$. Substituting $j'=j-1\ge0$ and comparing with~\eqref{eq:fu:rawclock},
\begin{equation}\label{eq:fu:shift}
\frac1{Nt}\sum_{j\ge1}\E\Bigl[\bigl(uu'+(uv'+u'v)\mathsf a_{j+1}+vv'\mathsf y_{j+1}\bigr)I_J(U_{j-1})\Bigr]=\sum_{i=0}^2\bigl(uu'+(uv'+u'v)\lambda_i+vv'\xi_i\bigr)Y_{J,i}
\end{equation}
for every pattern $J$, since $\frac1{Nt}\sum_{j'\ge0}\bar\psi_i(j'+1)\E\,I_J(U_{j'})=Y_{J,i}$. The occupation factor is contained in $Y_{J,i}$. Note that a term with $\chi^2$ uses $\xi_i$, which represents the corrected second moment $\mathsf y_{j+1}$; replacing it by $\lambda_i^2$ would be wrong.

\para{Positions and connectivity.} Let $e=1$ for $g=H-\abs{\cnn{x_0}\cap U_j}$ and $e=0$ for $g=1$. In rule 1 a product has at most $k$ roots, the vertex $\pi$, $e$ positions for $g$, at most $s-1$ private positions of a marked flag and at most $s$ fresh positions of the other factor (or $s-1$, if it is marked too), so at most $k+2s+e\le7$ positions. In rule 2 a product of an entry of $S_1$ with an entry of $Z_1$ or $S_1$ uses at most $k+(s-1)+s+e$ positions, and~\eqref{eq:fu:removal} adds one, again at most $k+2s+e\le7$. Every ordinary flag is connected, so its completed pattern contains all roots and is connected; a marked flag is connected as a flag on $k+1$ roots, and, as $\pi$ is unrelated to the other roots, $\pi$ is joined to them through its private positions (for $s=1$ there are none, so $M_j$ is empty). The position of $g$ is related to $x_0$, and the extension $J+A$ in~\eqref{eq:fu:removal} has $A\ne\emptyset$. So every pattern that occurs is connected and has at most seven positions, and every entry of $\mathcal T_{\mathrm{tr}}$ is a linear combination of the coordinates $X_J$ and $Y_{J,i}$ of Table~\ref{tab:fu:coords}. No new coordinates occur. This completes the proof of Lemma~\ref{lem:fu:transition}.\qed
\subsection{Separating the balanced five-cycle}\label{app:fu:cycle}
This appendix is used only for Theorem~\ref{thm:sharp:main}, that is, for the coefficient $q=\frac45$. The weighted graph $P_t$ of Proposition~\ref{prop:sharp:pentagon}, normalized to total mass $t$, is an equality case of the greedy and forward recoloring estimates of Section~\ref{sec:uniform} at this coefficient: the expected cost of its random greedy partition is exactly $\frac45\Def(P_t)$ (Section~\ref{sec:sharp:outline}), and the recolorings of Lemma~\ref{lem:fu:forward} gain nothing on it. It is not an equality case of every estimate of that section, since some of them hold only at the extremal counterexample: for $t\ge3$, a vertex $x$ of the clique has mass $1$ and $s_x=1$, so the independent set $\{x\}$ violates the first inequality of~\eqref{eq:fu:indep}. We therefore prove one further inequality, Proposition~\ref{prop:fu:cycle}, which holds at the extremal counterexample and fails for this example. It becomes one scalar row of the sharp finite calculation.

The idea is to select a large part of a blow-up of a five-cycle, the \emph{core}, and to recolor the core and the rest of the graph separately, using the induction hypothesis at ranks $2$ and $t-2$, and at rank $t-3$ when the remainder is nonempty. Three features make this work. Vertices outside the five classes that see both ends of an edge of the cycle can be placed on the outside. A vertex of the five classes that is placed on the outside misses a large mass there, and the upper tail of a threshold integral pays for these vertices. A fractional matching on the five classes tolerates some imbalance of the class masses without any loss in its total weight.

\para{Standing assumptions.} Throughout this appendix $q=\frac45$, and $G$ is the extremal counterexample of Lemma~\ref{lem:fu:max} in the sharp case of Table~\ref{tab:fu:params}. We use only the following properties: $3\le t$; $G$ has positive masses, total mass $t$ and $\omega(G)\le t$; every coloring of $G$ with at most $t$ colors, deterministic or random, has (expected) cost greater than $q\Def(G)$; the bound $\Dt[t'](G')\le q\Def[t'](G')$ holds for every $1\le t'<t$ and every weighted graph $G'$ with $\omega(G')\le t'$ (for $t'=2$ this is Lemma~\ref{lem:fu:ranktwo}); and $s_y=\abs{\cnn y}\ge1$ for every vertex $y$, by Lemma~\ref{lem:fu:extreme}. The rank ceiling $t\le34$ is not used. We take $\tau=1$ in~\eqref{eq:fu:upper}, so $\Def(G)=\Def^+(G)$, and we recall from the paragraph after~\eqref{eq:fu:upper} that a weighted graph $G'$ with $\omega(G')\le r$, $1\le r<t$, then has an $r$-coloring of cost at most $q\Def[r]^+(G')$, and that the empty graph has the empty coloring, of cost $0=q\Def[0]^+(\emptyset)$. For $X\subseteq V(G)$ we write $e(X)$ and $\Dt[2](X)$ for $e(G[X])$ and $\Dt[2](G[X])$, and we recall that $\int_{X^2}\one_{\{y\sim y'\}}\,d\mu_y\,d\mu_{y'}=\abs X^2-2e(X)$. A vertex $y$ \emph{misses} a vertex $y'\ne y$ if they are not adjacent, that is, if $y'\in\cnn y$. All decimals below denote exact rationals.

\para{Local notation.} In this appendix the letters $B$, $C$, $C_i$, $R$, $K$, $M$, $E$, $P$, $I$, $L$, $U$, $W$, $V_0$, $V_1$, and $a$, $c$, $c_i$, $d$, $r$, $u$, $z$, $b_y$, $h_Q$, $k_0$ have the meanings defined below. In particular $c$ is not the constant of Lemma~\ref{lem:fu:repair}, the sets $B$ and $C$ are not those of Section~\ref{sec:fu:common}, $M$, $E$ and $R$ are not $M_x$, $E_x$ and $R_x$, and $L$ is not the quantity of the recoloring step; the polynomial $P$ is not the example $P_t$.

\subsubsection{The five classes and the statement}
Let $x_0,\dots,x_4$ be distinct vertices of $G$ that span an induced five-cycle in $G$, with $x_i$ adjacent to $x_{i-1}$ and $x_{i+1}$; indices are taken modulo five. Let $B$ be the set of vertices adjacent to all five roots, and $C_i$ the set of vertices whose neighbors among the roots are exactly $x_{i-1}$ and $x_{i+1}$. In particular $x_i\in C_i$. Put
\[
C=\bigcup_{i}C_i,\qquad R=V(G)\setminus(B\cup C),\qquad c_i=\abs{C_i},\quad c=\abs C,\quad d=2-c,\quad r=\abs R,
\]
and let $z\ge0$ be defined by $z^2=5\sum_i(c_i-c/5)^2$. Let $a$ be the mass of the vertices of $R$ that are adjacent to at most one root. Every other vertex of $R$ is adjacent to both ends of some edge $x_ix_{i+1}$ of the cycle. Indeed, if the set $N_0$ of roots adjacent to a vertex has at least two elements and contains no edge of the cycle, then $N_0$ is independent in the five-cycle, so $N_0=\{x_{i-1},x_{i+1}\}$ for some $i$, and the vertex lies in $C_i$. For every vertex $y$ put
\[
b_y=\abs{\cnn y\cap B},\qquad\text{and}\qquad K=\int_Cb_y\,d\mu_y .
\]
Two classes $C_i$ and $C_j$ are \emph{consecutive} if $j=i\pm1$. Let $M$ be the \emph{ordered} mass of the non-adjacent pairs $(y,y')$ with $y,y'$ in consecutive classes, and $E$ the \emph{ordered} mass of the adjacent pairs $(y,y')$ with $y\in C_i$, $y'\in C_j$ and $j\notin\{i-1,i+1\}$, including $j=i$. Finally let
\[
P(z,d,r)=350z^2+2685d^2+695d+2605r-2594rd+154r^2 .
\]

\begin{proposition}\label{prop:fu:cycle}
Under the standing assumptions, every five distinct vertices $x_0,\dots,x_4$ spanning an induced five-cycle in $G$, in this cyclic order, satisfy
\begin{equation}\label{eq:fu:cyc}
P(z,d,r)+25130K+6990a+4900M+12000E\ge1000 .
\end{equation}
\end{proposition}

The inequality fails for the example. In $P_t$, normalized to total mass $t$, the cycle vertices have mass $\frac25$ and the clique vertices mass $1$. Take the cycle vertices as roots. Then $C_i=\{x_i\}$, $B$ is the clique, and $R=\emptyset$, so $c_i=\frac25$, $c=2$ and $z=d=r=a=K=M=E=0$, and the left side of~\eqref{eq:fu:cyc} is $0$. The example is not a counterexample, so this is no contradiction; the proof of~\eqref{eq:fu:cyc} uses that every coloring of $G$ costs more than $q\Def(G)$.

Note that $z^2+d^2=5\sum_i(c_i-\frac25)^2$, since $\sum_i(c_i-c/5)=0$; so $z$ measures the imbalance of the classes and $d$ their total deficiency.

\subsubsection{Three consequences of the induction hypothesis}
For a set $Q\subseteq V(G)$ of mass $l=\abs Q$ and a vertex $y$ put
\[
S(Q)=-2+2l-l^2+2e(Q)+\tfrac52\Dt[2](Q),\qquad h_Q(y)=\abs{\cnn y\setminus Q}.
\]
A \emph{deletion of weight $f$} in a vertex set $X$ removes some edges of $G[X]$ whose products of masses sum to $f$.

\begin{lemma}\label{lem:fu:cycinduct}
Under the standing assumptions, the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Let $Q\subseteq V(G)$, let $y_1y_2y_3$ be a triangle of $G$ with $y_1,y_2,y_3\in Q$, and let $J=(\cnn{y_1}\cup\cnn{y_2}\cup\cnn{y_3})\setminus Q$ and $j=\abs J$. Then
\begin{equation}\label{eq:fu:cyctri}
1<S(Q)+\tfrac54j^2\le S(Q)+\tfrac54\bigl(h_Q(y_1)+h_Q(y_2)+h_Q(y_3)\bigr)^2 .
\end{equation}
\item If a deletion of weight $f$ in $Q$ makes $G[Q]$ triangle-free, then
\begin{equation}\label{eq:fu:cycinside}
S(Q)\le-\tfrac12(l-2)^2+\tfrac92f .
\end{equation}
\item Let $V(G)=U\cup W$ be a partition and $\Lambda=\int_Uh_U(y)\,d\mu_y$. If deletions of total weight $f$ in $U$ and in $W$ leave graphs with clique numbers at most $2$ and at most $t-2$, respectively, then
\begin{equation}\label{eq:fu:cycpay}
f>\tfrac49\Lambda .
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $Z=V(G)\setminus(Q\cup J)$. A vertex of $Z$ is not in $Q$ and is adjacent to $y_1,y_2,y_3$, so every clique of $G[Z]$ extends by the triangle, and $\omega(G[Z])\le t-3$. If $t=3$, then $Z=\emptyset$, since a vertex of $Z$ would span a $K_4$ with the triangle. Color $Q$ optimally with two colors, $J$ with a third color, and $Z$ with $t-3$ further colors, at cost at most $q\Def[t-3]^+(G[Z])$: for $t\ge4$ by the induction hypothesis at rank $t-3\ge1$, and for $t=3$ by the empty coloring. This coloring uses $t$ colors and costs at most $\Dt[2](Q)+e(J)+q\Def[t-3]^+(G[Z])$, which must exceed $q\Def(G)=q\Def^+(G)$. Multiplying by $2/q=\frac52$,
\[
0<\tfrac52\bigl(\Dt[2](Q)+e(J)\bigr)+2\Def[t-3]^+(G[Z])-2\Def^+(G).
\]
By~\eqref{eq:fu:upper}, and since $\abs Z=t-l-j$,
\[
2\Def[t-3]^+(G[Z])-2\Def^+(G)=\int_{Z^2}\one_{\{y\sim y'\}}\,d\mu_y\,d\mu_{y'}-\int_{V^2}\one_{\{y\sim y'\}}\,d\mu_y\,d\mu_{y'}+2l+2j-3 .
\]
The pairs in $V^2\setminus Z^2$ are those with a coordinate in $J$, whose integral is $2\int_Js_y\,d\mu_y-(j^2-2e(J))$, together with the pairs in $Q^2$, $Q\times Z$ and $Z\times Q$, whose integral is $l^2-2e(Q)+2\int_Q\abs{\cnn y\cap Z}\,d\mu_y$. Collecting terms,
\[
0<S(Q)-1+2j-2\int_Js_y\,d\mu_y+j^2+\tfrac12e(J)-2\int_Q\abs{\cnn y\cap Z}\,d\mu_y\le S(Q)-1+\tfrac54j^2 ,
\]
where we used $s_y\ge1$, $e(J)\le\frac12j^2$ and the nonnegativity of the last integral. This is the first inequality of~\eqref{eq:fu:cyctri}. The second holds because $J\subseteq\bigcup_k(\cnn{y_k}\setminus Q)$ gives $j\le\sum_kh_Q(y_k)$.

(b) After the deletion, $G[Q]$ becomes a weighted graph $Q'$ with $\omega(Q')\le2<t$ and $e(Q')=e(Q)-f$. By the induction hypothesis at rank two, $\Dt[2](Q')\le q\Def[2](Q')=q(\frac14l^2-e(Q)+f)$. Restoring the deleted edges increases the cost of a coloring by at most $f$, so $\frac52\Dt[2](Q)\le\frac12l^2-2e(Q)+2f+\frac52f$. Substituting into the definition of $S(Q)$ gives $S(Q)\le-2+2l-\frac12l^2+\frac92f$, which is~\eqref{eq:fu:cycinside}.

(c) Let $U'$ and $W'$ be the weighted graphs left by the deletions, of weights $f_U$ and $f_W$ with $f_U+f_W=f$, and let $\abs U=l$, so $\abs W=t-l$. As $t\ge3$, both $2$ and $t-2$ are ranks between $1$ and $t-1$. By the induction hypothesis, $U'$ has a $2$-coloring of cost at most $q\Def[2](U')$ and $W'$ a $(t-2)$-coloring of cost at most $q\Def[t-2](W')$, which is $0$ if $W=\emptyset$. Using disjoint palettes and restoring the deleted edges gives a $t$-coloring of $G$ of cost at most $q(\Def[2](U')+\Def[t-2](W'))+f$. Each deleted edge adds twice its weight to the ordered non-adjacent mass, so by~\eqref{eq:fu:deficit}
\[
2\Def[2](U')+2\Def[t-2](W')=\int_{U^2}\one_{\{y\sim y'\}}+\int_{W^2}\one_{\{y\sim y'\}}+2f-\frac{l^2}2-\frac{(t-l)^2}{t-2},
\]
where the integrals are with respect to $d\mu_y\,d\mu_{y'}$. Since $\int_{V^2}\one_{\{y\sim y'\}}\,d\mu_y\,d\mu_{y'}=2\Def(G)+t$ and the pairs between $U$ and $W$ contribute $2\Lambda$ to it, and since $t-\frac12l^2-\frac{(t-l)^2}{t-2}=-\frac{t(l-2)^2}{2(t-2)}$,
\[
\Def[2](U')+\Def[t-2](W')=\Def(G)-\Lambda-\frac{t(l-2)^2}{4(t-2)}+f\le\Def(G)-\Lambda+f .
\]
The resulting coloring costs more than $q\Def(G)$, so $q(f-\Lambda)+f>0$, that is, $f>\frac q{1+q}\Lambda=\frac49\Lambda$.
\end{proof}

\subsubsection{A fractional matching on the five classes}
A \emph{fractional matching} on a set $\mathcal F$ of edges of $G$ is a function $\varphi:\mathcal F\to[0,\infty)$ with $\sum_{e\in\mathcal F,\,e\ni y}\varphi(e)\le\mu_y$ for every vertex $y$; its \emph{weight} is $\sum_{e\in\mathcal F}\varphi(e)$. Put
\[
v=\max\bigl\{0,\ d/2,\ d/2+0.49(z-c/5)\bigr\},\qquad\text{so that}\qquad 1-v=\min\bigl\{1,\ c/2-0.49(z-c/5)_+\bigr\}.
\]

\begin{lemma}\label{lem:fu:cycmatch}
Suppose that $c\ge1$. Let $P_0\subseteq C$, $u=\abs{C\setminus P_0}$, and let $\mathcal F$ be the set of edges of $G$ with both ends in $P_0$ and in consecutive classes. Then $\mathcal F$ has a fractional matching of weight at least
\begin{equation}\label{eq:fu:cycmatch}
k_0=1-v-u-\tfrac{25}6M .
\end{equation}
\end{lemma}

\begin{proof}
We use the following estimate for a vector $\delta\in\mathbb R^5$ with $\sum_i\delta_i=0$: for every set $I$ of $j$ indices,
\[
\Bigl\lvert\sum_{i\in I}\delta_i\Bigr\rvert=\Bigl\lvert\sum_i\bigl(\one_{\{i\in I\}}-\tfrac j5\bigr)\delta_i\Bigr\rvert\le\Bigl(\frac{j(5-j)}5\Bigr)^{1/2}\Bigl(\sum_i\delta_i^2\Bigr)^{1/2},
\]
by the Cauchy--Schwarz inequality and $\sum_i(\one_{\{i\in I\}}-\frac j5)^2=j(1-\frac j5)^2+(5-j)\frac{j^2}{25}=\frac{j(5-j)}5$. Putting $\zeta=\sqrt{5\sum_i\delta_i^2}$, the bound is $\frac{\sqrt{j(5-j)}}5\zeta$, which is at most $\frac25\zeta$ for $j=1$ and at most $\frac{\sqrt6}5\zeta\le0.49\zeta$ for every $j$ (with equality in the last step only for $\zeta=0$).

Let $\delta_i=c_i-c/5$, so that $5\sum_i\delta_i^2=z^2$. Put $\rho=1$ if $z\le c/5$ and $\rho=c/(5z)$ otherwise, and $c_i'=c/5+\rho\delta_i$; the vector $\rho\delta$ has spread $\rho z=\min\{z,c/5\}$. By the estimate with $j=1$, $c_i'\ge c/5-\frac25\cdot\frac c5=\frac3{25}c$, and with $j=2$, $c_i'+c_k'\le\frac25c+0.49\cdot\frac c5<\frac c2$ for $i\ne k$. Let
\[
w_i=\tfrac c2-c_{i+2}'-c_{i+4}'\qquad(i\in\mathbb Z/5).
\]
These numbers are nonnegative, $w_{i-1}+w_i=c-\sum_{k\ne i}c_k'=c_i'$, and $\sum_iw_i=\frac52c-2c=\frac c2$. In particular $w_i\le\min\{c_i',c_{i+1}'\}$.

For each $i$ let $m_i=\min\{c_i,c_i'\}$, and $\lambda_i=m_i/c_i$ if $c_i>0$ (if $c_i=0$ the class is empty and $\lambda_i$ plays no role). For all pairs $y\in C_i$, $y'\in C_{i+1}$, adjacent or not, put
\[
\varphi_0(y,y')=\frac{w_i}{c_i'c_{i+1}'}\,\lambda_i\mu_y\,\lambda_{i+1}\mu_{y'} .
\]
The total of $\varphi_0$ at a vertex $y\in C_i$ is
\[
\lambda_i\mu_y\Bigl(\frac{w_im_{i+1}}{c_i'c_{i+1}'}+\frac{w_{i-1}m_{i-1}}{c_{i-1}'c_i'}\Bigr)\le\lambda_i\mu_y\,\frac{w_i+w_{i-1}}{c_i'}=\lambda_i\mu_y\le\mu_y ,
\]
and, writing $m_k=c_k'(1-\varepsilon_k)$ with $\varepsilon_k=(c_k'-c_k)_+/c_k'\in[0,1]$, its total weight is
\[
\sum_iw_i\frac{m_im_{i+1}}{c_i'c_{i+1}'}=\sum_iw_i(1-\varepsilon_i)(1-\varepsilon_{i+1})\ge\sum_iw_i-\sum_k\varepsilon_k(w_{k-1}+w_k)=\frac c2-\sum_k(c_k'-c_k)_+ .
\]
If $\rho=1$ the last sum vanishes. Otherwise $c_k'-c_k=(\rho-1)\delta_k$, so the sum equals $(1-\rho)\bigl\lvert\sum_{k\in I}\delta_k\bigr\rvert$ for the set $I$ of indices with $\delta_k<0$, which is at most $0.49(1-\rho)z=0.49(z-c/5)$ by the estimate. In both cases the total weight of $\varphi_0$ is at least $\frac c2-0.49(z-c/5)_+\ge1-v$.

Now restrict $\varphi_0$ to the pairs in $\mathcal F$. Discarding the pairs with an end in $C\setminus P_0$ loses at most the total of $\varphi_0$ at these vertices, which is at most $u$. The remaining discarded pairs are non-adjacent pairs in consecutive classes. Since $w_i\le\min\{c_i',c_{i+1}'\}$ and $c_k'\ge\frac3{25}c\ge\frac3{25}$, we have $\varphi_0(y,y')\le\mu_y\mu_{y'}/\max\{c_i',c_{i+1}'\}\le\frac{25}3\mu_y\mu_{y'}$, and these pairs, having both ends in $P_0$, form part of the non-adjacent pairs in consecutive classes, whose unordered mass is $\frac12M$; so their unordered mass is at most $\frac12M$, and this loses at most $\frac{25}6M$. The restriction is a fractional matching on $\mathcal F$ of weight at least $1-v-u-\frac{25}6M=k_0$.
\end{proof}

\subsubsection{The core and the tail estimate}
For a real $L$ and $n\ge0$ put
\[
I(L,n)=\int_0^\infty\min\bigl\{n,\tfrac94(L-2\xi)_+\bigr\}\,d\xi=\tfrac9{16}\bigl(L_+^2-(L-\tfrac49n)_+^2\bigr).
\]
The formula holds because $\min\{n,g\}=g-(g-n)_+$ and $(\frac94(L-2\xi)_+-n)_+=\frac94(L-\frac49n-2\xi)_+$, and $\int_0^\infty\frac94(L'-2\xi)_+\,d\xi=\frac9{16}L_+'^2$.

\begin{lemma}\label{lem:fu:cyccore}
Under the standing assumptions, if $c\ge1$ and $E<0.10$, then
\begin{equation}\label{eq:fu:cyccore}
I\bigl(\tfrac49(1-v)-r,\ 0.21\bigr)\le K+\tfrac5{18}a+\tfrac7{36}M .
\end{equation}
\end{lemma}

\begin{proof}
For $\xi\ge0$ let $u(\xi)=\abs{\{y\in C:b_y>\xi\}}$, a nonincreasing function, and put $\bar u=u(1/3)$,
\[
L_*=\tfrac49(1-v)-r,\qquad L=L_*-\tfrac{50}{27}M-\bar u,\qquad n=(0.21-\tfrac54a)_+ .
\]
We first show that for every $\xi>0$
\begin{equation}\label{eq:fu:cycdist}
u(\xi)\ge\min\bigl\{n,\tfrac94(L-2\xi)_+\bigr\}.
\end{equation}
Suppose that~\eqref{eq:fu:cycdist} fails at some $\xi>0$, and write $u=u(\xi)$. Then $u<n$, so $n>0$ and $u+\frac54a<0.21$. Also $u<\frac94(L-2\xi)$, that is, $2\xi+r+\bar u<\frac49(1-v-u)-\frac{50}{27}M=\frac49k_0$ with $k_0$ as in~\eqref{eq:fu:cycmatch}. As $v\ge0$ and $M\ge0$, we obtain
\begin{equation}\label{eq:fu:cycfail}
u+\tfrac54a<0.21,\qquad 2\xi+r+\bar u<\tfrac49k_0\le\tfrac49(1-u);
\end{equation}
in particular $k_0>0$. Let $P_0=\{y\in C:b_y\le\xi\}$, so that $u=\abs{C\setminus P_0}$. Every root lies in $P_0$, since the vertices of $B$ are adjacent to it and so $b_{x_i}=0$.

\emph{The core follows the cycle.} Deleting the edges of $G[C]$ that join non-consecutive classes or lie within a class is a deletion of weight $\frac12E$ in $C$ and leaves a subgraph of a blow-up of the five-cycle, which is triangle-free. By~\eqref{eq:fu:cycinside}, $S(C)\le\frac94E<\frac9{40}$. Hence every triangle of $G$ inside $C$ satisfies $j>\frac79$ in Lemma~\ref{lem:fu:cycinduct}(a) with $Q=C$: otherwise~\eqref{eq:fu:cyctri} would give $1<\frac9{40}+\frac54\cdot\frac{49}{81}=\frac{3179}{3240}$. For $y\in C$ we have $\cnn y\setminus C\subseteq(\cnn y\cap B)\cup R$; so a triangle $y_1y_2y_3$ inside $C$ has
\[
j\le b_{y_1}+b_{y_2}+b_{y_3}+r ,\qquad\text{hence}\qquad b_{y_1}+b_{y_2}+b_{y_3}+r>\tfrac79 .
\]
Suppose that an edge $yy'$ of $G[P_0]$ joins $C_i$ and $C_j$ with $j\notin\{i-1,i+1\}$. If $j=i$, then $x_{i+1}$ is adjacent to both; if $j=i\pm2$, then $x_{i\pm1}$ is. So $y,y'$ and this root form a triangle inside $C$, and the root has $b=0$. This gives $b_y+b_{y'}+r>\frac79$, whereas $b_y+b_{y'}+r\le2\xi+r<\frac49$ by~\eqref{eq:fu:cycfail}. Hence every edge of $G[P_0]$ joins consecutive classes, and $G[P_0]$ is triangle-free.

\emph{Which vertices go outside.} Split $V(G)\setminus(B\cup P_0)=R\cup(C\setminus P_0)$ into the set $V_1$ of vertices adjacent to both ends of some edge of $G[P_0]$ and the set $V_0$ of the others, and put
\[
U=P_0\cup V_0,\qquad W=B\cup V_1,\qquad e_0=\abs{V_0}.
\]
The edges $x_ix_{i+1}$ of the cycle are edges of $G[P_0]$, so every vertex of $R$ that is adjacent to both ends of such an edge is in $V_1$. Hence $V_0$ is contained in the union of the set of vertices of $R$ adjacent to at most one root and the set $C\setminus P_0$, and $e_0\le a+u\le u+\frac54a<0.21$. Moreover $\abs{V_1}\le r+\bar u$. Indeed, let $y\in V_1\cap C$, adjacent to both ends of an edge $y'y''$ of $G[P_0]$. Then $yy'y''$ is a triangle inside $C$, so $b_y>\frac79-b_{y'}-b_{y''}-r\ge\frac79-2\xi-r>\frac79-\frac49=\frac13$; thus $V_1\cap C$ has mass at most $\bar u$, and $V_1\cap R$ has mass at most $r$.

\emph{Repairing $W$.} By Lemma~\ref{lem:fu:cycmatch} and $k_0>0$, there is a fractional matching $\varphi$ of weight $k\ge k_0$ on the edges of $G[P_0]$ between consecutive classes. Choose a random \emph{reference edge} $\varepsilon$, equal to each such edge $e$ with probability $\varphi(e)/k$. A vertex $y$ is an end of $\varepsilon$ with probability at most $\mu_y/k\le\mu_y/k_0$. For every $w\in W$ fix an edge $e_w$ of $G[P_0]$ whose ends are both adjacent to $w$: for $w\in V_1$ it exists by definition, and for $w\in B$ any edge of the cycle will do. Call $w\in W$ \emph{marked} if it misses an end of $\varepsilon$. For every marked $w$, delete the edges of $G[W]$ from $w$ to the vertices of $W$ that miss an end of $e_w$. Let $X$ be a clique of the remaining graph on $W$. If $X$ contains a marked vertex $w$, then every other vertex of $X$ is adjacent to $w$ by an edge that was not deleted, so it is adjacent to both ends of $e_w$, as is $w$; thus $X$ together with the ends of $e_w$ is a clique of $G$, and $X$ has at most $t-2$ vertices. If $X$ has no marked vertex, the same holds with $\varepsilon$ in place of $e_w$. So the remaining graph on $W$ has clique number at most $t-2$. For a marked $w$, call the edges from $w$ to the vertices of $W$ that miss an end of $e_w$ the edges \emph{prescribed by} $w$. The vertices of $W$ that miss an end $p$ of $e_w$ lie in $\cnn p\cap B$, of mass $b_p\le\xi$, or in $V_1$; so the edges prescribed by $w$ have total weight at most $\mu_w(2\xi+\abs{V_1})\le\mu_w(2\xi+r+\bar u)$. Other marked vertices may also delete edges at $w$, but every deleted edge is prescribed by at least one marked vertex, so the weight of the deletion is at most the sum, over the marked $w$, of the weights of the edges prescribed by $w$. A vertex $w$ is marked with probability at most $\sum_{p\in\cnn w\cap P_0}\mu_p/k_0=\abs{\cnn w\cap P_0}/k_0$. Hence the expected weight of the deletion is at most
\[
\frac{2\xi+r+\bar u}{k_0}\int_W\abs{\cnn w\cap P_0}\,d\mu_w=\frac{2\xi+r+\bar u}{k_0}\int_{P_0}\abs{\cnn y\cap W}\,d\mu_y\le\frac49\int_{P_0}h_U(y)\,d\mu_y ,
\]
by the symmetry of $\sim$, by $\cnn y\cap W=\cnn y\setminus U$ for $y\in U$, and by~\eqref{eq:fu:cycfail}. Fix a reference edge for which the deletion has weight $f_W$ at most this bound.

\emph{Repairing $U$.} Every triangle of $G[U]$ has at least two vertices in $V_0$: $G[P_0]$ is triangle-free, and a vertex of $V_0$ is not adjacent to both ends of an edge of $G[P_0]$. Deleting all edges of $G[V_0]$, of weight $e(V_0)\le\frac12e_0^2$, therefore makes $G[U]$ triangle-free, and~\eqref{eq:fu:cycinside} gives $S(U)\le\frac94e_0^2$. Now let $y_1y_2y_3$ be a triangle of $G[U]$. By~\eqref{eq:fu:cyctri},
\[
h_U(y_1)+h_U(y_2)+h_U(y_3)>0.84,
\]
since otherwise $1<\frac94(0.21)^2+\frac54(0.84)^2=\frac{39249}{40000}$. We claim that the triangle has an edge $yy'$ with $y,y'\in V_0$ and $h_U(y)+h_U(y')>\frac94e_0$. If all three vertices lie in $V_0$, take the two with the largest values of $h_U$; their sum exceeds $\frac23\cdot0.84=0.56>\frac94\cdot0.21>\frac94e_0$. Otherwise the triangle is $yy'p$ with $y,y'\in V_0$ and $p\in P_0$. Then $h_U(p)=\abs{\cnn p\cap W}\le b_p+\abs{V_1}\le\xi+r+\bar u<\frac49(1-u)$ by~\eqref{eq:fu:cycfail}, and with $e_0\le u+a$,
\[
h_U(p)+\tfrac94e_0<\tfrac49+\bigl(\tfrac94-\tfrac49\bigr)u+\tfrac94a\le\tfrac49+\bigl(\tfrac94-\tfrac49\bigr)\bigl(u+\tfrac54a\bigr)<\tfrac49+\tfrac{65}{36}\cdot0.21=\tfrac{593}{720}<0.84,
\]
where the middle step uses $\frac94\le\frac54(\frac94-\frac49)$. Hence $h_U(y)+h_U(y')>0.84-h_U(p)>\frac94e_0$, proving the claim. If $e_0=0$, then $U=P_0$ is already triangle-free and we put $f_U=0$. Otherwise delete exactly the edges $yy'$ of $G[V_0]$ with $h_U(y)+h_U(y')>\frac94e_0$; by the claim $G[U]$ becomes triangle-free, and the weight of the deletion is
\[
f_U\le\frac4{9e_0}\cdot\frac12\int_{V_0^2}\bigl(h_U(y)+h_U(y')\bigr)\,d\mu_y\,d\mu_{y'}=\frac49\int_{V_0}h_U(y)\,d\mu_y .
\]

The two deletions have total weight $f_U+f_W\le\frac49\int_Uh_U(y)\,d\mu_y$ and leave clique numbers at most $2$ on $U$ and at most $t-2$ on $W$, contradicting~\eqref{eq:fu:cycpay}. This proves~\eqref{eq:fu:cycdist}.

\emph{Integration.} Since $v\ge0$ and $r\ge0$, we have $L\le L_*\le\frac49$, so the right side of~\eqref{eq:fu:cycdist} vanishes for $\xi\ge\frac29$, while $u(\xi)\ge\bar u$ for $\xi\le\frac13$. Hence $u(\xi)\ge\min\{n,\frac94(L-2\xi)_+\}+\bar u\,\one_{\{2/9\le\xi\le1/3\}}$ for every $\xi>0$. As $K=\int_Cb_y\,d\mu_y=\int_0^\infty u(\xi)\,d\xi$,
\[
K\ge I(L,n)+\tfrac19\bar u .
\]
For $L'\le\frac49$ and $0\le n'\le n''\le0.21$, the integrands of $I(L',n')$ and $I(L',n'')$ differ only for $\xi<\frac12L'_+\le\frac29$, and by at most $n''-n'$ there, so $0\le I(L',n'')-I(L',n')\le\frac29(n''-n')$. For fixed $n'\le0.21$, the function $L'\mapsto I(L',n')$ is nondecreasing with derivative $\frac98\bigl(L'_+-(L'-\frac49n')_+\bigr)=\frac12\min\{\frac94L'_+,n'\}\le0.105$. Since $0.21-n\le\frac54a$ and $L_*-L=\frac{50}{27}M+\bar u$,
\[
I(L_*,0.21)\le I(L_*,n)+\tfrac29\cdot\tfrac54a\le I(L,n)+\tfrac5{18}a+0.105\bigl(\tfrac{50}{27}M+\bar u\bigr)\le K+\tfrac5{18}a+\tfrac7{36}M ,
\]
using $0.105\cdot\frac{50}{27}=\frac7{36}$ and $0.105<\frac19$. This is~\eqref{eq:fu:cyccore}.
\end{proof}

\subsubsection{The scalar inequality}
\begin{proof}[Proof of Proposition~\ref{prop:fu:cycle}]
The quantities $K$, $a$, $M$, $E$, $r$ and $z$ are nonnegative, and $d\le2$. We distinguish four cases.

\emph{Case $1\le d\le2$.} Minimizing $154r^2+(2605-2594d)r$ over all real $r$,
\[
P\ge2685d^2+695d-\frac{(2605-2594d)^2}{616}.
\]
The right side is a quadratic in $d$ with leading coefficient $2685-\frac{2594^2}{616}<0$, so on $[1,2]$ it is at least the smaller of its values $\frac{189269}{56}$ at $d=1$ and $\frac{114313}{88}>1299$ at $d=2$. Hence the left side of~\eqref{eq:fu:cyc} is at least $1299$.

In the remaining cases $d\le1$, so $2605-2594d\ge11>0$, and $(2605-2594d)r+154r^2\ge0$.

\emph{Case $d\le1$, $E\ge0.10$.} Then $P\ge2685d^2+695d\ge-\frac{695^2}{10740}>-45$, and $12000E\ge1200$, so the left side of~\eqref{eq:fu:cyc} exceeds $1155$.

\emph{Case $d\le1$, $r\ge1$.} Then $(2605-2594d)r\ge2605-2594d$, so $P\ge2685d^2-1899d+2605\ge2605-\frac{1899^2}{10740}>2269$.

\emph{Case $d\le1$, $E<0.10$, $0\le r\le1$.} Now $c=2-d\ge1$, so Lemma~\ref{lem:fu:cyccore} applies. As $25130\cdot\frac5{18}<6990$ and $25130\cdot\frac7{36}<4900$, the left side of~\eqref{eq:fu:cyc} is at least
\[
P(z,d,r)+25130\,I(L_*,0.21),\qquad L_*=\tfrac49(1-v)-r .
\]
We bound the integral below by supporting lines. For $0\le\lambda\le0.105$ and every real $L$,
\[
I(L,0.21)\ge\lambda L-\tfrac49\lambda^2 .
\]
Indeed, with $L_0=\frac49\cdot0.21$: if $L\le0$ the right side is at most $0=I$; if $0\le L\le L_0$, then $I=\frac9{16}L^2$ and the difference is $(\frac34L-\frac23\lambda)^2\ge0$; if $L\ge L_0$, then $I=0.105L-\frac49(0.105)^2$ and the difference is nondecreasing in $L$ and nonnegative at $L=L_0$ by the previous case.

The maximum $v$ equals one of the three affine functions $0$, $\frac12d$ and $\frac12d+0.49(z-\frac c5)=0.49z+0.598d-0.196$; write the one attained as $v=\alpha_1z+\alpha_2d+\alpha_0$. Put $\gamma=25130\lambda$. Then $P+25130\,I(L_*,0.21)$ is at least
\[
P+\gamma\bigl(\tfrac49(1-\alpha_0-\alpha_1z-\alpha_2d)-r\bigr)-\tfrac49\gamma\lambda .
\]
Minimizing $350z^2-\frac49\gamma\alpha_1z$ over real $z$ and $2685d^2+(695-2594r-\frac49\gamma\alpha_2)d$ over real $d$, this is at least
\[
T(r)=154r^2+(2605-\gamma)r+\tfrac49\gamma(1-\alpha_0-\lambda)-\frac{(\frac49\gamma\alpha_1)^2}{1400}-\frac{(695-2594r-\frac49\gamma\alpha_2)^2}{10740}.
\]
The coefficient of $r^2$ in $T$ is $154-\frac{2594^2}{10740}<0$, so on an interval $T$ is at least the smaller of its two endpoint values. The choice of $\lambda$ may depend on $r$; we use the following choices, where the last column gives strict lower bounds for the two endpoint values, obtained by exact rational substitution.
\begin{center}\small
\begin{tabular}{@{}lccc@{}}\toprule
$v$ & interval of $r$ & $1000\lambda$ & lower bounds for $T$ at the endpoints\\\midrule
$0$ & $[0,\frac3{10}]$ & $105$ & $1004$, $1052$\\
$0$ & $[\frac3{10},1]$ & $92$ & $1034$, $1044$\\
$\frac12d$ & $[0,\frac7{20}]$ & $100$ & $1003$, $1000$\\
$\frac12d$ & $[\frac7{20},1]$ & $76$ & $1008$, $1130$\\
$0.49z+0.598d-0.196$ & $[0,\frac3{10}]$ & $99$ & $1003$, $1000$\\
$0.49z+0.598d-0.196$ & $[\frac3{10},1]$ & $78$ & $1017$, $1097$\\\bottomrule
\end{tabular}
\end{center}
For instance, the two smallest values, at the right endpoints of the third and fifth lines, are $\frac{87069442169}{86994000}$ and $\frac{3358589722394107}{3356250000000}$, both greater than $1000$. Hence $T(r)>1000$ for $0\le r\le1$ in each of the three cases for $v$, and~\eqref{eq:fu:cyc} holds.
\end{proof}

\subsubsection{The cycle row}
Let $\mathcal P(x_0,\dots,x_4)$ be the left side of~\eqref{eq:fu:cyc} minus $1000$, as a function of the roots, and let $\Omega\subseteq V^5$ be the set of tuples $(x_0,\dots,x_4)$ that span an induced five-cycle in $G$ in this cyclic order. The sharp finite calculation uses the single further scalar row
\begin{equation}\label{eq:fu:cycrow}
\ell_{\mathrm{cyc}}=\frac1{1000\,t}\int_{V^5}\one_\Omega(x_0,\dots,x_4)\,\mathcal P(x_0,\dots,x_4)\,d\mu_{x_0}\cdots d\mu_{x_4}\ge0 .
\end{equation}
The set $\Omega$ fixes one cyclic labeling, and we do not divide by the number of its automorphisms. A tuple in $\Omega$ consists of five distinct vertices: $x_i\ne x_{i\pm1}$ as they are adjacent, and $x_i=x_{i+2}$ is impossible because $x_{i+2}$ is adjacent to $x_{i+3}$ while $x_i$ is not. So the integrand is nonnegative by Proposition~\ref{prop:fu:cycle}, which proves~\eqref{eq:fu:cycrow}.

We now express $\ell_{\mathrm{cyc}}$ in the coordinates of the finite calculation, in the conventions of Section~\ref{sec:fu:finish} and Appendix~\ref{app:fu:basic}. In the relation $\sim$, which the patterns record, the roots form the complementary five-cycle $x_i\sim x_{i\pm2}$. The class of a further vertex $y$ is determined by its mask on the roots: $y\in C_i$ exactly when $y\sim x_k$ for precisely $k\in\{i,i+2,i-2\}$, that is, for the masks $13,26,21,11,22$ for $i=0,\dots,4$; $y\in B$ exactly when the mask is empty; $y\in R$ for the other nonempty masks; and $y$ is counted in $a$ exactly when its mask has at least four elements. Substituting
\[
z^2=5\sum_ic_i^2-c^2,\qquad d=2-c,\qquad d^2=4-4c+c^2,\qquad rd=2r-rc ,
\]
the integrand of~\eqref{eq:fu:cycrow} becomes a polynomial of degree at most two in the class masses, plus the terms $K$, $a$, $M$ and $E$. Each class mass is an integral over one fresh position with the prescribed mask. A product of two class masses is expanded by the product rule: one fresh position for each factor, and a sum over the two possible relations between them. The term $K$ is the integral over a fresh position with a mask of some $C_i$ followed by a fresh position with empty mask, related to it by $\sim$. The terms $M$ and $E$ are integrals over ordered pairs of fresh positions with masks of two classes, consecutive and related by $\sim$ for $M$, and not consecutive and not related for $E$. Every fresh position is related to a root, except the position with empty mask in $K$, which is related to the other fresh position; so all patterns that occur are connected and have at most seven positions. Hence $\ell_{\mathrm{cyc}}$ is a linear form in the initial coordinates $X_J$, and it introduces no new coordinate. It is used only in the sharp case of Finite calculation~\ref{calc:fu:exact}, where its multiplier is positive.

\begin{remark}[The formal proof of the cycle row]\label{rem:fu:cyclean}
The Lean proof of Theorem~\ref{thm:sharp:main} (Remark~\ref{rem:sharp:lean} and Appendix~\ref{app:lean}) derives the same row~\eqref{eq:fu:cycrow} by a rational variant of this argument. It replaces $z$ by $z_{\mathbb Q}=\frac{20}{49}\sum_i(5c_i-c)_+$. By the estimate in the proof of Lemma~\ref{lem:fu:cycmatch}, $\sum_i(c_i-\frac c5)_+\le\frac{\sqrt6}5z$, so $z_{\mathbb Q}=\frac{100}{49}\sum_i(c_i-\frac c5)_+\le\frac{20\sqrt6}{49}z\le z$. Put $v_{\mathbb Q}=\max\{0,\frac12d,0.49z_{\mathbb Q}+0.598d-0.196\}$. The formal proof establishes the following \emph{rational threshold alternative}: if $c\ge1$ and $E<0.10$, then for every rational $\xi>0$
\[
100\,u(\xi)+125\,a\ge21\qquad\text{or}\qquad12\,u(\xi)+54\,\xi\ge12(1-v_{\mathbb Q})-27r-50M-27\,\bar u .
\]
Let $L_{\mathbb Q}$ be the number $L$ of the proof of Lemma~\ref{lem:fu:cyccore} with $v_{\mathbb Q}$ in place of $v$. Since $u(\xi)\ge0$, the first alternative says $u(\xi)\ge(0.21-\frac54a)_+=n$; the second, divided by $12$, says $u(\xi)\ge(1-v_{\mathbb Q})-\frac94r-\frac{25}6M-\frac94\bar u-\frac92\xi=\frac94(L_{\mathbb Q}-2\xi)$, and hence, again as $u(\xi)\ge0$, $u(\xi)\ge\frac94(L_{\mathbb Q}-2\xi)_+$. So the alternative is equivalent to~\eqref{eq:fu:cycdist} with $v_{\mathbb Q}$ in place of $v$, for rational $\xi>0$. Its proof differs from the one above in how the repair of $W$ is paid for. Instead of drawing a random reference edge from the fractional matching of Lemma~\ref{lem:fu:cycmatch}, it fixes a single reference edge $yy'$ of $G[P_0]$ and applies the deletion-cost bound~\eqref{eq:fu:cycpay} to the repairs of $U$ and $W$ described in the proof of Lemma~\ref{lem:fu:cyccore}, with the edge $yy'$ in place of $\varepsilon$; if both alternatives fail, this gives
\[
\int_{P_0}\abs{\cnn{z}\cap W}\,d\mu_z<\tfrac94\bigl(2\xi+r+\bar u\bigr)\bigl(\abs{\cnn{y}\cap W}+\abs{\cnn{y'}\cap W}\bigr).
\]
As the left side is nonnegative, the right side is positive. Applied to an edge of the cycle, which lies in $G[P_0]$, this shows that one of its ends, a vertex of $P_0$ of positive mass, has positive missing mass into $W$; so the integral on the left is positive. Hence the function equal to $\frac94(2\xi+r+\bar u)\abs{\cnn{z}\cap W}\big/\int_{P_0}\abs{\cnn{z'}\cap W}\,d\mu_{z'}$ at $z\in P_0$, built from the missing masses into $W$, and equal to $1$ on $C\setminus P_0$, is a fractional vertex cover of the edges of $G[C]$, of total weight $\frac94(2\xi+r+\bar u)+u(\xi)$. The linear programming dual of the fractional matching bound on the five classes bounds the total weight of such a cover below by $1-v_{\mathbb Q}-\frac{25}6M$, and the two bounds together give the second alternative, a contradiction. (In the Lean sources the alternative is \texttt{SingleThreshold}, in the module \texttt{CycleCore}, and its proof \texttt{single\_threshold}, in \texttt{PentFinish}, uses the split at the threshold and the triangle bound of \texttt{CutThreshold}, the cover of \texttt{CutCover} and \texttt{CutRealize}, and the dual bound of \texttt{PentDual}.) The formal proof then carries out the integration and the scalar argument of the last subsection with $z_{\mathbb Q}$ in place of $z$; since $P$ increases with $z^2$, this gives~\eqref{eq:fu:cyc}. The real fractional matching above and the rational cover of the formal proof are two derivations of the same inequality.
\end{remark}
\subsection{The rows and blocks of the finite calculation}\label{app:fu:dictionary}
This subsection lists the families of scalar rows and matrix blocks of Finite calculation~\ref{calc:fu:exact} and proves that each of them is valid at the extremal counterexample, in both cases unless stated otherwise; the parameters are those of Table~\ref{tab:fu:params}. The names in typewriter font are the names of the families in the certificate files; the companion document of the certificate archive gives the encodings of their instances. Only scalar rows with a positive multiplier and blocks with a nonzero vector enter~\eqref{eq:fu:certificate}, so only for these do the inequality or the positive semidefiniteness have to be proved. Some families present in the certificate files are not used in either case (the families \fulab{uni}, \fulab{spill}, \fulab{bd}, \fulab{good}, \fulab{bs}, and the flag squares with the weight $s_x-1$); we do not describe them.

\subsubsection{Patterns, flags and cells}\label{app:fu:basic}
Patterns and flags are those of Section~\ref{sec:fu:finish}: they record the relation $\sim$ on their positions, they are connected, vertices are sampled with replacement, and one labeling is counted. For $k$ roots of a given type and a size parameter $s$, the \emph{flag column} consists of all connected flags with at most $s$ fresh positions; for a connected type it includes the flag without fresh positions. In~\eqref{eq:fu:gram} every factor gets its own fresh positions, all relations between fresh positions of different factors are summed over, and equal patterns are collected with multiplicity. Polynomial weights on the roots are expanded by the same rule. For example, as $w_x=s_x-1$,
\[
2R'_x=-(1+\delta)+2(1+\delta)s_x+\Bigl((1-\delta)s_x^2+2\epsilon M_x-2\int_{\cnn{x}}s_z\,d\mu_z\Bigr)
\]
by~\eqref{eq:fu:root}. In the two-position term, for fresh positions $z,u$ with $i=\one_{\{x\sim z\}}$ and $j=\one_{\{x\sim u\}}$, the coefficient of the pattern is $(1-\delta)ij-i-j$ if $z\sim u$ and $(\frac1q-\delta)ij$ otherwise.

\para{Cells.} On ordered roots $x_0,\dots,x_{k-1}$, a vertex $z$ has the \emph{mask} $\sum_{j<k}2^j\one_{\{z\sim x_j\}}$. Write $z_i$ for the mass of the vertices with mask $i>0$, among the available vertices if the roots are available. A product of cell masses is expanded by adding one position for each factor, related to the roots exactly as its mask prescribes, with all relations among the added positions summed over. Let $\fuM_r(z)$ be the column of monomials of degree at most $r$ in the nonzero cell masses, starting with the constant $1$. A matrix described as a square with a given weight is the integral of the outer square of the specified column times this weight, under the stated condition on the roots.

\subsubsection{Local inequalities and time weights}\label{app:fu:local}
Unless stated otherwise a root integral is taken at $U=V$ and includes the factor $\frac1t$; for available roots it uses $\fuB$ or $\fuB_{\psi_i}$. The following weights are nonnegative at the extremal counterexample; each is used alone as a scalar row, as the weight of a flag square~\eqref{eq:fu:gram}, or both.
\begin{center}\small
\begin{tabular}{@{}lll@{}}\toprule
family & nonnegative weight & justification\\\midrule
\fulab{sq} & $1$ & \\
\fulab{hi} & $H-s_x$, or $H-\abs{U\cap \cnn{x}}$ for available roots & \eqref{eq:fu:dir}\\
\fulab{lo} & $s_x-1$ & \eqref{eq:fu:dir}\\
\fulab{dir} & $\abs{\cnn{y}\setminus \cnn{x}}-q(s_x-s_y)$, roots $x,y$ & \eqref{eq:fu:dir}\\
\fulab{R} & $2R'_x$ & Lemma~\ref{lem:fu:localgain}\\
\fulab{infl} & $\gamma\sigma_x+2\lambda(d_{xy}-1+\delta w_x)+(1-\delta)\lambda^2$, $xy\in E(G)$, $\lambda\ge0$ & \eqref{eq:fu:inflate}\\
\fulab{db} & left side of~\eqref{eq:fu:multi} at an edge $xy$, with parameter $\theta\in[0,1]$ & \eqref{eq:fu:multi}\\\bottomrule
\end{tabular}
\end{center}
Only \fulab{sq} and \fulab{hi} are used with available roots. The weight \fulab{pr} is the product of $2R'_x$ at one root and a second weight from the table. For \fulab{db} the flags have at most one fresh position. For example, a square on the three-root path with weight $2R'_x$ and one fresh position in each flag uses at most $3+2+1+1=7$ positions.

\para{Scalar rows from the process.} The rows \fulab{piv} and \fulab{cost} are the two inequalities~\eqref{eq:fu:fundamental}; the row \fulab{cost} uses $L$, not $L'$. The rows \fulab{id} and \fulab{zeq} are identities, used with either sign, for patterns $J$ with at most six positions:
\[
\sum_{A\ne\emptyset}Y_{J+A}=X_J,\qquad\text{respectively}\qquad \sum_{A\ne\emptyset}Y_{J+A,i}=\Lambda_{J,i}\quad(i=1,2),
\]
where $\Lambda_{J,i}$ is expanded by the middle expression of~\eqref{eq:fu:loss}. For patterns with seven positions, the rows \fulab{rate} and \fulab{zlo} state $7HY_J-X_J\ge0$ and $7HY_{J,i}-\Lambda_{J,i}\ge0$ ($i=1,2$); these hold since $0\le\Lambda\le7H$ on tuples of seven positions.

\para{Matrices from the process.} These refer to Section~\ref{sec:fu:moments}.
\begin{itemize}[leftmargin=*]
\item \fulab{clock} and \fulab{coupled} are, for a flag square with weight \fulab{sq} or \fulab{hi} on available roots, the single matrix with time weight $\psi_i$ and the block matrix~\eqref{eq:fu:coupling}, respectively.
\item \fulab{weighted} and \fulab{duolife} use~\eqref{eq:fu:lifemat} and its coupled form; the same coefficient $h_A$ is used for isomorphic extensions.
\item \fulab{lost} uses~\eqref{eq:fu:coupling} with the scalars $\Lambda_{J,i}$ or $7HY_{J,i}-\Lambda_{J,i}$.
\item \fulab{slowing} uses~\eqref{eq:fu:slowing} with $\varsigma=\nu$ or $\varsigma=0$.
\item \fulab{hank} uses~\eqref{eq:fu:hank} with $\iota\in\{0,1\}$ for patterns with at most six positions and $\iota=0$ for seven; the signed derivatives are evaluated by iterating~\eqref{eq:fu:differentiate}.
\item \fulab{transition} (sharp case only) is the matrix $\mathcal T_{\mathrm{tr}}$ of Lemma~\ref{lem:fu:transition}.
\end{itemize}

\para{The refinements of the sharp case.} In the sharp case the following families are used in the refined forms of Lemma~\ref{lem:fu:ticks}, with the state test given by the same flags, weight and event, and the raw integrals $Y_i$ of this state test; $X$ is its value at the initial state $U=V$, normalized by $\frac1t$.
\begin{itemize}[leftmargin=*]
\item \fulab{clock}: the matrix $Y_i-w_0\bar\psi_i(1)X/N-\one_{\{i=1\}}w_1(4\mathsf g+2\mathsf g^2)(Y_0-\bar\psi_0(1)X/N)$ in place of $Y_i$ (Lemma~\ref{lem:fu:ticks}(c)).
\item \fulab{coupled}: the matrix~\eqref{eq:fu:late} (Lemma~\ref{lem:fu:ticks}(b)).
\item \fulab{paired} and \fulab{extra} in the block form: the matrix $\mathcal C(Y;\Upsilon)$ of Lemma~\ref{lem:fu:ticks}(a), where $\Upsilon$ is $\sum_ia^{\mathrm{early}}_iY_i$ for \fulab{paired} and $e_0\sum_ia^{\mathrm{extra}}_iY_i$ for \fulab{extra}.
\item the rows \fulab{split} and the matrices \fulab{slice}: $Y_0$, $Y_1-2m_1\mathsf gY_0$ and $Y_2-m_2\frac\nu NY_1$ in place of the three raw integrals (Lemma~\ref{lem:fu:ticks}(c)).
\item \fulab{pairedsave}: the second matrix of Lemma~\ref{lem:fu:savings} with the lower right block of Lemma~\ref{lem:fu:ticks}(d).
\end{itemize}
All other time-weighted rows and blocks, in particular \fulab{weighted}, \fulab{duolife}, \fulab{lost}, \fulab{slowing}, \fulab{hank}, the identities, the single \fulab{extra} matrices with time weight $\psi_1$ and the first matrix of Lemma~\ref{lem:fu:savings}, are used with the raw integrals in both cases. In the uniform case all families are used in their raw form.

\para{The five-cycle row.} In the sharp case the certificate contains one further scalar row, the inequality of Proposition~\ref{prop:fu:cycle}, written as an integral over ordered induced five-cycles of $G$; all its terms are initial counts of connected patterns on at most seven positions (Appendix~\ref{app:fu:cycle}).

\subsubsection{The gain from releasing vertices}\label{app:fu:gain}
Three kinds of further coordinates record the statistic $\sigma_x$, the part of the pairs $x\sim v$ where $p_x(v)\ge1$, and a first moment of the excess of $p_x(v)$ over one.

\para{Weights on a rooted pattern.} For each connected pattern with at most five positions and one distinguished vertex $x$ there is a coordinate \fulab{D} for the integral of $\sigma_x$ (without the factor $\gamma$); there are $74$ such rooted patterns. The integral of $J_x=2R'_x-\gamma\sigma_x$ is then a linear form. The rows \fulab{Dup} state that it is nonnegative, by Lemma~\ref{lem:fu:localgain}, and the matrices \fulab{dps} and \fulab{dcr} are flag squares with the weights $\sigma_x$ and $J_x$, respectively.

The rows \fulab{rnd} integrate $qJ_x$ minus the right side of~\eqref{eq:fu:releasedeg}, where $b_v$ is a polynomial in $p=p_x(v)$ that is nonnegative for $p\ge0$: either all its coefficients are nonnegative, or it is a quadratic with positive leading coefficient and nonpositive discriminant. The integral $\int_{\cnn{x}}p^j\,d\mu_v$ is expanded by the position $v$ and $j$ further positions, all related to $x$, the last $j$ not related to $v$; a factor $s_v$ adds one position related to $v$. In the uniform case $\alpha=0$ and $\eta=1$, and~\eqref{eq:fu:releasedeg} agrees with~\eqref{eq:fu:release}. The matrices \fulab{pick} use the first inequality of~\eqref{eq:fu:chooseS}, $qJ_x+2T_\alpha(T)-2e_x(T)\ge0$, where a vertex of $\cnn{x}$ belongs to $T$ according to its mask on the other roots. Here $2e_x(T)$ is expanded by an ordered edge of $G$ inside $\cnn{x}$ with at least one end in $T$, $2e(T)$ by one with both ends in $T$, and $\int_Ts_v\,d\mu_v$ by a position in $T$ followed by a position related to it.

\para{The threshold at one.} On an ordered pair $x\sim v$ write
\[
z_1=p_x(v),\qquad z_2=p_v(x),\qquad z_3=\abs{\cnn{x}\cap \cnn{v}},
\]
so that $s_x=z_1+z_3$ and $s_v=z_2+z_3$. Split the measure $d\mu_x\,d\mu_v/t$ on these pairs into part~$1$, where $z_1\ge1$, and part~$0$, where $z_1<1$; this split is at $1$ in both cases. The $56$ coordinates \fulab{P} are the integrals of $\fuM_5(z)$ on part~$1$; subtracting them from the full moments gives part~$0$. The rows \fulab{pmax} state that part~$0$ moments are nonnegative. The rows \fulab{psign} integrate $\abs{z_1-1}$ times a monomial on one part, using the known sign of $z_1-1$ there. The matrices \fulab{cell} integrate on one part the outer square of $\fuM_k(z)$ times a monomial and one of the factors
\[
1,\quad\abs{z_1-1},\quad s_x-1,\quad s_v-1,\quad H-s_x,\quad H-s_v ,
\]
all nonnegative by~\eqref{eq:fu:dir} and the definition of the parts.

\para{The same function at different roots.} Write $\int_+$ for the integral over $v\in \cnn{x}$ on part~$1$, at fixed $x$, and let $E_x=\int_{\cnn{x}}(p_x(v)-1)_+\,d\mu_v=\int_+(p_x(v)-1)\,d\mu_v$. We use $\int_{\cnn{x}}p_x(v)\,d\mu_v=2M_x$ and the bounds $p-1\le(p-1)_+\le p$. Moreover $(p-1)_+\le(p-\eta)_+$, so $(p-1)_+^2/p\le g_\eta(p)$ and~\eqref{eq:fu:release} gives $qJ_x\ge\int_+(p-1)^2/p\,d\mu_v$; by the Cauchy--Schwarz inequality, $E_x^2\le\int_+p\,d\mu_v\int_+(p-1)^2/p\,d\mu_v\le2M_x\,qJ_x$. Hence
\begin{equation}\label{eq:fu:gainmatrix}
0\le E_x\le2M_x,\qquad E_x\ge2M_x-s_x,\qquad\begin{pmatrix}qJ_x&E_x\\E_x&2M_x\end{pmatrix}\succeq0 .
\end{equation}
There are $74$ coordinates \fulab{E} for the integrals of $E_x$ on the same rooted patterns as \fulab{D}. The rows \fulab{he} integrate $E_x-2M_x+s_x$ or $2M_x-E_x$. The matrices \fulab{hblock} are flag squares with the distinguished vertex as first root and one of the weights $E_x$, $E_x-2M_x+s_x$, $2M_x-E_x$, or the tensor product of the matrix in~\eqref{eq:fu:gainmatrix} with $\Phi\Phi^\top$, which is positive semidefinite pointwise, or the weight $\theta_{\rm he}\,2M_x-E_x$. The last weight is nonnegative: for $0\le p\le H$, $(p-1)_+\le(1-\frac1H)p\le\theta_{\rm he}\,p$ by~\eqref{eq:fu:paramprops}, and $p_x(v)\le s_x\le H$. The rows \fulab{teq} identify two descriptions of the same moments,
\[
\frac1t\int_VE_xs_x^n\,d\mu_x=\frac1t\int_V\int_+(z_1-1)(z_1+z_3)^n\,d\mu_v\,d\mu_x\qquad(0\le n\le4),
\]
the left side in the coordinates \fulab{E}, the right side in the coordinates \fulab{P}.

\subsubsection{The independent set in a common non-neighborhood}\label{app:fu:overlap}
Take a triangle $(x,v,y)$ of the relation $\sim$, and recall $T=\cnn{x}\cap \cnn{v}=B\cup C$ from Section~\ref{sec:fu:common}. With bits $1,2,4$ for the roots in this order, the cell masses satisfy
\[
\ell_y=1-z_3-z_4-z_5-z_6-\delta(z_4+z_5+z_6+z_7-1),
\]
since $\abs{\cnn{y}\mathbin\triangle T}=z_3+z_4+z_5+z_6$ and $w_y=z_4+z_5+z_6+z_7-1$. Let $Z=\fuM_1(z)$ and $V_2=\fuM_2(z)$. For every monomial $\mathsf M(z)$ of degree at most four record
\[
\frac1t\int\one_{\{y\in B\}}\mathsf M(z)\,d\mu_x\,d\mu_v\,d\mu_y ,
\]
the integral being over triangles of $\sim$. These are the $194$ coordinates \fulab{B}; monomials that correspond under the exchange of $x$ and $v$ are identified. The moments on $C$ are the full triangle moments minus the moments on $B$.

\para{Squares on the two parts.} The row \fulab{rem} states that a moment on $C$ is nonnegative. The squares \fulab{bc} integrate $ZZ^\top$ on $B$ or on $C$ with zero, one or two cell masses as weight, and \fulab{gram4} integrates $V_2V_2^\top$ on $B$ or on $C$.

\para{Squares on the pair.} For the pair $(x,v)$ let $a_1,a_2,a_3$ be the masses of the three nonzero masks, so that $a_i=z_i+z_{i+4}$ after adding $y$. The squares \fulab{cap4} integrate the outer square of $\fuM_2(a)$ over all pairs $x\sim v$ with the weight $cs_x-\abs C\ge0$. The matrices \fulab{avg} start from
\[
\begin{pmatrix}c_2&\abs C\\\abs C&\int_Cs_y\,d\mu_y\end{pmatrix}\succeq0 .
\]
Both are justified by~\eqref{eq:fu:bad}. In the latter quadratic form the first test coefficient is any linear combination of $\fuM_2(a)$ and the second any linear combination of $\fuM_1(a)$; the form is multiplied by $1$, $a_1$ or $a_3$ and integrated over the pairs. Terms with $\abs C$ or $\int_Cs_y\,d\mu_y$ use a third position $y\in C$ and the above substitution for $a_i$.

The matrices \fulab{harm} start, at a fixed pair, from
\[
\begin{pmatrix}e&\int_CZ^\top d\mu_y\\\int_CZ\,d\mu_y&\int_C\varphi_yZZ^\top d\mu_y\end{pmatrix},\qquad(e,\varphi_y)=(c,s_y)\ \text{or}\ (1,z_7).
\]
If $y\in C$, then $\abs C\le cs_y$ by Lemma~\ref{lem:fu:repair} applied to the independent set $C$ and its vertex $y$, and $\abs C\le z_7$ because $C\subseteq T\cap \cnn{y}$; thus $\abs C\le e\varphi_y$ on $C$ in both cases. For a scalar $a$ and a vector $\boldsymbol h$, the Cauchy--Schwarz inequality gives
\[
\Bigl(\int_C\boldsymbol h^\top Z\,d\mu_y\Bigr)^2\le\abs C\int_C(\boldsymbol h^\top Z)^2\,d\mu_y\le e\int_C\varphi_y(\boldsymbol h^\top Z)^2\,d\mu_y ,
\]
so the quadratic form $ea^2+2a\int_C\boldsymbol h^\top Z\,d\mu_y+\int_C\varphi_y(\boldsymbol h^\top Z)^2\,d\mu_y$ of the matrix has nonpositive discriminant and is nonnegative. The first test coefficient is a linear combination of $\fuM_2(a)$ as above, the others are constant, and the form is multiplied by $1$, $a_1$ or $a_3$ and integrated over the pairs.

\para{Recording the overlap statistic.} On the triangle let $\xi=\one_{\{y\in B\}}S_y$. Its integrals against all monomials of degree at most three in $z$, with the same identification as for \fulab{B}, are the $74$ coordinates \fulab{Y} (not to be confused with the time integrals $Y_{J,i}$). The matrix \fulab{rsc} integrates over the triangles the outer square of $\bigl(\one_{\{y\in B\}}V_2^\top,\ S_yZ^\top\bigr)^\top$, that is,
\[
\begin{pmatrix}\one_{\{y\in B\}}V_2V_2^\top&\xi V_2Z^\top\\\xi ZV_2^\top&\sigma_yZZ^\top\end{pmatrix};
\]
on $C$ only the lower diagonal block is nonzero. The matrices \fulab{rym} and \fulab{rel} integrate $ZZ^\top$ times $\xi$, respectively $\xi-\one_{\{y\in B\}}\ell_y$, optionally times one cell mass, and the rows \fulab{rly} integrate the latter weight against a monomial. Both weights are nonnegative, since $S_y\ge\ell_y$ on $B$ by the definition of $B$.

\subsubsection{The same overlap statistic in several flags}\label{app:fu:rootext}
The statistic $S_x$ depends only on $x$, so the squares on $B$ can be related to ordinary flags, and to the complementary set $C$.

\para{One distinguished vertex.} For each of the $74$ rooted patterns of \fulab{D} there is a coordinate \fulab{S} for the integral of $S_x$ at the distinguished vertex. The matrices \fulab{rootfree} are the flag square with weight $S_x$ and the prediction matrix~\eqref{eq:fu:orders}, with the distinguished vertex as first root; in the latter the second list of flags is an initial segment of the first, as allowed by~\eqref{eq:fu:orders}. A third kind of \fulab{rootfree} matrix uses three roots $(v,x,y)$ forming a path of $\sim$ with middle vertex $v$, flags with at most one fresh position, and the weight
\[
S_x+\abs{\cnn{y}\setminus\cnn{x}}-1+\delta w_x ,
\]
which is nonnegative by the definition of $S_x$, since $xy\in E(G)$. The matrices \fulab{more} use the same tests on further types with at most five positions in each product before the weight is expanded: either the prediction matrix~\eqref{eq:fu:orders}, or the flag square with the last weight for a neighbor $y$ of $x$ in $G$.

\para{Two parts of one triangle.} Return to a triangle $(x,v,y)$. The full integral of $S_y$ against a cell monomial of degree at most two is known from \fulab{S} (add a position with the prescribed mask for each factor and sum over the free pairs); subtracting the integral on $B$, recorded by \fulab{Y}, gives the integral on $C$. The matrix \fulab{rootsplit} integrates the outer square of the column
\[
\bigl(\one_{\{y\in B\}}V_2^\top,\ \one_{\{y\in C\}}Z^\top,\ S_yZ^\top\bigr)^\top .
\]
Its first two diagonal blocks use \fulab{B} and its complement, and the block between them is zero. The two blocks against the last part use \fulab{Y} and the subtraction just described. The last diagonal block integrates $\sigma_yZZ^\top$ over the whole triangle. This matrix contains \fulab{rsc} as a principal submatrix. Finally \fulab{rootC} integrates $ZZ^\top$ on $C$ with the weight $S_y$ or $\ell_y+\delta w_y-S_y$. Both are nonnegative on $C$: the second because $\ell_y>S_y$ there and $w_y\ge0$.

\subsubsection{The recoloring matrices}\label{app:fu:forward}
For available triples $(v,x,y)$ we use the notation of Section~\ref{sec:fu:recolor}: $W=p-d$ exceeds $2j$ on $\mathcal Q$ and lies between $0$ and $2j$ on $\mathcal T$. For $i=0,1,2$ the $330$ moments $\langle\one_{\mathcal N}\fuM_4(z)\rangle_i$ are the coordinates \fulab{slice}. The moments on $\mathcal Q$ are obtained from those on $\mathcal N$ by exchanging the roles of $x$ and $y$, that is, the mask bits $2$ and $4$, and those on $\mathcal T$ by subtracting both from the full moments.

In the following tests let $g_*=d-p$ on $\mathcal N$ and $g_*=p-d$ on $\mathcal T$; both are nonnegative.
\begin{itemize}[leftmargin=*]
\item The rows \fulab{split} state that a moment on $\mathcal T$ is nonnegative, or integrate $g_*$ times a monomial on $\mathcal N$ or $\mathcal T$.
\item The matrices \fulab{slice} integrate, on $\mathcal N$ or $\mathcal T$ and with one time weight, the outer square of $\fuM_2(z)$, or $ZZ^\top$ with $Z=\fuM_1(z)$ times $g_*$ (optionally multiplied by one cell mass), one or two cell masses, or $H-\abs{U\cap \cnn{\varrho}}$ for one of the roots $\varrho$.
\item The matrices \fulab{paired} are the block matrices~\eqref{eq:fu:coupling} of the same tests; this is valid because the event and the weight are evaluated at the same available set.
\item The matrices \fulab{extra} integrate $ZZ^\top$ on $\mathcal N$ or $\mathcal T$ times a product of two of the nonnegative factors $z_1,\dots,z_7$, $H-\abs{U\cap \cnn{\varrho}}$ ($\varrho=v,x,y$) and $g_*$, either in the block form~\eqref{eq:fu:coupling} or with the single time weight $\psi_1$. For example, with two factors $z_5$ and $H-\abs{U\cap\cnn{y}}$ on $\mathcal N$, the quadratic form of the block matrix, before the sharp correction of Lemma~\ref{lem:fu:ticks}(a), is $\bigl\langle\one_{\mathcal N}z_5(H-z_4-z_5-z_6-z_7)(\chi h(z)+(1-\chi)k(z))^2\bigr\rangle$ for affine forms $h,k$; here $z_4+z_5+z_6+z_7=\abs{U\cap \cnn{y}}\le H$.
\end{itemize}
The matrices \fulab{savings} and \fulab{pairedsave} are the two matrices of Lemma~\ref{lem:fu:savings}; their top left entry $L'$ is expanded with the polynomials of~\eqref{eq:fu:hat}, while the row \fulab{cost} uses $L$.
\subsection{The polynomial inequalities}\label{app:fu:polynomials}
The polynomials $\Gamma_i,\Gamma_i',\Gamma_i''$ and $P_{h,i}$ of Section~\ref{sec:fu:recolor} and the weights $\beta_h$ are part of the certificate; both cases use the same polynomials and weights, and only their application in~\eqref{eq:fu:hat} differs. Here we state the finitely many sign conditions that are checked and show that they imply the inequalities assumed in Section~\ref{sec:fu:recolor}, on the boxes stated there. Write $h_*=\frac94$. All substitutions below use variables in $[0,1]$.

\para{The uniform alternative.} Here $\Gamma_i(p,r)$ has degree at most four, apart from a possible term $p^5$; $\Gamma_i'(p,r,d)$ consists of monomials of degree at most four that contain $d$; and $\Gamma_i''(p,r,d)$ has degree at most four. We must show~\eqref{eq:fu:gfallback} for $0\le p,r,d\le h_*$, $r+d>0$. Put $r=h_*y$. On the low range $0\le p\le1$ the right side of~\eqref{eq:fu:gfallback} vanishes, and we put $p=x$; on the high range $1\le p\le h_*$ we put $p=1+\frac54x$. On the first branch, $d\le p$, put $d=pz$; on the second, $d\ge p$, put $d=p+(h_*-p)z$, so that the second branch is tested on all of $p\le d\le h_*$, which includes more than required. On the high range multiply through by the factor $p(r+d)$ on the first branch and by $p$ on the second; this clears the denominators of $g_1(p)=(p-1)^2/p$ and of $d/(r+d)$, and the factors are positive wherever~\eqref{eq:fu:gfallback} is required. In each case the right side minus the left side becomes a polynomial in $(x,y,z)\in[0,1]^3$, with degrees in the three variables at most $(5,5,4)$ on both branches of the low range, and $(7,6,5)$ and $(6,5,4)$ on the two branches of the high range. So~\eqref{eq:fu:gfallback} follows from the nonnegativity of four polynomials on the unit cube, for each $i$.

\para{The direct minorants.} Each $P_{h,i}$ is given in one of two forms, and we must show $P_{h,i}\le(p-d)^2/((p+j)(r+d))$ for $0\le p\le h_*$, $0<r\le h_*$, $d,j\ge0$ and $d+2j<p$.
\begin{itemize}[leftmargin=*]
\item $P_{h,i}=(p-d)^2A(p,j,u)$ with $u=r+d$, where $A$ is a quadratic polynomial in $p,j,u$. Then it suffices that $1-(p+j)uA(p,j,u)\ge0$ for $0\le p\le h_*$, $0\le2j\le p$ and $0\le u\le h_*+p-2j$, since $u=r+d<h_*+p-2j$ on the domain. Put $p=h_*x$, $j=py/2$ and $u=(h_*+p-2j)z$; the condition becomes the nonnegativity of a polynomial of degree at most four in each of $x,y,z$.
\item $P_{h,i}$ is a general polynomial of degree at most four in $(p,j,d,r)$. Put $p=h_*x$, $j=py/2$, $d=p(1-y)z$ and $r=h_*w$; this covers $0\le d\le p-2j$. Then $p-d=p(1-(1-y)z)$ and $p+j=p(1+\frac y2)$, and after cancelling a factor $p>0$ it suffices that
\[
p\bigl(1-(1-y)z\bigr)^2-\Bigl(1+\frac y2\Bigr)(r+d)P_{h,i}\ge0,
\]
a polynomial of degrees at most $(5,6,5,5)$ in $(x,y,z,w)\in[0,1]^4$. At $p=0$ the domain is empty.
\end{itemize}
The weights satisfy $\beta_h\ge0$ and $\sum_h\beta_h=\frac{17}{40}$. On $\mathcal Q$ we have $p>0$ and $r>0$, since the target $y$ itself lies in $U'\cap \cnn{v}$, so $D_*>0$ there.

\para{Why the sign tests suffice.} A polynomial of degree at most $n$ in one variable is written in the Bernstein basis $\binom nk x^k(1-x)^{n-k}$ of $[0,1]$; by the binomial theorem, the Bernstein coefficients of $x^k$ are $\binom jk/\binom nk$ for $0\le j\le n$. For several variables the conversion is done in each variable separately, with the coordinate degrees stated above. The basis functions are nonnegative on the box, so the polynomial is nonnegative there if all its coefficients are. Otherwise the box is bisected in one variable, cycling through the variables, and both halves are tested in the same way; the coefficients on the two halves are obtained by repeated averaging of adjacent coefficients, as the two outer diagonals of the averaging triangle, the second in reverse order, which follows by substituting $x/2$ and $(1+x)/2$ in the Bernstein basis. If every box of the resulting finite subdivision passes, the polynomial is nonnegative on the whole box. All these tests are exact rational computations (Appendix~\ref{app:fu:check}).
\subsection{Verification of the finite calculation}\label{app:fu:check}
Each of the two certificates of Finite calculation~\ref{calc:fu:exact} consists of the parameters of its column of Table~\ref{tab:fu:params}, the nonnegative integer multipliers of the scalar rows, the lists of integer vectors of the matrix blocks, the polynomials and weights of Appendix~\ref{app:fu:polynomials} and, in the sharp case, the profiles and parameters of Section~\ref{sec:fu:clock}. The checker uses only exact integer and rational arithmetic, no numerical solver and no tolerance. For each certificate it
\begin{enumerate}[leftmargin=*]
\item reads the parameters; the comparisons~\eqref{eq:fu:paramprops} between them are not part of the checker, they are proved in Section~\ref{sec:fu:setup} from the exact values of Table~\ref{tab:fu:params};
\item runs the scalar tests of Appendix~\ref{app:fu:scalar}, the polynomial tests of Appendix~\ref{app:fu:polynomials}, and, in the sharp case, the inequalities of Claim~\ref{clm:fu:varbound} for $n\le200$ together with the sign conditions at $n=200$ used in its proof;
\item enumerates the $996$ connected patterns on at most seven positions and the flag columns used by the blocks;
\item in the sharp case, independently verifies the scalar conclusion of Proposition~\ref{prop:fu:cycle} by exact quadratic minimization. In the units of~\eqref{eq:fu:cyc}, putting $s=\sqrt{z^2+d^2}$, the checker verifies $P+1200>1000$ and, when $d\ge1$, $P>1000$ on the region $\abs d\le s\le32$, $d\le2$, $0\le r\le12$. It also verifies $P+25130\,I\bigl(\frac49(1-v)-r,0.21\bigr)>1000$ for each of the three affine choices defining $v$, on the region $0\le z\le32$, $-2\le d\le2$, $0\le r\le12$. These ranges suffice at the extremal weighting, since $3c+r\le\sum_{i=0}^4s_{x_i}\le5H<12$, whence $c<4$, $d>-2$ and $s\le\sqrt5(c+2)<32$. The six supporting lines of Appendix~\ref{app:fu:cycle} are those of the Lean proof;
\item expands every scalar row, and every matrix block $M_k$ through the integer matrix $T_k=\sum_h\boldsymbol v_{kh}\boldsymbol v_{kh}^\top$ as $\sum_iT_{k,ii}M_{k,ii}+2\sum_{i>j}T_{k,ij}M_{k,ij}$, into the coordinates of Table~\ref{tab:fu:coords}, including, in the sharp case, the $28$ transition squares by the rules of Lemma~\ref{lem:fu:transition} and the five-cycle row of Proposition~\ref{prop:fu:cycle};
\item collects the coefficients $r_i$ of~\eqref{eq:fu:certificate} and checks their signs.
\end{enumerate}
Since every matrix multiplier is a sum of integer outer products, no eigenvalue computation is needed.

Both checks pass. In the uniform case, $9304$ scalar rows and $5857$ blocks are read, and all $5520$ coefficients are negative. In the sharp case, the $9304$ ordinary scalar rows, the five-cycle row and $5857$ blocks, among them the $28$ transition squares, are read; $5517$ coefficients are negative and three vanish, namely those of the coordinates recording the integrals of $\sigma_x$, $E_x$ and $S_x$ over one rooted pattern on five positions. With the integer scaling of the multipliers used in the certificates, the coefficient $r_0$ of $x_0=X_\bullet$ satisfies, in the sharp case,
\[
\frac{-r_0}{10^{32}}=\frac{723474057818259049073724350290390515631270855135126222509}{3275594474103596233401538\cdot10^{40}}\approx2.2087\cdot10^{-8},
\]
and, in the uniform case,
\[
\frac{-r_0}{10^{32}}=\frac{988145320817785673438438540196893}{260984375\cdot10^{32}}\approx3.7862\cdot10^{-8}.
\]
These numbers measure the strictness of the two identities and do not improve either coefficient $q$. Some nonzero coefficients are very small, so exact arithmetic is essential. In the sharp case the same certificate is also checked in Lean, including the inequality $-r_0/10^{32}>10^{-8}$; Section~\ref{sec:fu:lean} states the formal scope, and Section~\ref{sec:verification} records the runs. The data formats, the encodings of the families of Appendix~\ref{app:fu:dictionary} and the commands are described in the companion document of the certificate archive.
\section{Certificates for \texorpdfstring{$K_7$}{K7} and for the \texorpdfstring{$K_5$}{K5}-free density bounds}\label{app:cert:k7}

This appendix describes the certificates of Finite calculation~\ref{lem:k7:cert} and of Finite calculation~\ref{lem:k5d:cert}. There are $22$ files in JSON format: fifteen for rank six and seven for rank four. All of them use one format, but the expressions they denote depend on the parameters of the calculation. The files contain only nonnegative integer multipliers, integer Gram factors and, in the joint rows, a positive rational. No numerical optimization is needed to check them.

\subsection{Files and parameters}\label{sec:ck7:params}
In the order of Table~\ref{tab:k7:cert}, the rank-six files are \texttt{density}, \texttt{low-01}, \dots, \texttt{low-04}, \texttt{middle-10}, \texttt{middle-20}, \texttt{middle-30}, \texttt{middle-40} and \texttt{high-01}, \dots, \texttt{high-06}. They are evaluated with the clique bound $k=6$, the constants $a=0$ and $b=\frac13$ of the cut expressions $L_\Pi+aW-b$ (Definition~\ref{def:flags:Lcharge}), so that these are the expressions $\mathcal C(\Pi)=L_\Pi-\frac13$ of Section~\ref{sec:k7}, the degree bound $\gamma=\frac23$, the density window $[\ell,h]$ and residual charge $(\rho,0)$ of Table~\ref{tab:k7:cert}, and the affine charge $(0.313758,-0.085)$ of the parts of rank four. The first file needs neither the lower density bound $g_0$ nor the degree condition, so its interval starts at $0$. Rows with a factor $d_i-\frac23$ (the kinds \texttt{deg}, \texttt{degM} and \texttt{pdeg} below) and the joint rows of Lemma~\ref{lem:k7:joint} occur only in the four files \texttt{middle-*}, which cover $0.797\le p\le0.81$. The row \texttt{pvar}, the generator~(G2), also involves degrees; it occurs once in every rank-six file except the first. Table~\ref{tab:ck7:files} gives the number of rows of each kind. Every rank-six file also contains Gram matrices for squares: $52$ in the first file and $39$ in each of the others.

\begin{table}[ht]\centering\footnotesize
\caption{The rank-six data files, numbered as in Table~\ref{tab:k7:cert}. Cut rows are generators containing some $\mathcal C(\Pi)$, Tur\'an rows contain a Tur\'an expression, degree rows contain $d_i-\frac23$, and joint rows are instances of~\eqref{eq:k7:J}.}\label{tab:ck7:files}
\renewcommand{\arraystretch}{1.1}
\setlength{\tabcolsep}{4pt}\begin{tabular}{@{}rlrrrrr@{\qquad}rlrrrrr@{}}\toprule
 & file & rows & cut & Tur\'an & deg. & joint & & file & rows & cut & Tur\'an & deg. & joint\\\midrule
1 & \texttt{density} & 3269 & 3234 & 0 & 0 & 0 & 9 & \texttt{middle-40} & 1221 & 429 & 39 & 561 & 108\\
2 & \texttt{low-01} & 567 & 470 & 13 & 0 & 0 & 10 & \texttt{high-01} & 523 & 429 & 11 & 0 & 0\\
3 & \texttt{low-02} & 531 & 434 & 13 & 0 & 0 & 11 & \texttt{high-02} & 531 & 434 & 13 & 0 & 0\\
4 & \texttt{low-03} & 531 & 434 & 13 & 0 & 0 & 12 & \texttt{high-03} & 531 & 434 & 13 & 0 & 0\\
5 & \texttt{low-04} & 522 & 425 & 13 & 0 & 0 & 13 & \texttt{high-04} & 531 & 434 & 13 & 0 & 0\\
6 & \texttt{middle-10} & 1225 & 425 & 39 & 569 & 108 & 14 & \texttt{high-05} & 531 & 434 & 13 & 0 & 0\\
7 & \texttt{middle-20} & 1222 & 426 & 39 & 565 & 108 & 15 & \texttt{high-06} & 526 & 434 & 11 & 0 & 0\\
8 & \texttt{middle-30} & 1200 & 429 & 37 & 544 & 107 & & & & & & &\\\bottomrule
\end{tabular}
\end{table}

Across the fifteen files the cut rows use the following rules: grouping rules of ranks $r\in\{2,3,4\}$, the small rules for $r\in\{2,3,5\}$, the affine rule of rank four, fixed colors and the residual rule. The affine rule does not occur in the first file, and the small rule with $r=2$ occurs only there. All files except the first use plans with varying root cliques $C_I$.

The seven rank-four files \texttt{rank4-01}, \dots, \texttt{rank4-04} and \texttt{quad-01}, \dots, \texttt{quad-03} belong to the rows (A1)--(A4) and (Q1)--(Q3) of Table~\ref{tab:k5d:specs}, in this order, and are evaluated with $k=4$ and the parameters $a$, $b$, $[\ell,h]$, $\gamma$ of that table. The files \texttt{rank4-*} have $2345$ rows each, including degree rows, and their plans use the residual rule, with the residual charge $(b,-a)=(0.313758,-0.085)$, but not the affine rule of rank four. The files \texttt{quad-*} have $1724$ rows each, without degree rows, and their plans use the affine rule of rank four, with the charge $(0.317512,-0.09)$, but not the residual rule. In all seven files the grouping and small rules have ranks $2$ and $3$, and there are no joint rows.

\subsection{Positions, codes and squares}
Labeled graphs on the positions $0,\dots,6$ (code~\eqref{eq:enc:code}), type codes, masks (code~\eqref{eq:enc:mask}) and the extension indices of flags in squares are those of Appendix~\ref{app:encoding}. A root clique $C$ of a type $\sigma$ on $s$ roots is written as the increasing list of its elements, which are distinct root indices less than $s$ that are pairwise adjacent in $\sigma$.

The list \texttt{squares} contains triples $(s,\sigma,R)$. Here $\sigma$ is (the code of) a type on $s$ roots and $R$ is a list of integer vectors. With blocks of $\lfloor(7-s)/2\rfloor$ fresh positions in each factor, the triple contributes
\[
\unl[\sigma]{\sum_{\mathbf r\in R}r_{\iota}\,r_{\iota'}},
\]
where $\iota$ and $\iota'$ are the extension indices of the first and the second block. Thus $R$ has $20,20,72,16,32$ columns for $s=1,2,3,4,5$.

\subsection{Rows}
The list \texttt{blocks} contains triples $(\mathit{kind},s,\mathit{rows})$. Every row starts with the code of a type $\sigma$ on the $s$ roots and a nonnegative integer multiplier $\mathit{mult}$. The rest of the row is given in Table~\ref{tab:ck7:rows}. With the parameters of the file, a pair expression $P$ is one of the following.
\begin{itemize}[leftmargin=*]
\item \texttt{toss}: $(\frac12+a)W-b$, the cut expression of the rule with a single part and the affine charge $(0,\frac12)$, which is valid by~\eqref{eq:prelim:half}; for rank six it is $\frac12W-\frac13$.
\item \texttt{low}: $g_0=W-\ell$; \texttt{high}: $g_1=h-W$.
\item \texttt{tu}, $C$, $(w_I)_{I<2^s}$: the Tur\'an expression $w_Iw_J\bigl(\frac{r-1}r-W\bigr)$ with $r=k-\abs C\ge1$ (Lemma~\ref{lem:flags:basic}(a)), for masks $I,J$ of the two positions. The weights are nonnegative integers, and $w_I=0$ whenever $I\cap C\ne\emptyset$.
\item \texttt{cut}, $\Pi$: the cut expression $L_\Pi+aW-b$, which is $\mathcal C(\Pi)$ for rank six.
\end{itemize}
A plan $\Pi$ is a pair of lists. The first has one triple $(g_I,C_I,o_I)$ for each mask $I=0,\dots,2^s-1$: the index of its part, its root clique and its priority. The second gives the rule of each part, by index, with its rank and charge:
\[
\begin{array}{llll}
\text{code} & \text{rule} & \text{rank} & \text{charge}\\
(0,\epsilon) & \text{fixed color }\epsilon\in\{0,1\} & k & W\\
(1,r,j) & \text{grouping, } 2\le r\le6,\ 0\le j\le r,\ q=\qzero & r & \qzero\chi_{r,j}\frac{r-1}r+\bigl(1-(1+\qzero)\chi_{r,j}\bigr)W\\
(2,r) & \text{small, } r\in\{2,3,5\} & r & b_r\ \text{(Lemma~\ref{lem:k5d:small})}\\
(3) & \text{affine} & 4 & \text{rank-$4$ affine charge of the file}\\
(4) & \text{residual (only for part }0) & k & \text{residual charge of the file}
\end{array}
\]
Every clique $C_I$ must satisfy $C_I\cap I=\emptyset$ and $\abs{C_I}+r\ge k$, where $r$ is the rank of the rule of its part, and the charge $L_\Pi$ is then given by Definition~\ref{def:flags:Lcharge}; the column ``charge'' lists $c_P+d_PW$, its value on compatible pairs. For rank six these are the plans of Definition~\ref{def:k7:plan} and Table~\ref{tab:k7:plan}. For the files \texttt{rank4-*} the residual charge is $(b,-a)$, as required by Corollary~\ref{cor:flags:cut}(ii).

\begin{table}[ht]\centering\small
\caption{Row kinds. The expression is multiplied by $\mathit{mult}$ and wrapped in $\unl[\sigma]{\cdot}$ with the type $\sigma$. A square $\Phi_1\Phi_1'$ is the quadratic form of $R$ on the masks of the two positions named.}\label{tab:ck7:rows}
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}llcl@{}}\toprule
kind & data after $(\sigma,\mathit{mult})$ & $s$ & expression\\\midrule
\texttt{plain} & $P$ & $0$--$5$ & $P$ on positions $s,s+1$\\
\texttt{deg} & $i$ & $6$ & $d_i-\gamma$ on position $6$\\
\texttt{degM} & $i,R$ & $4$ & $(d_i-\gamma)$ on position $4$, times $\Phi_1\Phi_1'$ on $5,6$\\
\texttt{pairM} & $R,P$ & $3$ & $P$ on $3,4$, times $\Phi_1\Phi_1'$ on $5,6$\\
\texttt{mom} & \texttt{pmat}, $\nu$, $R$ & $1$, $3$ & square of $R$ on two blocks of $\frac{5-s}2$ positions, times $g_\nu$ on $5,6$\\
 & \texttt{pcut}, $\nu$, $\Pi$ & $3$ & $L_\Pi+aW-b$ on $3,4$, times $g_\nu$ on $5,6$\\
 & \texttt{pdeg}, $\nu$, $i$ & $4$ & $d_i-\gamma$ on $4$, times $g_\nu$ on $5,6$\\
 & \texttt{pbound} & $3$ & $g_1$ on $3,4$, times $g_0$ on $5,6$\\
 & \texttt{pvar} & $0$ & $(5W_{01}-4)(5W_{02}-4)$, times $g_1$ on $3,4$ and $g_0$ on $5,6$\\
\texttt{joint} & $u,\vartheta,X$ & $3$ & $\mathcal J$ of~\eqref{eq:k7:J} (rank six only), see below\\\bottomrule
\end{tabular}
\end{table}

In \texttt{mom} rows, $\nu=0$ selects $g_0$ and $\nu=1$ selects $g_1$. In a \texttt{pmat} row the positions $5,6$ are reserved for $g_\nu$, so the square does not follow the convention of \texttt{squares}: for $s=1$ its two blocks are the positions $1,2$ and $3,4$, with the index of two fresh positions and $6$ columns, and for $s=3$ they are the positions $3$ and $4$, with the mask as index and $8$ columns. The rank-six files use all kinds; the rank-four files use \texttt{plain}, \texttt{mom} with $s=3$ (\texttt{pmat}, \texttt{pcut}, \texttt{pbound}), and, in the files \texttt{rank4-*}, also \texttt{deg}, \texttt{degM} and \texttt{pdeg}.

\para{Joint rows.} A joint row has type code $1$ or $3$. In both types, with roots $x_0,x_1,x_2$ in positions $0,1,2$, the pair $x_1x_2$ is an edge and $x_0x_1$ is not; $x_0x_2$ is an edge for code $1$ and not for code $3$. The vector $X\in\mathbb Z^9$ gives $\Phi=\sum_{I=0}^7X_IM_I$ and $\lambda=X_8$, and $\vartheta$ is a positive rational. The masks of $Y$ have the codes $0$ and $1$. For $u=0,5,6,7$ let $\mathcal C^{(u)}$ be the shared cut (defined before Lemma~\ref{lem:k7:joint}) whose part with fixed color $1$ consists of the masks with codes
\[
\{4,5,6\},\qquad\{4,5,6,7\},\qquad\{4,5\},\qquad\{4,5,7\},
\]
respectively, the masks with the remaining codes outside $Y$ having fixed color $0$. The first cut is $\mathcal C_1=\mathcal C^{(0)}$. The second is $\mathcal C_2=H_\tau$ of~\eqref{eq:k7:H} with $\tau=0.057\,u/4$ if $0\le u\le4$, and $\mathcal C_2=\mathcal C^{(u)}$ for $u=5,6,7$. The cuts use positions $3,4$, the factors $\Phi$ and $\lambda y-\Phi$ use positions $5$ and $6$, and $R$ uses positions $3$ to $6$. The data use $u\in\{0,3,5,6,7\}$ and $\vartheta\in\{\frac14,1,2\}$.

\subsection{An example of a plan}
The following plan occurs in a cut row of file $10$. Its type has code $7$ on four roots: roots $0,1,2$ are pairwise nonadjacent and all adjacent to root $3$. Written as mask codes, the masks are split into three parts: the affine part $\{0,1,2,4\}$, the part $\{3,5,6,7,15\}$ with fixed color $0$, and the part $\{8,9,\dots,14\}$ with fixed color $1$. In the affine part the priorities order the masks as $0,4,1,2$, and in this order their cliques are $\{0,3\}$, $\{0,3\}$, $\{1,3\}$ and $\{0,3\}$. The only pairs of the affine part that are not compatible are those between masks $1$ and $2$: a vertex of mask $1$ is not adjacent to root $0$, which lies in the clique of the later mask $2$. A clique of edges between compatible masks of the affine part misses mask $1$ or mask $2$, so it extends by root $3$ and one of the roots $0,1$. Hence it has at most four vertices, although the affine part as a whole need not lie in the common neighborhood of an edge of the type.

\subsection{Checking}
For a certificate $F$, the value $\bar F(H)$ is the sum of the contributions above, averaged over the relabelings of $H$. A certificate passes if $\bar F(H)<0$ for every labeled graph $H$ on seven positions with $\omega(H)\le k$, that is, for every non-complete $H$ when $k=6$ ($1043$ isomorphism classes) and every $K_5$-free $H$ when $k=4$ ($986$ classes).

The check is carried out as follows. Within each block of the list \texttt{blocks}, the rows are grouped by their type. For every labeled graph $H$ on seven positions, the exact rational subtotal of each group at $H$ is rounded up to an integer; the contributions of \texttt{squares} are already integers. The sum of all these integers is an upper bound $F^\uparrow(H)\ge F(H)$. One then checks that $\sum_{\pi\in S_7}F^\uparrow(H^\pi)<0$ for each code $H$ among the $2^{21}$ labeled codes whose graph has no clique on $k+1$ positions. Since
\[
7!\,\bar F(H)=\sum_{\pi\in S_7}F(H^\pi)\le\sum_{\pi\in S_7}F^\uparrow(H^\pi),
\]
this proves $\bar F(H)<0$.

This check is part of the Lean formalization (Appendix~\ref{app:lean}), where the data files are read by an untrusted decoder. Every expression that the decoder can produce is valid under the hypotheses of the calculation, so a malformed entry can only be read as a different valid expression (for instance, an unknown tag of a pair expression is read as \texttt{toss}) or as zero, and a successful check implies the formal version of Finite calculation~\ref{lem:k7:cert} or Finite calculation~\ref{lem:k5d:cert} whatever the input. That the files are read exactly as described in this appendix is not part of the formal proof; it is what an independent checker following this appendix would confirm.
\section{Certificates for \texorpdfstring{$K_9$}{K9}}\label{app:cert:k9}

Finite calculation~\ref{lem:k9:cert} is certified by three data files, \texttt{j91}, \texttt{j92} and \texttt{j93}, one for each of the intervals $[0.75,0.861]$, $[0.861,0.867]$ and $[0.867,0.874]$ of the edge density. A short checker, written in Python with the standard library only, reads each file, validates every side condition, computes the coefficients $z_H$ of~\eqref{eq:k9:total} for all $1044$ graphs $H$ on seven vertices in exact rational arithmetic, and checks $\max_Hz_H<-2\cdot10^{-7}$. Section~\ref{sec:verification} says where the files are. This appendix gives the conventions needed to recompute the coefficients independently.

\subsection{Codes and the coefficient of a graph}
Labeled graphs on seven positions, types, masks, the extension indices of flags in squares, and the averages $c_F(H)$ over relabelings are those of Appendix~\ref{app:encoding}. Let $B$ be the right side of~\eqref{eq:k9:total}; thus $B=N\mathcal Z$ with $N=9\cdot10^{32}$. The checker evaluates $B$ once on each of the $2^{21}$ labeled codes $z$ and sets
\[
z_H=c_{\mathcal Z}(H)=\frac1{N\abs{\mathcal O_H}}\sum_{z\in\mathcal O_H}B(z),
\]
where $\mathcal O_H$ is the orbit of codes of the graph $H$; by Appendix~\ref{app:encoding} the average of $B$ over $\mathcal O_H$ is $c_B(H)=N\,c_{\mathcal Z}(H)$. (The checker works with integers: it multiplies $B$ by a common denominator $D$ of the data, sums the integers $DB(z)$ over the orbit, and divides by $DN\abs{\mathcal O_H}$.) It constructs the orbit of the least code not yet seen and checks that the $1044$ orbits partition all $2^{21}$ codes.

The positions occupied by the terms of $\mathcal O$ are those of Appendix~\ref{app:cert:k7} (Table~\ref{tab:ck7:rows}). In the averaged inequalities, every factor of a product, and every copy of a flag in a power, uses its own block of fresh positions. For example, with $h_k=(1-W_{2k})(W_{0k}-W_{1k})$, the penalty term of $\Lambda_4$ at the type $\tau$ is evaluated as $\gamma(64h_3h_4-\alpha)(64h_5h_6-\alpha)+\eta$; each copy of $\Psi^2$ uses its own pair of positions. Constants are extended to larger flags in the same way, and positions not used by a term are ignored.

As an illustration of the averaging, consider the term $\unl[K_6]{W_{06}-\frac34}$ and $H=K_7-xy$. The first six positions form a clique exactly when the last position is $x$ or $y$, which happens with probability $\frac27$. Given this, the last vertex is adjacent to root $0$ with probability $\frac56$. So the coefficient of $H$ is $\frac27(\frac56-\frac34)=\frac1{42}$. The probability of the root type has to be retained even for an expression that is nonnegative at every realization of the roots.

\subsection{Format of the data}
Each file is a JSON object with three entries. Rationals are written as JSON integers or as strings \texttt{"a"} or \texttt{"a/b"} of integers; for instance, $w_4$ is an integer written as a string. In all three files $w_1,\dots,w_4$ are integers, while $J$ and $w_5$ are not; the integrality condition below concerns only the rows of \texttt{blocks} and the Gram factors. The three entries are the following.
\begin{itemize}[leftmargin=*]
\item The entry \texttt{coeff} lists the fourteen parameters
\[
(\theta,\ b,\ c,\ \lambda,\ \alpha,\ y,\ \gamma,\ \eta,\ w_1,\ w_2,\ w_3,\ w_4,\ J,\ w_5).
\]
The first two belong to Lemma~\ref{lem:k9:two}, the next six to Lemma~\ref{lem:k9:scalar}(b), and the last six to~\eqref{eq:k9:total}.
\item The entries \texttt{squares} and \texttt{blocks} give the ordinary part $\mathcal O$. They have the format of Appendix~\ref{app:cert:k7}, evaluated with the parameters $k=8$, $a=0$, $b=\frac38$, density window $[\ell,h]=[p_-,p_+]$ and degree bound $\gamma=\frac34$ (in place of the parameters of Section~\ref{sec:ck7:params}). The three files use only the following part of that format: \texttt{squares} with $s\in\{1,3,5\}$ roots ($20$, $72$ and $32$ columns); \texttt{plain} rows with $s\in\{4,5\}$ and the pair expressions \texttt{tu} and \texttt{cut}, and with $s=5$ also \texttt{low} and \texttt{high}; \texttt{deg} rows ($s=6$); \texttt{degM} rows ($s=4$); \texttt{pairM} rows ($s=3$) with a \texttt{cut} expression; and \texttt{mom} rows with $s=3$ of the kinds \texttt{pmat} and \texttt{pbound}. These are the terms of the ordinary part described in Section~\ref{sec:k9}. (The checker also accepts, in \texttt{plain} rows with $s\in\{4,5\}$ and in \texttt{pairM} rows, any of the pair expressions \texttt{low}, \texttt{high}, \texttt{tu} and \texttt{cut}; each such term is again a valid expression of Lemma~\ref{lem:k9:valid} or its product with a square, so this is also sound.)
\item In a cut rule every priority is $0$, and the part codes are $(0,\epsilon)$ for the fixed color $\epsilon\in\{0,1\}$ (rank $8$), $(1,r,j)$ for the grouping part with parameters $r$ and $i=j$ and with $q=1$, of charge $\chi\frac{r-1}r+(1-2\chi)W$, and $(3)$ for the affine part of rank $6$ with the charge $\kNq(W)=0.333335+0.01(\frac56-W)$. These are the admissible cut rules of Section~\ref{sec:k9}. Note the two differences from Appendix~\ref{app:cert:k7}: grouping uses $q=1$ instead of $\qzero$, and the code $(3)$ has rank $6$ and the charge $\kNq$.
\end{itemize}

\subsection{What is checked}
For each file the checker verifies the following, using integers and exact fractions only.
\begin{itemize}[leftmargin=*]
\item $\theta\ge0$, $\theta^3\le2b$, $c\ge0$, $\lambda>0$, $y>0$, $c^2\le4y(1-y\alpha)$, $y^2\le4\lambda\gamma$, and $\gamma,\eta,w_1,\dots,w_5\ge0$.
\item The multiplier of every row in \texttt{blocks}, and every entry of a Gram factor and of a Tur\'an vector, is an integer; the multipliers and Tur\'an vectors are nonnegative, and every Gram factor has the right number of columns. Each pair $(s,h)$ occurs at most once in \texttt{squares}.
\item Every clique $C$ consists of distinct roots that are pairwise adjacent in the type $h$, and is disjoint from every mask $I$ with $w_I>0$ (Tur\'an expressions $T_{C,w}$) or every mask of its part (cut rules). All masks of a part use the same clique $C_g$, the rank $r_g$ of the rule of the part satisfies $\abs{C_g}+r_g\ge8$, and $2\le r\le6$, $0\le j\le r$ for grouping parts.
\item The averages $z_H=c_{\mathcal Z}(H)$ satisfy $\max_Hz_H<-2\cdot10^{-7}$.
\end{itemize}
The validity of the expressions (Lemma~\ref{lem:k9:valid}), the inequalities of Lemmas~\ref{lem:k9:two} and~\ref{lem:k9:four}, and the two inputs from Theorems~\ref{thm:k7:main} and~\ref{thm:k5d:affine} are proved in the text and not by the checker. Table~\ref{tab:k9:results} shows the size of the certificates and the output of the checker.

\begin{table}[ht]\centering\small
\caption{The three certificates. The counts are the rows without a Gram factor, the terms in \texttt{squares}, and the rows with a Gram factor multiplying a valid flag. The code is the least code~\eqref{eq:enc:code} of a graph $H$ attaining the maximum; the maxima are exact rationals, truncated here.}\label{tab:k9:results}
\begin{tabular}{@{}lcrrrrr@{}}\toprule
file & $[p_-,p_+]$ & linear & Gram & weighted & code & $10^7\max_Hz_H$\\\midrule
\texttt{j91} & $[0.750,0.861]$ & 564 & 36 & 159 & 75 & $-2.050471\ldots$\\
\texttt{j92} & $[0.861,0.867]$ & 468 & 34 & 176 & 11 & $-2.001422\ldots$\\
\texttt{j93} & $[0.867,0.874]$ & 646 & 39 & 196 & 77 & $-2.435795\ldots$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to the formal proof}
The Lean formalization of Theorem~\ref{thm:k9:main} (Appendix~\ref{app:lean}) does not evaluate the expressions~\eqref{eq:k9:total} of this appendix exactly, but closely related ones built from the same data. The parameters, the squares and all rows except those described below coincide.
\begin{itemize}[leftmargin=*]
\item Its grouping parts use the charge of Definition~\ref{def:flags:charge} with $q=\qzero$, which is valid by~\eqref{eq:flags:q0}, instead of $q=1$. Write $Q_q(e)=q\chi\frac{r-1}r+\bigl(1-(1+q)\chi\bigr)e$ for the grouping charge on a pair of masks of the part, with edge indicator $e$. Then
\[
Q_1(e)-Q_{\qzero}(e)=(1-\qzero)\,\chi\Bigl(\frac{r-1}r-e\Bigr).
\]
In all three files every grouping part $g$ has rank $r=8-\abs{C_g}$, so this difference is $(1-\qzero)\chi$ times the Tur\'an expression $T_{C_g,w}$ of Lemma~\ref{lem:flags:basic}(a) with $w_I=1$ for the masks $I$ of $g$ and $w_I=0$ otherwise.
\item In the \texttt{pairM} rows of the three formal witnesses there are respectively $26$, $24$ and $27$ additional rows, each multiplying a Tur\'an expression by a Gram term. They are exactly these compensating terms: for every grouping part of every \texttt{pairM} cut row, with multiplier $\mathit{mult}$ and Gram factor $R$, there is one additional row with the same type and the same $R$ whose Tur\'an expression is $\mathit{mult}\,(1-\qzero)\chi\,T_{C_g,w}$, and there are no other additional rows. Deleting these rows gives exactly the files described here.
\item The formal check computes upper bounds with upward rounding and checks negativity of the symmetrized sums, as for $K_7$ (Appendix~\ref{app:cert:k7}).
\end{itemize}
Consequently, for \texttt{j91} and \texttt{j92}, whose only grouping parts lie in \texttt{pairM} rows, the formal witness denotes the same function $N\mathcal Z$ as the file described here. In \texttt{j93} there are five \texttt{plain} rows with a grouping part outside \texttt{pairM} rows, and they have no compensating rows. Each of them has the type code $0$ on five roots, that is, the complete type; its grouping part consists of the single mask $\emptyset$, with the clique $C_g=\{0,\dots,4\}$, rank $r=3$ and parameter $j=1$ or $j=2$, so that $\chi=\frac23$ and $\frac{r-1}r=\frac23$. The multipliers of the five rows sum to $109796652\cdot10^{20}$. Both fresh positions $5,6$ of such a row have mask $\emptyset$ exactly when they are adjacent to all five roots. Hence, before any rounding, the Python function $N\mathcal Z$ minus the function evaluated in Lean is, on a labeled graph on the positions $0,\dots,6$,
\[
A\,\one_{\{\text{every pair of positions other than }\{5,6\}\text{ is an edge}\}}\Bigl(\frac23-W_{56}\Bigr),
\]
where $A=(1-\qzero)\cdot\frac23\cdot109796652\cdot10^{20}>0$.
The indicator vanishes unless the graph has at least $20$ edges, so the average of this difference over relabelings vanishes on every graph except $K_7$ and $K_7-e$. On $K_7$ every labeling gives $A(\frac23-1)$, so the average is $-\frac A3$. On $K_7-e$ a labeling contributes only if the missing edge occupies the pair $\{5,6\}$, which happens for a fraction $\frac1{21}$ of the labelings, and then contributes $\frac23A$; the average is $\frac{2A}{63}$. Dividing by $N$ gives the differences of the coefficients of $\mathcal Z$: the Python coefficient is smaller than the formal one at $K_7$ and larger at $K_7-e$. So neither family of unrounded coefficients bounds the other, although every term of both functions is valid. Thus the exact maxima of Table~\ref{tab:k9:results} belong to the Python evaluation with $q=1$, the formal proof rests on its own evaluation, and each of the two checks establishes Theorem~\ref{thm:k9:main} on its own. The formal proof also derives the inputs of Theorems~\ref{thm:k7:main} and~\ref{thm:k5d:affine}, and it handles the range of edge density above $0.874$ by an argument of its own instead of Section~\ref{sec:dense}.
\section{The two calculations for \texorpdfstring{$K_{11}$}{K11}}\label{app:cert:k11}

This appendix proves Finite calculation~\ref{lem:k11:calc}. Let $G$ be the weighted graph of Section~\ref{sec:k11:setup}: it has total mass $10$, positive masses, $\omega(G)\le10$ and $\Dt[2](G)\ge20$, and it satisfies Lemma~\ref{lem:k11:basic}. Both calculations have the same form and use the same scale $D$; they differ in the data and in three parameters, listed in Table~\ref{tab:certk11:param}: a lower bound $\ell$ for the edge density $p$, a weight $\gamma\ge0$ for the class masses of the greedy partition, and a target $T$.

\begin{table}[ht]\centering\small
\caption{Parameters of the two calculations. In both, $D=120\cdot10^{26}$. Calculation~(a) uses $p\ge\frac45$, from Lemma~\ref{lem:k11:basic}(b). Calculation~(b) uses $p\ge0.8872$, which is the conclusion of calculation~(a).}\label{tab:certk11:param}
\begin{tabular}{@{}lllll@{}}\toprule
calculation & $\ell$ & $\gamma$ & $T$ & conclusion\\\midrule
(a) & $\frac45$ & $0$ & $\frac{1278}{100000}$ & $\delta\le100T=1.278$\\
(b) & $\frac{8872}{10000}$ & $\frac7{120}D$ & $\frac{12695}{1000000}$ & $\mathcal L\le100T=1.2695$\\\bottomrule
\end{tabular}
\end{table}

\subsection{Patterns on six positions}
We sample vertices independently and with replacement, as in Section~\ref{sec:flags}. Consider $k\le6$ positions $0,1,\dots,k-1$ and a tuple $(x_0,\dots,x_{k-1})$ of vertices; repetitions are allowed. As in Definition~\ref{def:flags:sample}, the \emph{sampled graph} of the tuple is the graph on the positions in which $i\ne j$ are adjacent if and only if $x_ix_j\in E(G)$. The \emph{pattern} of the tuple is the code $z$ of its sampled graph in~\eqref{eq:enc:code} (Appendix~\ref{app:encoding}): bit $\binom j2+i$ of $z$ is one exactly when the edge $ij$ is \emph{missing}, that is, when $x_i\sim x_j$. We also regard a pattern as the graph of the relation $\sim$ on the positions, in which $i$ and $j$ are joined if bit $\binom j2+i$ is one; this graph is the complement of the sampled graph. Conversely, for an integer $h$ with $0\le h<2^{\binom s2}$ let $\sigma_h$ be the type on the positions $0,\dots,s-1$ in which $ij$ is an edge if and only if bit $\binom j2+i$ of $h$ is \emph{clear}. Thus $h$ is the code of $\sigma_h$ in~\eqref{eq:enc:code}, the first $s$ positions of a tuple have pattern $h$ if and only if their sampled graph is $\sigma_h$, and a set $C$ of positions is a clique of $\sigma_h$ if and only if it is an independent set of the pattern $h$, that is, the vertices $x_i$, $i\in C$, are distinct and pairwise adjacent in $G$. For example, the pattern $h=0$ on two positions is the edge $\sigma_0$ on $\{0,1\}$. Patterns on six positions are the integers $0\le z<2^{15}$, and the pattern of the first $k'$ positions is $z\bmod2^{k'(k'-1)/2}$. We write $W_{ij}=1$ if $x_ix_j\in E(G)$ and $W_{ij}=0$ otherwise. For $s\le j$, the \emph{mask} of position $j$ with respect to the first $s$ positions (the \emph{roots}) is $\sum_{i<s}2^i[x_i\sim x_j]$, an integer in $[0,2^s)$, as in~\eqref{eq:enc:mask}. A pattern function of order $k$ is a function of the pattern of the first $k$ positions. For such a function $g$ and a set $U\subseteq V(G)$ put
\[
\langle g\rangle_U=\sum_{(x_0,\dots,x_{k-1})\in U^k}\mu_{x_0}\cdots\mu_{x_{k-1}}\,g(z),\qquad
\langle g\rangle=10^{-k}\langle g\rangle_{V(G)} .
\]
Thus $\langle g\rangle$ is the expectation of $g$ when the positions are independent samples from $\mu/10$ (Definition~\ref{def:flags:sample}), and the indicator $[h]$ that the first $s$ positions have pattern $h$ is the function $\one_{\sigma_h}$ of that definition. For example $\langle W_{01}\rangle=p$, and $\langle[x_0\sim x_1]\rangle=\frac1{100}\int s_x\,d\mu_x$.

Every inequality below is reduced to the following finite test. This is the inequality form of the certificate principle of Section~\ref{sec:flags:cert}, with two differences: the pivot inequality concerns the unnormalized sums $\langle\cdot\rangle_U$ over an arbitrary set $U$ of vertices, and so its square terms are expanded directly below instead of through Lemma~\ref{lem:flags:gram}; and the pattern functions contain objective terms (the edge density, the class masses and the potential), which are not valid expressions. The potential cancels only when the two inequalities are combined at the end.

\begin{lemma}\label{lem:certk11:check}
Let $g$ be a rational pattern function of order $k\le6$, and let $\lceil g\rceil$ be obtained by rounding every value up to an integer. Suppose that for every $z$ with $0\le z<2^{15}$,
\[
\sum_{\pi}\lceil g\rceil(\pi z)\le0,
\]
where $\pi$ runs over the $k!$ permutations of the positions $0,\dots,k-1$ and $\pi z$ is the correspondingly relabeled pattern. Then $\langle g\rangle_U\le0$ for every weighted graph and every set $U$ of its vertices.
\end{lemma}

\begin{proof}
The sum defining $\langle g\rangle_U$ does not change if the positions are permuted, and the masses are nonnegative. Hence $k!\,\langle g\rangle_U=\langle\sum_\pi g\circ\pi\rangle_U\le\langle\sum_\pi\lceil g\rceil\circ\pi\rangle_U\le0$.
\end{proof}

The checker forms the sum over $\pi$ one position at a time, using the transpositions $(i\ j)$ with $i<j$ as coset representatives, and tests all $2^{15}$ patterns, including those that no tuple of vertices can produce.

\subsection{The potential and the pivot inequality}
Each calculation provides integer pattern functions $\varphi_1,\dots,\varphi_5$, where $\varphi_k$ has order $k$, and two nonnegative integers $\eta$ and $\theta$. For $U\subseteq V(G)$ let
\begin{equation}\label{eq:certk11:potential}
\Phi(U)=\sum_{k=1}^5\langle\varphi_k\rangle_U .
\end{equation}
In both calculations $\varphi_k$ is nonzero only at one labeled representative of each connected pattern on $k$ positions (connected as a graph of the relation $\sim$; for instance $\varphi_2$ is nonzero only at $z=1$, a nonadjacent pair); these are $1+1+2+6+21=31$ values. Clearly $\Phi(\emptyset)=0$.

\begin{lemma}\label{lem:certk11:pivot}
For every weighted graph and every nonempty set $U$ of its vertices,
\[
\sum_{x\in U}\mu_x\Bigl(\gamma\abs{\cnn{x}\cap U}^2+2\eta\,e(\cnn{x}\cap U)+\Phi(U\cap N(x))\Bigr)\le\abs U\bigl(\Phi(U)+\theta\bigr).
\]
\end{lemma}

The lemma says that one step of the greedy partition, started from $U$, decreases $\Phi$ on average by at least the cost of the step minus $\theta$. It holds for all weighted graphs; no property of $G$ is used.

\begin{proof}
We write both sides as sums of $\langle\cdot\rangle_U$. First, $\abs U\theta=\langle\theta\rangle_U$ with $\theta$ a constant of order $1$. Second, with the vertex $x$ at position $0$,
\[
\sum_{x\in U}\mu_x\bigl(\gamma\abs{\cnn{x}\cap U}^2+2\eta\,e(\cnn{x}\cap U)\bigr)=\bigl\langle[x_0\sim x_1][x_0\sim x_2]\,(\gamma+\eta W_{12})\bigr\rangle_U .
\]
Third, a tuple $(x_0,\dots,x_{k-1})\in U^k$ is a tuple of $(U\cap N(x))^k$ unless $x_i\sim x$ for some $i$. Putting $x$ at position $k$,
\[
\sum_{x\in U}\mu_x\bigl(\Phi(U)-\Phi(U\cap N(x))\bigr)=\sum_{k=1}^5\bigl\langle \rho_{k+1}\bigr\rangle_U,
\]
where $\rho_{k+1}$ is the pattern function of order $k+1$ given by
\[
\rho_{k+1}(z)=\bigl[x_i\sim x_k\text{ for some }i<k\bigr]\,\varphi_k\bigl(z\bmod 2^{k(k-1)/2}\bigr).
\]
So the lemma states that $\langle y\rangle_U\le0$ for the function $y=-\theta+[x_0\sim x_1][x_0\sim x_2](\gamma+\eta W_{12})-\sum_k\rho_{k+1}$, read order by order.

Each calculation also provides ten Gram blocks $(s,h,R)$, where $1\le s\le4$, $h$ is a pattern on $s$ positions and $R$ is an integer matrix. The columns of $R$ are indexed by the following \emph{features}: a constant feature of length $0$; the $2^s$ masks $M$, features of length $1$; and, if $s\le2$, the $2^s(2^s+1)$ triples $(\{M,M'\},a)$ with $a\in\{0,1\}$, features of length $2$. (In the data the triples are numbered as the two-position flags of Appendix~\ref{app:encoding}, after the $1+2^s$ previous columns.) Here the mask of a vertex $y$ with respect to roots $x_0,\dots,x_{s-1}$ is $\sum_{i<s}2^i[x_i\sim y]$, and an ordered pair $(y,y')$ \emph{has} the feature $(\{M,M'\},a)$ if the multiset of the masks of $y$ and $y'$ is $\{M,M'\}$ and $W(y,y')=a$, where $W(y,y')=1$ if $yy'\in E(G)$ and $0$ otherwise. Given roots $x_0,\dots,x_{s-1}$ in $U$, let $w$ be the vector indexed by the features with the entries
\[
w_{\mathrm{const}}=1,\qquad w_M=\sum_{\substack{y\in U\\ \text{mask }M}}\mu_y,\qquad w_{(\{M,M'\},a)}=\sum_{\substack{(y,y')\in U^2\\ \text{feature }(\{M,M'\},a)}}\mu_y\mu_{y'} ,
\]
and put
\[
Q=30\sum_{(s,h,R)}\ \sum_{(x_0,\dots,x_{s-1})\in U^s}\mu_{x_0}\cdots\mu_{x_{s-1}}\,[h]\,\lVert Rw\rVert^2 ,
\]
where $[h]$ is the indicator that the roots have pattern $h$. Clearly $Q\ge0$, since every term is a product of nonnegative masses and a square.

We expand $Q$ into sums $\langle\cdot\rangle_U$. Fix a block $(s,h,R)$, and write $\lVert Rw\rVert^2=\sum_{\alpha,\beta}\mathcal M_{\alpha\beta}w_\alpha w_\beta$ with $\mathcal M=R^{\mathsf T}R$, the sum running over pairs of features. Let $\alpha$ and $\beta$ have lengths $u$ and $u'$. The product $w_\alpha w_\beta$ is the sum, over all tuples $(y_1,\dots,y_u)\in U^u$ and $(y'_1,\dots,y'_{u'})\in U^{u'}$, of $\mu_{y_1}\cdots\mu_{y_u}\mu_{y'_1}\cdots\mu_{y'_{u'}}$ times the indicator that $(y_1,\dots,y_u)$ has the feature $\alpha$ and $(y'_1,\dots,y'_{u'})$ has the feature $\beta$ (a tuple of length $0$ has the constant feature). Place the roots at the positions $0,\dots,s-1$, the first tuple at the positions $s,\dots,s+u-1$ and the second at $s+u,\dots,s+u+u'-1$. Each of these indicators is a function of the pattern of the $s+u+u'$ positions: the mask of position $j$ is formed by the bits $\binom j2,\dots,\binom j2+s-1$, as in~\eqref{eq:enc:mask}, and $W$ between positions $j$ and $j+1$ is one minus bit $\binom{j+1}2+j$. (For a pair of positions the two masks are sorted only to look up the index of the feature.) Hence
\[
\sum_{(x_0,\dots,x_{s-1})\in U^s}\mu_{x_0}\cdots\mu_{x_{s-1}}[h]\,\mathcal M_{\alpha\beta}w_\alpha w_\beta=\bigl\langle g_{\alpha\beta}\bigr\rangle_U,
\]
where $g_{\alpha\beta}$ is the pattern function of order $s+u+u'$ that equals $\mathcal M_{\alpha\beta}$ if the roots have pattern $h$, positions $s,\dots,s+u-1$ have the feature $\alpha$ and positions $s+u,\dots,s+u+u'-1$ have the feature $\beta$, and $0$ otherwise. Summing over $\alpha,\beta$ and over the blocks writes $Q=\sum_{k=1}^6\langle q_k\rangle_U$, where $q_k$ is $30$ times the sum of the $g_{\alpha\beta}$ of order $k$; the orders range from $s$ to $s+4$ if $s\le2$ and from $s$ to $s+2$ if $s\in\{3,4\}$, so they lie between $1$ and $6$. Similarly $y=\sum_{k=1}^6y_k$, where $y_k$ is the part of $y$ of order $k$. The data are such that, for each order $k=1,\dots,6$, the function $y_k+q_k$ passes the test of Lemma~\ref{lem:certk11:check}, so $\langle y_k+q_k\rangle_U\le0$. Summing these six inequalities gives $\langle y\rangle_U+Q\le0$, and so $\langle y\rangle_U\le-Q\le0$. Only this combination has a sign: the individual functions $q_k$ need not be nonnegative.
\end{proof}

\begin{corollary}\label{cor:certk11:process}
If $\omega(G)\le10$, the classes $V_1,\dots,V_{10}$ of the random greedy partition (Definition~\ref{def:prelim:greedy}) satisfy
\[
\gamma\,\E\sum_{j=1}^{10}\abs{V_j}^2+2\eta\,\E\sum_{j=1}^{10}e(V_j)\le\Phi(V(G))+10\theta .
\]
\end{corollary}

\begin{proof}
Let $B_j$ be the set of remaining vertices before step $j$. Given $B_j\ne\emptyset$, the pivot is $x\in B_j$ with probability $\mu_x/\abs{B_j}$, $V_j=\cnn{x}\cap B_j$ and $B_{j+1}=B_j\cap N(x)$. Lemma~\ref{lem:certk11:pivot} with $U=B_j$ gives
\[
\E\bigl[\gamma\abs{V_j}^2+2\eta e(V_j)+\Phi(B_{j+1})\,\big|\,B_j\bigr]\le\Phi(B_j)+\theta ,
\]
and this holds trivially if $B_j=\emptyset$. Sum over $j=1,\dots,10$. The pivots form a clique, so $B_{11}=\emptyset$ and $\Phi(B_{11})=0$.
\end{proof}

\subsection{The initial inequality}
The second half of each calculation bounds $\Phi(V(G))$ from above.

\begin{lemma}\label{lem:certk11:initial}
Suppose that $p\ge\ell$. Then, with $A=\frac1{10}\int(s_x-\frac98)^2\,d\mu_x$,
\[
(D-8\eta)\bigl(\tfrac9{10}-p\bigr)+\gamma(A-1)+\tfrac1{10}\Phi(V(G))+\theta\le D\,T .
\]
\end{lemma}

\begin{proof}
Consider the pattern function of order $6$
\[
X_0=(D-8\eta)\bigl(\tfrac9{10}-W_{01}\bigr)+\gamma\Bigl(\bigl(10[x_0\sim x_1]-\tfrac98\bigr)\bigl(10[x_0\sim x_2]-\tfrac98\bigr)-1\Bigr)+\sum_{k=1}^510^{k-1}\varphi_k+\theta-DT .
\]
Given $x_0$, the expectation of $10[x_0\sim x_1]$ is $s_{x_0}$, so $\langle X_0\rangle$ is the left side of the lemma minus $DT$. Each calculation provides nonnegative integers $a_\psi$ and pattern functions $\psi$ of order at most $6$, of the five kinds below, such that $X_0+\sum_\psi a_\psi\psi$ passes the test of Lemma~\ref{lem:certk11:check} with $k=6$ and $U=V(G)$. We show that $\langle\psi\rangle\ge0$ for every $\psi$; then $\langle X_0\rangle\le-\sum_\psi a_\psi\langle\psi\rangle\le0$.

In what follows, $h$ is a pattern of the roots, $[h]=\one_{\sigma_h}$ is the indicator that the roots have pattern $h$, that is, that their sampled graph is the type $\sigma_h$, $M_j$ is the mask of position $j$ with respect to the roots, and $\mathcal M=R^{\mathsf T}R$ for an integer matrix $R$ given in the data. Given the roots, the positions after the roots are independent, and the expectation of $\mathcal M[M_j,M_{j'}]$ over two fresh positions $j,j'$ is $v^{\mathsf T}\mathcal Mv\ge0$, where $v$ is the distribution of the mask.
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=*]
\item \emph{Squares.} $\psi=[h]\,\mathcal M[\text{feature}_1,\text{feature}_2]$ with $s$ roots and two groups of $u$ further positions each, where $(s,u)\in\{(4,1),(2,2),(1,2)\}$ (so at most six positions occur), a feature being the mask ($u=1$) or the triple $(\{M,M'\},a)$ as above ($u=2$). Then $\langle\psi\rangle\ge0$ by Lemma~\ref{lem:flags:gram}.
\item \emph{Cuts at four roots.} $\psi=[h]\bigl(c(M_4,M_5,W_{45})-\frac25\bigr)$, where $c$ is the charge~\eqref{eq:certk11:charge} below of a labeling (a special cut rule for $(\sigma_h,10)$, defined below) with respect to four roots.
\item \emph{Density at four roots.} $\psi=[h](W_{45}-\ell)$. Here $\langle\psi\rangle=\langle[h]\rangle(p-\ell)\ge0$.
\item \emph{Products at two roots.} $\psi=[h]\,\chi\,\mathcal M[M_4,M_5]$, where the multiplier $\chi$ depends on positions $0$ to $3$ and is one of the following:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the pivot multiplier
\[
\chi_{\mathrm{piv}}=[x_2\sim x_0][x_3\sim x_0]W_{23}+[x_2\not\sim x_0][x_3\not\sim x_0]\,\qzero\bigl(\tfrac89-W_{23}\bigr)-\tfrac45\bigl(\tfrac9{10}-W_{23}\bigr);
\]
\item the cut multiplier $c(M_2,M_3,W_{23})-\frac25+\frac3{20000}[M_2=M_3=0]$, where $c$ is the charge~\eqref{eq:certk11:charge} of the labeling with root clique $C=\{0,1\}$, rank $r=8$, and labels $-1,1,0,1$ for the masks $0,1,2,3$ (the validity check requires $C$ to be a clique of $\sigma_h$, that is, $W_{01}=1$; so $h=0$ and $\sigma_h$ is the edge $\{0,1\}$);
\item $W_{23}-\ell$;
\item $\frac9{10}-W_{23}$.
\end{enumerate}
Since $\mathcal M[M_4,M_5]$ has nonnegative conditional expectation, it suffices that $\chi$ has nonnegative conditional expectation given the roots. For~(c) and~(d) this is $\ell\le p<\frac9{10}$ (Lemma~\ref{lem:k11:basic}(b) and Lemma~\ref{lem:flags:basic}(b)). For~(a), $\chi_{\mathrm{piv}}$ does not involve position $1$, so its conditional expectation given the roots depends only on $x_0$. Given $x_0=x$, the fresh positions $2,3$ are independent samples from $\mu/10$; the first term has expectation $\frac1{100}\cdot2e(\cnn{x})$, the second $\frac{\qzero}{100}\bigl(\frac89\abs{N(x)}^2-2e(G[N(x)])\bigr)=\frac{2\qzero}{100}\Def[9](G[N(x)])$, and the third $-\frac45(\frac9{10}-p)=-\frac45\cdot\frac2{100}\Def[10](G)$. So the conditional expectation is
\[
\tfrac2{100}\Bigl(e(\cnn{x})+\qzero\Def[9]\bigl(G[N(x)]\bigr)-\tfrac45\Def[10](G)\Bigr)\ge0,
\]
because every clique of $G[N(x)]$ extends by $x$ to a clique of $G$, so $\omega(G[N(x)])\le9$; making $\cnn{x}$ one class and adding the classes of an optimal $9$-partition of $G[N(x)]$ shows
\[
\Dt[10](G)\le e(\cnn{x})+\Dt[9](G[N(x)])\le e(\cnn{x})+\qzero\Def[9](G[N(x)])
\]
by~\eqref{eq:flags:q0} at rank nine, and $\Dt[10](G)\ge\frac45\Def[10](G)$ by Lemma~\ref{lem:k11:basic}(a). For~(b) see the cut charges below; the extra term $\frac3{20000}[M_2=M_3=0]$ is nonnegative, so it only weakens the inequality.
\item \emph{Degrees at three roots.} $\psi=[h]\bigl(W_{i3}-\frac45\bigr)\mathcal M[M_4,M_5]$ with $i\in\{0,1,2\}$. Given the roots, $W_{i3}$ has expectation $\abs{N(x_i)}/10\ge\frac45$ by Lemma~\ref{lem:k11:basic}(c), so $W_{i3}-\frac45$ is valid by Lemma~\ref{lem:flags:basic}(c).
\end{enumerate}

\para{Cut charges.} Let $h$ be a pattern of the roots. A \emph{labeling} is a cut rule $\Pi$ for $(\sigma_h,10)$ (Definition~\ref{def:flags:charge}), with every priority zero, of the following special form. It consists of a clique $C$ of $\sigma_h$ (that is, $W_{ij}=1$ for all distinct $i,j\in C$, so the roots in $C$ carry distinct, pairwise adjacent vertices of $G$), a rank $r\in\{6,8\}$ with $\abs C+r\ge10$, and a label $\lambda(M)\in\{-1,0,1\}$ for every mask $M$, where $\lambda(M)=-1$ only if $M$ has no bit in $C$. The masks with label $-1$ form an affine part with clique $C$, rank $r$ and charge $(\beta_r,0)$, where $\beta_6=\frac13$ and $\beta_8=\frac38$; the masks with label $0$ and those with label $1$ form two one-side parts with the empty clique, rank $10$, and $\pi_P=0$ and $\pi_P=1$, respectively. A label that no mask carries gives no part. The conditions of Definition~\ref{def:flags:charge} hold: $C$ is a clique of $\sigma_h$ and $C\cap M=\emptyset$ for the masks $M$ with label $-1$; $\abs C+r\ge10$, and $0+10\ge10$ for the one-side parts; and the affine condition, $f(J)\le\beta_r$ for every weighted graph $J$ with $\omega(J)\le r$ and positive total mass, is~\eqref{eq:k11:small}. The masks of each part all have the same clique, so they are pairwise compatible, and Definition~\ref{def:flags:Lcharge} gives the charge $c=L_\Pi$ of two fresh positions with masks $M,M'$ and adjacency indicator $W$:
\begin{equation}\label{eq:certk11:charge}
c(M,M',W)=\begin{cases}\beta_r&\lambda(M)=\lambda(M')=-1,\\ \frac12W&\text{exactly one label is }-1,\\ W\,[\lambda(M)=\lambda(M')]&\text{otherwise}.\end{cases}
\end{equation}
Indeed, an affine part has $\pi_P=\frac12$, so an edge between it and a one-side part is monochromatic with probability $\frac12\pi_{P'}+\frac12(1-\pi_{P'})=\frac12$, and an edge between the two one-side parts with probability $0\cdot1+1\cdot0=0$. Apply Corollary~\ref{cor:flags:cut}(i), with $k=10$, $a=0$ and $b=\frac25$, to $G$ with the normalized masses $\mu/10$: every $2$-coloring of $G$ has normalized cost at least $f(G)=2\Dt[2](G)/100\ge\frac25$, and $\Pi$ has no residual part. So $c-\frac25$ is valid, that is, its conditional expectation given the roots is nonnegative. This gives $\langle\psi\rangle\ge0$ in~(R2), by Lemma~\ref{lem:flags:average}(a), and the nonnegativity of the conditional expectation of the cut multiplier in~(R4)(b).
\end{proof}

\subsection{Proof of Finite calculation~\ref{lem:k11:calc}}
Every outcome of the greedy partition is a partition into at most ten classes, so by Lemma~\ref{lem:k11:basic}(a)
\[
2\sum_{j=1}^{10}e(V_j)\ge2\Dt[10](G)\ge\tfrac85\Def[10](G)=80\bigl(\tfrac9{10}-p\bigr).
\]
With Corollary~\ref{cor:certk11:process} and $\eta\ge0$ this gives $\Phi(V(G))+10\theta\ge\gamma\,\E\sum_j\abs{V_j}^2+80\eta(\frac9{10}-p)$. Adding $\frac1{10}$ of this inequality to Lemma~\ref{lem:certk11:initial}, the potential, $\theta$ and $\eta$ cancel:
\[
D\bigl(\tfrac9{10}-p\bigr)+\gamma\Bigl(A-1+\tfrac1{10}\E\sum_j\abs{V_j}^2\Bigr)\le DT .
\]
Multiply by $100/D$ and recall $\delta=100(\frac9{10}-p)$, $10A=\int(s_x-\frac98)^2\,d\mu_x$ and $\sum_j\abs{V_j}^2-10=\Var$. In calculation~(a), $\gamma=0$, $\ell=\frac45$, and we obtain $\delta\le100T=1.278$. In calculation~(b), $\frac{100\gamma}{10D}=\frac7{12}$, $\ell=0.8872$ (valid by~(a)), and we obtain $\mathcal L\le100T=1.2695$. \qed

\subsection{Data and checking}
\begin{table}[ht]\centering\small
\caption{Contents of the data of each calculation.}\label{tab:certk11:rows}
\begin{tabular}{@{}lll@{}}\toprule
part & content (same shape in both calculations) & number\\\midrule
potential & values of $\varphi_1,\dots,\varphi_5$ & $31$\\
pivot inequality & Gram blocks $(s,h,R)$ with $s=1,2,3,3$ and six blocks with $s=4$ & $10$\\
initial inequality & squares (R1): $11$ at four roots, $2$ at two roots, $1$ at one root & $14$\\
& cuts (R2): $2$ with $r=6$, $\abs C=4$; $3$ with $r=8$, $\abs C=2$ & $5$\\
& density (R3) & $11$\\
& products (R4): $\chi_{\mathrm{piv}}$: 2, cut: 1, $W-\ell$: 2, $\frac9{10}-W$: 2 & $7$\\
& degrees (R5) & $12$\\\bottomrule
\end{tabular}
\end{table}

Each calculation is a list $[\theta,\eta,\varphi,\mathcal Y,\mathcal X]$ of exact integers. Here $\varphi$ is a list of six arrays, the $k$-th of length $2^{k(k-1)/2}$ indexed by the pattern code ($\varphi_0$ is empty). $\mathcal Y$ is the list of Gram blocks $[s,h,R]$, and $R$ is given by its rows. $\mathcal X$ is the list of rows $[\text{kind},h,a_\psi,\dots]$ of Lemma~\ref{lem:certk11:initial}: kind $0$ is (R1) with further entries $s,u,R$; kind $1$ is (R2) with $r$ and a labeling; kind $2$ is (R3); kind $3$ is (R4) with $R$, an index $0,1,2,3$ selecting $\chi_{\mathrm{piv}}$, the cut multiplier, $W-\ell$ or $\frac9{10}-W$, and the labeling for index $1$; kind $4$ is (R5) with $i$ and $R$. A labeling lists, for each mask, a part index and a root clique (and a third field, the priority, which is $0$ throughout), and for each part index its rule code. Part $0$ is the part with label $-1$ and has the rule code $[3]$: given a realization of the roots, let $Y$ be the union of the mask classes with label $-1$; this part is colored by an optimal $2$-coloring of $G[Y]$, with the two colors swapped with probability $\frac12$, and it costs nothing if $Y=\emptyset$. Parts $1$ and $2$ are the parts with labels $0$ and $1$ and have the rule codes $[0,0]$ and $[0,1]$; the code $[0,\epsilon]$ denotes the one-side rule with $\pi_P=\epsilon$. In the data the masks with label $-1$ all carry the clique $C$ and the masks of the one-side parts carry the empty clique. The rank of the part with label $-1$ is $r\in\{6,8\}$, as above, and the one-side parts have rank $10$. Table~\ref{tab:certk11:rows} summarizes the contents. The checker tests the validity conditions of the labelings for every mask $M$ with clique $C_M$ in a part of rank $r_M$ ($C_M$ is a clique of $\sigma_h$, that is, bit $\binom j2+i$ of $h$ is clear for all $i<j$ in $C_M$; $\abs{C_M}+r_M\ge10$; and $M$ has no bit in $C_M$); for the one-side parts these conditions hold trivially, forms the pattern functions of Lemmas~\ref{lem:certk11:pivot} and~\ref{lem:certk11:initial} from the data, rounds them up, and performs the test of Lemma~\ref{lem:certk11:check} on all $2^{15}$ patterns: six times for each pivot inequality (orders $1$ to $6$) and once for each initial inequality. No floating-point arithmetic is involved.

These checks, the soundness of the test (Lemma~\ref{lem:certk11:check}), and the derivation of Finite calculation~\ref{lem:k11:calc} from them are carried out in Lean, in its rational sampling framework applied to normalized natural weights (the statements for real masses in this appendix are proved by hand above); see Section~\ref{sec:verification} and Appendix~\ref{app:lean}.
\section{Lean formalization}\label{app:lean}

Three Lean~4 projects (toolchain \texttt{v4.24.0}, no external packages) prove Theorems~\ref{thm:k7:main}, \ref{thm:k9:main} and~\ref{thm:k11:main} from first principles. Each contains the source, the certificate data, a script that builds the project and prints the main statements together with their axiom dependencies, and a manifest of SHA-256 digests. A fourth project proves Theorem~\ref{thm:sharp:main} for natural-number masses (paragraph \emph{The sharp saving} below). A fifth, small project verifies the construction of Theorem~\ref{thm:k5:construction} (paragraph \emph{The construction} below), a sixth evaluates the finite checks of the rooted-edge certificates of Remark~\ref{rem:asm:k6}, and a seventh proves Theorem~\ref{thm:uniform:main} with the constant $\qval$ for natural-number masses (Remark~\ref{rem:fu:lean}). All seven projects are part of the certificate archive (Section~\ref{sec:verification}).

\paragraph{Statements.}
The three clique projects state their results for a graph given by a Boolean adjacency matrix on $\{0,\dots,n-1\}$ that is symmetric and has no loops; the clique condition says that no list of $t+1$ pairwise adjacent vertices exists. A two-coloring is a map to $\{0,1\}$. The graph declarations for $K_9$ and $K_{11}$ count monochromatic edges once, with $i<j$. The $K_7$ declarations use the ordered count \texttt{inside}, which counts every monochromatic edge twice, so that $3\,\mathtt{inside}\le n^2$ for a minimizing coloring is $6D_2\le n^2$. Weighted versions use natural-number vertex weights $w$ of total mass $M$, impose the clique condition on the support of $w$, and count the \emph{ordered} monochromatic weight $I=\sum_{i,j}w(i)w(j)$ over ordered pairs of adjacent vertices of the same color, so that for a fixed coloring $c$ the quantity $I(c)$ is twice the weight of its monochromatic edges; its minimum over $2$-colorings is $2D_2$, and over $t$-colorings (in \texttt{Deficit.weighted\_bound}) it is $2D_t$. The statements of the paper for real masses follow from the natural-weight theorems by Corollary~\ref{cor:prelim:transfer}, which is not part of the formal proofs. Table~\ref{tab:lean:decls} lists the main declarations.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{6cm}l@{}}
\toprule
declaration & statement & paper \\
\midrule
\texttt{Sudakov.k7} & some coloring has $3I\le n^2$ (unit weights) & Thm.~\ref{thm:k7:main} \\
\texttt{Sudakov.k7\_weighted} & some coloring has $3I\le M^2$ & Thm.~\ref{thm:k7:main} \\
\texttt{Sudakov.k7\_equality} & equality iff $6\mid n$ and $G=T_6(n)$ & Thm.~\ref{thm:k7:main} \\
\texttt{Sudakov.K9} & $D_2(G)\le 3n^2/16$ & Thm.~\ref{thm:k9:main} \\
\texttt{Sudakov.weighted} ($K_9$) & some coloring has $8I\le 3M^2$ & Thm.~\ref{thm:k9:main} \\
\texttt{Sudakov.equality\_iff} ($K_9$) & equality iff $8\mid n$ and $G=T_8(n)$ & Thm.~\ref{thm:k9:main} \\
\texttt{Sudakov.K11} & some coloring has at most $n^2/5$ monochromatic edges & Thm.~\ref{thm:k11:main} \\
\texttt{Sudakov.weighted\_K11} & some coloring has $5I\le 2M^2$ & Thm.~\ref{thm:k11:main} \\
\texttt{Sudakov.sharp\_K11} & $5D_2(T_{10}(10m))=(10m)^2$ & Thm.~\ref{thm:k11:main} \\
\texttt{Deficit.weighted\_bound} & $D_t\le\frac{80177}{100000}\Delta_t$ for all $t\ge1$ & Thm.~\ref{thm:uniform:main} (weaker constant) \\
the same, in \texttt{TheoremC} & $D_t\le\frac{50109}{62500}\Delta_t$ for all $t\ge1$ & Thm.~\ref{thm:uniform:main} \\
\texttt{Deficit.weighted} (sharp) & some coloring with $t$ colors has $5tI+4tE\le4(t-1)M^2$, for $1\le t\le34$ & Thm.~\ref{thm:sharp:main} \\
\texttt{Turan.rank34} & the same for $t=34$ and unit weights & Thm.~\ref{thm:sharp:main} \\
\bottomrule
\end{tabular}
\caption{Main declarations of the Lean projects. The two declarations named \texttt{Deficit.weighted\_bound} and \texttt{Deficit.weighted} belong to different projects.}\label{tab:lean:decls}
\end{table}

\paragraph{The sharp saving.}
The fourth project (toolchain \texttt{v4.24.0}, no external packages) uses the same graph encoding as the clique projects and natural vertex weights, zero allowed; the clique condition is imposed on the vertices of positive weight. Its main theorem \texttt{Deficit.weighted} states, for every $1\le t\le34$, that every such weighted graph has a coloring $c$ with values in $\{0,\dots,t-1\}$ with $5t\,I(c)+4t\,E\le4(t-1)M^2$, where $M$ is the total weight and $E$ and $I(c)$ are the ordered sums of Remark~\ref{rem:sharp:lean}; this is $\Dt\le\frac45\Def$. The declarations \texttt{Turan.rankTwo}, \texttt{Turan.rankThree} and \texttt{Turan.rankFour} are its instances at $t=2,3,4$, and \texttt{Turan.rank34} restates the case $t=34$ for a graph with unit weights. The proof is by strong induction on $t$: rank one is elementary, rank two is proved by the five-position certificate of Section~\ref{sec:sharp}, and every rank $3\le t\le34$ by the main certificate, which is evaluated with \texttt{native\_decide}; the calls to lower ranks go through the induction hypothesis. The combinatorial lemma behind the five-cycle inequality is proved without \texttt{native\_decide}. The main theorem depends on the same five axioms as the clique theorems (paragraph \emph{Trusted base} below).

\paragraph{The rooted-edge checks.}
The sixth project evaluates, with \texttt{native\_decide}, the finite checks of the two six-position certificates of Remark~\ref{rem:asm:k6}: it builds the integral Gram matrices, symmetrizes over all $720$ permutations, checks nonnegativity on representatives of all isomorphism classes of graphs on six positions with the required clique bound, checks that these representatives cover all $2^{15}$ graph codes, and checks the strict slack on $K_{2,2}\sqcup2K_1$. It does not formalize the encoding or the reduction from the finite check to the graph theorems.

\paragraph{The construction.}
The fifth project uses the same toolchain. It describes $G(4k,k,10k)$ by the fifteen classes of the template of Definition~\ref{def:k5c:template}, with sizes $4k$, $k$ and $10k$, and a vertex is a pair of a class and an index in it. Two vertices are adjacent if and only if their classes are adjacent in the template. A $2$-coloring is an arbitrary map from the vertices to $\{0,1\}$; its number of monochromatic edges is computed class pair by class pair, as the sum, over the adjacent pairs of classes, of the products of the numbers of vertices of each color in the two classes. The declaration \texttt{Construction.blowup\_free} states that no five vertices are pairwise adjacent, \texttt{Construction.counts} that there are $45k$ vertices and $693k^2$ edges, and \texttt{Construction.best} that for $k\ge1$ every $2$-coloring has at least $255k^2$ monochromatic edges, that an explicit coloring constant on the classes has exactly $255k^2$, and that $135\cdot255k^2=17\,(45k)^2$. The proof first recolors one class at a time, without increasing the cost, to reach a coloring constant on the classes, and then checks the $2^{14}$ class colorings with a fixed color of the apex by \texttt{native\_decide}. The general formula of Proposition~\ref{prop:k5c:family} is not formalized. A clean build with one thread took about $7$ seconds.

\paragraph{Structure.}
The Lean proofs of the three clique theorems follow the paper with two differences in presentation. Instead of a maximizer over the weight simplex (Lemma~\ref{lem:ext:degree}), they fix the graph and take a counterexample weighting of least integral mass; moving one unit of weight gives a degree condition that suffices for the proof (in the $K_{11}$ project the weaker $s_x\le2$), without compactness. The finite checks are stated for every relabeled code of a fixed number of sampled positions, and a proved lemma converts a successful check into the inequality for an arbitrary weighted graph sampled with replacement (Section~\ref{sec:flags}). The certificate files are read by an untrusted decoder; the soundness lemma holds for every decoded expression, so a malformed entry can at worst be read as a different (still sound) expression or make a check fail; it cannot make a false inequality pass.

\paragraph{Trusted base.}
The public theorems depend on the axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and, through \texttt{native\_decide}, on \texttt{Lean.ofReduceBool} and \texttt{Lean.trustCompiler}. The last two mean that the large finite checks are executed by compiled code, so the Lean compiler and the C toolchain are trusted. No user-declared axiom, \texttt{sorry}, external solver or floating-point computation is used. The declarations of the construction project use a subset of these axioms. In the $K_7$ and $K_{11}$ projects the lower bounds for the balanced complete multipartite graphs use only the first three axioms.

\paragraph{Reproduction.}
For the $K_7$ project, a fresh build with four Lean threads took about 35 minutes and ended with the dependency audit passing for all public statements. For the $K_9$ project the same took about 31 minutes, with the same outcome. For the $K_{11}$ project it took about 36 minutes, and the audit printed ``All six theorem dependency checks passed''. For the project of Theorem~\ref{thm:sharp:main} (also toolchain \texttt{v4.24.0}), a fresh build with four Lean threads took about 42 minutes; its manifest check, its replay of every certificate coefficient and its axiom report passed. For the project \texttt{TheoremC}, a fresh build with three Lean threads took about 36 minutes and printed the statement and axiom report of \texttt{Deficit.weighted\_bound}.

\end{document}